\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amssymb}
\usepackage[authoryear]{natbib}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\AtBeginDocument{\emergencystretch=5em}
\providecommand{\startlocaldefs}{}
\def\endlocaldefs{}

\newcommand{\keywordseparator}{\ }
\newcommand{\kwd}[1]{\unskip\keywordseparator#1\renewcommand{\keywordseparator}{; }\ignorespaces}
\newcommand{\kwdgroup}[2][]{
  \renewcommand{\keywordseparator}{\ }
  \def\keywordtype{#1}\def\primarykeywords{type=primary}
  \ifx\keywordtype\primarykeywords\textit{Primary: }\else\textit{Secondary: }\fi
  #2\quad
}
\newenvironment{keyword}[1][]{
  \par\smallskip\noindent\small
  \renewcommand{\keywordseparator}{\ }
  \def\keywordclass{#1}
  \ifx\keywordclass\empty\textbf{Keywords: }\else\textbf{MSC2020: }\fi
}{\par}
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\relax\fi
\RequirePackage{amsthm,amsmath,amsfonts,amssymb,mathtools}
\RequirePackage{graphicx}
\graphicspath{{figures/}}
\RequirePackage{natbib}
\RequirePackage{refcount}
\RequirePackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black}
\RequirePackage[capitalise,noabbrev,nameinlink]{cleveref}
\numberwithin{equation}{section}
\startlocaldefs

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\AddToHook{env/theorem/begin}{\crefalias{theorem}{theorem}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/example/begin}{\crefalias{theorem}{example}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\AddToHook{cmd/appendix/before}{%
  \crefalias{section}{appendix}%
  \crefalias{subsection}{subappendix}%
  \crefalias{subsubsection}{subsubappendix}}

\newcommand{\proofof}[1]{Proof of #1}
\makeatletter
\newcommand{\@occ@alph@enumi}{\renewcommand{\theenumi}{\alph{enumi}}\renewcommand{\labelenumi}{\textup{(\theenumi)}}}
\newcommand{\@occ@alph@enumii}{\renewcommand{\theenumii}{\alph{enumii}}\renewcommand{\labelenumii}{\textup{(\theenumii)}}}
\newcommand{\@occ@alph@enumiii}{\renewcommand{\theenumiii}{\alph{enumiii}}\renewcommand{\labelenumiii}{\textup{(\theenumiii)}}}
\newcommand{\@occ@alph@enumiv}{\renewcommand{\theenumiv}{\alph{enumiv}}\renewcommand{\labelenumiv}{\textup{(\theenumiv)}}}
\newcommand{\@occ@roman@enumi}{\renewcommand{\theenumi}{\roman{enumi}}\renewcommand{\labelenumi}{\textup{(\theenumi)}}}
\newcommand{\@occ@roman@enumii}{\renewcommand{\theenumii}{\roman{enumii}}\renewcommand{\labelenumii}{\textup{(\theenumii)}}}
\newcommand{\@occ@roman@enumiii}{\renewcommand{\theenumiii}{\roman{enumiii}}\renewcommand{\labelenumiii}{\textup{(\theenumiii)}}}
\newcommand{\@occ@roman@enumiv}{\renewcommand{\theenumiv}{\roman{enumiv}}\renewcommand{\labelenumiv}{\textup{(\theenumiv)}}}
\newenvironment{alphenum}[1][]
  {\begin{enumerate}%
   \csname @occ@alph@\@listctr\endcsname\ignorespaces}
  {\end{enumerate}}
\newenvironment{romanenum}[1][]
  {\begin{enumerate}%
   \csname @occ@roman@\@listctr\endcsname\ignorespaces}
  {\end{enumerate}}
\makeatother
\endlocaldefs

\hypersetup{
  pdftitle={Frequentist Calibration of Martingale Posteriors: The Limits of Predictive Smoothing (Complete Version)},
  pdfauthor={Adam J. Suarez}
}
\newcommand{\suppref}[1]{\Cref{#1}}
\newcommand{\supprange}[2]{\Crefrange{#1}{#2}}
\newcommand{\mainref}[1]{\Cref{#1}}
\newcommand{\mainrange}[2]{\Crefrange{#1}{#2}}

\newcommand{\introsupplementnote}{}

\begin{document}
\title{Frequentist Calibration of Martingale Posteriors: The Limits of Predictive Smoothing}
\author{Adam J. Suarez\\\small\texttt{adam@ajsuarez.com}}
\date{}
\maketitle

\begin{abstract}
Under independent sampling, a consistent predictive-resampling rule can yield nominal $95\%$ equal-tailed intervals covering only $83.42\%$ in the limit, matching an unsmoothed P\'olya urn stopped early. With unit harmonic weights and current-law-preserving Markov smoothing, continuation can remove conditional variance relative to Dirichlet continuation from the same predictive law (\emph{covariance loss}). For a bounded nondegenerate scalar feature, require at least nominal asymptotic equal-tailed coverage across confidence levels and fixed local tilts. Pairing this coverage with a level-averaged squared half-width asymptotically at most the efficient Gaussian value is equivalent to first-order Bayesian-bootstrap agreement in conditional quadratic Wasserstein distance around the empirical mean. Even under this agreement, the width bound leaves covariance loss unidentified. A one-sided predictive-variance ceiling implies the width bound and, with local coverage at levels dense in an interval up to one, forces variance consistency and vanishing $n$-scaled loss. Dropping the width bound allows exact all-level coverage with unbounded inefficiency, while testing levels bounded away from one can still hide positive loss. Refining dyadic grids keep positive finite-time densities and calibrate nondegenerate bounded Lipschitz features, including cell widths of order $n^{-1/3}$ under smoothness and tail conditions on the log density ratio.
\end{abstract}



\tableofcontents

\section{Introduction}\label{sec:predictive-occupation-introduction}

Why can a nominal $95\%$ equal-tailed credible interval from predictive resampling cover only $83.42\%$ of the time? Consider a two-color urn under independent $\operatorname{Bernoulli}(p)$ sampling ($p\in(0,1)$, $\sigma^2=p(1-p)$) with concentration $a>0$ and interior initial proportions $(q_0,1-q_0)$. Giving refresh weight $c\in(1/2,1)$ to the observed color and distributing $1-c$ in the current proportions updates the color-$1$ probability by $q_{i+1}=q_i+c(X_{i+1}-q_i)/(a+i+1)$. Then $q_n\to p$ almost surely, yet downweighting new draws inflates the asymptotic sampling variance of $n^{1/2}(q_n-p)$ to $\{c^2/(2c-1)\}\sigma^2$ \citep[Theorem~9]{Chung1954} while shrinking the limiting conditional variance of $n^{1/2}(q_\infty-q_n)$ to $c^2\sigma^2$ (\Cref{sec:predictive-occupation-persistent-smoothing-a-covariance-obstruction}). At $c=3/4$, sampling variance is twice continuation variance, giving $83.42\%$ limiting coverage. Stopping an unsmoothed P\'olya urn early at $N=2n$ gives the exact same $83.42\%$ limit. There sampling variance stays $\sigma^2$, while truncation leaves half the continuation variance (\Cref{sec:predictive-occupation-recurrent-full-freezes}). Simulating longer cures early stopping, not persistent smoothing. Across samples the fitted center moves; given one sample, continuation reflects only conditional spread, so frequentist calibration is separate from working-law convergence.

Predictive resampling \citep{FongHolmesWalker2023} quantifies uncertainty without a prior over parameters by simulating future draws sequentially and taking the conditional law of the random limit as a \emph{martingale posterior}. Related conditionally identically distributed (c.i.d.) rules are framed by their authors as Bayesian predictive inference \citep{BertiPratelliRigo2004,BertiDreassiPratelliRigo2021,FortiniPetrone2020}, though directly specified rules need not arise from conditioning a prior. For independent observations $X_1,\ldots,X_n\sim P$ on a standard Borel space $E$, starting from an initial opinion $Q_0$ and concentration $a>0$, a history-dependent Markov kernel $K_i$ satisfying $Q_iK_i=Q_i$ updates the predictive distribution by
\[
Q_{i+1}=Q_i+\frac{K_i(X_{i+1},\cdot)-Q_i}{a+i+1}.
\]
Invariance makes $(Q_i)_{i\ge n}$ a martingale under continuation ($X_{i+1}\sim Q_i$, $i\ge n$) with weak limit $Q_\infty$; at $K_i=I$, continuation is a Blackwell--MacQueen P\'olya urn \citep{BlackwellMacQueen1973} yielding $\operatorname{DP}\{(a+n)Q_n\}$. Unit harmonic weight governs our undercoverage analysis: under identity updates, slower power-law weights $(a+i+1)^{-\zeta}$ ($\zeta\in(1/2,1)$) push coverage toward $100\%$ (\Cref{rem:predictive-occupation-compensating-gain}). For any Hilbert feature $\Phi$ with $Q_n\|\Phi\|^2<\infty$, coupling the smoothed path to one $\operatorname{DP}\{(a+n)Q_n\}$ draw contracts centered means in convex order and writes the posterior covariance reduction relative to $\operatorname{DP}\{(a+n)Q_n\}$, or \emph{covariance loss}, as an exact harmonic sum of expected future within-kernel deficits, with $n$-scaled trace $\Omega_n$ (\Cref{thm:predictive-occupation-exact-covariance-loss-and-future-occupation}).

\Cref{thm:predictive-occupation-local-coverage-converse} characterizes calibration for bounded scalar $f$ ($\sigma^2=\operatorname{Var}_P(f)>0$) along local tilts $dP_{n,h}=\{1+hn^{-1/2}(f-Pf)/\sigma\}\,dP$ ($h\in\mathbb R$) under a fixed strategy. At least nominal asymptotic equal-tailed coverage for every fixed $h$ and all confidence levels (or a dense set of them), with integrated squared half-width $W_n\le 1+o_P(1)$ in $\sigma/n^{1/2}$ units, is equivalent to first-order Bayesian-bootstrap agreement \citep{Rubin1981,Lo1987}: $\mathcal L_n^*\{n^{1/2}(Q_\infty f-\mathbb P_nf)\}\to N(0,\sigma^2)$ in $\mathsf W_2$ in $P^\infty$-probability (\Cref{sec:predictive-occupation-local-coverage-converse}). The predictive-variance ceiling $[\operatorname{Var}_{Q_n}(f)-\sigma^2]_+\to0$ implies $W_n\le 1+o_P(1)$ and needs local coverage only at levels dense in some $(1-\alpha_0,1)$ to force $\operatorname{Var}_{Q_n}(f)\to\sigma^2$, $\Omega_n(f)\to0$, $n^{1/2}(Q_nf-\mathbb P_nf)\to0$, and all-level calibration; width alone leaves $\Omega_n(f)$ unidentified. Without the width bound, a full-support four-point rule achieves exact all-level tilted coverage with positive loss and unbounded inefficiency (\Cref{prop:predictive-occupation-four-point-inefficiency}); under the ceiling, a stopped Brownian urn achieves exact $95\%$ tilted coverage (overcovering below $95\%$, \Cref{prop:predictive-occupation-single-level-counterexample}) and a clipped-normal rule in the supplement achieves exact coverage up to any cutoff $1-\alpha_0<1$, both with positive loss.

At full-support $p\in\Delta_d^\circ$ ($d\ge2$) from any $q_0\in\Delta_d$, window contiguity reduces local non-undercoverage for every coordinate $e_j$ (under its own tilts) to repeated-sampling conditions on realized kernels and fitted means (\Cref{thm:predictive-occupation-interior-truth-calibration}), ruling out continuous interior smoothers with $K(p)\ne I_d$ (\Cref{cor:predictive-occupation-persistent-local-failure}). Under almost-sure consistency and stability for every eigenvalue $\lambda$ of $K(p)^T$ on the simplex tangent space ($\operatorname{Re}\lambda>1/2$), the asymptotic sampling, multinomial, and continuation covariances satisfy $V\succeq\Sigma\succeq\Gamma$, with $V\ne\Gamma$ when $K(p)\ne I_d$ and equality possible on contrasts fixed by $K(p)$ (\Cref{thm:predictive-occupation-sampling-resampling-covariance-order,cor:predictive-occupation-persistent-scalar-coverage}). Any nonzero tangent eigenvalue of $K(p)^T$ with $\operatorname{Re}\lambda\le1/2$ drives joint Euclidean-ball coverage to zero (\Cref{thm:predictive-occupation-spectral-threshold-collapse}), as at the uniform law for a unit-harmonic, common-rate, fixed-order binary flip-$1/4$ adaptation of \citet{AgnolettoRigonDunson2026}. Outside $\Delta_d^\circ$, centering and future loss decouple (\Cref{prop:predictive-occupation-terminal-mixture-and-strict-undercoverage}).

\Cref{sec:predictive-occupation-adaptive-intervention-budgets} develops two sufficient calibration regimes. On $\mathbb R$ from a positive initial density, refining dyadic grids \citep{BertiDreassiPratelliRigo2021,BertiDreassiLeisenPratelliRigo2023} keep positive finite-time densities and calibrate nondegenerate bounded Lipschitz features under \Cref{prop:predictive-occupation-refining-grid-calibration}(a) (widths $\sum_{i<n}w_i=o(n^{1/2})$ for arbitrary Borel $P$) or \Cref{prop:predictive-occupation-refining-grid-calibration}(b) (including widths as large as order $n^{-1/3}$ in its smooth-ratio class). Separate summability gives density-valued limits \citep{BertiPratelliRigo2013} and total-variation consistency for sampling densities (\Cref{prop:predictive-occupation-refining-grid-calibration}(c)). Without localization, no-reset waning budgets calibrate at $o(n^{1/2})$ in general and $o(n)$ under bounded operators while approaching $\mathbb P_n$ in total variation (\Cref{prop:predictive-occupation-sqrt-budget-calibration,thm:predictive-occupation-coverage-under-adaptive-sublinear-intervention-budgets}). For finite horizons $N/n\to r\in(1,\infty)$, \Cref{sec:predictive-occupation-recurrent-full-freezes} compares $(1-n/N)^{-1/2}$ rescaling with $\operatorname{DP}\{(a+N)Q_N\}$ completion. Completion is exact for unsmoothed post-$N$ tails ($K_i=I$, $i\ge N$) and otherwise controlled in squared $\mathsf W_{2,\mathcal H}$ by the post-$N$ $n$-scaled loss.

Our unit-harmonic class covers fixed-kernel Dirichlet sequences \citep{BertiDreassiLeisenPratelliRigo2023kernel}, refining partitions \citep{BertiDreassiPratelliRigo2021,BertiDreassiLeisenPratelliRigo2023}, unit-weight discrete Metropolis--Hastings rules \citep[rule MAD-1]{AgnolettoRigonDunson2026}, and unit-weight Gaussian-copula updates \citep{HahnMartinWalker2018,HolmesWalker2023}, also from a fitted start \citep[(17)]{BissiriWalker2025}. For a continuous distribution function, interior rows, and $0<|\rho|<1$ ($\rho=0$ is complete refresh), the larger weight of \citet{FongHolmesWalker2023} eventually leaves this Markov class (\Cref{rem:predictive-occupation-compensating-gain}). Prior work gives working-law central limit theorems \citep{BertiPratelliRigo2021,FortiniPetrone2020,FortiniPetrone2025,FortiniNgPetroneRousseauWei2026}, also for regression \citep[Theorem~2]{AgnolettoEtAl2026Regression}, and frequentist results for parametric \citep{FongYiu2026parametric} and quantile \citep[Theorems~3--4]{FongYiu2026quantile} continuations. \citet{WangFongFrazier2026} express equal-tailed interval coverage through the limiting sampling and continuation variances in Corollary~1(i), note in Appendix~C.2.1 that the two can differ even when the predictive limit equals $P$, and propose bootstrap bagging as a conservative remedy. Here we characterize external frequentist calibration of unadjusted nonparametric martingale posteriors.\introsupplementnote
\section{Two laws and one predictive strategy}\label{sec:predictive-occupation-two-laws-and-one-predictive-strategy}

\subsection{Invariant harmonic updates and simulated continuation}

Let $E$ be a standard Borel space. On $E^{\mathbb N}$, write $X_1,X_2,\ldots$ for the coordinate observations, $\mathcal F_n=\sigma(X_1,\ldots,X_n)$ for the $\sigma$-field of the first $n$ observations ($\mathcal F_0$ trivial), and $\mathbb P_n=n^{-1}\sum_{j=1}^n\delta_{X_j}$ for the empirical distribution. Write $Qf=\int f\,dQ$ for $Q$-integrable $f$. Unsubscripted logarithms are natural.

Fix an initial opinion, $Q_0$, on $E$, and a concentration parameter $a>0$. After each finite history $x_{1:n}\in E^n$ ($n\ge0$), the observer specifies a Markov kernel $K_n$ such that $(x_{1:n},x)\mapsto K_n(x_{1:n},x,A)$ is Borel measurable on $E^n\times E$ and $(Q_nK_n)(A)=\int K_n(x_{1:n},x,A)\,Q_n(dx)=Q_n(A)$ for every Borel set $A\subseteq E$. Suppressing $X_{1:n}$ in $K_n(X_{n+1},\cdot)$, the opinion updates at unit harmonic step weight $\gamma_{n+1}=(a+n+1)^{-1}$ by
\begin{equation}\label{eq:predictive-occupation-harmonic-update}
Q_{n+1}=Q_n+\frac{K_n(X_{n+1},\cdot)-Q_n}{a+n+1}.
\end{equation}
This unit harmonic weight matches the P\'olya urn and defines the scope of our undercoverage analysis; under identity updates, larger power-law weights $(a+n+1)^{-\zeta}$ ($\zeta\in(1/2,1)$) yield asymptotic overcoverage (\Cref{rem:predictive-occupation-compensating-gain}). Any recursion with predictable step weight $g_n/(a+n+1)$ and a $Q_n$-invariant Markov kernel $K_n$ enters \eqref{eq:predictive-occupation-harmonic-update} through $\widetilde K_n=g_nK_n+(1-g_n)Q_n$ whenever $0\le g_n\le 1$, or when $g_n>1$ and $K_n(x,\cdot)\ge(1-g_n^{-1})Q_n$ for every $x\in E$; weights $g_n>1$ violating this minorization leave the Markov class \eqref{eq:predictive-occupation-harmonic-update} (\Cref{rem:predictive-occupation-compensating-gain}).

Write $\mathsf R$ for the working law on $E^{\mathbb N}$ generated by $X_{n+1}\mid\mathcal F_n\sim Q_n$, with prefix laws $\mathsf R_n$. By \citet[Theorem~3.1]{BertiPratelliRigo2012} and \citet[Theorem~3]{BertiDreassiPratelliRigo2021}, the sequence is c.i.d.\ if and only if $Q_n$ is stationary for $x\mapsto Q_{n+1}(x_{1:n},x)$ at the empty history and for $\mathsf R_n$-almost every $x_{1:n}$ thereafter. Integrating \eqref{eq:predictive-occupation-harmonic-update} against $Q_n(dx)$ reduces this to $Q_nK_n=Q_n$. We impose it for every $x_{1:n}$, so under continuation from any supplied history $(Q_if)_{i\ge n}$ is a martingale for each bounded Borel $f$, without requiring exchangeability \citep[Proposition~2.2]{Kallenberg1988}. See also \citet{BertiPratelliRigo2004}. For $K_n=K$ fixed across steps and histories, this is equivalent to $Q_0K=Q_0$ and $K(x,\cdot)K=K(x,\cdot)$ for all $x$, giving a pointwise version of the kernel-based Dirichlet construction \citep{FortiniPetroneSariev2021,BertiDreassiLeisenPratelliRigo2023kernel} (\suppref{sec:predictive-occupation-dirichlet-domination-on-every-history}). Write $\mathsf P_{n,x_{1:n}}^*$ for the continuation law on $E^{\mathbb N}$ from $x_{1:n}\in E^n$, drawing $X_{i+1}\sim Q_i$ and applying \eqref{eq:predictive-occupation-harmonic-update} for $i\ge n$ with all history-dependent state and cumulative smoothing weight retained. We abbreviate it to $\mathsf P_n^*$, with expectation $\mathsf E_n^*$ and conditional law $\mathcal L_n^*$.

We study inferential targets in a separable real Hilbert space, $\mathcal H$, defined by a Borel feature map $\Phi:E\to\mathcal H$ (covering scalar means, probability vectors in $\mathbb R^d$ or $\ell^2(\mathbb N_0)$, and kernel mean embeddings \citep[Theorem~1]{SriperumbudurGrettonFukumizuScholkopfLanckriet2010}), writing
\begin{equation}\label{eq:predictive-occupation-feature-mean-and-covariance}
\mu_\Phi(Q)=Q\Phi,\qquad
C_\Phi(Q)=Q(\Phi\otimes\Phi)-(Q\Phi)\otimes(Q\Phi).
\end{equation}
Along $(X_i)_{i>n}\sim\mathsf P_{n,x_{1:n}}^*$ whenever $Q_n\|\Phi\|^2<\infty$, the martingale $(Q_i\Phi)_{i\ge n}$ converges almost surely and in $L^2(\mathsf P_{n,x_{1:n}}^*)$ to a terminal limit, $\Theta_\infty$, with $\mathsf E_n^*\Theta_\infty=Q_n\Phi$; our fixed-history coupling and covariance results require only $Q_n\|\Phi\|^2<\infty$, whereas the asymptotic calibration theorems assume a uniform bound $\sup_x\|\Phi(x)\|\le B<\infty$. Equipping $E$ with any compatible Polish metric, \suppref{lem:predictive-occupation-working-law-posterior-and-specified-continuation} shows that $(Q_N)_{N\ge n}$ and $(\mathbb P_N)_{N\ge1}$ converge weakly $\mathsf P_{n,x_{1:n}}^*$-almost surely (and in total variation when $E$ is countable and discrete) to a Borel measurable random probability measure $Q_\infty=\mathcal T$ defining a measurable martingale posterior kernel
\begin{equation}\label{eq:predictive-occupation-barycentre-identity}
\Pi_n(x_{1:n},\cdot)=\mathcal L_{\mathsf P_{n,x_{1:n}}^*}(Q_\infty),\qquad
\mathsf E_n^*Q_\infty=Q_n,
\end{equation}
and that $\Theta_\infty=Q_\infty\Phi$ $\mathsf P_{n,x_{1:n}}^*$-almost surely for each fixed Borel map $\Phi$ with $Q_n\|\Phi\|^2<\infty$.

\subsection{Independent sampling, credible sets, and the P\'olya--Dirichlet baseline}\label{sec:predictive-occupation-classical-identity-baseline}

We evaluate coverage under independent sampling from $P$ on $E$, with product laws $P^{\otimes n}$ and $P^\infty$, under which $n^{1/2}(\mathbb P_n\Phi-P\Phi)\Rightarrow N_{\mathcal H}\{0,C_\Phi(P)\}$ for bounded Borel $\Phi$. External sampling and the working law can differ sharply \citep[Examples~1 and~4]{DreassiLeisenPratelliRigo2026}: pure empirical updating ($a=0$) from one draw repeats that value forever under $\mathsf R$, whereas restarting from $n$ observations generates a P\'olya urn on the observed values. Defining $\mathsf P_{n,x_{1:n}}^*$ via \eqref{eq:predictive-occupation-harmonic-update} on every $x_{1:n}\in E^n$ constructs credible sets without a de Finetti representation for $\mathsf R$ or domination of $P^{\otimes n}$ by $\mathsf R_n$. Write $\Phi_{\mathrm N}$, $\phi=\Phi_{\mathrm N}'$, and $z_u=\Phi_{\mathrm N}^{-1}(u)$ for the standard normal distribution function, density, and $u$-quantile, and normalize total variation distance by
\begin{equation}\label{eq:predictive-occupation-tv-and-hellinger}
\operatorname{TV}(P,Q)=\sup_A|P(A)-Q(A)|=\tfrac12\|P-Q\|_1.
\end{equation}

For nominal level $1-\alpha\in(0,1)$, set $R_{n,\alpha}=\inf\{u\ge0:\mathsf P_n^*(\|\Theta_\infty-Q_n\Phi\|\le u)\ge 1-\alpha\}$ and, for $\ell\in\mathcal H$ and $u\in(0,1)$, $\xi^*_{n,u}(\ell)=\inf\{x\in\mathbb R:\mathsf P_n^*(\langle\ell,\Theta_\infty\rangle\le x)\ge u\}$. The closed Hilbert-norm credible ball for $P\Phi$ and equal-tailed credible interval for $\langle\ell,P\Phi\rangle$ are
\begin{equation}\label{eq:predictive-occupation-general-credible-ball}
B_{n,\alpha}=\bigl\{\theta\in\mathcal H:\|\theta-Q_n\Phi\|\le R_{n,\alpha}\bigr\},
\end{equation}
and
\begin{equation}\label{eq:predictive-occupation-scalar-continuation-interval}
I_{n,\alpha}(\ell)=\bigl[\xi^*_{n,\alpha/2}(\ell),\,\xi^*_{n,1-\alpha/2}(\ell)\bigr].
\end{equation}
For a scalar Borel function $f:E\to\mathbb R$ with $Q_nf^2<\infty$, we write $\xi^*_{n,u}(f)$ for the conditional $u$-quantile of $Q_\infty f$, and $I_{n,\alpha}(f)$ and $\Omega_n(f)$ for the interval \eqref{eq:predictive-occupation-scalar-continuation-interval} (with $\mathcal H=\mathbb R$, $\Phi=f$, and $\ell=1$) and its weighted future variance deficit. On a finite space $E=\{1,\ldots,d\}$ with coordinate map $\Phi(x)=e_x\in\mathbb R^d$, where $Q_n\Phi=q_n$ and $\Theta_\infty=q_\infty$, $I_{n,\alpha}(f)$ coincides with \eqref{eq:predictive-occupation-scalar-continuation-interval} for the contrast vector $f\in\mathbb R^d$. Throughout this paper, we consider coverage only for bounded feature means $P\Phi$ and their linear projections $\langle\ell,P\Phi\rangle$. Total-variation density bands and unbounded moments are outside our scope.

When $K_i(x,\cdot)=\delta_x$ at every step, \eqref{eq:predictive-occupation-harmonic-update} reduces to the P\'olya urn \citep{BlackwellMacQueen1973}. Restarting at the supplied history gives the usual posterior formula for conditionally independent sampling \citep[Proposition~4 and Theorem~1]{Ferguson1973},
\begin{equation}\label{eq:predictive-occupation-identity-dirichlet-baseline}
Q_n=\frac{aQ_0+n\mathbb P_n}{a+n},\qquad
\Pi_n=\operatorname{DP}(aQ_0+n\mathbb P_n),
\end{equation}
where $a\downarrow0$ recovers the Bayesian bootstrap \citep{Rubin1981} by the coupling of \citet[(6.12)]{Lo1987}, and $n^{1/2}\|(Q_n-\mathbb P_n)\Phi\|\le 2aBn^{1/2}/(a+n)\to0$ pathwise. For distribution functions, \citet[Theorem~2.1]{Lo1983} states a Brownian bridge limit for a continuous sampling law on $[0,1]$ dominated by $Q_0$, \citet[Theorem~2.1]{Lo1987} gives a Gaussian approximation on $\mathbb R$ including $a=0$, and \citet[Theorem~1]{RayVanDerVaart2021} treat conditional Laplace transforms of projections. Matching weak limits need not yield nominal coverage for closed balls at a discontinuous quantile: when $P$ is a point mass, the Bayesian-bootstrap radius is $R_{n,\alpha}=0$ and $B_{n,\alpha}$ covers $P\Phi$ with probability one. Assuming $C_\Phi(P)\ne0$ for $B_{n,\alpha}$ ensures that the limiting norm distribution function is continuous and strictly increasing on $[0,\infty)$, while assuming $\langle\ell,C_\Phi(P)\ell\rangle>0$ for $I_{n,\alpha}(\ell)$ ensures the same on $\mathbb R$ (\suppref{lem:predictive-occupation-gaussian-coverage-transfer}).
\section{Dirichlet comparison and local coverage characterization}\label{sec:predictive-occupation-occupation-covariance-loss-and-coverage}

\subsection{Same-start Dirichlet coupling and exact covariance loss}\label{sec:predictive-occupation-an-exact-covariance-identity}

Let $f:E\to\mathbb R$ be a bounded Borel function. Along a simulated continuation from $X_1,\ldots,X_n$, drawing $X_{i+1}$ from $Q_i$ at step $i\ge n$ updates $Q_if$ by $\gamma_{i+1}\{(K_if)(X_{i+1})-Q_if\}$, where $\gamma_{i+1}=(a+i+1)^{-1}$. Replacing the identity kernel $K_i=I$ by a $Q_i$-invariant Markov kernel $K_i$ reduces the conditional step variance from $\gamma_{i+1}^2\operatorname{Var}_{Q_i}(f)$ to $\gamma_{i+1}^2\operatorname{Var}_{Q_i}(K_if)$; since $Q_i=Q_iK_i$, the law of total variance gives
\[
\operatorname{Var}_{Q_i}(f)-\operatorname{Var}_{Q_i}(K_if)
=\int Q_i(dx)\operatorname{Var}_{Y\sim K_i(x,\cdot)}\{f(Y)\}\ge0.
\]

More generally, for a Borel feature map $\Phi:E\to\mathcal H$ into a separable real Hilbert space $\mathcal H$ with $Q_n\|\Phi\|^2<\infty$ at the fixed starting history $x_{1:n}\in E^n$, invariance gives $\mathsf E_n^*Q_i\|\Phi\|^2=Q_n\|\Phi\|^2<\infty$ for every $i\ge n$, so $m_i=Q_i\Phi$ converges almost surely and in $L^2(\mathsf P_n^*)$ to $\Theta_\infty$. At step $i\ge n$, smoothing removes the positive within-kernel covariance operator
\begin{equation}\label{eq:predictive-occupation-covariance-deficit}
\mathcal D_i
=C_\Phi(Q_i)-\operatorname{Cov}_{Q_i}(K_i\Phi)
=\int Q_i(dx)\operatorname{Cov}_{Y\sim K_i(x,\cdot)}\{\Phi(Y)\}\succeq0,\qquad
\mathfrak d_i=\operatorname{tr}\mathcal D_i,
\end{equation}
and summing expected trace losses across future steps defines the \emph{weighted future covariance deficit}
\begin{equation}\label{eq:predictive-occupation-future-loss-occupation}
\Omega_n
=n\sum_{i=n}^\infty
\frac{\mathsf E_n^*\mathfrak d_i}{(a+i+1)(a+i+2)}.
\end{equation}
Write $Z_n=n^{1/2}(\Theta_\infty-Q_n\Phi)$. The next theorem couples $(X_i)_{i>n}$ with a single draw $\widetilde Q_{\infty,n}\sim\operatorname{DP}\{(a+n)Q_n\}$ on an extended probability space (still denoted by $\mathsf E_n^*$ when averaging over both variables) whose feature mean generates the entire smoothed martingale by conditioning.

\begin{theorem}\label{thm:predictive-occupation-exact-covariance-loss-and-future-occupation}
Fix any finite history $x_{1:n}\in E^n$ in the invariant harmonic rule \eqref{eq:predictive-occupation-harmonic-update}, and let $\Phi:E\to\mathcal H$ be a Borel map with $Q_n\|\Phi\|^2<\infty$. One probability space carries $(X_i)_{i>n}\sim\mathsf P_n^*$ and $\widetilde Q_{\infty,n}\sim\operatorname{DP}\{(a+n)Q_n\}$ such that $\mathsf E_n^*(\widetilde Q_{\infty,n}\Phi\mid\mathcal F_N)=Q_N\Phi$ for every $N\ge n$ and $\Theta_\infty=\mathsf E_n^*(\widetilde Q_{\infty,n}\Phi\mid\mathcal F_\infty)$ almost surely, where $\mathcal F_\infty=\sigma(\bigcup_{N\ge n}\mathcal F_N)$. Moreover, $\widetilde Z_n=n^{1/2}(\widetilde Q_{\infty,n}\Phi-Q_n\Phi)$ satisfies $\mathsf E_n^*\|Z_n-\widetilde Z_n\|^2=\Omega_n$.
\end{theorem}

To relate the coupling cost to the terminal covariance, set $C_i=C_\Phi(Q_i)$ and $\sigma_n=[\{n/(a+n+1)\}\operatorname{tr}C_\Phi(Q_n)]^{1/2}=\{\mathsf E_n^*\|\widetilde Z_n\|^2\}^{1/2}$ by the Dirichlet moment formulas \citep[Theorems~3--4]{Ferguson1973}. Under continuation, $m_{i+1}-m_i$ has conditional covariance $\gamma_{i+1}^2(C_i-\mathcal D_i)$ while $Q_i(\Phi\otimes\Phi)$ is a trace-class martingale, so expanding $C_{i+1}=Q_{i+1}(\Phi\otimes\Phi)-m_{i+1}\otimes m_{i+1}$ gives
\begin{equation}\label{eq:predictive-occupation-covariance-recursion}
\mathsf E_i^*C_{i+1}
=(1-\gamma_{i+1}^2)C_i+\gamma_{i+1}^2\mathcal D_i.
\end{equation}
Setting $L_i=(m_i-m_n)\otimes(m_i-m_n)+C_i/(a+i+1)$, \eqref{eq:predictive-occupation-covariance-recursion} gives $\mathsf E_i^*L_{i+1}-L_i=-\mathcal D_i/\{(a+i+1)(a+i+2)\}$, and summing across $i\ge n$ (\suppref{sec:predictive-occupation-dirichlet-domination-on-every-history}) yields the exact trace-class terminal covariance
\begin{equation}\label{eq:predictive-occupation-exact-covariance-loss}
\operatorname{Cov}_n^*(\Theta_\infty)
=\frac{C_\Phi(Q_n)}{a+n+1}
-\sum_{i=n}^\infty
\frac{\mathsf E_n^*\mathcal D_i}{(a+i+1)(a+i+2)}.
\end{equation}
Beyond \eqref{eq:predictive-occupation-exact-covariance-loss}, conditional Jensen contracts centered means in convex order: $\mathsf E_n^*\psi(Z_n)\le\mathsf E_n^*\psi(\widetilde Z_n)$ for convex Lipschitz $\psi:\mathcal H\to\mathbb R$. For $\mathcal W_n=\mathsf W_{2,\mathcal H}\{\mathcal L_n^*(Z_n),\mathcal L_n^*(\widetilde Z_n)\}$, orthogonality gives $\mathcal W_n^2\le\Omega_n=\sigma_n^2-\mathsf E_n^*\|Z_n\|^2$, hence $\mathcal W_n\le\sigma_n$; squaring the reverse $L^2$ triangle inequality yields
\begin{equation}\label{eq:predictive-occupation-dirichlet-wasserstein-upper-bound}
\mathcal W_n^2\le\Omega_n\le 2\sigma_n\mathcal W_n-\mathcal W_n^2.
\end{equation}
At $\sigma_n=0$ all terms vanish; for $\sigma_n>0$, every $(\mathcal W_n/\sigma_n,\Omega_n/\sigma_n^2)$ obeying \eqref{eq:predictive-occupation-dirichlet-wasserstein-upper-bound} is attained across rules and features, with lower-edge equality characterized in \suppref{sec:predictive-occupation-dirichlet-domination-on-every-history}. When $\sup_x\|\Phi(x)\|\le B<\infty$, $\sigma_n\le B$ equates $\mathcal W_n\to0$ with $\Omega_n\to0$ without covariance consistency; under trace-norm covariance consistency this transfers the Dirichlet Gaussian limit (\Cref{lem:predictive-occupation-conditional-gaussian-limit}). Restarting the coupling at $N$ yields $\operatorname{DP}\{(a+N)Q_N\}$ completion, exact for unsmoothed post-$N$ tails (\Cref{sec:predictive-occupation-recurrent-full-freezes}).

In \citet[Theorem~1.2]{LetacPiccioni2018}, Dirichlet means contract in convex order as concentration grows at a fixed base law with finite first moment; here concentration and $Q_n$ stay fixed while the continuation rule varies. For one set $A$ and refresh kernels $K_i=(1-u_i)I+u_iQ_i$ with deterministic $u_i\in[0,1]$, the masses $Q_i(A)$ follow a time-dependent P\'olya urn, and \citet[Proposition~1]{Pemantle1990} already gives this convex order against the Beta law. With one regular conditional kernel $K$, continuation stays exchangeable, so stick-breaking \citep[Theorems~9 and~13]{BertiDreassiLeisenPratelliRigo2023kernel} already yields the feature-path coupling and $\Omega_n=n\mathfrak d_n/(a+n+1)$ (\suppref{sec:predictive-occupation-dirichlet-domination-on-every-history}), leaving conditional-mean variation as in \citet[Theorem~1 and Example~2]{BertiPratelliRigo2021}. Varying $K_i$ can break exchangeability \citep[reversing][pp.~514--515]{Kallenberg1988}: one refresh $K_n(x,\cdot)=Q_n$ before identity steps makes draws $n+1,n+2$ independent yet $n+2,n+3$ dependent for nondegenerate $Q_n$, so we couple step by step.

At step $N\ge n$ ($s=a+N$, $q=Q_N$), draw independent $X\sim q$, $W\sim\operatorname{Beta}(s,1)$, $M\sim\operatorname{DP}(sq)$, then $R\mid X\sim\operatorname{DP}\{K_N(X,\cdot)\}$ and $Y\mid R\sim R$, and set $M^-=WM+(1-W)\delta_Y$, $M^+=WM+(1-W)R$. By gamma aggregation \citep[Section~2 and Theorem~1]{Ferguson1973} and Dirichlet mixing \citep[Lemmas~3.1--3.2]{Sethuraman1994}, $M^+\mid X\sim\operatorname{DP}\{(s+1)Q_{N+1}\}$, while $qK_N=q$ gives $M^-\sim\operatorname{DP}(sq)$ with $E\{M^-(A)\mid X,M^+\}=M^+(A)$. Chaining via disintegration gives a reverse martingale $(M_i\Phi)_{i\ge n}$ from $\widetilde Q_{\infty,n}=M_n$ whose orthogonal steps have conditional covariance $\mathcal D_i/\{(a+i+1)(a+i+2)\}$ given $\mathcal F_i$, directly yielding \eqref{eq:predictive-occupation-future-loss-occupation} (\suppref{sec:predictive-occupation-dirichlet-domination-on-every-history}).

\subsection{Conditional Gaussian limits, empirical centering, and calibration}\label{sec:predictive-occupation-past-occupation-and-external-centering}

For bounded $\Phi$, vanishing loss $\Omega_n\to0$ is characterized by the expected fraction of continuation steps in $[n,\lfloor\kappa n\rfloor]$ with $\mathfrak d_i>t$, and under trace-norm covariance consistency it characterizes the conditional Gaussian limit (\suppref{sec:predictive-occupation-the-conditional-gaussian-limit-and-future-occupation}).

\begin{lemma}\label{lem:predictive-occupation-conditional-gaussian-limit}
Let $\Phi:E\to\mathcal H$ be a Borel map with $\sup_x\|\Phi(x)\|\le B<\infty$, and let $\mathsf S$ be a probability law on the observed sequence $(X_1,X_2,\ldots)$. Then $\Omega_n\to0$ in $\mathsf S$-probability if and only if, for every $\kappa>1$ and $t>0$,
\begin{equation}\label{eq:predictive-occupation-relative-horizon-occupation}
\frac1n\mathsf E_n^*\sum_{i=n}^{\lfloor\kappa n\rfloor}1\{\mathfrak d_i>t\}\longrightarrow0
\end{equation}
in $\mathsf S$-probability. If, in addition, $\|C_\Phi(Q_n)-C_\Phi(P)\|_1\to0$ in $\mathsf S$-probability for a distribution $P$ on $E$, where $\|\cdot\|_1$ denotes trace norm, then $\Omega_n\to0$ in $\mathsf S$-probability holds if and only if $\mathcal L_n^*(Z_n)$ converges to $N_{\mathcal H}\{0,C_\Phi(P)\}$ in $\mathsf S$-probability in bounded-Lipschitz distance, and equivalently in $\mathsf W_{2,\mathcal H}$.
\end{lemma}

Trace-norm consistency follows from $\operatorname{TV}(Q_n,P)\to0$, because $\|C_\Phi(Q_n)-C_\Phi(P)\|_1\le 6B^2\operatorname{TV}(Q_n,P)$, or from weak convergence under any Polish realization of $E$ when $\Phi$ is bounded and $P$-almost everywhere continuous (\suppref{sec:predictive-occupation-the-conditional-gaussian-limit-and-future-occupation}). Because $\mathfrak d_i$ measures only variance lost inside $K_i$, centering $Q_n\Phi$ around $\mathbb P_n\Phi$ requires control of the past kernel residuals $R_i(x)=K_i\Phi(x)-\Phi(x)$.

\begin{theorem}\label{thm:predictive-occupation-past-occupation-and-empirical-equivalence}
Let $\Phi:E\to\mathcal H$ be a Borel map with $\sup_x\|\Phi(x)\|\le B<\infty$, let $X_1,X_2,\ldots$ be independent draws from $P$, and put $R_i(x)=K_i\Phi(x)-\Phi(x)$.
\begin{alphenum}
\item If
\begin{equation}\label{eq:predictive-occupation-past-occupation-conditions}
\frac1n\sum_{i=0}^{n-1}P\|R_i-PR_i\|^2\longrightarrow0,\qquad
\frac1{n^{1/2}}\Bigl\|\sum_{i=0}^{n-1}PR_i\Bigr\|\longrightarrow0
\end{equation}
in $P^\infty$-probability, then $n^{1/2}(Q_n\Phi-\mathbb P_n\Phi)\to0$ in $P^\infty$-probability and $n^{1/2}(Q_n\Phi-P\Phi)\Rightarrow N_{\mathcal H}\{0,C_\Phi(P)\}$.
\item Whenever $\|C_\Phi(Q_n)-C_\Phi(P)\|_1\to0$, $\Omega_n\to0$, and $n^{1/2}(Q_n\Phi-\mathbb P_n\Phi)\to0$ in $P^\infty$-probability, the credible sets \eqref{eq:predictive-occupation-general-credible-ball}--\eqref{eq:predictive-occupation-scalar-continuation-interval} satisfy $P^\infty(P\Phi\in B_{n,\alpha})\to 1-\alpha$ when $C_\Phi(P)\ne0$, and $P^\infty\{\langle\ell,P\Phi\rangle\in I_{n,\alpha}(\ell)\}\to 1-\alpha$ when $\langle\ell,C_\Phi(P)\ell\rangle>0$, for every $\alpha\in(0,1)$.
\end{alphenum}
\end{theorem}

Multiplying \eqref{eq:predictive-occupation-harmonic-update} by $a+i+1$ and summing over $0\le i<n$ yields the exact telescoping identity
\begin{equation}\label{eq:predictive-occupation-telescoped-centering-identity}
(a+n)(Q_n\Phi-\mathbb P_n\Phi)
=a(Q_0\Phi-\mathbb P_n\Phi)
+\sum_{i=0}^{n-1}R_i(X_{i+1}),
\end{equation}
which underlies the scalar martingale increments in \citet[Theorem~3.3]{BertiPratelliRigo2004}. Under $P^\infty$, $R_i(X_{i+1})-PR_i$ is a bounded Hilbert martingale difference, so \eqref{eq:predictive-occupation-past-occupation-conditions} immediately gives part~(a) while permitting drift cancellation and displacements outside the support of $P$. Because $Q_iR_i=0$ gives $PR_i=(P-Q_i)R_i$, an auxiliary predictable Hellinger--displacement test and its layer-cake representation appear in \suppref{sec:predictive-occupation-gaussian-coverage-transfer}. Part~(b) follows from \Cref{lem:predictive-occupation-conditional-gaussian-limit} and quantile convergence for nondegenerate Gaussian norms and projections (\suppref{sec:predictive-occupation-gaussian-coverage-transfer}). \citet[Theorem~3.1 and Section~4]{FortiniPetrone2023} and \citet[arXiv:2402.10126v2, Section~2.4]{FortiniPetrone2025} ask when working-law conditional Gaussian limits yield frequentist coverage (the latter as an open problem), \citet[Theorems~2--3 and Section~4.4]{FongYiu2026parametric} establish coverage in regular parametric models from a strongly consistent start with matching sampling variance, and \citet[slides~13--17]{FortiniPetroneBattistonCappello2026} adjust distribution-function credibility levels using empirical centering error. Part~(b) supplies sufficient conditions for unadjusted coverage; we next ask what such coverage implies in return.

\subsection{Local coverage converse at efficient width}\label{sec:predictive-occupation-local-coverage-converse}

Fix a single invariant harmonic strategy \eqref{eq:predictive-occupation-harmonic-update}, a probability distribution $P$ on $E$, and a bounded Borel function $f:E\to\mathbb R$ with $\sigma^2=\operatorname{Var}_P(f)>0$. Set $g=(f-Pf)/\sigma$ and, for each $h\in\mathbb R$ and all $n>h^2\|g\|_\infty^2$, define the tilted distribution
\begin{equation}\label{eq:predictive-occupation-local-score-family}
dP_{n,h}=\bigl(1+hn^{-1/2}g\bigr)\,dP,\qquad
P_{n,h}f=Pf+h\sigma n^{-1/2},
\end{equation}
keeping the observer's update and continuation policy fixed across all $h$. Measure the spread of the equal-tailed continuation intervals across levels in efficient standard-error units $\sigma/n^{1/2}$ by the \emph{reported squared half-width}
\begin{equation}\label{eq:predictive-occupation-reported-width}
W_n
=\frac{n}{4\sigma^2}\int_0^1
\bigl\{\xi^*_{n,(1+u)/2}(f)-\xi^*_{n,(1-u)/2}(f)\bigr\}^2\,du.
\end{equation}
For a Gaussian posterior of variance $\sigma^2/n$, $W_n=\int_0^1 z_{(1+u)/2}^2\,du=1$. Pairing the $(1\pm u)/2$ quantiles across $u\in(0,1)$ splits the scaled continuation variance into $W_n$ plus the level-averaged squared offset of the interval midpoint from the posterior mean $Q_nf$ (in $\sigma/n^{1/2}$ units), bounding $W_n$ by that variance without capping any single level separately. The proof of our main converse rests on the following Gaussian-shift uniqueness lemma.

\begin{lemma}\label{lem:predictive-occupation-gaussian-interval-uniqueness}
Let $(T,U)$ be defined under a family of probability laws $(R_h)_{h\in\mathbb R}$ such that $T\sim N(0,1)$ under $R_0$ and $dR_h/dR_0=\exp(hT-h^2/2)$ for every $h\in\mathbb R$, so $T\sim N(h,1)$ under $R_h$ with the conditional law of any auxiliary randomization $U$ given $T$ fixed across $h$. For each $u\in(0,1)$, report a closed interval $[C_u-r_u,C_u+r_u]$ with finite, jointly measurable midpoint $C_u$ and radius $r_u\ge0$ determined by $(T,U)$ independently of $h$. If, for every $h\in\mathbb R$,
\[
R_h\bigl(|C_u-h|\le r_u\bigr)\ge u
\quad\text{for Lebesgue-almost every }u\in(0,1),\qquad
E_{R_h}\!\int_0^1 r_u^2\,du\le1,
\]
then for every $h\in\mathbb R$, $R_h$-almost surely, $C_u=T$ and $r_u=z_{(1+u)/2}$ for Lebesgue-almost every $u\in(0,1)$.
\end{lemma}

\begin{proof}
Mix the shifts with $H\sim N(0,\sigma_0^2)$ ($\sigma_0>0$). Set $b=\sigma_0^2/(1+\sigma_0^2)$ and write $M_b$ for the marginal law of $(T,U)$. Completing the square gives $H\mid(T,U)\sim N(bT,b)$ and
\[
\frac{dM_b}{dR_0}
=(1-b)^{1/2}\exp(bT^2/2)\ge(1-b)^{1/2}.
\]
Let $A_b(u)=\Pr(|C_u-H|\le r_u\mid T,U)$ be the conditional $N(bT,b)$ mass of $[C_u-r_u,C_u+r_u]$, and abbreviate $q_u=z_{(1+u)/2}>0$, so $2\Phi_{\mathrm N}(q_u)-1=u$ and $\int_0^1 q_u^2\,du=1$. Centering at $bT$ maximizes the $N(bT,b)$ mass of an interval of half-width $r_u$, and the map $s\mapsto 2\Phi_{\mathrm N}\{(s/b)^{1/2}\}-1$ is strictly concave on $[0,\infty)$ with derivative $\phi(q_u)/(bq_u)$ at $s=bq_u^2$. Its tangent line at $bq_u^2$ therefore yields
\[
A_b(u)
\le 2\Phi_{\mathrm N}(r_u/b^{1/2})-1
\le u+\frac{\phi(q_u)}{bq_u}\bigl(r_u^2-bq_u^2\bigr),
\]
with equality throughout if and only if $C_u=bT$ and $r_u=b^{1/2}q_u$. Hence the slack
\[
L_b(u)
:=r_u^2-bq_u^2-\frac{bq_u}{\phi(q_u)}\bigl\{A_b(u)-u\bigr\}\ge0
\]
is nonnegative for all $u\in(0,1)$. For Lebesgue-almost every $u$, integrating $R_h(|C_u-h|\le r_u)\ge u$ against $H\sim N(0,\sigma_0^2)$ by Fubini gives $E_{M_b}A_b(u)\ge u$, so $E_{M_b}L_b(u)\le E_{M_b}r_u^2-bq_u^2$. Taking expectation at fixed $u$ first and then integrating the nonnegative slack $L_b(u)$ over $u\in(0,1)$ by Tonelli avoids integrating the unbounded factor $q_u/\phi(q_u)$ near $u=1$ separately and gives
\[
(1-b)^{1/2}E_{R_0}\!\int_0^1 L_b(u)\,du
\le E_{M_b}\!\int_0^1 L_b(u)\,du
=\int_0^1 E_{M_b}L_b(u)\,du
\le E_{M_b}\!\int_0^1 r_u^2\,du-b
\le 1-b,
\]
using $\int_0^1 q_u^2\,du=1$ and $E_{M_b}\int_0^1 r_u^2\,du\le1$. Dividing by $(1-b)^{1/2}$ gives $E_{R_0}\int_0^1 L_b(u)\,du\le(1-b)^{1/2}\to0$ as $b\uparrow1$. For every fixed $(T,U,u)$, $A_b(u)\to A_1(u)=\Pr(|C_u-H_1|\le r_u\mid T,U)$ with $H_1\sim N(T,1)$, so $L_b(u)\to L_1(u)\ge0$ pointwise. Fatou's lemma yields $E_{R_0}\int_0^1 L_1(u)\,du=0$, so $L_1(u)=0$ $R_0\otimes du$-almost everywhere. The equality condition at $b=1$ forces $C_u=T$ and $r_u=q_u=z_{(1+u)/2}$ for Lebesgue-almost every $u$, $R_0$-almost surely, and mutual equivalence of $R_h$ and $R_0$ extends this to every $h\in\mathbb R$.
\end{proof}

We now separate calibration at efficient reported width from the stronger predictive-variance ceiling that identifies $\Omega_n(f)$. Let $B_n$ denote the Bayesian bootstrap \citep{Rubin1981} on $X_1,\ldots,X_n$, assigning $\operatorname{Dirichlet}(1,\ldots,1)$ weights to the observed sample.

\begin{theorem}\label{thm:predictive-occupation-local-coverage-converse}
In the invariant harmonic rule \eqref{eq:predictive-occupation-harmonic-update}, let $f:E\to\mathbb R$ be a bounded Borel function with $\sigma^2=\operatorname{Var}_P(f)>0$, and let $W_n$ be the reported squared half-width \eqref{eq:predictive-occupation-reported-width}.
\begin{alphenum}
\item The following are equivalent:
\begin{romanenum}
\item for every fixed $h\in\mathbb R$ and every $\alpha$ in $(0,1)$ (or in a dense subset of $(0,1)$),
\begin{equation}\label{eq:predictive-occupation-local-non-undercoverage}
\liminf_{n\to\infty}P_{n,h}^{\otimes n}\bigl\{P_{n,h}f\in I_{n,\alpha}(f)\bigr\}\ge 1-\alpha,
\end{equation}
and $(W_n-1)_+\to0$ in $P^\infty$-probability;
\item $\mathsf W_2[\mathcal L_n^*\{n^{1/2}(Q_\infty f-\mathbb P_nf)\},N(0,\sigma^2)]\to0$ in $P^\infty$-probability;
\item $\mathsf W_2[\mathcal L_n^*\{n^{1/2}(Q_\infty f-\mathbb P_nf)\},\mathcal L_n^*\{n^{1/2}(B_nf-\mathbb P_nf)\}]\to0$ in $P^\infty$-probability.
\end{romanenum}
\item If, in addition, the one-sided predictive-variance ceiling
\begin{equation}\label{eq:predictive-occupation-one-sided-variance-ceiling}
\bigl[\operatorname{Var}_{Q_n}(f)-\sigma^2\bigr]_+\longrightarrow0
\quad\text{in }P^\infty\text{-probability}
\end{equation}
holds, then $(W_n-1)_+\to0$ in $P^\infty$-probability automatically, and for any $\alpha_0\in(0,1)$ and $D\subseteq(0,1)$ with $(0,\alpha_0)\subseteq\overline D$, requiring \eqref{eq:predictive-occupation-local-non-undercoverage} for every fixed $h\in\mathbb R$ and $\alpha\in D$ is equivalent to each of \textup{(ii)}--\textup{(iii)} and to
\begin{romanenum}\setcounter{enumii}{3}
\item $n^{1/2}(Q_nf-\mathbb P_nf)\to0$, $\Omega_n(f)\to0$, and $\operatorname{Var}_{Q_n}(f)\to\sigma^2$ in $P^\infty$-probability.
\end{romanenum}
\end{alphenum}
Moreover, under \textup{(a)(i)--(iii)}, or any of the equivalent conditions in \textup{(b)}, $\sup_{|h|\le M}|P_{n,h}^{\otimes n}\{P_{n,h}f\in I_{n,\alpha}(f)\}-(1-\alpha)|\to0$ for every fixed $\alpha\in(0,1)$ and $M<\infty$.
\end{theorem}

\suppref{sec:predictive-occupation-local-coverage-converse-proof} proves part~(a) from \Cref{lem:predictive-occupation-gaussian-interval-uniqueness}: a universal fourth-moment bound on $\mu_n=\mathcal L_n^*\{n^{1/2}(Q_\infty-Q_n)g\}$ and coverage at $h=0$ give tightness of $(\mu_n,Y_n)$ ($Y_n=n^{1/2}Q_ng$), while $T_n=n^{1/2}\mathbb P_ng\Rightarrow N(0,1)$. Along any subsequential limit $(T,Y,\mu)$ under $R_0$, Le Cam contiguity \citep[Theorem~6.6]{vanderVaart1998} gives $dR_h=e^{hT-h^2/2}\,dR_0$, Fubini gives almost-sure quantile continuity levels, and $\mathsf W_2$-continuity gives $\int_0^1 r_\mu(u)^2\,du\le1$ $R_0$-almost surely; \Cref{lem:predictive-occupation-gaussian-interval-uniqueness} and centering of $\mu$ then force $Y=T$ and $\mu=N(0,1)$, yielding~(ii) and~(iii). In~(b), pairing centered quantiles combines with \eqref{eq:predictive-occupation-exact-covariance-loss} to give
\begin{equation}\label{eq:predictive-occupation-width-covariance-bound}
W_n
\le\int x^2\,\mu_n(dx)
=\frac{n}{a+n+1}\frac{\operatorname{Var}_{Q_n}(f)}{\sigma^2}
-\frac{\Omega_n(f)}{\sigma^2}.
\end{equation}
Thus \eqref{eq:predictive-occupation-one-sided-variance-ceiling} gives $(W_n-1)_+\to0$, and~(ii) forces $\operatorname{Var}_{Q_n}(f)\to\sigma^2$ and $\Omega_n(f)\to0$. Under \eqref{eq:predictive-occupation-one-sided-variance-ceiling}, appending independent signs gives each limit $\mu$ a completion $X+(1-A)^{1/2}Z\sim N(0,1)$ ($X\sim\mu$, $A\in[0,1]$, $Z\sim N(0,1)$ independent of $(X,A)$), bounding $\int_{1-\alpha_0}^1 r_\mu(u)^2\,du\le\int_{1-\alpha_0}^1 z_{(1+u)/2}^2\,du$ strictly unless $\mu=N(0,1)$. Filling $u\le 1-\alpha_0$ with $[T-z_{(1+u)/2},T+z_{(1+u)/2}]$ applies \Cref{lem:predictive-occupation-gaussian-interval-uniqueness}: when~(iv) fails under \eqref{eq:predictive-occupation-one-sided-variance-ceiling}, every $(1-\alpha_0,1)$ contains a fixed level with $\liminf$ coverage below nominal at some fixed tilt $h$. By contrast, part~(a) assumes all/dense levels and efficient width alone leaves $\Omega_n(f)$ unidentified when inflated $\operatorname{Var}_{Q_n}(f)>\sigma^2$ offsets $\Omega_n(f)>0$.

The ceiling \eqref{eq:predictive-occupation-one-sided-variance-ceiling} holds automatically whenever $\operatorname{Var}_{Q_n}(f)\to\sigma^2$ in $P^\infty$-probability, for instance under weak consistency of $Q_n$ for continuous $f$, or for an indicator $f=1_A$ once \eqref{eq:predictive-occupation-local-non-undercoverage} gives tightness of $n^{1/2}Q_ng$ and hence mean consistency $Q_nf\to Pf$ (indicator status alone cannot cap $\operatorname{Var}_{Q_n}(f)$ without mean consistency). For single-level normal intervals, \citet[Section~8]{Joshi1969} uses the diffuse-prior argument of \citet[Section~5]{Blyth1951} with a length penalty \citep[see also][pp.~807--808, 811]{BrownFox1974}, and normal-mean squared-error admissibility appears in \citet[Theorem~2.1.1]{Brown1966}; integrating squared half-width across levels in \Cref{lem:predictive-occupation-gaussian-interval-uniqueness} fixes both midpoint and radius in one step without assuming Gaussianity, symmetry, or a per-level length cap. In contrast to compact-tilt uniformity as a consequence of the theorem, no fixed bounded shift range $|h|\le M$ suffices for the converse even with exact all-level coverage under both ceilings (\suppref{sec:predictive-occupation-single-level-counterexample-proof}).

\subsection{Why neither the width ceiling nor multiple levels can be dropped}\label{sec:predictive-occupation-necessity-examples}

Without a width or variance ceiling, discarding magnitude information can still achieve exact all-level local calibration with positive covariance loss and arbitrarily poor efficiency.

\begin{proposition}\label{prop:predictive-occupation-four-point-inefficiency}
Fix $t>1$ and $a>0$, set $E=\{-t,-1,1,t\}$ and $f(x)=x$, let $Q_0$ be uniform on $E$, and let $P$ draw a fair sign independent of magnitude with $P(|X|=t)=(t+1)^{-1}$ and $P(|X|=1)=t(t+1)^{-1}$, so $Pf=0$ and $\sigma^2=\operatorname{Var}_P(f)=t$. Run \eqref{eq:predictive-occupation-harmonic-update} with the fixed kernel $K(x,\cdot)$ that keeps $\operatorname{sgn}(x)$ and draws $|Y|$ uniformly from $\{1,t\}$. Then $Q_iK=Q_i$ on every finite history, both $Q_0$ and $P$ have full support on $E$, and for every fixed $h\in\mathbb R$ and every $\alpha\in(0,1)$,
\[
P_{n,h}^{\otimes n}\bigl\{P_{n,h}f\in I_{n,\alpha}(f)\bigr\}\longrightarrow 1-\alpha.
\]
Nevertheless, putting $d=(t+1)/2$ and $v=(t-1)^2/4$, under $P^\infty$ we have $n^{1/2}(Q_nf-\mathbb P_nf)\Rightarrow N(0,v)$, $\operatorname{Var}_{Q_n}(f)\to t+2v$, $\Omega_n(f)\to v>0$, and
\[
W_n\longrightarrow\frac{d^2}{t}=1+\frac{v}{t}=\frac{(t+1)^2}{4t}>1
\]
in $P^\infty$-probability, so the ratio of asymptotic posterior variance to $\sigma^2$ diverges as $t\to\infty$.
\end{proposition}

At $t=3$, $\sigma^2=3$, both fitted and continuation variances tend to $d^2=4$, $\operatorname{Var}_{Q_n}(f)\to5$, $\Omega_n(f)\to1$, and $W_n\to4/3>1$ (\Cref{fig:predictive-occupation-coverage}A,C); rescaling $f$ by $1/t$ keeps $|f|\le1$. Here $Q_n$ is inconsistent for $P$, so \Cref{thm:predictive-occupation-interior-truth-calibration}(b) fails on the four-state vector. \suppref{sec:predictive-occupation-single-level-counterexample-proof} proves \Cref{prop:predictive-occupation-four-point-inefficiency}, characterizes calibrated fixed-partition smoothers ($Pm=Pf$, $\operatorname{Cov}_P(m,f)=\sigma^2$ for $m=Kf$, including $m=f$ $P$-almost surely with $W_n\to1$ and positive loss), and gives a zero-loss inefficient projection.

Conversely, under \eqref{eq:predictive-occupation-one-sided-variance-ceiling}, checking \eqref{eq:predictive-occupation-local-non-undercoverage} on levels bounded away from one does not rule out positive covariance loss even across all $h\in\mathbb R$.

\begin{proposition}\label{prop:predictive-occupation-single-level-counterexample}
Fix any confidence level $1-\alpha_0\in(0,1)$ and set $z_0=z_{1-\alpha_0/2}$. On $E=[0,1]$ with $P=Q_0=\operatorname{Unif}[0,1]$, concentration $a>0$, and $g(x)=2\,1_{\{x>1/2\}}-1$, consider the strategy in \eqref{eq:predictive-occupation-harmonic-update} that uses $K_i=I$ until the first repeated observation $X_j\in\{X_1,\ldots,X_{j-1}\}$ (including step $j-1$), records $k=j-1$ and $Q_kg$, continues with $K_i=I$ until the first step $i\ge j$ satisfying $k^{1/2}|(Q_i-Q_k)g|\ge z_0$, and switches to $K_r(x,\cdot)=Q_r$ for all $r\ge i$. Then $Q_iK_i=Q_i$ on every finite history, $n^{1/2}(Q_ng-\mathbb P_ng)\to0$ and $\operatorname{Var}_{Q_n}(g)\to1$ $P^\infty$-almost surely, and for every fixed $h\in\mathbb R$,
\begin{equation}\label{eq:predictive-occupation-single-level-exact-coverage}
P_{n,h}^{\otimes n}\bigl\{P_{n,h}g\in I_{n,\alpha_0}(g)\bigr\}\longrightarrow 1-\alpha_0.
\end{equation}
Nevertheless, letting $(B_t)_{t\ge0}$ be standard Brownian motion and $\tau=\inf\{t\ge0:|B_t|=z_0\}$, we have $\mathsf W_2[\mathcal L_n^*\{n^{1/2}(Q_\infty-Q_n)g\},\mathcal L(B_{\tau\wedge1})]\to0$ and $\Omega_n(g)\to 1-E(\tau\wedge1)>0$ in $P^\infty$-probability.
\end{proposition}

Under $P$ and each $P_{n,h}$, sample draws are almost surely distinct, whereas continuation repeats an atom at step $n+1$ with probability $n/(a+n)\to1$, converging on the clock $t_i=1-(a+n)/(a+i)$ to $B_{\tau\wedge1}$ (\suppref{sec:predictive-occupation-single-level-counterexample-proof}). By reflection, atoms at $\pm z_0$ carry mass $\Pr(\tau\le1)/2>\alpha_0/2$, fixing the $\alpha_0/2$ and $1-\alpha_0/2$ quantiles at $\pm z_0$ despite $E(\tau\wedge1)<1$. At $1-\alpha_0=0.95$, $\Pr(\tau>1)>0.9000$ (by a positive correction below $10^{-8}$) and $1-E(\tau\wedge1)\approx 0.0259$: levels from $\Pr(\tau>1)$ upward share endpoints $\pm z_0$ and $95\%$ coverage, while levels below $95\%$ strictly overcover (\Cref{fig:predictive-occupation-coverage}A). By contrast, a backward-heat mixture after the first repeat (\suppref{sec:predictive-occupation-single-level-counterexample-proof}) converges in $\mathsf W_2$ to $\max\{-z_0,\min(Z,z_0)\}$ ($Z\sim N(0,1)$), giving exact coverage $1-\alpha$ at every fixed level up to $1-\alpha_0$ (and $1-\alpha_0$ above) across all fixed tilts with loss $E\{(Z^2-z_0^2)_+\}>0$.

\section{When empirical centering suffices}\label{sec:predictive-occupation-when-centering-suffices}

\subsection{Interior finite-state contiguity and observable calibration}\label{sec:predictive-occupation-interior-contiguity}

When a smoothing rule lacks a deterministic displacement bound forcing $\Omega_n\to0$, can empirical centering of $Q_n\Phi$ around $\mathbb P_n\Phi$ on the observed sample already force $\Omega_n\to0$, and can \Cref{thm:predictive-occupation-local-coverage-converse} be tested from realized updates? Infinite-horizon transfer \citep[Theorems~1 and~2]{BertiCrimaldiPratelliRigo2009} requires absolute continuity on $E^{\mathbb N}$, which fails even for a two-color P\'olya urn because the limiting frequency equals $p$ almost surely under $P^\infty$ and with probability zero under the beta mixture $\mathsf R$. Instead, for each $\kappa>1$ and $N=\lfloor\kappa n\rfloor$, define the hybrid law $\mathsf H_n$ on $E^N$ that draws $X_1,\ldots,X_n$ independently from $P$ and continues $X_{n+1},\ldots,X_N$ under $\mathsf P_{n,X_{1:n}}^*$. On $E=\{1,\ldots,d\}$ with simplex $\Delta_d$ and interior $\Delta_d^\circ=\{q\in\Delta_d:\min_x q(x)>0\}$, for any $q_0\in\Delta_d$ and $p\in\Delta_d^\circ$ with $n^{1/2}\|q_n-p\|_2=O_{P^\infty}(1)$, the laws $\mathsf H_n$ and $P^{\otimes N}$ are mutually contiguous on $E^N$ (\suppref{lem:predictive-occupation-local-mutual-contiguity}): events on $X_{1:N}$ have vanishing probability under $\mathsf H_n$ if and only if they have vanishing probability under $P^{\otimes N}$. Write $\Phi(x)=e_x\in\mathbb R^d$, so $Q_n\Phi=q_n$, $\mathbb P_n\Phi=\widehat p_n$, $\Theta_\infty=q_\infty$, and $\Sigma_0=\operatorname{diag}(p)-pp^T$.

\begin{theorem}\label{thm:predictive-occupation-interior-truth-calibration}
Let $E=\{1,\ldots,d\}$ be finite, fix $a>0$, $q_0\in\Delta_d$, and $p\in\Delta_d^\circ$, and run any invariant harmonic rule \eqref{eq:predictive-occupation-harmonic-update} (with row-stochastic $K_i$ satisfying $K_i^Tq_i=q_i$ on every history).
\begin{alphenum}
\item If $n^{1/2}\|q_n-p\|_2=O_{P^\infty}(1)$, the following are equivalent in $P^\infty$-probability:
\begin{romanenum}
\item $\Omega_n\to0$;
\item $n^{-1}\mathsf E_n^*\sum_{i=n}^{\lfloor\kappa n\rfloor}1\{\mathfrak d_i>t\}\to0$ for all $\kappa>1$ and $t>0$;
\item $n^{-1}\sum_{i=n}^{\lfloor\kappa n\rfloor}1\{\mathfrak d_i>t\}\to0$ for all $\kappa>1$ and $t>0$;
\item $n^{-1}\sum_{i<n}\mathfrak d_i\to0$.
\end{romanenum}
\item For $d\ge2$, the following are equivalent:
\begin{romanenum}
\item for each coordinate indicator $e_j$ ($1\le j\le d$), $I_{n,\alpha}(e_j)$ satisfies the local non-undercoverage condition \eqref{eq:predictive-occupation-local-non-undercoverage} along its tilted family \eqref{eq:predictive-occupation-local-score-family};
\item $n^{1/2}\|q_n-\widehat p_n\|_2\to0$ in $P^\infty$-probability;
\item $n^{1/2}\|q_n-p\|_2=O_{P^\infty}(1)$ and $n^{-1}\sum_{i<n}\|K_i-I\|_F^2\to0$ in $P^\infty$-probability;
\item $n^{1/2}\|q_n-\widehat p_n\|_2=O_{P^\infty}(1)$ and $n^{-1}\sum_{i<n}\{1-\min_x K_i(x,x)\}\to0$ in $P^\infty$-probability.
\end{romanenum}
When \textup{(i)}--\textup{(iv)} hold, $n^{-1}\sum_{i<n}E_P\|K_i-I\|_F^2\to0$, both $\Omega_n$ and $\mathsf W_2[\mathcal L_n^*\{n^{1/2}(q_\infty-q_n)\},N_{\mathbb R^d}(0,\Sigma_0)]$ converge to zero in $P^\infty$-probability, $P^\infty(p\in B_{n,\alpha})\to 1-\alpha$ for every $\alpha\in(0,1)$, and every fixed nonconstant contrast $f\in\mathbb R^d$ satisfies the conclusions of \Cref{thm:predictive-occupation-local-coverage-converse}.
\item Fix $f\in\mathbb R^d$ with $f^T\Sigma_0f>0$. If $n^{1/2}\|q_n-p\|_2=O_{P^\infty}(1)$ and $n^{1/2}f^T(q_n-\widehat p_n)\to0$ in $P^\infty$-probability, then $\Omega_n(f)$ and $\mathsf W_2[\mathcal L_n^*\{n^{1/2}f^T(q_\infty-q_n)\},N(0,f^T\Sigma_0f)]$ converge to zero in $P^\infty$-probability, and $P^\infty\{f^Tp\in I_{n,\alpha}(f)\}\to 1-\alpha$ for every $\alpha\in(0,1)$.
\end{alphenum}
\end{theorem}

The proportional-window contiguity mechanism behind \Cref{thm:predictive-occupation-interior-truth-calibration} is elementary (\suppref{lem:predictive-occupation-local-mutual-contiguity}). Let $p_{\min}=\min_x p(x)>0$, $V_i=\|q_i-p\|_2^2$, and $N=\lfloor\kappa n\rfloor$ ($\kappa>1$). On the prefix event $G_n(L)=\{nV_n\le L\}$ with $n\ge 4L/p_{\min}^2$, every coordinate satisfies $q_n(x)\ge p_{\min}/2$, and $q_{i+1}\ge(1-\gamma_{i+1})q_i$ keeps $q_i(x)>p_{\min}/(2\kappa)=:\rho>0$ across every extension $n\le i\le N$, even when $q_0$ lies on the boundary of $\Delta_d$. Hence $\mathsf P_n^*$ and $P^{\otimes(N-n)}$ are mutually absolutely continuous on $X_{n+1:N}$ on $G_n(L)$, with one-step chi-square divergences $\chi^2(q_i\Vert p)$ and $\chi^2(p\Vert q_i)$ both at most $V_i/\rho$. Iterating the one-step conditional $L^2$ bound $E_iV_{i+1}\le\{1+(1+2d)\gamma_{i+1}\}V_i+\gamma_{i+1}^2$ (valid under both laws) bounds $E(\sum_{i=n}^{N-1}V_i\mid\mathcal F_n)\le C(\kappa,L)$ on $G_n(L)$, while iterating $(1+V_i/\rho)e^{-V_i/\rho}\le1$ yields the damped likelihood bound
\[
E_\mu\!\left\{\left(\frac{d\nu}{d\mu}\right)^2\exp\!\left(-\frac1\rho\sum_{i=n}^{N-1}V_i\right)\right\}\le1
\]
for both $(\nu,\mu)=(\mathsf P_n^*,P^{\otimes(N-n)})$ and $(P^{\otimes(N-n)},\mathsf P_n^*)$ on $G_n(L)$. Splitting on $\{\sum_{i=n}^{N-1}V_i\le M\}$ with Cauchy--Schwarz and Markov's inequality, and choosing $L$ then $M$ using $nV_n=O_{P^\infty}(1)$, transfers vanishing event probabilities both ways between $\mathsf H_n$ and $P^{\otimes N}$ after averaging over the prefix.

With window contiguity in hand, $n^{1/2}$-scale empirical centering at $n$ and $N=\lfloor\kappa n\rfloor$ makes $\sum_{j=n}^{N-1}R_j(X_{j+1})=o_{P^\infty}(n^{1/2})$ by \eqref{eq:predictive-occupation-telescoped-centering-identity}; contiguity carries this to $\mathsf H_n$, where $R_j(X_{j+1})$ is a bounded martingale difference, and fourth-moment uniform integrability forces $n^{-1}\sum_{j=n}^{N-1}E_{\mathsf H_n}(Q_j\|R_j\|^2)\to0$, yielding $\Omega_n\to0$ and $n^{-1}\sum_{i<n}E_P\|K_i-I\|_F^2\to0$. Conversely, $\max_x\{1-K_i(x,x)\}^2\le\|K_i-I\|_F^2\le 2d\max_x\{1-K_i(x,x)\}^2$ makes~(iii) and~(iv) equivalent and controls both noise and drift over late windows $[\lfloor\delta n\rfloor,n)$ (\suppref{sec:predictive-occupation-interior-truth-and-diffuse-trigger-proof}). Both clauses of~(iv) involve only realized kernels and fitted means under repeated sampling $P^\infty$, with no continuation expectation; a single observed path cannot certify them. Neither tightness assumption can be dropped (\suppref{prop:predictive-occupation-binary-tightness-necessity}), and in part~(c) centering only $f$ without full-vector tightness allows other coordinates to break window contiguity (\suppref{sec:predictive-occupation-interior-truth-and-diffuse-trigger-proof}).

\begin{remark}\label{rem:predictive-occupation-infinite-space-contiguity-limits}
Positive minimum mass $\min_{x\in E}p(x)>0$ cannot be replaced by full support on $\mathbb R^d$ or $\mathbb N_0$ (\suppref{sec:predictive-occupation-infinite-space-contiguity-proofs}). On $\mathbb R^d$ with diffuse full-support $P=Q_0$, sample ties have probability zero whereas continuation repeats a draw at step $n+1$ with probability $n/(a+n)\to1$; freezing via $K_i(x,\cdot)=Q_i$ after the first repeat matches the P\'olya--Dirichlet opinion $P^\infty$-almost surely yet shrinks $R_{n,\alpha}$ and $|I_{n,\alpha}(\ell)|$ to $O(n^{-1})$ and drives nondegenerate coverage to zero (\suppref{prop:predictive-occupation-diffuse-repeat-trigger}). On $\mathbb N_0$ with infinite-support $P$, window contiguity already fails for the calibrated identity urn $K_i=I$ (\suppref{prop:predictive-occupation-countable-identity-noncontiguity}), and a full-support power-law repeat trigger satisfies $n^{1/2}\operatorname{TV}(Q_n,\mathbb P_n)\to0$ $P^\infty$-almost surely and in $L^2(P^\infty)$ while driving nondegenerate coverage to zero (\suppref{prop:predictive-occupation-countable-full-sequence-collapse}).
\end{remark}

\subsection{A boundary trigger with exact non-Gaussian undercoverage}\label{sec:predictive-occupation-perfect-external-centering-need-not-control-future-occupation}

At the boundary of the simplex, window contiguity fails even under pathwise empirical centering, so the interior assumption $p\in\Delta_d^\circ$ is needed in \Cref{thm:predictive-occupation-interior-truth-calibration}(b). Let $E=\{1,2,3\}$ with $a>0$ and $q_0\in\Delta_3^\circ$, and set $\eta=aq_0(3)>0$. Consider the invariant rule that uses $K_i=I$ while state~$3$ has not appeared ($3\notin\{X_1,\ldots,X_i\}$) and switches to complete refresh, $K_i(x,\cdot)=Q_i$, after the first visit to state~$3$, a predictable full freeze permitted by \citet[(1) and~(4)]{BertiDreassiPratelliRigo2021}.

Under independent draws from $p=(1/2,1/2,0)^T$ with contrast $f=(1,-1,0)^T$, state~$3$ never occurs, so $q_n=(aq_0+n\widehat p_n)/(a+n)$, $nE_P\|q_n-\widehat p_n\|_2^2\to0$, and $n^{1/2}Q_nf\Rightarrow N(0,1)$; by contrast, whenever $p(3)>0$, state~$3$ occurs at a finite step almost surely and freezes $q_n$, making it inconsistent for $p$ (\suppref{sec:predictive-occupation-the-stopped-continuation-law}). Along a continuation under $\mathsf P_n^*$ from a state-$3$-free sample of size $n$, let $\tau_n>n$ be the first draw of state~$3$. Before $\tau_n$, the continuation is a P\'olya urn of mass $a+n$ and trigger mass $\eta$, giving
\begin{equation}\label{eq:predictive-occupation-trigger-waiting-time}
\mathsf P_n^*(\tau_n>n+k)
=\prod_{j=0}^{k-1}\left(1-\frac{\eta}{a+n+j}\right),\qquad
\mathsf P_n^*(\tau_n/n>t)\longrightarrow t^{-\eta}\quad(t\ge1).
\end{equation}
Because complete refresh freezes $Q_i=Q_{\tau_n}$ for $i\ge\tau_n$ and $\operatorname{Var}_{Q_{\tau_n}}(f)\to1$, summing harmonic weights from $\tau_n$ onward yields, $P^\infty$-almost surely,
\begin{equation}\label{eq:predictive-occupation-trigger-future-occupation-limit}
\Omega_n(f)
=n\mathsf E_n^*\frac{\operatorname{Var}_{Q_{\tau_n}}(f)}{a+\tau_n+1}
\longrightarrow\frac{\eta}{1+\eta}>0,
\end{equation}
and hence
\begin{equation}\label{eq:predictive-occupation-trigger-variance-comparison}
n\operatorname{Var}_n^*(Q_\infty f)\longrightarrow\frac1{1+\eta}<1,\qquad
n\operatorname{Var}_P(Q_nf)\longrightarrow1.
\end{equation}
Factoring the pre-trigger miss count from the $\{1,2\}$ P\'olya urn and averaging its normal limit over $1-n/\tau_n\Rightarrow V_\eta\sim\operatorname{Beta}(1,\eta)$ gives the conditional weak and $\mathsf W_2$ limits $P^\infty$-almost surely. The same construction extends on any standard Borel space to bounded Hilbert features and to freezing after the $k$-th hit of any $P$-null trigger set $A$ with $0<Q_0(A)<1$, where $\eta=aQ_0(A)$ and $V\sim\operatorname{Beta}(k,\eta)$ (\suppref{sec:predictive-occupation-the-stopped-continuation-law}).

\begin{proposition}\label{prop:predictive-occupation-terminal-mixture-and-strict-undercoverage}
On $E=\{1,2,3\}$, fix $a>0$ and $q_0\in\Delta_3^\circ$ with $\eta=aq_0(3)>0$, and run \eqref{eq:predictive-occupation-harmonic-update} with $K_i(x,\cdot)=\delta_x$ when $3\notin\{X_1,\ldots,X_i\}$ and $K_i(x,\cdot)=Q_i$ when $3\in\{X_1,\ldots,X_i\}$. Under $P^\infty$ with $p=(1/2,1/2,0)^T$ and $f=(1,-1,0)^T$, let $Z\sim N(0,1)$ and $V_\eta\sim\operatorname{Beta}(1,\eta)$ be independent. Along $P^\infty$-almost every observed history,
\begin{equation}\label{eq:predictive-occupation-trigger-terminal-mixture-limit}
\mathcal L_n^*\!\left\{n^{1/2}(Q_\infty f-Q_nf)\right\}
\ \Longrightarrow\
\nu_\eta:=\mathcal L(V_\eta^{1/2}Z)
\end{equation}
in bounded-Lipschitz and quadratic Wasserstein distance, where $\nu_\eta$ has distribution function
\begin{equation}\label{eq:predictive-occupation-trigger-mixture-cdf}
H_\eta(x)=\eta\int_0^1\Phi_{\mathrm N}(xv^{-1/2})(1-v)^{\eta-1}\,dv.
\end{equation}
For each $\alpha\in(0,1)$, let $c_{\eta,\alpha}>0$ solve $H_\eta(c_{\eta,\alpha})=1-\alpha/2$. Then
\begin{equation}\label{eq:predictive-occupation-trigger-limiting-coverage}
P^\infty\{Pf\in I_{n,\alpha}(f)\}\longrightarrow 2\Phi_{\mathrm N}(c_{\eta,\alpha})-1<1-\alpha.
\end{equation}
\end{proposition}

Here $\nu_\eta$ has variance $(1+\eta)^{-1}$ and kurtosis $6(1+\eta)/(2+\eta)>3$, so limiting coverage in \eqref{eq:predictive-occupation-trigger-limiting-coverage} is determined by the mixture quantile $c_{\eta,\alpha}$ rather than the variance-matched normal cutoff $(1+\eta)^{-1/2}z_{1-\alpha/2}$; at nominal level $95\%$, \eqref{eq:predictive-occupation-trigger-limiting-coverage} gives $92.75\%$, $90.39\%$, $85.70\%$, and $77.40\%$ at $\eta=1/4$, $1/2$, $1$, and $2$. Even for $p,q_0\in\Delta_d^\circ$ with $q_n\to p$ almost surely, persistent smoothing can keep continuation variance strictly below sampling variance.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{occupation-coverage.pdf}
\ifdefined\figwidth\setlength{\figwidth}{\linewidth}\fi
\caption[Calibration limits, finite-sample sums, and refining-grid centering error]{Analytical coverage (A--C) and refining-grid centering error (D), without Monte Carlo.
A: Limiting coverage on $1-\alpha\in[70\%,100\%)$ for the $95\%$-stopped urn (\Cref{prop:predictive-occupation-single-level-counterexample}, solid), the normal curve with continuation-to-sampling variance ratio $1/2$ ($c=3/4$ refresh or $N=2n$ truncation, dashed; $83.42\%$ at $95\%$), and the calibrated diagonal (dotted; includes \Cref{prop:predictive-occupation-four-point-inefficiency}).
B: Limiting nominal $95\%$ eigenmode coverage on $\beta\in(1/2,1]$ (\Cref{sec:predictive-occupation-persistent-smoothing-a-covariance-obstruction}), marking $\beta=0.7$ ($78.49\%$) and $0.9$ ($92.04\%$, three-state path) and $\beta=0.75$ ($83.42\%$, $c=3/4$).
C: Exact-sum $95\%$ coverage at $n=100,200,500,1{,}000,2{,}000,5{,}000$ ($a=2$): four-point rule at $t=3,h=0$ (circles, matching the full unsmoothed $p=q_0=1/2$ urn; $94.31\%$, $94.63\%$ at $n=100,1{,}000$) and the $p=q_0=1/2$ urn truncated at $N=2n$ (squares, \Cref{sec:predictive-occupation-recurrent-full-freezes}; $86.68\%$, $84.53\%$).
D: Root mean square of $n^{1/2}(Q_n-\mathbb P_n)\sin$ by quadrature of the exact mean-square identity under $Q_0=N(0,1)$, $P=N(1/2,1)$, $a=2$, and $J_i=\lfloor\gamma\log_2(i+1)\rfloor$ at powers of two $n=2^6,\ldots,2^{16}$ (\Cref{prop:predictive-occupation-refining-grid-calibration}): vanishing for $\gamma=3/4,1/3$, and nonvanishing over the plotted range (about $0.18$--$0.28$) for $\gamma=1/5$ (asymptotic order $n^{1/10}$).}
\label{fig:predictive-occupation-coverage}
\end{figure}
\clearpage
\section{Persistent smoothing on a finite simplex}\label{sec:predictive-occupation-persistent-smoothing-a-covariance-obstruction}

\subsection{Immediate local failure, covariance order, and spectral collapse}

On the interior of a finite simplex, persistent smoothing breaks calibration even without boundary triggers or density-estimation bias. Let $E=\{1,\ldots,d\}$ ($d\ge2$), fix $a>0$ and $q_0,p\in\Delta_d^\circ$, and write $P_p^\infty$ and $E_p$ for independent sampling from $p$. Let $K(q)$ be a measurable row-stochastic matrix on $\Delta_d^\circ$ with $K(q)^Tq=q$, continuous at $p$, updating by $q_{n+1}=q_n+\{K(q_n)^Te_{X_{n+1}}-q_n\}/(a+n+1)$. On the tangent space $T=\{v\in\mathbb R^d:\mathbf1^Tv=0\}$, equipped with the Euclidean inner product, orthogonal projector $\Pi_T=I_d-d^{-1}\mathbf1\mathbf1^T$, and identity $I_T$, set $A=K(p)^T|_T$, $A^*=\Pi_TK(p)|_T$, $\Sigma=(\operatorname{diag}(p)-pp^T)|_T$, and $\Gamma=A\Sigma A^*$.

\Cref{thm:predictive-occupation-interior-truth-calibration}(b) immediately rules out componentwise local calibration for every nonidentity persistent smoother, with no spectral or consistency assumption.

\begin{corollary}\label{cor:predictive-occupation-persistent-local-failure}
Let $E=\{1,\ldots,d\}$ ($d\ge2$), fix $a>0$ and $q_0,p\in\Delta_d^\circ$, and let $K(q)$ be measurable and row-stochastic on $\Delta_d^\circ$ with $K(q)^Tq=q$, continuous at $p$. If $K(p)\ne I_d$, then the coordinate intervals $I_{n,\alpha}(e_j)$ ($1\le j\le d$) fail the componentwise local non-undercoverage criterion of \Cref{thm:predictive-occupation-interior-truth-calibration}(b)\textup{(i)}.
\end{corollary}

\begin{proof}
If \Cref{thm:predictive-occupation-interior-truth-calibration}(b)(i) held, then part~(b)(iii) would yield both $n^{1/2}\|q_n-p\|_2=O_{P_p^\infty}(1)$ (hence $q_i\to p$ in $P_p^\infty$-probability) and $n^{-1}\sum_{i<n}E_p\|K(q_i)-I_d\|_F^2\to0$. Because $q\mapsto\|K(q)-I_d\|_F^2$ is continuous at $p$ and bounded by $2d$, bounded convergence gives $n^{-1}\sum_{i<n}E_p\|K(q_i)-I_d\|_F^2\to\|K(p)-I_d\|_F^2>0$, a contradiction.
\end{proof}

In particular, \Cref{cor:predictive-occupation-persistent-local-failure} covers zero-eigenvalue rules such as complete refresh $K(q)=\mathbf1q^T$ ($A=0$), which covers $p$ pointwise surely when $q_0=p$ yet fails along nonzero local shifts. To quantify the resulting undercoverage at $p$ itself, assume next that $q_n\to p$ almost surely and every tangent eigenvalue of $A$ has real part exceeding $1/2$: damping each observation slows the decay of earlier errors while shrinking continuation increments, bracketing the multinomial covariance ($V\succeq\Sigma\succeq\Gamma$) and separating $V$ and $\Gamma$ whenever $K(p)\ne I_d$.

\begin{theorem}\label{thm:predictive-occupation-sampling-resampling-covariance-order}
Suppose every eigenvalue of $A$ has real part exceeding $1/2$, and $q_n\to p$ $P_p^\infty$-almost surely. Then
\[
n^{1/2}(q_n-p)\Rightarrow N_T(0,V),\qquad
\mathsf W_{2,T}\!\left[
\mathcal L_n^*\bigl\{n^{1/2}(q_\infty-q_n)\bigr\},
N_T(0,\Gamma)\right]\longrightarrow0,
\]
where the conditional convergence holds $P_p^\infty$-almost surely, and $V$ is the unique operator on $T$ solving $(A-I_T/2)V+V(A^*-I_T/2)=\Gamma$. Moreover,
\begin{equation}\label{eq:predictive-occupation-covariance-order}
V\succeq\Sigma\succeq\Gamma,
\end{equation}
and $V=\Gamma$, $V=\Sigma$, and $K(p)=I_d$ are equivalent.
\end{theorem}

Invariance transforms the multinomial score $e_{X_{n+1}}-q_n$ by the possibly nonsymmetric gain $K(q_n)^T$ \citep[compare][Section~5.3]{FongYiu2026parametric}. Under $P_p^\infty$, the drift $-K(q_n)^T(q_n-p)$ yields the sampling limit via \citet[Corollary~2.7]{Berger1986} without differentiating $K$, or via \citet[Theorem~2.1]{Fort2015} given a local second-moment bound, producing the Lyapunov covariance of \citet[Part~II, (4.5.33)]{BenvenisteMetivierPriouret1990}; along continuations, martingale increments give $\Gamma$ with $\Sigma\succeq\Gamma$ by stationary contraction of $K(p)$ (\supprange{sec:predictive-occupation-setup-and-tangent-coordinates}{sec:predictive-occupation-the-conditional-continuation-limit}). For $V\succeq\Sigma$, the excess Lyapunov equation in \citet[Part~I, proof of Proposition~4]{BenvenisteMetivierPriouret1990} gives
\begin{equation}\label{eq:predictive-occupation-external-excess-covariance}
V-\Sigma=\int_0^\infty e^{-(A-I_T/2)t}
(A-I_T)\Sigma(A^*-I_T)e^{-(A^*-I_T/2)t}\,dt\succeq0.
\end{equation}
Since $\Sigma\succ0$ on $T$, $V=\Gamma$ or $V=\Sigma$ forces $(A-I_T)\Sigma(A^*-I_T)=0$, hence $K(p)=I_d$ (\suppref{sec:predictive-occupation-covariance-order-and-equality}).

For a nonconstant contrast $f\in\mathbb R^d$, write $V_f=\langle\Pi_T f,V\Pi_T f\rangle$ and $\Gamma_f=\langle\Pi_T f,\Gamma\Pi_T f\rangle$ for the asymptotic variances of $n^{1/2}f^T(q_n-p)$ and $n^{1/2}f^T(q_\infty-q_n)$.

\begin{corollary}\label{cor:predictive-occupation-persistent-scalar-coverage}
Under the hypotheses of \Cref{thm:predictive-occupation-sampling-resampling-covariance-order}, every nonconstant $f\in\mathbb R^d$ satisfies
\begin{equation}\label{eq:predictive-occupation-scalar-calibration-characterization}
V_f=\Gamma_f
\quad\Longleftrightarrow\quad
V_f=\operatorname{Var}_p(f)
\quad\Longleftrightarrow\quad K(p)f=f,
\end{equation}
and for every $\alpha\in(0,1)$, the equal-tailed interval $I_{n,\alpha}(f)$ in \eqref{eq:predictive-occupation-scalar-continuation-interval} satisfies
\begin{equation}\label{eq:predictive-occupation-general-contrast-coverage}
P_p^\infty\{f^Tp\in I_{n,\alpha}(f)\}
\longrightarrow
2\Phi_{\mathrm N}\bigl\{z_{1-\alpha/2}(\Gamma_f/V_f)^{1/2}\bigr\}-1\le1-\alpha,
\end{equation}
with equality if and only if $K(p)f=f$. In particular, if $K(p)$ is irreducible, $I_{n,\alpha}(f)$ strictly undercovers every nonconstant contrast without assuming reversibility.
\end{corollary}

Given the two Gaussian limits, \eqref{eq:predictive-occupation-general-contrast-coverage} is the scalar calculation in the proof of \citet[Corollary~1(i)]{WangFongFrazier2026}, here supplied with the order $\Gamma_f\le\operatorname{Var}_p(f)\le V_f$ and equality criterion $K(p)f=f$. Along any nonconstant real eigenfunction $K(p)f=\beta f$ with $p^Tf=0$ and $\beta>1/2$, we have $V_f=\{\beta^2/(2\beta-1)\}\operatorname{Var}_p(f)$ and $\Gamma_f=\beta^2\operatorname{Var}_p(f)$, reducing \eqref{eq:predictive-occupation-general-contrast-coverage} to
\begin{equation}\label{eq:predictive-occupation-reversible-mode-coverage}
2\Phi_{\mathrm N}\bigl\{z_{1-\alpha/2}(2\beta-1)^{1/2}\bigr\}-1.
\end{equation}
For joint credible sets, in addition to the Euclidean ball $B_{n,\alpha}$ in \eqref{eq:predictive-occupation-general-credible-ball} for $\Phi(x)=e_x$, let $\widehat\Gamma_n$ be an $\mathcal F_n$-measurable positive definite operator on $T$ converging in $P_p^\infty$-probability to $\Gamma$, such as $[K(q_n)^T\{\operatorname{diag}(q_n)-q_nq_n^T\}K(q_n)]|_T+n^{-1}I_T$, let $c_{n,\alpha}$ be the conditional $(1-\alpha)$-quantile of $n\langle q_\infty-q_n,\widehat\Gamma_n^{-1}(q_\infty-q_n)\rangle$, and set $E_{n,\alpha}=\{q\in\Delta_d:n\langle q-q_n,\widehat\Gamma_n^{-1}(q-q_n)\rangle\le c_{n,\alpha}\}$ (\suppref{sec:predictive-occupation-ellipsoid-coverage-proof}). Write $\lambda_1(M)\ge\cdots\ge\lambda_{d-1}(M)$ for the ordered eigenvalues of a symmetric operator $M$ on $T$.

\begin{corollary}\label{cor:predictive-occupation-continuation-ellipsoids}
Under the hypotheses of \Cref{thm:predictive-occupation-sampling-resampling-covariance-order}, for each $\alpha\in(0,1)$, $c_{n,\alpha}$ converges in $P_p^\infty$-probability to the $(1-\alpha)$-quantile $c_{d-1,\alpha}$ of $\chi_{d-1}^2$, $nR_{n,\alpha}^2$ converges in $P_p^\infty$-probability to the $(1-\alpha)$-quantile $r_\alpha^2$ of $\sum_{j=1}^{d-1}\lambda_j(\Gamma)Z_j^2$, and
\begin{equation}\label{eq:predictive-occupation-ellipsoid-coverage}
\begin{aligned}
P_p^\infty(p\in E_{n,\alpha})
&\longrightarrow
\Pr\!\left(\sum_{j=1}^{d-1}\nu_jZ_j^2\le c_{d-1,\alpha}\right)
\le1-\alpha,\\
P_p^\infty(p\in B_{n,\alpha})
&\longrightarrow
\Pr\!\left\{\sum_{j=1}^{d-1}\lambda_j(V)Z_j^2\le r_\alpha^2\right\}
\le1-\alpha,
\end{aligned}
\end{equation}
where $Z_1,\ldots,Z_{d-1}$ are independent standard normal variables and $\nu_j\ge1$ are the eigenvalues of $\Gamma^{-1/2}V\Gamma^{-1/2}$; in both lines of \eqref{eq:predictive-occupation-ellipsoid-coverage}, the inequality is strict if and only if $K(p)\ne I_d$.
\end{corollary}

A general-space analog for within-cell refresh kernels on a finite Borel partition splits $C_\Phi(P)$ into between-cell and within-cell components and produces the same variance wedge on the within-cell part (\suppref{prop:predictive-occupation-within-cell-covariance-wedge}). Returning to $\Delta_d^\circ$, when $A=K(p)^T|_T$ has a nonzero eigenvalue with real part at most $1/2$, joint Euclidean-ball coverage collapses completely without requiring global consistency of $q_n$ (\suppref{sec:predictive-occupation-spectral-threshold-collapse-proof}).

\begin{theorem}\label{thm:predictive-occupation-spectral-threshold-collapse}
Let $E=\{1,\ldots,d\}$ with $d\ge2$, fix $a>0$ and $q_0,p\in\Delta_d^\circ$, and let $K$ be measurable and row-stochastic on $\Delta_d^\circ$ with $K(q)^Tq=q$ and continuous at $p$. If $A=K(p)^T|_T$ has a nonzero eigenvalue $\lambda$ satisfying $\operatorname{Re}\lambda\le1/2$, then under $P_p^\infty$,
\begin{equation}\label{eq:predictive-occupation-spectral-collapse}
P_p^\infty\bigl(n^{1/2}\|q_n-p\|_2\le R\bigr)\longrightarrow0
\qquad(R<\infty),
\end{equation}
and for the joint Euclidean credible ball $B_{n,\alpha}$ ($\Phi(x)=e_x$), $P_p^\infty(p\in B_{n,\alpha})\to0$ for every $\alpha\in(0,1)$.
\end{theorem}

The proof (\suppref{sec:predictive-occupation-spectral-threshold-collapse-proof}) fixes a window factor $L>1$, lets $n\to\infty$ first, and only then sends $L\to\infty$. On $\{n^{1/2}\|q_n-p\|_2\le R\}$, backward summation over $[\lfloor n/L\rfloor,n)$ keeps $q_j$ near $p$ and extracts a linearized weighted sum of categorical innovations that is asymptotically Gaussian as $n\to\infty$ at fixed $L$. Its limiting variance along a left eigenvector $w$ scales as $|\lambda|^2(w^*\Sigma w)\int_{1/L}^1 x^{2\operatorname{Re}\lambda-2}\,dx$, growing logarithmically ($\log L$) at the critical threshold $\operatorname{Re}\lambda=1/2$ and algebraically ($L^{1-2\operatorname{Re}\lambda}$) when $\operatorname{Re}\lambda<1/2$, while continuation radii stay $O(n^{-1/2})$. Because $L$ is sent to $\infty$ after $n$, this argument yields zero limiting coverage without supplying a general rate in $n$. Excluding $\lambda=0$ is essential for pointwise collapse at $p$, since complete refresh from $q_0=p$ keeps $q_n=p$, whereas \Cref{cor:predictive-occupation-persistent-local-failure} rules it out locally. \Cref{thm:predictive-occupation-spectral-threshold-collapse} concerns $B_{n,\alpha}$, not contrasts orthogonal to the slow eigenspace.

\subsection{Global consistency, refresh, Metropolis--Hastings, and weight scope}

The next lemma is a special case of \citet[Theorem~1 and its vector extension]{Gladyshev1965}, proved via \citet[Theorem~1]{RobbinsSiegmund1971} without differentiating $K$ or requiring eigenvalues above $1/2$ (\suppref{sec:predictive-occupation-global-consistency-proof}).

\begin{lemma}\label{lem:predictive-occupation-global-consistency}
Let $K$ be measurable and row-stochastic on $\Delta_d^\circ$ with $K(q)^Tq=q$, fix $a>0$ and $q_0,p\in\Delta_d^\circ$, and iterate $q_{n+1}=q_n+\{K(q_n)^Te_{X_{n+1}}-q_n\}/(a+n+1)$ under $P_p^\infty$. If some $\kappa_0>0$ satisfies
\begin{equation}\label{eq:predictive-occupation-global-radial-coercivity}
(q-p)^T\frac{K(q)+K(q)^T}{2}(q-p)
\ge\kappa_0\|q-p\|^2
\quad(q\in\Delta_d^\circ),
\end{equation}
in particular if $v^T\{K(q)+K(q)^T\}v\ge 2\kappa_0\|v\|^2$ for all $v\in T$ and $q\in\Delta_d^\circ$, then $q_n\to p$ $P_p^\infty$-almost surely.
\end{lemma}

Taking step $c/(a+n+1)$ toward the new observation in \citet[(1) and (4)]{BertiDreassiPratelliRigo2021} gives the scalar refresh family
\begin{equation}\label{eq:predictive-occupation-global-invariant-family}
K_c(q)=cI_d+(1-c)\mathbf1q^T,\qquad \frac12<c\le1,
\end{equation}
which updates by $q_{n+1}=q_n+c(e_{X_{n+1}}-q_n)/(a+n+1)$, satisfies \eqref{eq:predictive-occupation-global-radial-coercivity} with $\kappa_0=c$, and has
\begin{equation}\label{eq:predictive-occupation-global-family-covariances}
V=\frac{c^2}{2c-1}\Sigma,\qquad
\Gamma=c^2\Sigma.
\end{equation}
For each nonconstant contrast, the sampling limit follows from \citet[Theorem~9]{Chung1954} once we account for $a$ (\suppref{sec:predictive-occupation-an-exact-covariance-interpretation-for-deterministic-interventions}), agreeing with \citet[Appendix~A.1]{DevrajMeyn2017}, while continuation leaves the factor $c^2$. Every nonconstant contrast undercovers when $c<1$. At $c=3/4$, nominal $95\%$ equal-tailed intervals have limiting coverage $83.42\%$ by \eqref{eq:predictive-occupation-reversible-mode-coverage} (\Cref{fig:predictive-occupation-coverage}A,B). For $\operatorname{Bernoulli}(1/2)$ ($a=2$, $q_0=1/2$, $20{,}000$ replicates), Gaussian intervals with exact conditional variance gave $85.27\%$, $83.73\%$, and $83.32\%$ coverage at $n=256$, $4{,}096$, and $65{,}536$ (\suppref{sec:predictive-occupation-an-exact-covariance-interpretation-for-deterministic-interventions}). At the critical value $c=1/2$, \Cref{thm:predictive-occupation-spectral-threshold-collapse} drives joint Euclidean-ball coverage to zero. The continuation and sampling variance factors $v_n$ and $s_n$ satisfy $v_n/s_n\sim 1/\log n$. This gives no rate for actual coverage. At $a=2$ and $n=1{,}000$, the Gaussian variance-ratio benchmark $2\Phi_{\mathrm N}\{z_{0.975}(v_n/s_n)^{1/2}\}-1$ is $57.29\%$ (\suppref{sec:predictive-occupation-an-exact-covariance-interpretation-for-deterministic-interventions}).

Next, let $H$ be a symmetric stochastic proposal matrix on a connected graph over $E=\{1,\ldots,d\}$ ($d\ge2$) with maximum off-diagonal mass $\rho_{\max}=\max_i\sum_{j\ne i}H_{i,j}$, and define the $q$-reversible Metropolis--Hastings kernel
\begin{equation}\label{eq:predictive-occupation-persistent-mh-kernel}
K(q)_{i,j}=H_{i,j}\min\{1,q_j/q_i\}\quad(i\ne j),\qquad
K(q)_{i,i}=1-\sum_{j\ne i}K(q)_{i,j}.
\end{equation}
If $\rho_{\max}<1/2$ then $q_n\to p$ almost surely and the tangent eigenvalues lie in $[1-2\rho_{\max},1)$ (\suppref{sec:predictive-occupation-global-consistency-proof}), so $\rho_{\max}<1/4$ suffices for strict asymptotic undercoverage of $E_{n,\alpha}$, $B_{n,\alpha}$, and $I_{n,\alpha}(f)$ for every nonconstant $f$. On the three-state path $1\leftrightarrow 2\leftrightarrow 3$ with adjacent proposal probability $0.1$ ($\rho_{\max}=0.2$) at $p=(1,1,1)^T/3$, $K(p)=H$ has eigenfunctions $f_1=(1,0,-1)^T$ and $f_2=(1,-2,1)^T$ with eigenvalues $0.9$ and $0.7$, giving nominal $95\%$ limiting coverages $92.04\%$ and $78.49\%$ (\Cref{fig:predictive-occupation-coverage}B).

On $E=\{0,1\}^k$ ($k\ge1$ fixed), a connected symmetric single-coordinate proposal with total off-diagonal mass $0<\rho_{\max}<1/4$ meets this bound. For independent coordinate flips, we adapt the classification proposal of \citet{AgnolettoRigonDunson2026} to a simplified setting with common flip probability $0<\delta<1/2$, unit harmonic steps, one fixed observation order, and infinite continuation (setting aside the tuned response, power-law steps, and permutation averaging of their experiment). At the uniform law $p=2^{-k}\mathbf1$, every proposal is accepted at $q=p$ and the smallest tangent eigenvalue is $(1-2\delta)^k$ (\suppref{sec:predictive-occupation-spectral-threshold-collapse-proof}). Whenever $\delta\ge(1-2^{-1/k})/2$ (including $\delta=1/4$, which is critical at $k=1$ with $\lambda=1/2$ and subcritical for $k\ge2$), \Cref{thm:predictive-occupation-spectral-threshold-collapse} yields zero limiting coverage for $B_{n,\alpha}$ at every $0<\alpha<1$ and, for $k=1$, for each nonconstant contrast; below this threshold, $B_{n,\alpha}$, $E_{n,\alpha}$, and each nonconstant contrast retain positive limiting coverage strictly below $1-\alpha$.

\begin{remark}\label{rem:predictive-occupation-compensating-gain}
Our undercoverage results depend essentially on unit harmonic step decay $(a+i+1)^{-1}$. In the identity-update example $K_i=I$, replacing unit harmonic weights with slower power-law weights $\omega_i=(a+i+1)^{-\zeta}$ ($1/2<\zeta<1$), as in rule MAD-2/3 of \citet{AgnolettoRigonDunson2026}, turns nominal coverage into overcoverage. For any bounded scalar feature of positive variance $\sigma^2$, set $b_n^2=\sum_{i\ge n}\omega_i^2\sim n^{1-2\zeta}/(2\zeta-1)$ and define the variance factor $s_n$ by $s_0=0$ and $s_{i+1}=(1-\omega_i)^2s_i+\omega_i^2$. Then the conditional continuation variance divided by $b_n^2$ converges in $P^\infty$-probability to $\sigma^2$, while the sampling variance is $\sigma^2s_n\sim\sigma^2\omega_n/2\ll\sigma^2b_n^2$. Conditional normal quantiles around $Q_nf$ therefore outgrow the $o_{P^\infty}(b_n)$ sampling error, and equal-tailed coverage tends to $1$ at every nominal level (\suppref{sec:predictive-occupation-an-exact-covariance-interpretation-for-deterministic-interventions}). In simulations of Newton's recursion, \citet[Section~5.3]{FortiniPetrone2020} observed narrow intervals that miss the data-generating mixing distribution under harmonic weights and wider intervals under slower weights.

At harmonic order $g/(a+i+1)$ with $K_i=I_d$ and $1/2<g<a+1$, we have $V_g=\{g^2/(2g-1)\}\Sigma$ \citep[Theorem~9]{Chung1954} and $\Gamma_g=g^2\Sigma$, so $g=1$ is the unique constant multiplier giving $V_g=\Gamma_g$ or $V_g=\Sigma$. Because one weight governs both stages, this differs from adjusting only the resampling gain at a fixed estimate \citep[Section~5.3]{FongYiu2026parametric}. Absorbing $g>1$ into $\widetilde K_i=gK_i+(1-g)Q_i$ inside \eqref{eq:predictive-occupation-harmonic-update} requires the minorization $K_i(x,\cdot)\ge(1-g^{-1})Q_i$. That condition fails whenever a transition kernel assigns zero mass to a state of positive predictive mass, and fails for binary product proposals at $p=2^{-k}\mathbf1$ when $(2\delta)^k<1-g^{-1}$. For a continuous distribution function $F_Q$, any interior row ($0<F_Q(x)<1$), and $0<|\rho|<1$ (at $\rho=0$ the kernel is complete refresh), minorization also eventually fails for the Gaussian-copula update \citep{HahnMartinWalker2018,HolmesWalker2023} under the larger weight $(2-i^{-1})/(i+1)$ of \citet{FongHolmesWalker2023} (\suppref{sec:predictive-occupation-an-exact-covariance-interpretation-for-deterministic-interventions}).
\end{remark}
\section{Spatial refinement, adaptive budgets, and finite simulation}\label{sec:predictive-occupation-adaptive-intervention-budgets}

\subsection{Refining-grid spatial smoothing on the real line}\label{sec:predictive-occupation-refining-grid-smoothing}

Calibration can be preserved while smoothing every observation if the kernels localize fast enough in space. Take $E=\mathbb R$, fix $a>0$, and choose an initial opinion $Q_0$ with a strictly positive Lebesgue density $q_0$. For nondecreasing integers $0\le J_0\le J_1\le\cdots$, let $\mathcal A_i=\{[kw_i,(k+1)w_i):k\in\mathbb Z\}$ be nested dyadic partitions with cell width $w_i=2^{-J_i}\le1$, let $A_i(x)\in\mathcal A_i$ be the cell containing $x$, and smooth step $i$ conditionally across $A_i(X_{i+1})$ by
\begin{equation}\label{eq:predictive-occupation-refining-grid-kernel}
K_i(x,dy)=Q_0\{dy\mid A_i(x)\}=\frac{1_{A_i(x)}(y)}{Q_0\{A_i(x)\}}\,Q_0(dy).
\end{equation}
This dyadic family specializes the refining-partition construction of \citet[Example~13]{BertiDreassiPratelliRigo2021} and \citet[Examples~3--4]{BertiDreassiLeisenPratelliRigo2023}, generalizing the fixed-partition kernel in \citet[Example~1]{BertiDreassiLeisenPratelliRigo2023kernel}. \citet[Theorem~4]{BertiDreassiLeisenPratelliRigo2023} compare one-step predictions and path laws for a nonatomic base and, after Theorem~5, leave the terminal measure $Q_\infty$ in Example~4 open. On every finite history $X_{1:n}\in\mathbb R^n$, $Q_n$ has strictly positive Lebesgue density $g_nq_0$, where
\begin{equation}\label{eq:predictive-occupation-refining-grid-density}
g_n(y):=\frac{dQ_n}{dQ_0}(y)
=\frac1{a+n}\left[a+\sum_{i=0}^{n-1}\frac{1_{A_i(X_{i+1})}(y)}{Q_0\{A_i(X_{i+1})\}}\right].
\end{equation}
Whereas the predictive kernel density estimator of \citet{ChristensenSvardalRonnebergStoltenberg2026} refits every past observation with the current bandwidth $h_n$, here each draw $X_{i+1}$ retains its earlier cell $A_i(X_{i+1})$ even as later cells narrow. Because $\mathcal A_m$ refines $\mathcal A_i$ for every $i<m$, $g_m$ is constant on each cell $A\in\mathcal A_m$, so $Q_m(\cdot\mid A)=Q_0(\cdot\mid A)$ and $Q_mK_m=Q_m$ hold on every history.

\begin{proposition}\label{prop:predictive-occupation-refining-grid-calibration}
Let $E=\mathbb R$, let $Q_0$ have a strictly positive Lebesgue density, fix $a>0$, and iterate \eqref{eq:predictive-occupation-harmonic-update} with \eqref{eq:predictive-occupation-refining-grid-kernel} at cell widths $w_i=2^{-J_i}$ ($0\le J_0\le J_1\le\cdots$ in $\mathbb N_0$). Let $\Phi:\mathbb R\to\mathcal H$ satisfy $\sup_x\|\Phi(x)\|\le B<\infty$ and $\|\Phi(x)-\Phi(y)\|\le L_\Phi|x-y|$.
\begin{alphenum}
\item Suppose $\sum_{i=0}^{n-1}w_i=o(n^{1/2})$, and let $P$ be any Borel probability measure on $\mathbb R$. Then $n^{1/2}\|Q_n\Phi-\mathbb P_n\Phi\|\to0$ and $\Omega_n\le nL_\Phi^2w_n^2/(a+n+1)\to0$ on every history, while $\|C_\Phi(Q_n)-C_\Phi(P)\|_1\to0$ and $\mathsf W_{2,\mathcal H}[\mathcal L_n^*(Z_n),N_{\mathcal H}\{0,C_\Phi(P)\}]\to0$ $P^\infty$-almost surely. Consequently, for every $\alpha\in(0,1)$, $P^\infty(P\Phi\in B_{n,\alpha})\to 1-\alpha$ when $C_\Phi(P)\ne0$, and $P^\infty\{\langle\ell,P\Phi\rangle\in I_{n,\alpha}(\ell)\}\to 1-\alpha$ when $\langle\ell,C_\Phi(P)\ell\rangle>0$.
\item Suppose $w_i\downarrow0$ with $\sum_{i=0}^{n-1}w_i^2=o(n^{1/2})$, and suppose $r=dP/dQ_0$ admits a strictly positive version with $\psi=\log r\in C^1(\mathbb R)$ whose unit-neighborhood envelope $M(x)=\sup_{|y-x|\le1}|\psi'(y)|$ satisfies $PM<\infty$. Then $\Omega_n\le nL_\Phi^2w_n^2/(a+n+1)\to0$ still holds on every history, while $n^{1/2}\|Q_n\Phi-\mathbb P_n\Phi\|\to0$ in $L^2(P^\infty)$; moreover $\|C_\Phi(Q_n)-C_\Phi(P)\|_1\to0$ and $\mathsf W_{2,\mathcal H}[\mathcal L_n^*(Z_n),N_{\mathcal H}\{0,C_\Phi(P)\}]\to0$ $P^\infty$-almost surely, and the same nondegenerate coverage limits hold for $B_{n,\alpha}$ and $I_{n,\alpha}(\ell)$.
\item Suppose $J_i\to\infty$ and $\sum_{i=0}^\infty\{w_i(a+i+1)^2\}^{-1}<\infty$ (which implies $nw_n\to\infty$). On every finite history $x_{1:n}\in\mathbb R^n$, $Q_\infty$ in \eqref{eq:predictive-occupation-barycentre-identity} is $\mathsf P_{n,x_{1:n}}^*$-almost surely absolutely continuous with respect to Lebesgue measure with $\operatorname{TV}(Q_N,Q_\infty)\to0$ $\mathsf P_{n,x_{1:n}}^*$-almost surely; under independent sampling from any Lebesgue-absolutely-continuous law $P$, $\operatorname{TV}(Q_n,P)\to0$ $P^\infty$-almost surely.
\end{alphenum}
\end{proposition}

Because $K_i(x,\cdot)$ is supported on $A_i(x)$, $\|R_i(x)\|\le L_\Phi w_i$ and $\mathfrak d_i\le L_\Phi^2w_i^2$ hold on every history, yielding part~(a) directly from \eqref{eq:predictive-occupation-telescoped-centering-identity} without any smoothness or density assumption on $P$. In part~(b), the $C^1$ log-ratio $\psi=\log(dP/dQ_0)$ and its $P$-integrable local envelope $M$ improve centering under sampling: on any cell $A$ of width $w\le1$, $r/Q_0(r\mid A)\ge e^{-\operatorname{osc}_A\psi}$, giving $\operatorname{TV}\{P(\cdot\mid A),Q_0(\cdot\mid A)\}\le 1-e^{-\operatorname{osc}_A\psi}\le wM(x)$ for every $x\in A$. Multiplying by the feature diameter $L_\Phi w$ yields one-step drift $\|PR_i\|\le L_\Phi w_i^2 PM$, while the independent centered residuals have mean squared norm $n^{-1}\sum_{i<n}P\|R_i-PR_i\|^2\le L_\Phi^2n^{-1}\sum_{i<n}w_i^2\to0$, so \Cref{thm:predictive-occupation-past-occupation-and-empirical-equivalence} applies (\suppref{sec:predictive-occupation-refining-grid-proof}).

Among power-law schedules $w_i\asymp(i+1)^{-\gamma}$, parts~(a) and~(c) hold together for $1/2<\gamma<1$, as at $J_i=\lfloor\frac34\log_2(i+1)\rfloor$. For arbitrary Borel laws, such schedules calibrate nondegenerate bounded Lipschitz features, including the feature map $\Phi_\sigma$ of the characteristic Gaussian kernel \citep[Theorem~9]{SriperumbudurGrettonFukumizuScholkopfLanckriet2010}. They yield density-valued continuation limits \citep[Theorems~1 and~4]{BertiPratelliRigo2013}, and part~(c) already gives Lebesgue densities and total-variation continuation convergence across all $0<\gamma<1$ \citep[compare][Theorems~2.7--2.8, for refitted kernel density continuations; \suppref{sec:predictive-occupation-refining-grid-proof}]{ChristensenSvardalRonnebergStoltenberg2026}. When $P$ has a Lebesgue density, they also give total-variation consistency under sampling. Under the smooth-ratio and integrable-envelope hypotheses of part~(b), parts~(b) and~(c) hold together across $1/4<\gamma<1$, including the classical histogram rate $\gamma=1/3$. The threshold $\gamma=1/4$ is sharp for this smooth class: when $q_0$ is positive and continuous and $f$ is bounded $C^1$ with bounded derivative, \suppref{sec:predictive-occupation-refining-grid-proof} shows $P(K_wf-f)=-(w^2/12)P(f'\psi')+o(w^2)$ as $w\downarrow0$. For $Q_0=N(0,1)$, $P=N(1/2,1)$, and $f(x)=\sin x$, the coefficient is $-e^{-1/2}\cos(1/2)/24\approx -0.02218$. In \Cref{fig:predictive-occupation-coverage}D, the root mean square of $n^{1/2}(Q_n-\mathbb P_n)f$ vanishes at $\gamma=3/4$ and $\gamma=1/3$ and stays nonvanishing (about $0.18$--$0.28$) across the plotted range at $\gamma=1/5$. For $0<\gamma\le1/4$ the drift is asymptotically negative and of order $n^{1/2-2\gamma}$, hence of order $n^{1/10}$ at $\gamma=1/5$. It drives coverage to zero for $0<\gamma<1/4$ and keeps $\limsup$ coverage strictly below nominal at $\gamma=1/4$.

\subsection{Sublinear smoothing budgets and adaptive discrete smoothing}\label{sec:predictive-occupation-nonlocal-smoothing-chosen-from-the-data}

Without spatial localization, how often can we smooth? Write $K_i=(1-u_i)I+u_iM_i$ in \eqref{eq:predictive-occupation-harmonic-update}, where $u_i\in[0,1]$ and the $Q_i$-invariant kernels $M_i$ are predictable, under a deterministic nondecreasing budget $m$ satisfying
\begin{equation}\label{eq:predictive-occupation-sublinear-intervention-budget}
\sum_{i=0}^{n-1}u_i\le m(n),\qquad m(n)=o(n),
\end{equation}
on every observed and simulated history without resetting either $i$ or $S_n^{\mathrm{int}}=\sum_{i<n}u_i$ at continuation (any predictable $u_n^{\mathrm{raw}}\in[0,1]$ satisfies \eqref{eq:predictive-occupation-sublinear-intervention-budget} once clipped to $\min\{u_n^{\mathrm{raw}},[m(n+1)-S_n^{\mathrm{int}}]_+\}$). Telescoping the update immediately gives
\[
(a+n)(Q_n-\mathbb P_n)=a(Q_0-\mathbb P_n)+\sum_{i<n}u_i\{M_i(X_{i+1},\cdot)-\delta_{X_{i+1}}\},
\]
so $\operatorname{TV}(Q_n,\mathbb P_n)\le\{a+m(n)\}/(a+n)\to0$ on every history. Sublinear budgets therefore serve finite-sample discrete stabilization rather than producing asymptotically smooth continuous densities.

\begin{proposition}\label{prop:predictive-occupation-sqrt-budget-calibration}
In this budgeted mixture setting with $\sum_{i<n}u_i\le m(n)=o(n)$ on every observed and continuation history, let $\Phi:E\to\mathcal H$ satisfy $\sup_x\|\Phi(x)\|\le B<\infty$, and let $X_1,X_2,\ldots$ be independent draws from $P$. Then $\Omega_n\to0$ uniformly over starting histories, and $\|C_\Phi(Q_n)-C_\Phi(P)\|_1\to0$ and $\mathsf W_{2,\mathcal H}[\mathcal L_n^*(Z_n),N_{\mathcal H}\{0,C_\Phi(P)\}]\to0$ $P^\infty$-almost surely. If $m(n)=o(n^{1/2})$, then $n^{1/2}\|Q_n\Phi-\mathbb P_n\Phi\|\to0$ on every history, and $B_{n,\alpha}$ and $I_{n,\alpha}(\ell)$ achieve limiting coverage $1-\alpha$ under $P^\infty$ whenever $C_\Phi(P)\ne0$ and $\langle\ell,C_\Phi(P)\ell\rangle>0$, respectively.
\end{proposition}

Here $\mathfrak d_i\le 4B^2u_i$ and summation by parts give
\begin{equation}\label{eq:predictive-occupation-intervention-future-occupation}
\sup_{x_{1:n}\in E^n}n\sum_{i=n}^\infty\frac{\mathsf E_{n,x_{1:n}}^*u_i}{(a+i+1)^2}\longrightarrow0
\end{equation}
(\suppref{sec:predictive-occupation-conditional-terminal-calibration}). Without further structure on $M_i$, the rate $m(n)=o(n^{1/2})$ is sharp: on $E=[0,1]$ with $Q_0=\operatorname{Unif}[0,1]$, letting $M_i$ fix $\{X_1,\ldots,X_i\}$ and redraw from $Q_0$ elsewhere preserves $Q_i$ on every history, yet under $P=\operatorname{Beta}(2,1)$ with $f(x)=x$ and deterministic weights spending the full budget $\sum_{i<n}u_i=n^{1/2}$, nominal $95\%$ equal-tailed coverage drops to $89.10\%$ (\suppref{prop:predictive-occupation-redraw-budget-boundary}).

Calibration extends to every $m(n)=o(n)$ once drift scales with current estimation error: suppose a bounded Borel feature $\Psi:E\to\mathcal H_0$ ($\sup_x\|\Psi(x)\|_{\mathcal H_0}\le B<\infty$) admits $L<\infty$ and predictable linear operators $L_i(x_{1:i}):\mathcal H_0\to\mathcal H_0$ such that, for every $x_{1:i}\in E^i$ and zero-mass finite signed Borel measure $\nu$,
\begin{equation}\label{eq:predictive-occupation-feature-operator-criterion}
(\nu M_i)\Psi=L_i(\nu\Psi),\qquad
\sup_{i\ge0,\,x_{1:i}\in E^i}\|L_i(x_{1:i})\|_{\mathcal H_0\to\mathcal H_0}\le L.
\end{equation}
In this \emph{bounded-operator budget regime}, let $\Phi(x)=c_0+T\Psi(x)$ for $c_0\in\mathcal H$ and bounded linear $T:\mathcal H_0\to\mathcal H$.

\begin{theorem}\label{thm:predictive-occupation-coverage-under-adaptive-sublinear-intervention-budgets}
In the bounded-operator budget regime, under independent sampling $P^\infty$ from any distribution $P$ on $E$,
\begin{equation}\label{eq:predictive-occupation-intervention-empirical-equivalence}
\Bigl\{E_P\bigl\|n^{1/2}(Q_n\Phi-\mathbb P_n\Phi)\bigr\|^2\Bigr\}^{1/2}
\le C\bigl[n^{-1/2}+\{m(n)/n\}^{1/2}\bigr]\longrightarrow0,
\end{equation}
where $C<\infty$ depends only on $(a,m,B,L,\|T\|)$ and is uniform over $Q_0$, $P$, and all admissible predictable policies, and the $\{m(n)/n\}^{1/2}$ rate is sharp even in $L^1(P^\infty)$. Consequently, $n^{1/2}(Q_n\Phi-P\Phi)$ under $P^\infty$ and $\mathcal L_n^*(Z_n)$ (in $\mathsf W_{2,\mathcal H}$, $P^\infty$-almost surely) both converge to $N_{\mathcal H}\{0,C_\Phi(P)\}$, and for every $\alpha\in(0,1)$, $P^\infty(P\Phi\in B_{n,\alpha})\to 1-\alpha$ when $C_\Phi(P)\ne0$ and $P^\infty\{\langle\ell,P\Phi\rangle\in I_{n,\alpha}(\ell)\}\to 1-\alpha$ when $\langle\ell,C_\Phi(P)\ell\rangle>0$.
\end{theorem}

Three families satisfy \eqref{eq:predictive-occupation-feature-operator-criterion} (\suppref{sec:predictive-occupation-two-coherent-intervention-models}): (i)~refresh kernels $M_i(x,\cdot)=Q_i$ on any standard Borel space ($\Psi=\Phi$, $L_i=0$); (ii)~arbitrary predictable $q_i$-invariant stochastic matrices on finite $E=\{1,\ldots,d\}$ ($\Psi(x)=e_x\in\mathbb R^d$, $L_i=M_i^T$, $L=d^{1/2}$); and (iii)~Metropolis--Hastings kernels on finite or countable discrete $E$ from predictable symmetric stochastic proposals ($L=2^{1/2}$ by Schur's test). Closing the drift as $P(M_i-I)\Psi=(I-L_i)(Q_i\Psi-P\Psi)$ yields \eqref{eq:predictive-occupation-intervention-empirical-equivalence} via an exponential-potential bound, with fourth-moment exceedance and layer-cake bounds (\supprange{sec:predictive-occupation-learning-and-predictive-occupation}{sec:predictive-occupation-occupation-controls-adaptive-selection-of-the-exceptional-updates}); for bounded scalar features $f=c_0+T\Psi$ with a variance floor $\operatorname{Var}_P(f)\ge v>0$, a uniform finite-sample coverage-error bound of order $[\{1+m(n)\}/n]^{1/3}+\{\sup_{k\ge n}m(k)/k\}^{1/3}$ appears in \suppref{prop:predictive-occupation-finite-sample-budget-coverage}, and \suppref{sec:predictive-occupation-an-exact-covariance-interpretation-for-deterministic-interventions} evaluates the variance-ratio benchmark for $n/\log n$ freeze schedules.

In particular, on $E=\{1,\ldots,d\}$ or $E=\mathbb N_0$, any discrete Metropolis--Hastings kernel $K_i$ with predictable stochastic proposal $H^{(i)}$ and maximum off-diagonal mass $\rho_i=\sup_{x\in E}\sum_{y\ne x}H^{(i)}_{x,y}$ decomposes as $K_i=(1-\rho_i)I+\rho_iM_i$. Whenever $\sum_{i<n}\rho_i\le m(n)=o(n)$ on every observed and continuation history without reset (for instance under cooling $\rho_i\le\min\{1,C(i+1)^{-\beta}\}$, $\beta\in(0,1]$, or clipping at unit harmonic weight), \Cref{thm:predictive-occupation-coverage-under-adaptive-sublinear-intervention-budgets} restores asymptotic calibration for unit-harmonic discrete Metropolis--Hastings updates (modifying the fixed-proposal construction of \citet{AgnolettoRigonDunson2026}). This holds on finite $E$ for arbitrary proposals and on $\mathbb N_0$ for symmetric proposals, covering joint $\ell^2(\mathbb N_0)$ balls, contrasts $\ell\in\ell^2(\mathbb N_0)$, and finite-set tails.

\subsection{Finite simulation horizons and Dirichlet completion}\label{sec:predictive-occupation-recurrent-full-freezes}

Suppose the observer simulates $N-n$ extra draws and uses $Q_N$ in place of $Q_\infty$. On every history with $Q_n\|\Phi\|^2<\infty$,
\[
\mathsf W_{2,\mathcal H}^2\bigl[\mathcal L_n^*\bigl\{n^{1/2}(Q_N\Phi-Q_n\Phi)\bigr\},\mathcal L_n^*(Z_n)\bigr]\le\frac{n\operatorname{tr}C_\Phi(Q_n)}{a+N+1}
\]
(\suppref{sec:predictive-occupation-specializations-and-computation}), at most $nB^2/(a+N+1)$ when $\sup_x\|\Phi(x)\|\le B<\infty$. For such bounded $\Phi$, if $N/n\to r\in(1,\infty)$, $\|C_\Phi(Q_n)-C_\Phi(P)\|_1\to0$, and $\Omega_n\to0$ in $P^\infty$-probability, then $\mathcal L_n^*\{n^{1/2}(Q_N\Phi-Q_n\Phi)\}\to N_{\mathcal H}\{0,(1-r^{-1})C_\Phi(P)\}$ in $\mathsf W_{2,\mathcal H}$ in probability.

The same $(1-r^{-1})$ factor arises by truncating the Gaussian location series \citep[Example~5.1]{HolmesWalker2023}, differencing fixed-design regression covariances \citep[Propositions~2--3 and Section~3.4]{AgnolettoEtAl2026Regression} (with a Gaussian tail correction as in \citet[Section~3.4]{FongYiu2026parametric}), or splitting raw quantile increments \citep[Theorem~2]{FongYiu2026quantile}. Under $N/n\to r\in(1,\infty)$, for bounded positive-variance scalar $f$ with $\operatorname{Var}_{Q_n}(f)\to\operatorname{Var}_P(f)$, $\Omega_n(f)\to0$, and $n^{1/2}(Q_nf-\mathbb P_nf)\to0$ in $P^\infty$-probability, $Q_Nf$ quantiles give limiting equal-tailed coverage $2\Phi_{\mathrm N}\{z_{1-\alpha/2}(1-r^{-1})^{1/2}\}-1$. Stopping an unsmoothed P\'olya urn at $N=2n$ yields $83.42\%$ nominal-$95\%$ limiting coverage, matching the $c=3/4$ refresh curve at all levels ($86.68\%$ at $n=100$, $84.53\%$ at $n=1{,}000$ by exact sums, $p=q_0=1/2$, $a=2$; \Cref{fig:predictive-occupation-coverage}A,C). Rescaling via $Q_n+(1-n/N)^{-1/2}(Q_N-Q_n)$ stays a probability measure on $E$ for $N>n$ (\suppref{sec:predictive-occupation-specializations-and-computation}) and restores first-order scalar coverage. Completing with one draw $D_N\sim\operatorname{DP}\{(a+N)Q_N\}$ (one Dirichlet vector on finite $E$) has centered $n^{1/2}$-scaled squared $\mathsf W_{2,\mathcal H}$ error at most $n\sum_{i=N}^\infty\mathsf E_n^*\mathfrak d_i/\{(a+i+1)(a+i+2)\}$ when $Q_n\|\Phi\|^2<\infty$, exact for unsmoothed tails ($K_i=I$, $i\ge N$). When post-$N$ invariant kernels are unknown at a fixed history with $Q_N\|\Phi\|^2<\infty$, $(Q_N+D_N)/2$ gives the unique minimax square-integrable feature law for $\Theta_\infty$ in $\mathsf W_{2,\mathcal H}$ over invariant continuations, with exact radius $\frac12\{\operatorname{tr}C_\Phi(Q_N)/(a+N+1)\}^{1/2}$ (\suppref{sec:predictive-occupation-specializations-and-computation}); this fixed-history guarantee is separate from frequentist coverage, pooled histories, and exact identity-tail completion.
\section{Discussion}\label{sec:predictive-occupation-discussion}

Smoothing presents a dilemma for predictive inference. A forecaster may have good reasons to smooth the empirical distribution, such as maintaining a positive density or assigning probability to observations that have never occurred. Yet the same smoothing that spreads mass beyond the observed sample can distort the uncertainty reported by predictive resampling.

Our results place a limit on how much freedom this leaves. Within the unit-harmonic invariant class \eqref{eq:predictive-occupation-harmonic-update}, fix a bounded nondegenerate scalar feature, and evaluate its equal-tailed intervals along the fixed local tilts \eqref{eq:predictive-occupation-local-score-family}. A martingale posterior that achieves at least nominal asymptotic coverage across confidence levels while keeping its level-averaged squared half-width asymptotically at most the efficient Gaussian value must agree, to first order, with the Bayesian bootstrap (\Cref{thm:predictive-occupation-local-coverage-converse}(a)). The predictive distributions themselves may look quite different. Their uncertainty about the feature of interest must eventually look the same.

This boundary separates what calibration allows and rules out. Continuous smoothers on the interior of a finite simplex with $K(p)\ne I_d$ break coordinatewise local calibration (\Cref{cor:predictive-occupation-persistent-local-failure}); dropping the width bound permits exact all-level calibration with arbitrarily inefficient intervals (\Cref{prop:predictive-occupation-four-point-inefficiency}), yet contrasts fixed by $K(p)$ can stay calibrated (\Cref{cor:predictive-occupation-persistent-scalar-coverage}). Nor does feature agreement identify covariance loss: under the width bound alone, inflated predictive variance can offset positive $\Omega_n(f)$ by \eqref{eq:predictive-occupation-width-covariance-bound} (\suppref{sec:predictive-occupation-single-level-counterexample-proof}), whereas under the predictive-variance ceiling \eqref{eq:predictive-occupation-one-sided-variance-ceiling}, agreement also forces variance consistency, empirical centering, and $\Omega_n(f)\to0$ (\Cref{thm:predictive-occupation-local-coverage-converse}(b)).

Standard nominal levels fall short. Even under the ceiling, equal-tailed intervals through $95\%$ probe only central quantiles and miss tail truncation, hiding positive loss behind exact $95\%$ local coverage (\Cref{prop:predictive-occupation-single-level-counterexample}) or exact coverage at every level through $95\%$ with strict undercoverage above it; \Cref{thm:predictive-occupation-local-coverage-converse}(b) uses levels dense in an interval up to one and every fixed tilt $h\in\mathbb R$, while no bounded tilt range suffices (\suppref{sec:predictive-occupation-single-level-counterexample-proof}).

The two $83.42\%$ examples give a practical diagnostic. Persistent refresh ($c=3/4$) and an unsmoothed P\'olya urn stopped at $N=2n$ both yield $83.42\%$ limiting coverage at nominal $95\%$, and extra Monte Carlo draws only estimate the same conditional law. Extending $N$ separates them. At $N=2n$, the unsmoothed urn misses half the limiting continuation variance; under the proportional-horizon hypotheses of \Cref{sec:predictive-occupation-recurrent-full-freezes} ($N/n\to r>1$), stopping at $N\sim rn$ omits fraction $1/r$ of a nondegenerate limiting covariance, whereas $O(i^{-2})$ conditional step variances alone give only an upper bound on the omitted tail. Longer simulation ($N/n\to\infty$) cures early stopping but leaves persistent refresh at $83.42\%$; one $\operatorname{DP}\{(a+N)Q_N\}$ draw completes the unsmoothed urn exactly, and $({1-n/N})^{-1/2}$ rescaling restores first-order scalar coverage (\Cref{sec:predictive-occupation-recurrent-full-freezes}). The accompanying code \citep{SuarezCLArchive} computes finite-sample coverage for the stopped urn by summing binomial probabilities.

Nor does calibration force a forecaster back to empirical point masses. On $\mathbb R$ from a positive initial density, refining dyadic grids keep a strictly positive Lebesgue density at every finite sample size and calibrate bounded nondegenerate Lipschitz features once cells narrow fast enough (\Cref{prop:predictive-occupation-refining-grid-calibration}), including widths of order $n^{-1/3}$ under part~(b) and density-valued limits with total-variation consistency for sampling densities under part~(c). Sublinear budgets can calibrate without localization, but then $Q_n$ approaches $\mathbb P_n$ in total variation (\Cref{sec:predictive-occupation-nonlocal-smoothing-chosen-from-the-data}).

Two open questions stand out. First, \Cref{thm:predictive-occupation-local-coverage-converse} treats scalar intervals; whether exact Hilbert-ball coverage at every fixed level and local tilt, under a predictive-covariance bound, forces vanishing $n$-scaled loss is open. Second, unit harmonic weights \eqref{eq:predictive-occupation-harmonic-update} govern undercoverage (slower power-law weights drive identity-update coverage to $100\%$, \Cref{rem:predictive-occupation-compensating-gain}), leaving non-minorized schedules outside \eqref{eq:predictive-occupation-harmonic-update} open.

\section*{Data and code availability}
The interactive Lean reader \citep{SuarezCLReader} uses the numbering of
either edition to link each formalized result to its Lean statement.
The reproducibility archive \citep{SuarezCLArchive} contains the Lean proofs,
verification records, and the code and data for \Cref{fig:predictive-occupation-coverage}.
It includes the locked Pixi environment, Monte Carlo seeds, settings,
and standard errors. All proofs are analytical.

\section*{Appendix reading guide and notation}

In the appendices, we call any probability law, $\mathsf S$, on the observed sequence $(X_1,X_2,\ldots)$ an \emph{external law}; when the observations are independent draws from a probability distribution $P$ on $E$, the external law is $P^\infty$, with expectation $E_P$ and empirical distribution $\mathbb P_n$. Under the continuation law $\mathsf P_{n,x_{1:n}}^*$, with expectation $\mathsf E_n^*$ and conditional law $\mathcal L_n^*$, the prefix is fixed at $X_{1:n}=x_{1:n}$, and for each $i\ge n$ we draw $X_{i+1}\sim Q_i$ and update $Q_{i+1}$ by \mainref{eq:predictive-occupation-harmonic-update}. Quantities such as $\Omega_n$ and $\mathcal L_n^*\{n^{1/2}(\Theta_\infty-Q_n\Phi)\}$ are evaluated under $\mathsf P_{n,x_{1:n}}^*$ at a fixed history $x_{1:n}$ before substituting the random sample $X_{1:n}$ (\Cref{tab:predictive-occupation-notation}).

\Crefrange{sec:predictive-occupation-path-targets-conditional-laws-and-bounded-features}{sec:predictive-occupation-single-level-counterexample-proof} construct the Polish posterior limit $Q_\infty=\mathcal T$, prove the fixed-history covariance identity and $\operatorname{DP}\{(a+n)Q_n\}$ path coupling (\mainref{thm:predictive-occupation-exact-covariance-loss-and-future-occupation}), establish the relative-horizon occupation and conditional Gaussian equivalences (\mainref{lem:predictive-occupation-conditional-gaussian-limit}), prove empirical centering, auxiliary Hellinger bounds, and quantile transfer (\mainref{thm:predictive-occupation-past-occupation-and-empirical-equivalence}), analyze finite-horizon truncation and $\operatorname{DP}\{(a+N)Q_N\}$ completion, prove refining-grid calibration and sharp $\gamma=1/4$ drift expansion (\mainref{prop:predictive-occupation-refining-grid-calibration}), and prove the scalar local coverage converse (\mainref{thm:predictive-occupation-local-coverage-converse}) alongside the four-point and stopped-urn counterexamples (\mainref{prop:predictive-occupation-four-point-inefficiency,prop:predictive-occupation-single-level-counterexample}). Given those results, \Cref{sec:predictive-occupation-interior-and-boundary-proofs,sec:predictive-occupation-sampling-and-resampling-covariance-under-persistent-smoothing,sec:predictive-occupation-predictive-inference-under-an-adaptive-occupation-budget} can be read in any order. The first table below lists where each formal statement of the main text is proved.

\medskip
\begingroup
\small
\noindent
\begin{tabular}{@{}p{0.46\linewidth}p{0.50\linewidth}@{}}
\hline
\raggedright Main-text reference & \raggedright Where proved \tabularnewline
\hline
\raggedright Polish posterior limit $Q_\infty=\mathcal T$ and barycenter $\mathsf E_n^*Q_\infty=Q_n$ (\mainref{eq:predictive-occupation-barycentre-identity}) & \raggedright Measurability of $\mathcal T$, Polish tightness, and square-integrable feature identification in \Cref{sec:predictive-occupation-path-targets-conditional-laws-and-bounded-features} (\Cref{lem:predictive-occupation-working-law-posterior-and-specified-continuation}). \tabularnewline
\raggedright Exact covariance identity (\mainref{eq:predictive-occupation-exact-covariance-loss}), \mainref{thm:predictive-occupation-exact-covariance-loss-and-future-occupation}, and transport bounds (\mainref{eq:predictive-occupation-dirichlet-wasserstein-upper-bound}) & \raggedright Telescoping covariance identity, reverse-martingale path coupling, and transport bounds in \Cref{sec:predictive-occupation-dirichlet-domination-on-every-history}; finite horizon $N\ge n$, panel~C sums for \mainref{fig:predictive-occupation-coverage}, and $\operatorname{DP}\{(a+N)Q_N\}$ completion in \Cref{sec:predictive-occupation-specializations-and-computation}. \tabularnewline
\raggedright \mainref{lem:predictive-occupation-conditional-gaussian-limit} and \mainref{thm:predictive-occupation-past-occupation-and-empirical-equivalence} & \raggedright Occupation and $\mathsf W_{2,\mathcal H}$ Gaussian equivalences in \Cref{sec:predictive-occupation-the-conditional-gaussian-limit-and-future-occupation}; telescoping drift, Hellinger test, and quantile transfer in \Cref{sec:predictive-occupation-gaussian-coverage-transfer}. \tabularnewline
\raggedright \mainref{lem:predictive-occupation-gaussian-interval-uniqueness}, \mainref{thm:predictive-occupation-local-coverage-converse}, \mainref{prop:predictive-occupation-four-point-inefficiency}, and \mainref{prop:predictive-occupation-single-level-counterexample} & \raggedright Tangent inequality proved in the main text; local transfer, Bayesian-bootstrap $\mathsf W_2$ equivalence, and variance ceiling in \Cref{sec:predictive-occupation-local-coverage-converse-proof}; four-point family, fixed-partition criterion, and repeat-started Brownian exit rule in \Cref{sec:predictive-occupation-single-level-counterexample-proof}. \tabularnewline
\raggedright \mainref{thm:predictive-occupation-interior-truth-calibration}, \mainref{rem:predictive-occupation-infinite-space-contiguity-limits}, and \mainref{prop:predictive-occupation-terminal-mixture-and-strict-undercoverage} & \raggedright Window contiguity, four-way equivalence, and binary tightness check (\Cref{prop:predictive-occupation-binary-tightness-necessity}) in \Cref{sec:predictive-occupation-interior-truth-and-diffuse-trigger-proof}; general null-trigger factorization (\Cref{prop:predictive-occupation-general-null-trigger}) in \Cref{sec:predictive-occupation-the-stopped-continuation-law}; Polish repeat trigger, $\mathbb N_0$ noncontiguity, and countable collapse (\Crefrange{prop:predictive-occupation-diffuse-repeat-trigger}{prop:predictive-occupation-countable-full-sequence-collapse}) in \Cref{sec:predictive-occupation-infinite-space-contiguity-proofs}. \tabularnewline
\raggedright \mainref{cor:predictive-occupation-persistent-local-failure}, \mainref{thm:predictive-occupation-sampling-resampling-covariance-order}, \mainrange{cor:predictive-occupation-persistent-scalar-coverage}{cor:predictive-occupation-continuation-ellipsoids}, and \mainref{thm:predictive-occupation-spectral-threshold-collapse} & \raggedright \mainref{cor:predictive-occupation-persistent-local-failure} proved in the main text; tangent recursions, Lyapunov comparison, ellipsoid and Euclidean-ball limits in \Crefrange{sec:predictive-occupation-setup-and-tangent-coordinates}{sec:predictive-occupation-ellipsoid-coverage-proof}; general-space within-cell wedge (\Cref{prop:predictive-occupation-within-cell-covariance-wedge}) in \Cref{sec:predictive-occupation-within-cell-wedge-proof}; spectral collapse and binary product proposals in \Cref{sec:predictive-occupation-spectral-threshold-collapse-proof}. \tabularnewline
\raggedright \mainref{lem:predictive-occupation-global-consistency} and \mainref{rem:predictive-occupation-compensating-gain} & \raggedright Robbins--Siegmund consistency in \Cref{sec:predictive-occupation-global-consistency-proof}; outer-gain variances, power-law step-weight overcoverage, and Gaussian-copula minorization in \Cref{sec:predictive-occupation-an-exact-covariance-interpretation-for-deterministic-interventions}. \tabularnewline
\raggedright \mainref{prop:predictive-occupation-refining-grid-calibration}, \mainref{prop:predictive-occupation-sqrt-budget-calibration}, and \mainref{thm:predictive-occupation-coverage-under-adaptive-sublinear-intervention-budgets} & \raggedright Refining-grid calibration, smooth-ratio $\sum w_i^2=o(n^{1/2})$, sharp $\gamma=1/4$ drift, and density limits in \Cref{sec:predictive-occupation-refining-grid-proof}; dyadic $L^2$ centering, sharpness, exceedances, redraw boundary (\Cref{prop:predictive-occupation-redraw-budget-boundary}), $n/\log n$ freezes, and uniform finite-sample scalar coverage (\Cref{prop:predictive-occupation-finite-sample-budget-coverage}) in \Crefrange{sec:predictive-occupation-two-coherent-intervention-models}{sec:predictive-occupation-finite-sample-budget-proof}. \tabularnewline
\hline
\end{tabular}
\par
\endgroup

\begin{table}[htbp]
\centering
\footnotesize
\caption{Notation for one-step opinions, simulated continuation, and external laws.}\label{tab:predictive-occupation-notation}
\begin{tabular}{@{}p{0.27\linewidth}p{0.69\linewidth}@{}}
\hline
\raggedright Symbol & \raggedright Meaning \tabularnewline
\hline
\raggedright $Q_n,\ K_n,\ \gamma_{n+1}$ & \raggedright One-step opinion $Q_n$, Markov kernel $K_n$ satisfying $Q_nK_n=Q_n$ on every finite history $x_{1:n}$, and unit harmonic step weight $(a+n+1)^{-1}$. \tabularnewline
\raggedright $\mathsf R;\ \mathsf P_{n,x_{1:n}}^*,\ \mathsf E_n^*,\ \mathcal L_n^*$ & \raggedright Working path law $\mathsf R$ on $E^{\mathbb N}$, together with the continuation law, expectation, and conditional distribution starting from history $x_{1:n}$. \tabularnewline
\raggedright $\Theta_\infty,\ Q_\infty;\ B_{n,\alpha},\ I_{n,\alpha}(\ell)$ & \raggedright Terminal feature limit $\Theta_\infty=\lim_i Q_i\Phi$ in $\mathcal H$, Polish random measure $Q_\infty$, credible ball $B_{n,\alpha}$, and equal-tailed interval $I_{n,\alpha}(\ell)$ (\mainref{sec:predictive-occupation-two-laws-and-one-predictive-strategy}). \tabularnewline
\raggedright $\mathsf S;\ P^\infty,\ P_p^\infty,\ P_{n,h}^{\otimes n},\ \mathbb P_n$ & \raggedright External law $\mathsf S$ on observed histories, product law $P^\infty$ ($P_p^\infty$ for $p\in\Delta_d$), local tilted product law $P_{n,h}^{\otimes n}$ ($h\in\mathbb R$, \mainref{eq:predictive-occupation-local-score-family}), and empirical distribution $\mathbb P_n=n^{-1}\sum_{j=1}^n\delta_{X_j}$. \tabularnewline
\raggedright $\Phi,\ C_\Phi(Q),\ \mathcal D_i,\ \mathfrak d_i,\ \Omega_n,\ W_n$ & \raggedright Borel feature $\Phi:E\to\mathcal H$, covariance operator $C_\Phi(Q)$, one-step deficit $\mathcal D_i$ with trace $\mathfrak d_i=\operatorname{tr}\mathcal D_i$, weighted future covariance deficit $\Omega_n$ (\mainref{sec:predictive-occupation-an-exact-covariance-identity}), and reported squared half-width $W_n$ (\mainref{eq:predictive-occupation-reported-width}); $\Phi_{\mathrm N}$ and $\phi=\Phi_{\mathrm N}'$ are the standard normal distribution function and density. \tabularnewline
\raggedright $R_i,\ \operatorname{TV},\ d_{\mathrm H,i},\ w_i$ & \raggedright Kernel residual $R_i=(K_i-I)\Phi$, normalized total variation $\operatorname{TV}(P,Q)$ (\mainref{eq:predictive-occupation-tv-and-hellinger}), Hellinger distance $d_{\mathrm H,i}=h(P,Q_i)$ (\Cref{sec:predictive-occupation-gaussian-coverage-transfer}), and dyadic cell width $w_i=2^{-J_i}$ (\mainref{sec:predictive-occupation-refining-grid-smoothing}). \tabularnewline
\raggedright $\kappa,\ r,\ \eta,\ \lambda,\ \zeta,\ \rho_{\max}$ & \raggedright Proportional window ratio $\kappa>1$ (\mainref{sec:predictive-occupation-interior-contiguity}), finite-horizon ratio $r=\lim N/n$ (\mainref{sec:predictive-occupation-recurrent-full-freezes}), trigger concentration $\eta$ (\mainref{sec:predictive-occupation-perfect-external-centering-need-not-control-future-occupation}), tangent eigenvalue $\lambda$, power-law step exponent $\zeta\in(1/2,1)$, and maximum off-diagonal proposal mass $\rho_{\max}$ (\mainref{sec:predictive-occupation-persistent-smoothing-a-covariance-obstruction}). \tabularnewline
\raggedright $u_i,\ m(n);\ L_i,\ L;\ N_\varepsilon(e)$ & \raggedright Predictable weight $u_i\in[0,1]$ obeying $\sum_{i<n}u_i\le m(n)=o(n)$ on every history, linear operator $(\nu M_i)\Psi=L_i(\nu\Psi)$ with $\|L_i(x_{1:i})\|\le L$, and error exceedance count $\sum_{n=0}^\infty 1\{e_n>\varepsilon\}$ for $e_n=\|Q_n\Psi-P\Psi\|_{\mathcal H_0}$ under $P^\infty$ (\mainref{sec:predictive-occupation-adaptive-intervention-budgets}). \tabularnewline
\hline
\end{tabular}
\end{table}

\appendix
\section{Covariance loss, occupation, and general feature posteriors}\label{sec:predictive-occupation-covariance-loss-occupation-and-general-feature-posteriors}

\subsection{Path targets, conditional laws, and bounded features}\label{sec:predictive-occupation-path-targets-conditional-laws-and-bounded-features}

Throughout this appendix, we let $E$ be a standard Borel space, $\mathcal H$ be a separable real Hilbert space, and $\Phi:E\to\mathcal H$ be a Borel map; statements requiring bounded features impose $\sup_x\|\Phi(x)\|\le B<\infty$, whereas the fixed-history terminal identification below and the Dirichlet coupling of \Cref{sec:predictive-occupation-dirichlet-domination-on-every-history} require only $Q_n(h)\|\Phi\|^2<\infty$. For each probability measure $Q$ on $E$ with $Q\|\Phi\|^2<\infty$, we write
\begin{equation}\label{eq:predictive-occupation-bounded-feature-moments}
m(Q)=\mu_\Phi(Q)=Q\Phi,\qquad
C(Q)=C_\Phi(Q)=Q(\Phi\otimes\Phi)-m(Q)\otimes m(Q),
\end{equation}
where $u\otimes v$ denotes the rank-one operator $w\mapsto\langle v,w\rangle u$, and operator expectations are taken in the Bochner sense under the trace-class norm. Each covariance operator $C(Q)$ is positive and self-adjoint with $\operatorname{tr}C(Q)\le Q\|\Phi\|^2$ ($\le B^2$ when $\sup_x\|\Phi(x)\|\le B$).

At step $i\ge0$, after every finite history $h\in E^i$, we update the opinion $Q_i$ along a measurable Markov kernel $K_i$ satisfying $Q_iK_i=Q_i$ by
\begin{equation}\label{eq:predictive-occupation-invariant-recursion}
Q_{i+1}=Q_i+\gamma_{i+1}\{K_i(X_{i+1},\cdot)-Q_i\},\qquad
\gamma_{i+1}=\frac1{a+i+1},\qquad Q_iK_i=Q_i,\quad a>0.
\end{equation}

Fix a history $h\in E^n$ with $Q_n(h)\|\Phi\|^2<\infty$. Under $\mathsf P_{n,h}^*$, invariance makes $(m(Q_i))_{i\ge n}$ a Hilbert martingale, and Jensen's inequality gives
\[
\mathsf E_{n,h}^*\|m(Q_i)\|^2
\le \mathsf E_{n,h}^*\{Q_i\|\Phi\|^2\}
=Q_n(h)\|\Phi\|^2 \qquad(i\ge n).
\]
This $L^2$-bounded martingale converges almost surely and in $L^2$ to a limit $\Theta_\infty$. If $\sup_x\|\Phi(x)\|\le B<\infty$, then $\|m(Q_i)\|\le B$ for every $i\ge n$, so convergence also holds in $L^p$ for every $1\le p<\infty$. For such bounded features we also have
\begin{equation}\label{eq:predictive-occupation-continuation-empirical-limit}
\frac1N\sum_{i=0}^{N-1}\Phi(X_{i+1})\longrightarrow\Theta_\infty
\quad\text{almost surely under continuation}.
\end{equation}

The next lemma constructs the Polish posterior limit and verifies that its feature expectation agrees almost surely with $\Theta_\infty$.

\begin{lemma}\label{lem:predictive-occupation-working-law-posterior-and-specified-continuation}
Suppose $(Q_i,K_i)_{i\ge0}$ satisfies \eqref{eq:predictive-occupation-invariant-recursion} on every finite history under the joint measurability convention (\mainref{sec:predictive-occupation-two-laws-and-one-predictive-strategy}). Equip the standard Borel space $E$ with a compatible Polish metric, and for each path $\omega=(x_1,x_2,\ldots)\in E^{\mathbb N}$, set $\mathcal T(\omega)=\lim_{N\to\infty}N^{-1}\sum_{j=1}^N\delta_{x_j}$ in the weak topology on $\mathcal P(E)$ whenever that limit exists, and set $\mathcal T(\omega)=Q_0$ otherwise. Then $\mathcal T$ is Borel measurable, and for every finite history $h$, continuation gives
\[
\mathbb P_N\Rightarrow \mathcal T,
\qquad Q_N\Rightarrow \mathcal T
\quad\mathsf P_{n,h}^*\text{-almost surely},
\]
with $\operatorname{TV}(\mathbb P_N,\mathcal T)\to0$ and $\operatorname{TV}(Q_N,\mathcal T)\to0$ $\mathsf P_{n,h}^*$-almost surely when $E$ is countable discrete. The kernels $\Pi_n(h,\cdot)=\mathsf P_{n,h}^*(\mathcal T\in\cdot)$ are measurable, satisfy $\mathsf E_{n,h}^*\{\mathcal T(A)\}=Q_n(h,A)$ for every Borel $A\subseteq E$, and are versions of $\mathcal L_{\mathsf R}(\mathcal T\mid\mathcal F_n)$. Under the law $P^\infty$ of independent and identically distributed (i.i.d.) observations from $P$, $\mathcal T=P$ almost surely. For each fixed Borel map $\Phi:E\to\mathcal H$ into a separable Hilbert space, whenever $Q_n(h)\|\Phi\|^2<\infty$ at the starting history $h$, we have $\mathcal T\|\Phi\|^2<\infty$ and $\Theta_\infty=\lim_{N\to\infty}Q_N\Phi=\mathcal T\Phi$ $\mathsf P_{n,h}^*$-almost surely; when $\sup_x\|\Phi(x)\|\le B<\infty$, the measurable functional
\[
\mathcal T_\Phi(\omega)=\lim_{N\to\infty}\frac1N\sum_{j=1}^N\Phi(x_j)
\]
(with value zero if the norm limit does not exist) also satisfies $\mathcal T_\Phi=\lim_{N\to\infty}Q_N\Phi=\mathcal T\Phi$ $\mathsf P_{n,h}^*$-almost surely on every finite history $h$ (with probability-one sets that may depend on $h$ and the fixed feature $\Phi$), and $\mathcal T_\Phi=P\Phi$ $P^\infty$-almost surely.
\end{lemma}

\begin{proof}
When $E$ is Polish, $\mathcal P(E)$ is Polish under the weak topology and admits a complete separable compatible metric, such as the bounded-Lipschitz metric. Since each empirical map $\omega\mapsto\mathbb P_N(\omega)$ is Borel measurable, the set of paths on which $(\mathbb P_N(\omega))_{N\ge1}$ is Cauchy is Borel measurable, and the pointwise limit on that set is Borel measurable as well. Setting $\mathcal T(\omega)=Q_0$ outside the convergence set therefore gives a Borel measurable map $\mathcal T:E^{\mathbb N}\to\mathcal P(E)$, and the same Cauchy-criterion argument in the complete separable space $\mathcal H$ shows that $\mathcal T_\Phi$ is Borel measurable.

Next, from each finite history $h\in E^n$, we construct $\mathsf P_{n,h}^*$ on $E^{\mathbb N}$ via the Ionescu--Tulcea theorem \citep[Theorem~8.24]{Kallenberg2021} by fixing the prefix $X_{1:n}=h$ and iterating the one-step opinions $Q_i(X_{1:i},\cdot)$ ($i\ge n$), where $Q_{i+1}$ is updated from $Q_i$ and $K_i(X_{1:i},X_{i+1},\cdot)$ through \eqref{eq:predictive-occupation-invariant-recursion}. Because finite-dimensional cylinder probabilities under $\mathsf P_{n,h}^*$ are Borel functions of $h$, a monotone-class argument shows that $h\mapsto\mathsf P_{n,h}^*(B)$ is Borel measurable for every path event $B\in\mathcal B(E^{\mathbb N})$. On finite-dimensional cylinders, $\mathsf P_{n,h}^*$ also agrees with the conditional distribution of the path given $X_{1:n}=h$ under $\mathsf R$ for $\mathsf R_n$-almost every $h$, so the same monotone-class extension identifies $\mathsf P_{n,h}^*$ as a regular conditional continuation under $\mathsf R$. Composing $\mathsf P_{n,h}^*$ with $\mathcal T$ then yields a measurable kernel $\Pi_n(h,\cdot)=\mathsf P_{n,h}^*(\mathcal T\in\cdot)$ that serves as a version of $\mathcal L_{\mathsf R}(\mathcal T\mid\mathcal F_n)$.

Fix any starting history $h=x_{1:n}$. Tightness of the single probability measure $Q_n(h)$ on Polish $E$ supplies increasing compact sets $D_1\subseteq D_2\subseteq\cdots\subseteq E$, chosen to contain $\{x_1,\ldots,x_n\}$, such that $Q_n(h,D_j^c)\le 2^{-3j}$ for every $j\ge1$. Under $\mathsf P_{n,h}^*$, invariance makes each $(Q_i(D_j^c))_{i\ge n}$ a nonnegative bounded martingale with initial expectation $Q_n(h,D_j^c)$, so Doob's maximal inequality yields $\mathsf P_{n,h}^*\{\sup_{i\ge n}Q_i(D_j^c)>2^{-j}\}\le 2^{-2j}$, and the Borel--Cantelli lemma makes $(Q_i)_{i\ge n}$ uniformly tight $\mathsf P_{n,h}^*$-almost surely. Let $\mathcal G\subset C_b(E)$ be a countable convergence-determining family of bounded continuous functions on Polish $E$ \citep[compare][proof of Theorem~2.5]{BertiPratelliRigo2004}. Invariance makes the continuation tail $(X_i)_{i>n}$ conditionally identically distributed{} under $\mathsf P_{n,h}^*$, so applying the bounded martingale convergence and c.i.d.\ strong law of \citet[Lemma~2.1 and Theorem~2.2]{BertiPratelliRigo2004} to each $g\in\mathcal G$ and to each indicator $1_{D_j^c}$ shows that, $\mathsf P_{n,h}^*$-almost surely, $(\mathbb P_N)_{N\ge1}$ is also tight (its fixed $n$-point prefix lying in $D_1$ and contributing $O(N^{-1})$ to bounded integrals) and both $Q_N$ and $\mathbb P_N$ converge weakly to the same random probability measure $Q_\infty=\mathcal T$. When $E$ is countable with the discrete metric, convergence on each singleton together with tightness implies $\ell^1$ and hence total-variation convergence.

Conditional bounded convergence gives $\mathsf E_{n,h}^*(\mathcal T g\mid\mathcal F_N)=Q_Ng$ for every $g\in\mathcal G$ and $N\ge n$; because $\mathcal G$ determines probability measures on $E$, equality of regular conditional expectations extends to all Borel indicators, giving $\mathsf E_{n,h}^*\{\mathcal T(A)\mid\mathcal F_N\}=Q_N(A)$ for every Borel $A\subseteq E$ and in particular the barycenter identity at $N=n$. Extending from indicators to bounded Borel maps and Bochner integrals yields $Q_N\Phi=\mathsf E_{n,h}^*(\mathcal T\Phi\mid\mathcal F_N)$ for $N\ge n$ when $\Phi$ is bounded. More generally, when $Q_n(h)\|\Phi\|^2<\infty$, setting $\Phi_M=\Phi 1_{\{\|\Phi\|\le M\}}$ gives $\mathsf E_{n,h}^*(\mathcal T\|\Phi_M\|^2)=Q_n(h)\|\Phi_M\|^2\le Q_n(h)\|\Phi\|^2$ for every $M\ge1$, so monotone convergence yields $\mathsf E_{n,h}^*(\mathcal T\|\Phi\|^2)=Q_n(h)\|\Phi\|^2<\infty$ and Jensen's inequality gives $\mathsf E_{n,h}^*(\|\mathcal T\Phi\|^2)\le Q_n(h)\|\Phi\|^2<\infty$; letting $M\to\infty$ in $Q_N\Phi_M=\mathsf E_{n,h}^*(\mathcal T\Phi_M\mid\mathcal F_N)$ extends the identity $Q_N\Phi=\mathsf E_{n,h}^*(\mathcal T\Phi\mid\mathcal F_N)$ to all $N\ge n$, and $L^2(\mathsf P_{n,h}^*;\mathcal H)$ martingale convergence together with $\mathcal F_\infty$-measurability of $\mathcal T$ identifies $\Theta_\infty=\lim_{N\to\infty}Q_N\Phi=\mathcal T\Phi$ $\mathsf P_{n,h}^*$-almost surely. For a bounded Hilbert feature, the martingale differences $\{\Phi(X_{i+1})-Q_i\Phi\}/(i+1)$ have square-summable second moments, so martingale-series convergence and Kronecker's lemma also give $\mathcal T_\Phi=\lim_{N\to\infty}Q_N\Phi=\mathcal T\Phi$ $\mathsf P_{n,h}^*$-almost surely. Under $P^\infty$, the ordinary scalar strong law on the convergence-determining family $\mathcal G$ gives $\mathcal T=P$ almost surely, and the bounded Hilbert strong law gives $\mathcal T_\Phi=P\Phi$ almost surely. All continuation arguments hold separately from each specified history $h$, with probability-one sets for $\Theta_\infty=\mathcal T\Phi$ that may depend on $h$ and the fixed feature $\Phi$.
\end{proof}

In the general theory, continuation values on working-law null histories are part of the specified strategy and cannot be recovered from the working path law alone. For a fixed kernel the update is the balanced measure-valued urn recursion of \citet[Section~1.3]{MaillerMarckert2017} and \citet[Theorem~1]{FortiniPetroneSariev2021}. When $K_n=K$ depends on neither $n$ nor the history, applying $Q_nK=Q_n$ at $n=0$ gives $Q_0K=Q_0$, and applying it at $n=1$ after history $x_1\in E$, where $Q_1=\{aQ_0+K(x_1,\cdot)\}/(a+1)$, forces $K(x_1,\cdot)K=K(x_1,\cdot)$ for every $x_1\in E$; conversely, $Q_0K=Q_0$ and $K(x,\cdot)K=K(x,\cdot)$ ($x\in E$) give $Q_n=\{aQ_0+\sum_{i=1}^n K(X_i,\cdot)\}/(a+n)$ and $Q_nK=Q_n$ on every finite history.

\subsection{Dirichlet domination on every history}\label{sec:predictive-occupation-dirichlet-domination-on-every-history}

We now prove \mainref{thm:predictive-occupation-exact-covariance-loss-and-future-occupation}
by constructing a single probability space on each starting history that
couples the infinite continuation path with one same-start Dirichlet draw.
The Dirichlet law $\operatorname{DP}(sq)$ ($s>0$, $q\in\mathcal P(E)$) is a
measurable probability kernel in its base measure: its finite-partition laws
are Dirichlet distributions, and their measurable dependence extends to the
evaluation $\sigma$-field on the standard Borel space $\mathcal P(E)$.

Suppose first that the same kernel $K$ is used from step $n$ onward. Write $q=Q_n$. Invariance at this step and after each possible next observation gives $qK=q$ and $K^2=K$ pointwise. Conversely these two conditions propagate invariance. For the equivalence of conditional identical distribution and exchangeability under the working law in this balanced fixed-kernel case see \citet[Corollary~2.4 and Proposition~4.15]{ChorbadzhiyskaSarievSavov2026}. We require invariance at every prescribed start, including histories of probability zero under $\mathsf R$. If $X\sim q$ and $Y\mid X\sim K(X,\cdot)$, then $E\{Kg(Y)\mid X\}=Kg(X)$ for bounded Borel $g$. The variables $Kg(X)$ and $Kg(Y)$ have the same second moment, so $Kg(Y)=Kg(X)$ almost surely. A countable determining class now gives $K(Y,\cdot)=K(X,\cdot)$ almost surely, as in the proof of their Theorem~2.1 (Supplementary Material, Section~C.1). Hence the conditional law of $Y$ given $K(Y,\cdot)$ is $K(Y,\cdot)$.

We can therefore start a kernel-based Dirichlet sequence at $q$ on this particular history. By \citet[Theorem~9]{BertiDreassiLeisenPratelliRigo2023kernel}, the directing measure has the representation $M=\sum_j V_j K(Z_j,\cdot)$ with stick-breaking weights of concentration $a+n$ and i.i.d.\ locations $Z_j\sim q$ independent of the weights. Their Theorem~13 gives the corresponding posterior representation almost surely. Draw $Y_j$ independently given the locations, with laws $K(Z_j,\cdot)$, independently of the weights. Then $\widetilde M=\sum_j V_j\delta_{Y_j}$ has law $\operatorname{DP}\{(a+n)q\}$ by invariance and the identity-kernel case of the same representation. Generate the continuation independently of the $Y_j$ given the weights and locations, with common conditional law $M$ and conditional independence across draws. Thus the conditional mean of $\widetilde M\Phi$ given the weights, locations and entire continuation is $M\Phi$. This is also its conditional mean given the continuation alone, since $M\Phi$ is the limiting empirical average. Conditioning up to $N$ gives $Q_N\Phi$. Conditional independence thus gives $E\|\widetilde M\Phi-M\Phi\|^2=\mathfrak d_n E\sum_j V_j^2=\mathfrak d_n/(a+n+1)$, where the last equality follows by summing the geometric series for the second moments of the stick-breaking weights. With changing kernels the continuation need not be exchangeable. We construct the coupling one step at a time.

\paragraph{One-step coupling}
At continuation step $N\ge n$ following a finite history $H_N=(x_1,\ldots,x_N)$,
write $s=a+N$, $q=Q_N(H_N)$, and $K_N(x,\cdot)=K_N(H_N,x,\cdot)$. We take
independent random elements $X\sim q$, $W\sim\operatorname{Beta}(s,1)$, and
$M\sim\operatorname{DP}(sq)$. Conditional on $X$, we draw
$R\sim\operatorname{DP}\{K_N(X,\cdot)\}$ independently of $(W,M)$, draw
$Y\mid R\sim R$, and set
\begin{equation}\label{eq:predictive-occupation-dirichlet-one-step-measures}
M^-=WM+(1-W)\delta_Y,\qquad
M^+=WM+(1-W)R.
\end{equation}
On any finite Borel partition of $E$, we can represent independent
Dirichlet vectors by normalizing independent gamma variables of total shapes $s$
and $1$ \citep[Section~2]{Ferguson1973}, and summing those gamma variables before normalizing yields the
aggregated Dirichlet distribution, including on cells of zero base mass.
The first two assertions below are the mixing identities of
\citet[Lemmas~3.1--3.2]{Sethuraman1994}.
The choice of $Y$ given $R$ ties the two mixtures together in the third.
\begin{enumerate}
\item Given $X$, finite-partition gamma aggregation gives
$M^+\mid X\sim\operatorname{DP}\{sq+K_N(X,\cdot)\}
=\operatorname{DP}\{(s+1)Q_{N+1}(H_N,X)\}$.
\item Since $E\{R(A)\mid X\}=K_N(X,A)$ and $qK_N=q$, the marginal law of $Y$ is
$q$, and $Y$ is independent of $(W,M)$. By Dirichlet conjugacy \citep[Proposition~4 and Theorem~1]{Ferguson1973}, if $\widetilde M\sim\operatorname{DP}(sq)$ and $\widetilde Y\mid\widetilde M\sim\widetilde M$, then $\widetilde Y\sim q$ and $\widetilde M\mid\widetilde Y=y\sim\operatorname{DP}(sq+\delta_y)$, which has the same law as $WM+(1-W)\delta_y$, so averaging over $Y\sim q$ gives $M^-\sim\operatorname{DP}(sq)$.
\item Conditional on $(X,W,M,R)$, the draw $Y$ has distribution $R$, so for
every Borel set $A\subseteq E$,
\begin{equation}\label{eq:predictive-occupation-dirichlet-one-step-martingale}
E\{M^-(A)\mid X,W,M,R\}=WM(A)+(1-W)R(A)=M^+(A),
\end{equation}
and taking conditional expectations given $(X,M^+)$ yields
$E\{M^-(A)\mid X,M^+\}=M^+(A)$.
\end{enumerate}

\paragraph{Chaining across horizons and measurable dependence on the starting history}
For each $N\ge n$, the joint law of $(M^-,X,M^+)$ in
\eqref{eq:predictive-occupation-dirichlet-one-step-measures} defines a
measurable probability kernel $h\mapsto\rho_{N,h}$ from $E^N$ to the standard
Borel product space $\mathcal P(E)\times E\times\mathcal P(E)$, with first
marginal $\nu_{N,h}=\operatorname{DP}\{(a+N)Q_N(h)\}$. By parameterized
disintegration of kernels on standard Borel spaces
\citep[Theorem~9.27]{Kallenberg2021}, there exists a probability kernel
$\mu_N(h,m^-;dx,dm^+)$, jointly measurable in $(h,m^-)\in E^N\times\mathcal P(E)$,
such that
\[
\rho_{N,h}(dm^-,dx,dm^+)
=\nu_{N,h}(dm^-)\,\mu_N(h,m^-;dx,dm^+)
\quad\text{for every }h\in E^N,
\]
where any exceptional set is $\nu_{N,h}$-null separately for each $h$ and is
assigned a fixed probability law without affecting the disintegration.

Fix any starting history $h=x_{1:n}\in E^n$. Draw
$M_n\sim\operatorname{DP}\{(a+n)Q_n(h)\}$ at step $n$ and, inductively for each
$N\ge n$, given $(H_N,M_n,\ldots,M_N)$ with $H_N=(h,X_{n+1:N})$, draw
$(X_{N+1},M_{N+1})$ from $\mu_N(H_N,M_N;\cdot)$. By induction on $N\ge n$, the
joint law of $(X_{n+1:N},M_n,\ldots,M_N)$ satisfies:
(I1) $X_{n+1:N}$ has its continuation distribution under $\mathsf P_{n,h}^*$;
(I2) $M_N\mid\mathcal F_N\sim\operatorname{DP}\{(a+N)Q_N\}$; and
(I3) $E\{M_n(A)\mid\mathcal F_N,M_N\}=M_N(A)$ for every Borel set $A\subseteq E$.
Indeed, all three properties hold at $N=n$. Given (I1)--(I3) at step $N$,
property (I2) implies that conditional on $\mathcal F_N$, the triple
$(M_N,X_{N+1},M_{N+1})$ has law $\rho_{N,H_N}$; property~1 of the one-step
coupling then gives $X_{N+1}\mid\mathcal F_N\sim Q_N$ and
$M_{N+1}\mid\mathcal F_{N+1}\sim\operatorname{DP}\{(a+N+1)Q_{N+1}\}$, establishing
(I1) and (I2) at $N+1$. Because $(X_{N+1},M_{N+1})$ is drawn from a kernel
depending only on $(H_N,M_N)$, it is conditionally independent of $M_n$ given
$(\mathcal F_N,M_N)$. The induction hypothesis (I3), the tower property, and
\eqref{eq:predictive-occupation-dirichlet-one-step-martingale} therefore give
\begin{align*}
E\{M_n(A)\mid\mathcal F_{N+1},M_{N+1}\}
&=E\bigl[E\{M_n(A)\mid\mathcal F_N,M_N,X_{N+1},M_{N+1}\}\bigm|\mathcal F_{N+1},M_{N+1}\bigr]\\
&=E\{M_N(A)\mid\mathcal F_N,X_{N+1},M_{N+1}\}
=M_{N+1}(A),
\end{align*}
establishing (I3) at $N+1$.

Again by the Ionescu--Tulcea theorem, iterating the measurable kernels $\mu_N$ yields
a measurable coupling kernel on every starting history $h\in E^n$ carrying the
infinite continuation sequence $(X_i)_{i>n}$ under $\mathsf P_{n,h}^*$ together
with $\widetilde Q_{\infty,n}:=M_n\sim\operatorname{DP}\{(a+n)Q_n(h)\}$. Taking
conditional expectations given $\mathcal F_N$ in (I3) and using
$E\{M_N(A)\mid\mathcal F_N\}=Q_N(A)$ from (I2) gives, on every starting history,
\begin{equation}\label{eq:predictive-occupation-dirichlet-path-coupling}
E\{\widetilde Q_{\infty,n}(A)\mid\mathcal F_N\}=Q_N(A)
\qquad\text{for every }N\ge n\text{ and Borel }A\subseteq E.
\end{equation}
For any Borel feature map $\Phi:E\to\mathcal H$ with $Q_n\|\Phi\|<\infty$ at the fixed starting history, the set $\mathcal I_\Phi=\{m\in\mathcal P(E):m\|\Phi\|<\infty\}$ is measurable in the evaluation $\sigma$-field, and $E(\widetilde Q_{\infty,n}\|\Phi\|)=Q_n\|\Phi\|<\infty$ implies $\widetilde Q_{\infty,n}\in\mathcal I_\Phi$ almost surely. We set $\widetilde Q_{\infty,n}\Phi=0$ on the null complement $\mathcal I_\Phi^c$. On $\mathcal I_\Phi$, for each vector $u$ in a countable dense subset of the separable space $\mathcal H$, the scalar integral $m\mapsto m\langle u,\Phi\rangle=\langle u,m\Phi\rangle$ is Borel measurable, so $m\mapsto m\Phi$ is Pettis and hence strongly Borel measurable in $\mathcal H$. By Jensen's inequality, we have $E\|\widetilde Q_{\infty,n}\Phi\|\le E(\widetilde Q_{\infty,n}\|\Phi\|)=Q_n\|\Phi\|<\infty$, which shows that $\widetilde Q_{\infty,n}\Phi$ is Bochner integrable. Approximating bounded Borel maps from indicators by linearity and a monotone-class argument, and then truncating $\Phi 1_{\{\|\Phi\|\le M\}}$ as $M\to\infty$, extends \eqref{eq:predictive-occupation-dirichlet-path-coupling} to $E(\widetilde Q_{\infty,n}\Phi\mid\mathcal F_N)=Q_N\Phi$ for every $N\ge n$. Because $\widetilde Q_{\infty,n}\Phi$ is Bochner integrable, $(Q_N\Phi)_{N\ge n}$ is a uniformly integrable $\mathcal H$-valued martingale and converges almost surely and in $L^1(\mathcal H)$ to $E(\widetilde Q_{\infty,n}\Phi\mid\mathcal F_\infty)$ as $N\to\infty$, where $\mathcal F_\infty=\sigma(\bigcup_{N\ge n}\mathcal F_N)$.
Since $Q_N\Phi\to\Theta_\infty$ almost surely under continuation, we obtain the
exact terminal representation
\begin{equation}\label{eq:predictive-occupation-terminal-conditional-expectation}
\Theta_\infty=E(\widetilde Q_{\infty,n}\Phi\mid\mathcal F_\infty)
\qquad\text{almost surely,}
\end{equation}
where the probability-one set may depend on the fixed integrable feature $\Phi$.

\paragraph{Square-integrable covariance identity, reverse-martingale decomposition, and exact coupling cost}
Fix a starting history with $q=Q_n$ and $q\|\Phi\|^2<\infty$ (which holds on every history when $\sup_x\|\Phi(x)\|\le B<\infty$). Invariance and monotone convergence give $\mathsf E_n^*Q_i\|\Phi\|^2=q\|\Phi\|^2$ for every $i\ge n$. Consequently, $m_i=Q_i\Phi$ is an $L^2$-bounded Hilbert martingale with conditional $L^2$ limit $\Theta_\infty$, and $Q_i(\Phi\otimes\Phi)$ is an integrable trace-class-valued martingale. Under continuation, $m_{i+1}-m_i=\gamma_{i+1}\{K_i\Phi(X_{i+1})-m_i\}$ has conditional covariance $\gamma_{i+1}^2(C_i-\mathcal D_i)$ where $C_i=C_\Phi(Q_i)$, so expanding $C_{i+1}=Q_{i+1}(\Phi\otimes\Phi)-m_{i+1}\otimes m_{i+1}$ establishes \mainref{eq:predictive-occupation-covariance-recursion}, $\mathsf E_i^*C_{i+1}=(1-\gamma_{i+1}^2)C_i+\gamma_{i+1}^2\mathcal D_i$. Since $0\preceq\mathcal D_i\preceq C_i$, this recursion implies $\mathsf E_i^*C_{i+1}\preceq C_i$, so iterating expectations from time $n$ yields $0\preceq\mathsf E_n^*\mathcal D_i\preceq\mathsf E_n^*C_i\preceq C_n$ for every $i\ge n$. Setting $s_i=a+i$ and
\begin{equation}\label{eq:predictive-occupation-telescoping-covariance-potential}
L_i=(m_i-m_n)\otimes(m_i-m_n)+\frac{C_i}{s_i+1}\qquad(i\ge n),
\end{equation}
combining $\mathsf E_i^*\{(m_{i+1}-m_n)\otimes(m_{i+1}-m_n)\}=(m_i-m_n)\otimes(m_i-m_n)+(C_i-\mathcal D_i)/(s_i+1)^2$ with \mainref{eq:predictive-occupation-covariance-recursion} divided by $s_i+2$ cancels the $C_i$ terms and gives
\[
\mathsf E_i^*L_{i+1}-L_i=-\frac{\mathcal D_i}{(s_i+1)(s_i+2)}.
\]
Summing over $n\le i<N$ yields $\mathsf E_n^*L_N=C_n/(a+n+1)-\sum_{i=n}^{N-1}\mathsf E_n^*\mathcal D_i/\{(a+i+1)(a+i+2)\}$. Because $\operatorname{tr}\mathsf E_n^*C_N\le\operatorname{tr}C_n<\infty$, the second term of $\mathsf E_n^*L_N$ has trace norm at most $\operatorname{tr}C_n/(a+N+1)\to0$, while $m_N\to\Theta_\infty$ in $L^2(\mathsf P_n^*;\mathcal H)$ implies $(m_N-m_n)\otimes(m_N-m_n)\to(\Theta_\infty-m_n)\otimes(\Theta_\infty-m_n)$ in $L^1$ trace norm by Cauchy--Schwarz. Sending $N\to\infty$ yields \mainref{eq:predictive-occupation-exact-covariance-loss} and $\mathsf E_n^*\|Z_n\|^2=\sigma_n^2-\Omega_n$ whenever $Q_n\|\Phi\|^2<\infty$. Moreover, because each summand $\mathsf E_n^*\mathcal D_i/\{(s_i+1)(s_i+2)\}$ is positive and trace-class with trace at most $\operatorname{tr}C_n/\{(s_i+1)(s_i+2)\}$, telescoping from any horizon $N\ge n$ bounds the unscaled operator remainder in trace norm by
\[
\left\|\sum_{i=N}^\infty\frac{\mathsf E_n^*\mathcal D_i}{(a+i+1)(a+i+2)}\right\|_1
=\sum_{i=N}^\infty\frac{\mathsf E_n^*\mathfrak d_i}{(a+i+1)(a+i+2)}
\le\frac{\operatorname{tr}C_\Phi(Q_n)}{a+N+1}.
\]
This remainder bound is translation-invariant in $\Phi$, vanishes when $\Phi$ is $Q_n$-almost constant, and holds with equality when continuation freezes via $K_i(x,\cdot)=Q_i$ for all $i\ge n$.

The weights $\{(a+i+1)(a+i+2)\}^{-1}$ also follow directly from the reverse martingale $(M_i\Phi)_{i\ge n}$. Put $\mathcal G_i=\sigma(\mathcal F_\infty,M_i,M_{i+1},\ldots)$ for $i\ge n$, so $(\mathcal G_i)_{i\ge n}$ decreases. Because the forward construction draws $(X_{j+1},M_{j+1})$ for $j\ge i+1$ conditionally from $(H_j,M_j)$ alone, cylinder events of $(X_{j+1},M_{j+1})_{j\ge i+1}$ are conditionally independent of $M_i$ given $(\mathcal F_{i+1},M_{i+1})$, and a monotone-class extension gives $E(M_i\Phi\mid\mathcal G_{i+1})=E(M_i\Phi\mid\mathcal F_{i+1},M_{i+1})=M_{i+1}\Phi$ almost surely, while $E\|M_i\Phi-m_i\|^2=(a+i+1)^{-1}\mathsf E_n^*\operatorname{tr}C_i\to0$ gives $M_i\Phi\to\Theta_\infty$ in $L^2$. In \eqref{eq:predictive-occupation-dirichlet-one-step-measures}, $M_i-M_{i+1}$ has the conditional law given $\mathcal F_i$ of $(1-W)(\delta_Y-R)$ with $W\sim\operatorname{Beta}(s_i,1)$, $X\sim Q_i$, $R\mid X\sim\operatorname{DP}\{K_i(X,\cdot)\}$, and $Y\mid(X,R)\sim R$; since $E\{(1-W)^2\}=2/\{(s_i+1)(s_i+2)\}$ and a mass-one Dirichlet draw satisfies $E\{C_\Phi(R)\mid X\}=\frac12 C_\Phi\{K_i(X,\cdot)\}$, we have $E\{(M_i\Phi-M_{i+1}\Phi)\otimes(M_i\Phi-M_{i+1}\Phi)\mid\mathcal F_i\}=\mathcal D_i/\{(s_i+1)(s_i+2)\}$. The reverse-martingale differences have zero cross-covariances. Taking expectations from the fixed starting history and summing thus gives
\[
\operatorname{Cov}(M_n\Phi-\Theta_\infty)
=\sum_{i=n}^\infty\frac{\mathsf E_n^*\mathcal D_i}{(s_i+1)(s_i+2)}.
\]

Under the path coupling above, let $U=\Theta_\infty$ and $V=\widetilde Q_{\infty,n}\Phi$, so that $U=E(V\mid\mathcal F_\infty)$ almost surely by \eqref{eq:predictive-occupation-terminal-conditional-expectation}. Then for every convex Lipschitz function $\psi:\mathcal H\to\mathbb R$, conditional Jensen's inequality gives $E\psi(U)\le E\psi(V)$, and applying this inequality to $u\mapsto\psi\{n^{1/2}(u-Q_n\Phi)\}$ yields $\mathsf E_n^*\psi(Z_n)\le\mathsf E_n^*\psi(\widetilde Z_n)$ below \mainref{thm:predictive-occupation-exact-covariance-loss-and-future-occupation}. Because
$E(V\mid\mathcal F_\infty)=U$ and $E U=E V=m(Q_n)$, Hilbert orthogonality gives
\begin{equation}\label{eq:predictive-occupation-dirichlet-orthogonality-cost}
E\|V-U\|^2
=E\|V-m(Q_n)\|^2-E\|U-m(Q_n)\|^2
=\frac{\Omega_n}{n},\qquad n\ge1,
\end{equation}
where the second equality uses the Dirichlet variance formula
\citep[Theorems~3--4]{Ferguson1973} summed over an orthonormal basis,
$E\|V-m(Q_n)\|^2=\operatorname{tr}C(Q_n)/(a+n+1)$ and
$\mathsf E_n^*\|Z_n\|^2=\sigma_n^2-\Omega_n$. Multiplying \eqref{eq:predictive-occupation-dirichlet-orthogonality-cost} by $n$ yields the left-hand inequality in \mainref{eq:predictive-occupation-dirichlet-wasserstein-upper-bound} at every fixed history with $Q_n\|\Phi\|^2<\infty$. Equivalently, $\Omega_n=n\,E\operatorname{tr}\operatorname{Cov}(\widetilde Q_{\infty,n}\Phi\mid\mathcal F_\infty)$, so $\Omega_n$ equals $n$ times the expected conditional trace variance of $\widetilde Q_{\infty,n}\Phi$ given $\mathcal F_\infty$. In particular, if the continuation freezes at $Q_n$ via $K_i(x,\cdot)=Q_i$ for all $i\ge n$, then $U=m(Q_n)$ almost surely and $\Omega_n=n\operatorname{tr}C(Q_n)/(a+n+1)$, which equals the squared quadratic Wasserstein distance from the point mass at $0$ and shows that the unit coefficient on $\Omega_n$ in \mainref{eq:predictive-occupation-dirichlet-wasserstein-upper-bound} cannot be improved.

Conversely, write $\mathcal W_n=\mathsf W_{2,\mathcal H}\{\mathcal L_n^*(Z_n),\mathcal L_n^*(\widetilde Z_n)\}$, $\varsigma_n=(\mathsf E_n^*\|Z_n\|^2)^{1/2}$, and $\sigma_n=(\mathsf E_n^*\|\widetilde Z_n\|^2)^{1/2}$. The covariance identity gives $\varsigma_n\le\sigma_n$ and $\Omega_n=\sigma_n^2-\varsigma_n^2$, so the left-hand inequality $\mathcal W_n^2\le\Omega_n$ implies $0\le\mathcal W_n\le\sigma_n$. Under any coupling of $\mathcal L_n^*(Z_n)$ and $\mathcal L_n^*(\widetilde Z_n)$, the reverse $L^2$ triangle inequality yields $\sigma_n-\varsigma_n\le\mathcal W_n$, hence $0\le\sigma_n-\mathcal W_n\le\varsigma_n$. Squaring nonnegative sides retains the quadratic term and gives
\[
\Omega_n=\sigma_n^2-\varsigma_n^2\le\sigma_n^2-(\sigma_n-\mathcal W_n)^2=2\sigma_n\mathcal W_n-\mathcal W_n^2,
\]
proving the right-hand inequality in \mainref{eq:predictive-occupation-dirichlet-wasserstein-upper-bound}. When $\sigma_n=0$ (including $n=0$ or $Q_n$-almost constant $\Phi$), $\mathcal W_n=\Omega_n=0$ and both scaled laws are point masses at zero. For bounded features $\sup_x\|\Phi(x)\|\le B<\infty$, $\sigma_n\le B$ on every history, giving $\Omega_n\le 2B\mathcal W_n-\mathcal W_n^2\le 2B\mathcal W_n$ for $B>0$ (while $B=0$ or $n=0$ falls under $\sigma_n=0$). Along sequences of histories, a bounded $\sigma_n$, or a $\sigma_n$ bounded in external probability, gives the converse implication $\mathcal W_n\to0\Rightarrow\Omega_n\to0$; separate finite second moments at each fixed history do not supply a uniform tail bound as $n$ varies.

For every fixed $a>0$ and $n\ge1$, the normalized region implied by \mainref{eq:predictive-occupation-dirichlet-wasserstein-upper-bound} for $\sigma_n>0$, namely
\[
\mathcal R:=\bigl\{(w,z)\in[0,1]^2:w^2\le z\le 2w-w^2\bigr\},\qquad
w:=\frac{\mathcal W_n}{\sigma_n},\quad z:=\frac{\Omega_n}{\sigma_n^2},
\]
is exact across invariant harmonic rules and bounded features. The degenerate slices $z=0$ ($w=0$) and $z=1$ ($w=1$) are attained for any nondegenerate $Q_n$ by identity continuation $K_i=I$ and complete freeze $K_i(x,\cdot)=Q_i$ ($i\ge n$), respectively. Fix $z\in(0,1)$ and take $E=\{-1,1\}^2$ with coordinate signs $(X,Y)$. For each $\rho\in[0,(1-z)^{1/2}]\subset[0,1)$, set $q_\rho(x,y)=(1+\rho xy)/4$ on $E$, so $q_\rho$ has uniform marginals on $\{-1,1\}$ and conditional rows $q_\rho(x\mid y)=(1+\rho xy)/2$ with $E_{q_\rho}(X\mid Y)=\rho Y$. Start at $Q_0=q_\rho$, apply complete refresh $K_i(\cdot)=Q_i$ for $0\le i<n$ (giving $Q_n=q_\rho$ on every history), and for $i\ge n$ use the fixed kernel $K_\rho\{(x,y),(dx',dy')\}=q_\rho(dx'\mid y)\delta_y(dy')$. Each continuation update replaces only a convex fraction of the $Y$-marginal by $\delta_{Y_{i+1}}$ while keeping both conditional rows $Q_i(\cdot\mid y)=q_\rho(\cdot\mid y)$ unchanged for every observation, so $Q_iK_\rho=Q_i$ holds on every history. Under $\mathsf P_n^*$, the $Y$-marginals follow a symmetric two-color P\'olya urn of initial mass $s_n=a+n$, giving $Q_\infty Y=T:=2\xi-1$ with a common variable $\xi\sim\operatorname{Beta}(s_n/2,s_n/2)$ ($E(T^2)=(s_n+1)^{-1}$) and $Q_\infty X=\rho T$. For $\widetilde Q_{\infty,n}\sim\operatorname{DP}(s_nq_\rho)$, write $T_X=\widetilde Q_{\infty,n}X$ and $T_Y=\widetilde Q_{\infty,n}Y$; by Dirichlet aggregation, both marginals $T_X$ and $T_Y$ have the same law as $T$ (no independence between $T_X$ and $T_Y$ is needed). Setting $\alpha(\rho)=\{z/(1-\rho^2)\}^{1/2}\in[z^{1/2},1]$, $\beta(\rho)=\{1-\alpha(\rho)^2\}^{1/2}$, and $\Phi_\rho(x,y)=(\alpha(\rho)x,\beta(\rho)y)\in\mathbb R^2$ gives $Q_n\Phi_\rho=0$, $\operatorname{tr}C_{\Phi_\rho}(q_\rho)=1$, $\sigma_n^2=n/(a+n+1)>0$, $Z_n(\rho)=n^{1/2}(\alpha(\rho)\rho T,\beta(\rho)T)$, $\widetilde Z_n(\rho)=n^{1/2}(\alpha(\rho)T_X,\beta(\rho)T_Y)$, and $\Omega_n/\sigma_n^2=\alpha(\rho)^2(1-\rho^2)=z$ identically across $\rho$.

At the endpoint $\rho=0$, $Z_n(0)=n^{1/2}(0,\beta(0)T)$, so every coupling pays at least $n\alpha(0)^2E(T_X^2)=z\sigma_n^2$ in the first coordinate, while coupling $T=T_Y$ eliminates the second-coordinate cost and attains $w(0)=z^{1/2}$. At the opposite endpoint $\rho=(1-z)^{1/2}$, $\beta(\rho)=0$ and $\alpha(\rho)=1$, so pairing $T=T_X$ gives $\mathcal W_n\le(1-\rho)\sigma_n$ and hence $w\{(1-z)^{1/2}\}=1-(1-z)^{1/2}$ by \mainref{eq:predictive-occupation-dirichlet-wasserstein-upper-bound}. Along this scalar upper boundary $z=1-\rho^2$, $\Omega_n/(\sigma_n\mathcal W_n)=1+\rho\to2$ as $\rho\uparrow1$, and letting $n\to\infty$ sends $\sigma_n\uparrow1=\sup_{(x,y)\in E}\|\Phi_\rho(x,y)\|$, showing that the uniform $2B$ coefficient is likewise sharp.

For continuity on the compact interval $[0,(1-z)^{1/2}]$, realizing $Z_n(\rho)=n^{1/2}(\alpha(\rho)\rho T,\beta(\rho)T)$ with the same Beta variable $\xi$ across all $\rho$ yields continuity of $\rho\mapsto\mathcal L_n^*\{Z_n(\rho)\}$ in $\mathsf W_2$ directly from $L^2$ convergence. For $\widetilde Z_n(\rho)$, all four Dirichlet parameters $s_nq_\rho(x,y)$ lie in $[c_-,s_n]$ with $c_-=s_n\{1-(1-z)^{1/2}\}/4>0$, so the simplex densities are dominated by a constant multiple of the integrable $\operatorname{Dirichlet}(c_-,c_-,c_-,c_-)$ density. Dominated convergence gives total-variation continuity of $\mathcal L(\widetilde Q_{\infty,n})$ in $\rho$; because $(\mu,\rho)\mapsto n^{1/2}(\alpha(\rho)\mu X,\beta(\rho)\mu Y)$ is continuous and uniformly bounded on $\mathcal P(E)\times[0,(1-z)^{1/2}]$, $\rho\mapsto\mathcal L_n^*\{\widetilde Z_n(\rho)\}$ is also $\mathsf W_2$-continuous. By the triangle inequality, $\rho\mapsto w(\rho)$ is continuous on $[0,(1-z)^{1/2}]$, so the intermediate value theorem fills $[1-(1-z)^{1/2},z^{1/2}]$ and realizes every $(w,z)\in\mathcal R$ as both the rule and feature vary.

\paragraph{Equality criterion on the lower transport boundary}
Fix a starting history $x_{1:n}\in E^n$ ($n\ge1$), subtract $Q_n\Phi$ so that $Q_n\Phi=0$, and work in unscaled coordinates with $V_i=M_i\Phi$, $V=V_n$, $U=\Theta_\infty$, $A=\operatorname{Cov}_n^*(U)$, and $D=\operatorname{Cov}_n^*(V-U)=\operatorname{Cov}_n^*(V)-A$, so $\operatorname{tr}D=\Omega_n/n$. Assuming only $Q_n\|\Phi\|^2<\infty$, $AD=0$ is equivalent to $U=PV$ almost surely for a deterministic orthogonal projection $P$ on $\mathcal H$ (take $P$ onto $\overline{\operatorname{ran}(A)}$, which gives $(I-P)A(I-P)=0$ and $PDP=0$, hence $(I-P)U=0$ and $P(V-U)=0$ almost surely; conversely $U=PV$ places $\operatorname{ran}(A)\subseteq\operatorname{ran}(P)$ and $\operatorname{ran}(D)\subseteq\operatorname{ran}(P)^\perp$, giving $AD=0$). Whenever $U=PV$ almost surely, every coupling $(\tilde V,\tilde U)$ of $(\mathcal L V,\mathcal L U)$ satisfies $(I-P)\tilde U=0$ almost surely, so $E\|\tilde V-\tilde U\|^2\ge E\|(I-P)\tilde V\|^2=\operatorname{tr}D$ is matched by $(V,U)$, proving that $AD=0$ suffices for $\mathcal W_n^2=\Omega_n$ (including when $A=0$, $D=0$, or $\operatorname{Cov}_n^*(V)=0$).

Conversely, assume only $Q_n\|\Phi\|^2<\infty$ (the same fitted second-moment hypothesis as sufficiency) and $\mathcal W_n^2=\Omega_n$. Then $(V,U)$ is an optimal coupling with $E\|V\|^2<\infty$ and $E\|U\|^2<\infty$, so $\operatorname{supp}\mathcal L_n^*(V,U)$ is monotone ($\langle v-v',u-u'\rangle\ge0$ for every pair in the support; otherwise swapping $U$-marginals of equal positive mass across small disjoint open neighborhoods via independent cross-pairings strictly reduces $E\|V-U\|^2$). Across two independent copies, $\langle V^{(1)}-V^{(2)},U^{(1)}-U^{(2)}\rangle\ge0$ is integrable by Cauchy--Schwarz; conditioning on $\mathcal G_i^{(1)}\otimes\mathcal G_i^{(2)}$ using $E(V\mid\mathcal G_i)=V_i$ and $\mathcal G_i$-measurability of $U$ shows that for each $i\ge n$ the strong support $\Gamma_i:=\operatorname{supp}\mathcal L_n^*(V_i,U)$ is strongly closed and monotone in $\mathcal H\times\mathcal H$ (requiring no bounded range or weak compactness).

Fix a reachable step $i\ge n$. By invariance, $\mathsf E_n^*Q_i\|\Phi\|^2=Q_n\|\Phi\|^2<\infty$, so for $\mathsf P_n^*$-almost every history $H_i$, $q:=Q_i$ satisfies $q\|\Phi\|^2<\infty$; put $s=a+i$ and $S:=\operatorname{supp}(\Phi_*q)$, noting that minorization $Q_i\ge\{(a+n)/(a+i)\}Q_n$ and $\mathsf E_n^*(\Phi_*Q_i)(\operatorname{supp}(\Phi_*Q_n)^c)=0$ give $S=\operatorname{supp}(\Phi_*Q_n)$ $\mathsf P_n^*$-almost surely. Reconstruct the one-step coupling conditionally given $H_i$ via \eqref{eq:predictive-occupation-dirichlet-one-step-measures} with $c=M\Phi$, $y=\Phi(Y)$, and $v=M^-\Phi=Wc+(1-W)y$, and draw two fresh copies $u,u'$ conditionally independently from the regular conditional law of $U$ given $(H_i,V_i=v)$, using only $(H_i,v)$ and independent randomization. Then $(v,u),(v,u')\in\Gamma_i$ almost surely, and since $U=E(V_i\mid\mathcal F_\infty)$ while $V_i=M^-\Phi$ lies in the closed affine span of $S$ almost surely (from $q\|\Phi\|<\infty$), both $u,u'$ lie in that closed affine span and $u-u'$ belongs to the closed linear span of $S-S$ almost surely.

Fixing $(c,y)$, monotonicity along the affine line $v(w)=y+w(c-y)$ ($w\in(0,1)$) makes the possible values of $\langle c-y,\cdot\rangle$ on sections of $\Gamma_i$ nondecreasing in $w$, so sections with more than one value correspond to pairwise disjoint nonempty open intervals and occur at most countably often. Because $W\sim\operatorname{Beta}(s,1)$ has a continuous law independent of $(c,y)$ given $H_i$, Fubini applied to the measurable event $\{\langle c-y,u-u'\rangle\ne0\}$ gives $\langle c-y,u-u'\rangle=0$ almost surely, hence $\langle v-y,u-u'\rangle=0$ almost surely.

By Dirichlet conjugacy \citep[Proposition~4 and Theorem~1]{Ferguson1973}, $Y\mid(H_i,M^-)\sim M^-$; because $(u,u')$ uses only $(H_i,M^-\Phi)$ and independent randomization, conditioning solely on $(H_i,M^-,u,u')$ (without conditioning on $W$ or $M$) preserves $Y\mid(H_i,M^-,u,u')\sim M^-$. Disintegrating $\langle v-\Phi(Y),u-u'\rangle=0$ over $(H_i,M^-,u,u')$ places full $(\Phi_*M^-)$-mass on the strongly closed set $\{y\in\mathcal H:\langle v-y,u-u'\rangle=0\}$, which therefore contains $\operatorname{supp}(\Phi_*M^-)=S$ (almost surely by the two-cell Beta law \citep[proof of Proposition~1]{Ferguson1973} on a countable open basis $\mathcal O$ of $\mathcal H$). Hence $\langle y_1-y_0,u-u'\rangle=0$ for all $y_0,y_1\in S$, forcing $u=u'$ almost surely. Thus $U$ is almost surely a Borel function of $(H_i,V_i)$ (e.g., $E(U\mid H_i,V_i)$) and hence of $(H_i,M^-)$.

Next, in \eqref{eq:predictive-occupation-dirichlet-one-step-measures}, independence of $(W,M)$ from $(X,Y)$ given $H_i$ yields $M^-\perp X\mid(H_i,Y)$. For any Borel $B\subseteq E$ with $q(B)>0$, put $k_B(y):=\Pr(X\in B\mid H_i,Y=y)$, so $qk_B=q(B)>0$ (as $Y\sim q$ given $H_i$) and $q(\{k_B>1/m\})>0$ for some integer $m\ge1$; the two-cell Beta law \citep[proof of Proposition~1]{Ferguson1973} then gives $\Pr(X\in B\mid H_i,M^-)=M^-k_B\ge m^{-1}M^-(\{k_B>1/m\})>0$ almost surely. Because $U$ is almost surely a function of $(H_i,M^-)$, every event $E_U$ with $\Pr(U\in E_U\mid H_i)>0$ satisfies rectangular positivity $\Pr(U\in E_U,\,X\in B\mid H_i)=E[1_{\{U\in E_U\}}M^-k_B\mid H_i]>0$ (without assuming mutual absolute continuity). Let $S_U:=\operatorname{supp}\mathcal L_n^*(U)$ denote the fixed restart support. By induction on $i\ge n$, assume $\operatorname{supp}\mathcal L(U\mid H_i)=S_U$ $\mathsf P_n^*$-almost surely (immediate at $i=n$). For each $O\in\mathcal O$ meeting $S_U$, rectangular positivity forces $q(\{x:\Pr(U\in O\mid H_i,X=x)=0\})=0$; for each $O\in\mathcal O$ disjoint from $S_U$, $\Pr(U\in O\mid H_i)=0$ gives $\Pr(U\in O\mid H_i,X=x)=0$ for $q$-almost every $x$. Intersecting over the countable basis $\mathcal O$ yields $\operatorname{supp}\mathcal L(U\mid H_{i+1})=S_U$ $\mathsf P_n^*$-almost surely, and induction over $i\ge n$ gives $\operatorname{supp}\mathcal L(U\mid H_i,X)=S_U$ simultaneously at $\mathsf P_n^*$-almost every reachable row $(H_i,X)$ (making no assertion on unreachable rows).

For each step $i\ge n$, reconstruct the chain by drawing $H_i$ under $\mathsf P_n^*$, forming $(X,W,M,R,Y,M^-,M^+)$ conditionally via \eqref{eq:predictive-occupation-dirichlet-one-step-measures}, and generating the suffix $(X_{j+1},M_{j+1})_{j\ge i+1}$ from $(H_{i+1},M^+)$ via the Markov kernels $\mu_j$, conditionally independently of $(W,M,R,Y)$ given $(H_{i+1},M^+)$, so $Y\mid(H_i,X,W,M,R,U)\sim R$. Conditioning on $\mathsf P_n^*$-almost every reachable row $(H_i,X=x)$, we have $q\|\Phi\|^2<\infty$, $K_i(H_i,x,\cdot)\|\Phi\|^2<\infty$, $\operatorname{supp}\mathcal L(U\mid H_i,X=x)=S_U$, and $\operatorname{supp}(\Phi_*R)=S_x:=\operatorname{supp}\{\Phi_*K_i(H_i,x,\cdot)\}$ almost surely (again by the two-cell Beta law on $\mathcal O$). Because $\Gamma_i$ is strongly closed and $(WM\Phi+(1-W)\Phi(Y),U)\in\Gamma_i$ almost surely, disintegrating over $(W,M,R,U)$ given $(H_i,X=x)$ yields a single probability-one event on which $(wc+(1-w)y,u)\in\Gamma_i$ simultaneously for every $y\in S_x$ (with $w=W$, $c=M\Phi$, $u=U$).

Fix any $y_0,y_1\in S_x$ and put $d=y_1-y_0$ and $b=wc+(1-w)y_0$. Comparing opposite endpoints for any two realizing triples $(w,c,u)$ and $(w',c',u')$ on this full-measure event yields
\[
\min(1-w,\,1-w')\,\bigl|\langle d,u-u'\rangle\bigr|
\le\langle b-b',\,u-u'\rangle.
\]
Taking $(w',c')=(w,c)$ with $w\in(0,1)$ shows $\langle d,u\rangle=\langle d,u'\rangle$, so disintegration gives a Borel function $F(w,c)$ such that $\langle d,U\rangle=F(W,M\Phi)$ almost surely given $(H_i,X=x)$. Under this conditioning $(W,M\Phi)$ has law $\operatorname{Beta}(s,1)\otimes\nu$, where $\nu:=\mathcal L(M\Phi\mid H_i)$. Call $(w,c)$ good if the regular conditional law of $U$ given $(W,M\Phi)=(w,c)$ in this row assigns probability one to the set of $u$ with $\langle d,u\rangle=F(w,c)$ and $(b+(1-w)(y-y_0),u)\in\Gamma_i$ for both $y\in\{y_0,y_1\}$. These pairs form a Borel set of full product measure.

Along any affine segment $t\mapsto(w(t),c(t))$ ($t\in[t_0,t_m]$) with $b(t)=b_*+te$, $1-w(t)\ge\eta>0$, good endpoints $t_0<t_m$, and dense good parameters in $[t_0,t_m]$, pick good partitions $t_0<t_1<\cdots<t_m$ of mesh $\delta\downarrow0$ with realizing $u_j$ at $t_j$ (holding the finite endpoint values $u_0,u_m$ fixed): monotonicity makes $\langle e,u_j\rangle$ nondecreasing, so summing the comparison bound gives $\eta|F(w(t_m),c(t_m))-F(w(t_0),c(t_0))|\le\delta\langle e,u_m-u_0\rangle\to0$, forcing $F$ to agree at both endpoints. By Fubini on $(0,1)$, applying this segment argument in $w$ removes $w$ and gives $F(W,M\Phi)=f(M\Phi)$ almost surely for a Borel $f$.

Choose one good $w\in(0,1)$ for which $(w,c)$ is good and $F(w,c)=f(c)$ for $\nu$-almost every $c$. By the stick-breaking representation of $\operatorname{DP}(sq)$ \citep[(2.1), (3.1)--(3.2), and Theorem~3.4]{Sethuraman1994}, a draw $C\sim\nu$ satisfies $C=(1-r)C'+rZ$ with independent $C'\sim\nu$, $Z\sim\Phi_*q$, and $r\sim\operatorname{Beta}(1,s)$, and the full stick series $C=\sum_{j=1}^\infty p_jZ_j$ converges absolutely in $\mathcal H$ almost surely because $q\|\Phi\|<\infty$. Along $r\mapsto c(r)=(1-r)C'+rZ$, $b(r)=wc(r)+(1-w)y_0$ is affine with $1-w>0$ fixed; by Fubini, for almost every $(C',Z)$ the pair $(w,c(r))$ is good with $F(w,c(r))=f(c(r))$ for Lebesgue-almost every $r\in(0,1)$ and at $r=0$ (since $c(0)=C'\sim\nu$). The affine-segment argument between $0$ and each good $r\in(0,1)$ yields $f(C)=f(C')$ almost surely. Iterating in the i.i.d.\ stick sequence $((r_j,Z_j))_{j\ge1}$ deletes every finite initial block, so $f(C)$ agrees almost surely with a function of the residual stick mean from indices $j>k$ for every $k\ge1$; Kolmogorov's zero--one law therefore forces $f(C)=\kappa$ almost surely for a deterministic constant $\kappa\in\mathbb R$.

Thus $\langle d,U\rangle=\kappa$ almost surely given $(H_i,X=x)$, so the strongly closed hyperplane $\{u\in\mathcal H:\langle d,u\rangle=\kappa\}$ contains $\operatorname{supp}\mathcal L(U\mid H_i,X=x)=S_U$. Hence $\langle d,U\rangle=\kappa$ unconditionally $\mathsf P_n^*$-almost surely, and centering $EU=0$ gives $\kappa=0$ and $Ad=0$. Because the reachable row $(H_i,x)$ and its simultaneous support event were fixed before choosing $y_0,y_1\in S_x$, this holds for all $y_0,y_1\in S_x$ (equivalently on a countable dense subset of $S_x$ and by continuity of $A$). Writing $\nu_x=\Phi_*K_i(H_i,x,\cdot)$ and $\operatorname{Cov}_{Y\sim K_i(H_i,x,\cdot)}\{\Phi(Y)\}=\frac12\iint_{S_x\times S_x}(y_1-y_0)\otimes(y_1-y_0)\,\nu_x(dy_0)\nu_x(dy_1)$ yields $A\mathcal D_i=0$ $\mathsf P_n^*$-almost surely; for every $h\in\mathcal H$, the nonnegative series $\langle Ah,DAh\rangle=\sum_{i=n}^\infty\langle Ah,\mathsf E_n^*\mathcal D_iAh\rangle/\{(a+i+1)(a+i+2)\}$ therefore vanishes, giving $DAh=0$ and (taking adjoints) $AD=0$. This establishes necessity under $Q_n\|\Phi\|^2<\infty$ alone at each fixed restart $n\ge1$.

Necessity uses the chained Dirichlet coupling. A generic martingale projection need not suffice. For $V\sim\operatorname{Unif}[-1,1]$ and threshold $c=0$, the conditional expectation $U=E(V\mid 1_{\{V>0\}})=\frac12\operatorname{sgn}(V)$ has $A=\operatorname{Var}(U)=1/4>0$ and $D=\operatorname{Var}(V-U)=1/12>0$, yet $U$ is nondecreasing in $V$, so $(V,U)$ is comonotone and achieves $\mathsf W_2^2(\mathcal L V,\mathcal L U)=E(V-U)^2$ with $AD>0$. In particular, for any scalar feature ($\mathcal H=\mathbb R$) with $Q_nf^2<\infty$, $\mathcal W_n^2=\Omega_n$ holds if and only if either $\Omega_n(f)=0$ (zero loss) or $\operatorname{Var}_n^*(\Theta_\infty)=0$ (frozen terminal feature), so attaining interior lower-edge points $0<w^2=z<1$ in $\mathcal R$ requires $\dim\mathcal H\ge2$.

\subsection{A bounded-increment Hilbert martingale limit}\label{sec:predictive-occupation-a-bounded-increment-hilbert-martingale-limit}

We record the classical martingale limit used below. Consider finite rows of real martingale differences $(\xi_{nj})_j$. Suppose that $\max_j|\xi_{nj}|\le b_n\to0$, that their predictable variance sum $A_n$ is bounded above by a deterministic constant $M$, and that $A_n\to\sigma^2$ in probability. Then
\begin{equation}\label{eq:predictive-occupation-scalar-martingale-clt}
\sum_j\xi_{nj}\Rightarrow N(0,\sigma^2).
\end{equation}

For $\sigma^2>0$, this is the martingale-array central limit theorem of
\citet[Theorem~35.12]{Billingsley1995}: the bound $b_n\to0$
makes its Lindeberg sum zero eventually for each positive threshold, and
$A_n\to\sigma^2$ is its predictable-variance condition. The theorem permits
the probability space to vary with $n$, and we extend each finite row by zeros.
If $\sigma^2=0$, boundedness of $A_n$
gives $E A_n\to0$, so martingale orthogonality proves convergence in $L^2$.
Cram\'er--Wold gives the finite-dimensional assertion.

For random elements $V_n$ of a separable Hilbert space $\mathcal H$, convergence in law of every finite-dimensional projection to the corresponding projection of a centered Gaussian element extends to weak convergence in $\mathcal H$ if, for increasing finite-rank orthogonal projections $P_m$ with dense union,
\begin{equation}\label{eq:predictive-occupation-hilbert-tightness-criterion}
\lim_{m\to\infty}\limsup_{n\to\infty}
E\left\|(I-P_m)V_n\right\|^2=0.
\end{equation}

Indeed, Markov's inequality and a diagonal choice of projections give sets with uniformly small projection tails; intersecting these with a norm bound gives relatively compact subsets of the Hilbert space. Finite-dimensional convergence and tightness identify the Gaussian limit.

\paragraph{Continuation estimates}
For the invariant recursion \eqref{eq:predictive-occupation-invariant-recursion} and every bounded measurable $g$, martingale orthogonality and Doob's inequality give
\begin{equation}\label{eq:predictive-occupation-continuation-doob-coordinate-bound}
\mathsf E_n^*\sup_{k\ge n}|Q_kg-Q_ng|^2
\le4\|g\|_\infty^2\sum_{k\ge n}\gamma_{k+1}^2
\le\frac{4\|g\|_\infty^2}{a+n}.
\end{equation}

\subsection{The conditional Gaussian limit and future occupation}\label{sec:predictive-occupation-the-conditional-gaussian-limit-and-future-occupation}

We now prove \mainref{lem:predictive-occupation-conditional-gaussian-limit}. Let $\mathsf S$ be an external law on observed histories, and assume, for a fixed probability measure $P$ on $E$,
\begin{equation}\label{eq:predictive-occupation-trace-covariance-consistency}
\|C(Q_n)-C(P)\|_1\longrightarrow0
\quad\text{in }\mathsf S\text{-probability}.
\end{equation}

This follows from total-variation consistency of $Q_n$ when $\Phi$ is bounded Borel. It also follows from weak consistency $Q_n\Rightarrow P$ under any compatible Polish metric on $E$ when $\Phi$ is bounded and $P$-almost everywhere continuous: along any deterministic weakly convergent sequence $q_n\Rightarrow P$, Skorokhod's representation theorem \citep[Theorem~5.31]{Kallenberg2021} places $Y_n\sim q_n$ and $Y\sim P$ on a common probability space with $Y_n\to Y$ almost surely, so $\Phi(Y_n)\to\Phi(Y)$ in $\mathcal H$ and $\Phi(Y_n)\otimes\Phi(Y_n)\to\Phi(Y)\otimes\Phi(Y)$ in trace norm almost surely, and dominated convergence ($\|\Phi\|\le B$, $\|\Phi\otimes\Phi\|_1\le B^2$) yields $\|C(q_n)-C(P)\|_1\to0$.

Let $G_P$ be the centered Hilbert Gaussian with covariance $C(P)$, and write $Z_n=n^{1/2}\{\Theta_\infty-m(Q_n)\}$. Under \eqref{eq:predictive-occupation-trace-covariance-consistency}, the following conditions are equivalent, with all convergences in $\mathsf S$-probability:
\begin{equation}\label{eq:predictive-occupation-conditional-limit-equivalences}
\begin{split}
&d_{\mathrm{BL},\mathcal H}\!\left\{
\mathcal L_n^*(Z_n),\mathcal L(G_P)\right\}\to0;\\
&\mathsf W_{2,\mathcal H}\!\left\{
\mathcal L_n^*(Z_n),\mathcal L(G_P)\right\}\to0;\\
&\Omega_n\to0;\\
&\frac1n\mathsf E_n^*\sum_{i=n}^{\lfloor\kappa n\rfloor}
1\{\mathfrak d_i>t\}\to0
\quad\text{for every fixed }\kappa>1,\ t>0.
\end{split}
\end{equation}

Here $\mathsf W_{2,\mathcal H}$ is quadratic Wasserstein distance between laws on $\mathcal H$. Testing integer $\kappa\ge2$ and positive rational $t$ suffices in the last condition. These are conditional terminal-law assertions; the sampling law of the center requires a separate argument.

For a fixed regular conditional kernel $K$, \citet[Theorem~1 and Example~1]{BertiPratelliRigo2021} obtain a conditional Gaussian limit in probability for bounded scalar features under the working law. Our weights have $1-q_i=(a+i+1)^{-1}$ in their notation, so their condition~(10) holds with both constants one. Their variance is $\operatorname{Var}_{Q_\infty}(Kf)$, leaving only the variation among partition means in their Example~2.

At these weights the almost sure conditional limit follows for each fixed bounded Borel $f:E\to\mathbb R$ from \citet{BertiCrimaldiPratelliRigo2011}. Work under the exchangeable law $\mathsf R$ and write $M=Q_\infty$. For any fixed bounded Borel $g$, $Q_kg=E_{\mathsf R}(Mg\mid\mathcal F_k)\to Mg$ almost surely. Since $Q_kK=Q_k$, the increments $d_k=Q_kf-Q_{k-1}f=\{Kf(X_k)-Q_{k-1}f\}/(a+k)$ satisfy $|kd_k|\le2\|f\|_\infty$ and
\[
E_{\mathsf R}(k^2d_k^2\mid\mathcal F_{k-1})
=\{k/(a+k)\}^2\operatorname{Var}_{Q_{k-1}}(Kf)
\to V=\operatorname{Var}_M(Kf)\quad\text{almost surely}.
\]
Their Lemma~2 applied to $k^2d_k^2$ gives $n\sum_{k\ge n}d_k^2\to V$ almost surely. Their Proposition~1 now applies to the bounded predictors $Q_kf$ of $f(X_{k+1})$. The conditional law of $n^{1/2}(Mf-Q_nf)$ given $\mathcal F_n$ converges weakly to $N(0,V)$ almost surely, including when $V=0$.

For the empirical error, the summand in their Theorem~1(b) is the square of
\[
f(X_k)-Q_{k-1}f-kd_k=f(X_k)-Kf(X_k)+a d_k.
\]
Given $M$, the observations are independent with law $M$. Since $d_k=O(k^{-1})$, the average of these squares tends almost surely to $M\{(f-Kf)^2\}=\operatorname{Var}_M(f)-V$. Indeed, $M$ mixes rows of $K$ on each of which $Kf$ is almost surely constant (\Cref{sec:predictive-occupation-dirichlet-domination-on-every-history}), so $M(fKf)=M\{(Kf)^2\}$ and $M(Kf)=Mf$. The bound on $kd_k$ gives condition~(a), and the martingale property gives their~(3). Thus $n^{1/2}(\mathbb P_n-Q_n)f$ converges stably under $\mathsf R$ to $N\{0,\operatorname{Var}_M(f)-V\}$. For $f=1_A$ both limits are stated in \citet[Supplementary Material, Theorem~B.1]{ChorbadzhiyskaSarievSavov2026}. These scalar weak limits alone do not address sampling under $P^\infty$ or continuation from arbitrary prescribed histories.

A reduction in variance also occurs with adaptive kernels. Consider Newton's recursion in \citet[Section~3 and Theorems~5 and~7]{FortiniPetrone2020}. For a mixing law $H$ and sampling distributions $F_\theta$, draw $\theta\sim H$ and then two observations independently from $F_\theta$. Symmetry makes $HF=\int F_\theta\,H(d\theta)$ invariant for the conditional law $K_H$ of the second given the first. Under their assumptions with harmonic gains and limiting mixing law $G$, the conditional limit has variance $\operatorname{Var}_{GF}(K_G f)$ for a bounded feature $f$. Indeed, approximate $\theta\mapsto F_\theta f$ uniformly by simple functions in their finite-dimensional result. By orthogonality the error in the scaled martingale tail has second moment bounded by the squared approximation error times $n\sum_{i\ge n}(a+i+1)^{-2}$.

On a single working path, \citet[Theorem~2.2 and Corollary~2.4]{Crimaldi2009} obtains a scalar conditional Gaussian limit by controlling the realized tail sum of squared martingale differences. For exchangeable sequences and continuity sets, \citet[Theorem~3.1]{FortiniPetrone2023} use an integrable envelope on scaled predictive increments and a positive limiting sum of scaled squared increments; their Section~4 notes that this result also holds for c.i.d.\ sequences. On a finite grid, \citet[arXiv:2402.10126v2, Proposition~2.6]{FortiniPetrone2025} assume convergence of the scaled conditional covariance of each new predictive increment to a positive definite matrix for c.i.d.\ data. Recurrent full freezes make this covariance zero along a subsequence even when the normalized tail sum has a positive limit. The martingale array method of \citet[Theorem~A.1]{Crimaldi2009} suggests another approach to restarted continuations. One can condition each row on the whole observed sequence and simulate it using only its prefix. The realized variation and the Hilbert-space tails then need separate control. Here the observed histories can follow a different law. We ask when the limiting covariance is the full sampling covariance, including in directions of zero variance.

Sufficiency rests on the Dirichlet comparison of \Cref{sec:predictive-occupation-dirichlet-domination-on-every-history}: once $\Omega_n\to0$, the continuation law is close in quadratic Wasserstein distance to the same-start Dirichlet law, whose Gaussian limit we record first.

For the ordinary Dirichlet posterior and a fixed bounded scalar feature, \citet[Theorem~1]{RayVanDerVaart2021} give convergence of conditional Laplace transforms uniformly over individual projections in a suitable class. A singleton is Glivenko--Cantelli and a constant envelope satisfies their moment conditions for a finite base measure. Here the bases may vary with $n$ without arising from an empirical measure. Even so, the scalar limit follows from the fixed-base bridge theorem of \citet[Theorem~4.2]{James2008}. Indeed, for $D_s\sim\operatorname{DP}\{s\,\mathrm{Unif}[0,1]\}$ the process $Z_s(t)=s^{1/2}\{D_s([0,t])-t\}$ converges to a Brownian bridge on the class of initial intervals. For noninteger $s$, adding to the gamma measure of integer mass parameter $\lfloor s\rfloor$ an independent one of mass parameter $r=s-\lfloor s\rfloor$ before normalization gives it a weight of second moment $r(r+1)/\{s(s+1)\}$, negligible even after scaling the weight by $s^{1/2}$.

For $|f|\le b$, write $F$ for the distribution function of $f$ under $q$. Pushing $D_s$ forward by the generalized quantile of $F$ and integrating over levels give, for $M\sim\operatorname{DP}(sq)$,
\[
s^{1/2}(Mf-qf)\ \stackrel{d}{=}\ -\int_{-b}^b Z_s\{F(y)\}\,dy .
\]
This identity allows atoms. Right-endpoint Riemann sums are $2b$-Lipschitz in the uniform norm independently of $F$ and converge to the integral for each of the two time-changed paths, which are right continuous with left limits. Thus the bounded Lipschitz approximation by the corresponding Brownian bridge integral holds uniformly as $F$ varies with $s$. Integration of the bridge covariance gives the law $N\{0,\operatorname{Var}_q(f)\}$ for this integral.

More directly, \citet[Theorem~4.1(ii)]{Torrisi2023} gives all fixed finite-dimensional projections, including singular limits. Push the base forward to the chosen coordinates and take $h_j=s^{1/2}\langle u_j,\Phi-m(q)\rangle$ for directions $u_j$ and $\|\Phi\|\le B$. Then the covariance in (4.3) is $\langle u_i,C(q)u_j\rangle$, and the term in (4.4) is at most $8B^3\|u_j\|^3s^{-1/2}$. We give the short gamma argument below to show where trace-norm control enters the passage to quadratic Wasserstein distance in $\mathcal H$.

\begin{lemma}\label{lem:predictive-occupation-dirichlet-gaussian-limit}
Let $\Phi:E\to\mathcal H$ be Borel with $\sup_x\|\Phi(x)\|\le B$. Let $q_n$ be probability measures on $E$, let $s_n\to\infty$, and let $M_n\sim\operatorname{DP}(s_nq_n)$. Put $V_n=s_n^{1/2}\{M_n\Phi-m(q_n)\}$. If $\|C(q_n)-C\|_1\to0$ for a trace-class operator $C$, then
\[
\mathsf W_{2,\mathcal H}\{\mathcal L(V_n),N_{\mathcal H}(0,C)\}\longrightarrow0.
\]
\end{lemma}

\begin{proof}
Suppress the index in $s=s_n$ and $q=q_n$. For every bounded Borel $g:E\to\mathbb R$, $E(M_ng)=qg$ and $\operatorname{Var}(M_ng)=\operatorname{Var}_q(g)/(s+1)$: for simple $g$ these are the moment formulas on a finite partition, and uniform approximation gives the bounded case \citep[Theorems~3--4]{Ferguson1973}. Summing over the coordinates of an orthonormal basis, for every orthogonal projection $\Pi$ on $\mathcal H$,
\begin{equation}\label{eq:predictive-occupation-dirichlet-projected-second-moment}
E\|\Pi V_n\|^2=\frac{s}{s+1}\operatorname{tr}\{\Pi C(q)\Pi\}.
\end{equation}

Fix $u\in\mathcal H$ and put $g=\langle u,\Phi-m(q)\rangle$, so that $qg=0$, $\|g\|_\infty\le2B\|u\|$, and $qg^2=\langle u,C(q)u\rangle$. Choose a simple Borel function $h=\sum_kc_k1_{A_k}$ on a finite Borel partition $(A_k)$ with $qh=0$ and $\|g-h\|_\infty\le2/s$; centering a uniform simple approximation of $g$ achieves this. The vector $(M_n(A_k))_k$ has the Dirichlet distribution with parameters $sq(A_k)$, so it can be realized as $(G_k/G)_k$ with independent $G_k\sim\operatorname{Gamma}(sq(A_k),1)$, where $G_k=0$ for cells of zero mass, and $G=\sum_kG_k\sim\operatorname{Gamma}(s,1)$. Hence
\[
s^{1/2}M_nh=\frac{T_n}{G/s},\qquad
T_n=s^{-1/2}\sum_kc_kG_k,\qquad
E e^{itT_n}=\exp\Bigl\{-s\,q\log\bigl(1-iths^{-1/2}\bigr)\Bigr\}.
\]
Since $|{-\log(1-w)}-w-w^2/2|\le|w|^3$ for complex $|w|\le1/2$ and $qh=0$, for each fixed real $t$,
\[
-s\,q\log\bigl(1-iths^{-1/2}\bigr)
=-\frac{t^2}{2}\,qh^2+O\bigl(|t|^3\|h\|_\infty^3s^{-1/2}\bigr).
\]
Moreover, $|qh^2-qg^2|\le\|g-h\|_\infty(\|g\|_\infty+\|h\|_\infty)\to0$ and $qg^2\to\langle u,Cu\rangle$, while $G/s\to1$ in probability. Slutsky's theorem gives $s^{1/2}M_nh\Rightarrow N(0,\langle u,Cu\rangle)$, and $E|s^{1/2}M_n(g-h)|^2\le\|g-h\|_\infty^2\to0$ by the variance formula. Therefore $\langle u,V_n\rangle=s^{1/2}M_ng\Rightarrow N(0,\langle u,Cu\rangle)$ for every $u\in\mathcal H$, which is convergence of all finite-dimensional projections.

Let $P_m$ project onto the first $m$ vectors of an orthonormal basis. By \eqref{eq:predictive-occupation-dirichlet-projected-second-moment} and trace-norm convergence, $\limsup_nE\|(I-P_m)V_n\|^2\le\operatorname{tr}\{(I-P_m)C(I-P_m)\}$, which tends to zero as $m\to\infty$. The criterion \eqref{eq:predictive-occupation-hilbert-tightness-criterion} gives $V_n\Rightarrow N_{\mathcal H}(0,C)$. Finally, $E\|V_n\|^2=\{s/(s+1)\}\operatorname{tr}C(q)\to\operatorname{tr}C$, the second moment of the limit. Weak convergence together with convergence of second moments is equivalent to quadratic Wasserstein convergence on a separable Hilbert space.
\end{proof}

\paragraph{Sufficiency}
Suppose \eqref{eq:predictive-occupation-trace-covariance-consistency} and $\Omega_n\to0$. By the subsequence principle, consider any deterministic sequence of starting histories along which both convergences hold. Under the path coupling of \Cref{sec:predictive-occupation-dirichlet-domination-on-every-history}, $\widetilde Z_n=n^{1/2}\{\widetilde Q_{\infty,n}\Phi-m(Q_n)\}$ with $\widetilde Q_{\infty,n}\sim\operatorname{DP}\{(a+n)Q_n\}$. \Cref{lem:predictive-occupation-dirichlet-gaussian-limit}, applied with $s_n=a+n$ and $q_n=Q_n$, and $n/(a+n)\to1$ give $\mathsf W_{2,\mathcal H}\{\mathcal L_n^*(\widetilde Z_n),\mathcal L(G_P)\}\to0$. The exact coupling cost \eqref{eq:predictive-occupation-dirichlet-orthogonality-cost} bounds $\mathsf W_{2,\mathcal H}^2\{\mathcal L_n^*(Z_n),\mathcal L_n^*(\widetilde Z_n)\}$ by $\Omega_n$, so the triangle inequality yields
\[
\mathsf W_{2,\mathcal H}\!\left\{\mathcal L_n^*(Z_n),\mathcal L(G_P)\right\}
\le\Omega_n^{1/2}
+\mathsf W_{2,\mathcal H}\!\left\{\mathcal L_n^*(\widetilde Z_n),\mathcal L(G_P)\right\}
\longrightarrow0.
\]
Quadratic Wasserstein convergence implies bounded-Lipschitz convergence, and the subsequence argument proves both in external probability.

\paragraph{Necessity and second moments}
Suppose the conditional laws of $Z_n$ converge weakly to $G_P$, and
consider a deterministic sequence of starting histories along which this
convergence and \eqref{eq:predictive-occupation-trace-covariance-consistency}
hold. Portmanteau applied to the nonnegative continuous squared norm gives
the lower bound in
\[
\operatorname{tr}C(P)
\le\liminf_n\mathsf E_n^*\|Z_n\|^2
\le\limsup_n\mathsf E_n^*\|Z_n\|^2
\le\lim_n\frac n{a+n+1}\operatorname{tr}C(Q_n)
=\operatorname{tr}C(P).
\]
The upper bound follows from
$\mathsf E_n^*\|Z_n\|^2=\sigma_n^2-\Omega_n$ (\mainref{eq:predictive-occupation-exact-covariance-loss}) and
$\Omega_n\ge0$. Hence the second moments converge and $\Omega_n\to0$.
Weak convergence together with convergence of second moments is equivalent
to quadratic Wasserstein convergence on a separable Hilbert space. The
subsequence principle gives both conclusions in external probability.
Together with sufficiency, this proves the first three equivalences in
\eqref{eq:predictive-occupation-conditional-limit-equivalences}.

\paragraph{A uniform fourth-moment bound}
For the other continuation limits used below, we also retain a direct
uniform-integrability bound. Write the scaled terminal fluctuation as a sum of
Hilbert martingale differences,
\begin{equation}\label{eq:predictive-occupation-scaled-terminal-martingale}
Z_n=n^{1/2}\{\Theta_\infty-m(Q_n)\}
=\sum_{i=n}^{\infty}\xi_{ni},\qquad
\xi_{ni}=n^{1/2}\gamma_{i+1}
\{K_i\Phi(X_{i+1})-m(Q_i)\},
\end{equation}
so that $\|\xi_{ni}\|\le b_{ni}:=2Bn^{1/2}\gamma_{i+1}$ and
$A=\sum_{i\ge n}b_{ni}^2\le4B^2$. First, for any partial sum $S$ of a
separable-Hilbert martingale and next martingale difference $\xi$ with
deterministic norm bound $\|\xi\|\le b$, the nonnegative upper bound
$0\le\|S+\xi\|^2\le\|S\|^2+b^2+2\langle S,\xi\rangle$ squares to
$\|S+\xi\|^4\le\|S\|^4+2b^2\|S\|^2+b^4+4(\|S\|^2+b^2)\langle S,\xi\rangle+4\langle S,\xi\rangle^2$.
Applying $4\langle S,\xi\rangle^2\le 4b^2\|S\|^2$ and conditional centering gives
\begin{equation}\label{eq:predictive-occupation-fourth-moment-increment}
E\|S+\xi\|^4
\le E\|S\|^4+6b^2E\|S\|^2+b^4.
\end{equation}
Starting from $S_0=0$ with deterministic increment bounds $\|\xi_k\|\le b_k$,
martingale orthogonality $E\|S_{k-1}\|^2\le\sum_{j<k}b_j^2$ and summation yield
$E\|S_m\|^4\le 6\sum_{k=1}^m b_k^2\sum_{j<k}b_j^2+\sum_{k=1}^m b_k^4
=3(\sum_{k=1}^m b_k^2)^2-2\sum_{k=1}^m b_k^4$, exact on independent symmetric
scalar signs of magnitudes $b_k$. For \eqref{eq:predictive-occupation-scaled-terminal-martingale},
Fatou's lemma immediately gives $\mathsf E_n^*\|Z_n\|^4\le 3A^2\le 48B^4$ from
the harmonic increment bounds alone, without using the Dirichlet coupling. This
elementary increment estimate remains available for other bounded-increment
Hilbert martingales used below.

The same-start Dirichlet coupling of
\mainref{thm:predictive-occupation-exact-covariance-loss-and-future-occupation}
sharpens this fourth-moment bound and retains the squared covariance loss. Fix
any starting history, write $s=a+n>0$, $q=Q_n$, $m=q\Phi$, $X=\Phi-m$,
$D=(s+1)(s+2)(s+3)$, and $T=n^{1/2}(M\Phi-m)=n^{1/2}MX$ for the coupled draw
$M\sim\operatorname{DP}(sq)$. For any sub-$\sigma$-field
$\mathcal G\subseteq\mathcal F_\infty$, set $U=E(T\mid\mathcal G)$ and
$R_{\mathcal G}=E(\|T-U\|^2\mid\mathcal G)$. Orthogonality gives
$E(\|T\|^2\mid\mathcal G)=\|U\|^2+R_{\mathcal G}$, so squaring and taking
expectations yield the exact slack identity
\[
E\|T\|^4-E\|U\|^4-(ER_{\mathcal G})^2
=E\operatorname{Var}(\|T\|^2\mid\mathcal G)
+\operatorname{Var}(R_{\mathcal G})+2E(\|U\|^2R_{\mathcal G})\ge0,
\]
and hence $E\|U\|^4+(ER_{\mathcal G})^2\le E\|T\|^4$. At
$\mathcal G=\mathcal F_\infty$, \mainref{thm:predictive-occupation-exact-covariance-loss-and-future-occupation}
gives $(U,ER_{\mathcal G})=(Z_n,\Omega_n)$, while at any finite horizon
$\mathcal G=\mathcal F_N$ ($N\ge n$) nested conditional orthogonality gives
$U=n^{1/2}(Q_N\Phi-m)$ and
$ER_{\mathcal F_N}=\Omega_n+\mathsf E_n^*\|Z_n-n^{1/2}(Q_N\Phi-m)\|^2$, so the
same upper bound controls finite-horizon forecasts with the remaining forecast
variation inside the squared residual.

To evaluate $E\|T\|^4$, note that all terms vanish when $n=0$ or $B=0$. Assume
$n\ge1$ and $B>0$, put $Y=MX$, let $X',\widetilde X$ be independent draws from
$\mathcal L_q(X)$, and write $v=q\|X\|^2$, $C=C_\Phi(q)$,
$c=\operatorname{tr}(C^2)=E\langle X',\widetilde X\rangle^2$, $w=q\|X\|^4$,
and $m_4=E\|Y\|^4$ (finite since $\|Y\|\le 2B$). By the Dirichlet mixing
identity in item~2 of
\Cref{sec:predictive-occupation-dirichlet-domination-on-every-history}, $M$ has
the same law as $WM'+(1-W)\delta_{\xi'}$ with mutually independent
$W\sim\operatorname{Beta}(s,1)$, $M'\sim\operatorname{DP}(sq)$, and
$\xi'\sim q$, so $Y$ has the same law as $WY'+(1-W)X'$ with mutually
independent $W\sim\operatorname{Beta}(s,1)$, $Y'\stackrel{d}{=}Y$, and
$X'\sim\mathcal L_q(X)$. Expanding $\|WY'+(1-W)X'\|^4$, independence and centering remove the odd terms, while $\operatorname{Cov}(Y')=C/(s+1)$ \citep[Theorems~3--4]{Ferguson1973} gives $E\|Y'\|^2=v/(s+1)$ and $E\langle Y',X'\rangle^2=E\langle\widetilde X,X'\rangle^2/(s+1)=c/(s+1)$, yielding $m_4=E(W^4)m_4+E\{(1-W)^4\}w+E\{W^2(1-W)^2\}(2v^2+4c)/(s+1)$. Substituting $E(W^4)=s/(s+4)$, $E\{(1-W)^4\}=24/\{D(s+4)\}$, and $E\{W^2(1-W)^2\}=2s/\{(s+2)(s+3)(s+4)\}$ gives
\[
m_4=\frac{s}{s+4}m_4+\frac{24w}{D(s+4)}+\frac{4s(v^2+2c)}{D(s+4)},
\]
and solving for $m_4$ yields the exact Hilbert Dirichlet fourth moment
$E\|T\|^4=n^2m_4=n^2\{s(v^2+2c)+6w\}/D$. In the scalar case ($\mathcal H=\mathbb R$, where $c=v^2$), this reduces to $DE(Y^4)=3sv^2+6w$, the centered fourth-moment case of the Hjort--Ongaro recursion as stated and proved in \citet[Proposition~3.2, (19)]{LetacPiccioni2018}; averaging that scalar identity over standard Gaussian directions in finite-dimensional projections (with $v$ and $c$ for that finite-rank compression, where $E_g\langle g,Y\rangle^4=3\|Y\|^4$ and $E_g\langle Cg,g\rangle^2=v^2+2c$) and passing to increasing finite-rank projections also recovers the Hilbert formula above. Keeping the direct refresh derivation, we now combine this classical Dirichlet moment with the squared-loss projection bound and a sharp bounded-feature optimization. Setting $u=B^2-\|m\|^2\in[0,B^2]$,
Cauchy--Schwarz gives $c\le v^2\le u^2$, while
$0\le\|X\|^2=\|\Phi\|^2-\|m\|^2-2\langle X,m\rangle\le u-2\langle X,m\rangle$
squares and averages under $q$ to
$w\le u^2+4\langle Cm,m\rangle\le u^2+4u(B^2-u)$. Thus
$s(v^2+2c)+6w\le 3(s-6)u^2+24B^2u$. On $[0,B^2]$, this quadratic achieves its
maximum at the interior point $u_*=4B^2/(6-s)$ for $0<s<2$, with value
$48B^4/(6-s)$, and at the endpoint $u_*=B^2$ for $s\ge2$, with value
$(3s+6)B^4$. Defining $F(s)=48/(6-s)$ for $0<s<2$ and $F(s)=3s+6$ for $s\ge2$
(which coincide at $s=2$), we obtain $n^2F(s)/D=3n^2/\{(s+1)(s+3)\}<3$ when
$s\ge2$, while for $0<s<2$ (which with $n\ge1$ occurs only at $n=1$, $0<a<1$)
we have $F(s)<12$ and $D-4s^2=s^3+2s^2+11s+6>0$, so $n^2F(s)/D<3$ there as
well. Combining this with the projection inequality yields, for every $n\ge0$
and every starting history,
\begin{equation}\label{eq:predictive-occupation-uniform-fourth-moment}
\mathsf E_n^*\|Z_n\|^4+\Omega_n^2
\le\frac{n^2B^4F(a+n)}{(a+n+1)(a+n+2)(a+n+3)}
\le 3B^4.
\end{equation}

For any fixed $a>0$, $n\ge1$, and $B>0$, the first upper bound in
\eqref{eq:predictive-occupation-uniform-fourth-moment} is sharp for the fourth
moment alone when the model and starting history may vary: fix a unit vector
$e\in\mathcal H$, take $E=\{-1,1\}$, $\Phi(x)=Bxe$, and base law $q$ with
$q(\{1\})=\frac12\{1+(1-u_*/B^2)^{1/2}\}$ (making every step in the quadratic
bound exact), start at $Q_0=q$, apply full refresh $K_i(x,\cdot)=Q_i$ for
$0\le i<n$ (keeping $Q_n=q$ on every history), and switch to identity updates
$K_i=I$ for $i\ge n$, so $\Omega_n=0$ and $Z_n=T$ almost surely. Letting
$n\to\infty$ at any fixed $a>0$ with balanced signs ($u_*=B^2$) shows that the
uniform Hilbert constant $3$ is optimal; we do not claim sharpness at
prescribed positive loss $\Omega_n>0$ or at a fixed finite horizon $N$. For the
convergence arguments below, only finiteness and uniformity over starting
histories matter. In particular, for every $R>0$,
\[
\sup_{n,\,\text{starting histories}}
\mathsf E_n^*\!\left[\|Z_n\|^2 1\{\|Z_n\|>R\}\right]
\le\frac{3B^4}{R^2}\longrightarrow0
\quad\text{as }R\to\infty.
\]
Thus any weakly convergent sequence of these conditional terminal laws
also has convergent second moments and converges in quadratic Wasserstein
distance, including when its limit is not the efficient Gaussian.

\paragraph{Occupation equivalence}
For fixed $\kappa>1,t>0$,
\begin{equation}\label{eq:predictive-occupation-occupation-lower-bound}
\Omega_n\ge
\frac{nt}{(a+\lfloor\kappa n\rfloor+1)(a+\lfloor\kappa n\rfloor+2)}
\mathsf E_n^*\sum_{i=n}^{\lfloor\kappa n\rfloor}1\{\mathfrak d_i>t\}.
\end{equation}

Hence $\Omega_n\to0$ implies the last line of \eqref{eq:predictive-occupation-conditional-limit-equivalences}. Conversely, threshold at $t$, use $\mathfrak d_i\le B^2$, and let $t\downarrow0$. That occupation condition implies
$n^{-1}\mathsf E_n^*\sum_{i=n}^{\lfloor\kappa n\rfloor}\mathfrak d_i\to0$
for each fixed $\kappa$. The corresponding part of $\Omega_n$ tends to zero; the remaining tail is at most
\[
B^2n\sum_{i>\lfloor\kappa n\rfloor}
\frac1{(a+i+1)(a+i+2)}
=\frac{B^2n}{a+\lfloor\kappa n\rfloor+2}
\le B^2/\kappa+o(1).
\]

Let $\kappa\to\infty$. This establishes the unconditional occupation equivalence in \mainref{lem:predictive-occupation-conditional-gaussian-limit} and completes the proof of \eqref{eq:predictive-occupation-conditional-limit-equivalences}.

The condition permits infinitely many large defects. For example, it holds if
$\mathfrak d_i\le r_i+D1\{i\in S\}$ on every history, with deterministic bounded $r_i\to0$ and a history-uniform bound $|S\cap[0,N)|=o(N)$.
The conditional expected formulation also allows random schedules without a deterministic support set.

\subsection{Past displacement centering, conditional quantiles, and coverage}\label{sec:predictive-occupation-gaussian-coverage-transfer}

\citet[Theorems~2--3 and Section~4.4]{FongYiu2026parametric} obtain coverage in the parametric setting by matching the sampling limit of a consistent initial estimate with the conditional Gaussian limit of the resampling law. The same sufficient condition works for Hilbert balls even when $C$ has a nontrivial nullspace and the radius is computed from the same observations as the center.

\begin{lemma}\label{lem:predictive-occupation-gaussian-coverage-transfer}
Let $\mathcal H$ be a separable real Hilbert space and let $G\sim
N_{\mathcal H}(0,C)$, where $C\ne0$ is a positive self-adjoint trace-class
operator. Under an external law $\mathsf S$, let $\widehat\theta_n$ be an
observed-history-measurable center and let $\mathsf P_n^*$ be a probability
kernel specified on those histories under which $\Theta$ is an $\mathcal H$-valued
random element with conditional law $\mathcal L_n^*(\Theta)$. Suppose,
for a fixed $\theta_0\in\mathcal H$ and deterministic $s_n>0$, that
\[
d_{\mathrm{BL},\mathcal H}\!\left[
\mathcal L_n^*\{s_n(\Theta-\widehat\theta_n)\},\mathcal L(G)\right]
\longrightarrow0\quad\textnormal{in $\mathsf S$-probability},
\qquad
s_n(\widehat\theta_n-\theta_0)\Rightarrow G\quad\textnormal{under $\mathsf S$}.
\]
For fixed $0<\alpha<1$, define
\[
R_{n,\alpha}=\inf\{r\ge0:
\mathsf P_n^*(\|\Theta-\widehat\theta_n\|\le r)\ge1-\alpha\}.
\]
Then the distribution function $F(r)=\Pr(\|G\|\le r)$ is continuous on
$[0,\infty)$ and strictly increasing there, with $F(0)=0$. Its
$(1-\alpha)$-quantile $q_\alpha$ is positive and unique, and
\begin{equation}\label{eq:predictive-occupation-gaussian-coverage-transfer}
s_nR_{n,\alpha}\longrightarrow q_\alpha
\quad\textnormal{in $\mathsf S$-probability},\qquad
\mathsf S(\|\widehat\theta_n-\theta_0\|\le R_{n,\alpha})
\longrightarrow1-\alpha.
\end{equation}
\end{lemma}

\begin{proof}
By the spectral expansion,
$\|G\|^2=\sum_j\nu_j Z_j^2$, with independent standard normal $Z_j$,
positive $\nu_j$, and $0<\sum_j\nu_j<\infty$; the sum may be
finite. Conditioning on all coordinates except the first proves that
$\|G\|$ has no atoms. The remaining sum
$V=\sum_{j\ge2}\nu_jZ_j^2$ has positive probability of being smaller
than any $\delta>0$: choose a finite truncation whose expected tail is
less than $\delta/4$, use Markov's inequality for that tail, and restrict
the finitely many other coordinates to a sufficiently small neighborhood
of zero. Independence gives positive probability for their intersection.
For $0\le u<v$, choose $0<\delta<v^2-u^2$. The independent events
$V<\delta$ and $u^2<\nu_1Z_1^2<v^2-\delta$ have positive probability
and imply $u<\|G\|<v$. This proves the asserted regularity, including
positive small-ball probabilities.

The norm map is continuous, so the conditional distribution function
$F_n(t)=\mathsf P_n^*(s_n\|\Theta-\widehat\theta_n\|\le t)$ converges to
$F(t)$ in $\mathsf S$-probability for every fixed $t\ge0$. This follows
either by continuous upper and lower approximations to the ball indicator
or by applying weak convergence along almost surely convergent
subsequences. For $0<\varepsilon<q_\alpha$,
$F(q_\alpha-\varepsilon)<1-\alpha<F(q_\alpha+\varepsilon)$.
With $\mathsf S$-probability tending to one, we therefore have $F_n(q_\alpha-\varepsilon)<1-\alpha<F_n(q_\alpha+\varepsilon)$, which gives $q_\alpha-\varepsilon\le s_nR_{n,\alpha}\le q_\alpha+\varepsilon$ and hence $s_nR_{n,\alpha}\to q_\alpha$ in $\mathsf S$-probability. Finally,
\[
\bigl(s_n\|\widehat\theta_n-\theta_0\|,\,s_nR_{n,\alpha}\bigr)
\Rightarrow(\|G\|,q_\alpha)
\]
by Slutsky's theorem. Since $\|G\|$ has a continuous distribution on $[0,\infty)$, the pair $(\|G\|,q_\alpha)$ assigns zero probability to the boundary $\{x=r\}$ of $\{(x,r):x\le r\}$, and the Portmanteau theorem gives $\mathsf S(\|\widehat\theta_n-\theta_0\|\le R_{n,\alpha})\to\Pr(\|G\|\le q_\alpha)=1-\alpha$ without requiring independence between $\widehat\theta_n$ and $R_{n,\alpha}$.
\end{proof}

\begin{proof}[\proofof{\mainref{thm:predictive-occupation-past-occupation-and-empirical-equivalence}}]
For part~(a), in \mainref{eq:predictive-occupation-telescoped-centering-identity}, $(a+n)(Q_n\Phi-\mathbb P_n\Phi)=a(Q_0\Phi-\mathbb P_n\Phi)+\sum_{i=0}^{n-1}R_i(X_{i+1})$, the initial term has norm at most $2aB$ and vanishes after division by $n^{1/2}$. Under $P^\infty$, the centered innovations $R_i(X_{i+1})-PR_i$ form a bounded Hilbert martingale difference sequence with conditional second moments $P\|R_i-PR_i\|^2\le 4B^2$; whenever $n^{-1}\sum_{i<n}P\|R_i-PR_i\|^2\to0$ in $P^\infty$-probability, bounded convergence and martingale orthogonality send $n^{-1/2}\sum_{i<n}\{R_i(X_{i+1})-PR_i\}\to0$ in $L^2(\mathcal H)$. Combining this with $n^{-1/2}\|\sum_{i<n}PR_i\|\to0$ in $P^\infty$-probability from \mainref{eq:predictive-occupation-past-occupation-conditions} yields $n^{1/2}(Q_n\Phi-\mathbb P_n\Phi)\to0$ in $P^\infty$-probability and $n^{1/2}(Q_n\Phi-P\Phi)\Rightarrow N_{\mathcal H}\{0,C_\Phi(P)\}$ by the bounded Hilbert-valued central limit theorem.

For part~(b), trace-norm consistency $\|C_\Phi(Q_n)-C_\Phi(P)\|_1\to0$ and $\Omega_n\to0$ in $P^\infty$-probability yield $\mathsf W_{2,\mathcal H}[\mathcal L_n^*(Z_n),N_{\mathcal H}\{0,C_\Phi(P)\}]\to0$ in $P^\infty$-probability by \mainref{lem:predictive-occupation-conditional-gaussian-limit}, while $n^{1/2}(Q_n\Phi-\mathbb P_n\Phi)\to0$ in $P^\infty$-probability and the Hilbert central limit theorem for $\mathbb P_n\Phi$ give $n^{1/2}(Q_n\Phi-P\Phi)\Rightarrow N_{\mathcal H}\{0,C_\Phi(P)\}$. Applying \Cref{lem:predictive-occupation-gaussian-coverage-transfer} with $s_n=n^{1/2}$, $\widehat\theta_n=Q_n\Phi$, $\theta_0=P\Phi$, and $\Theta=\Theta_\infty$ yields $P^\infty(P\Phi\in B_{n,\alpha})\to 1-\alpha$ whenever $C_\Phi(P)\ne0$. For $\ell\in\mathcal H$ with $\sigma_\ell^2=\langle\ell,C_\Phi(P)\ell\rangle>0$, projecting both Gaussian limits onto $\ell$ gives $n^{1/2}\langle\ell,Q_n\Phi-P\Phi\rangle\Rightarrow N(0,\sigma_\ell^2)$ and conditional convergence of $n^{1/2}\langle\ell,\Theta_\infty-Q_n\Phi\rangle$ to $N(0,\sigma_\ell^2)$ in $P^\infty$-probability; since $\Phi_{\mathrm N}$ is continuous and strictly increasing, $n^{1/2}\{\xi^*_{n,u}(\ell)-\langle\ell,Q_n\Phi\rangle\}\to\sigma_\ell z_u$ in $P^\infty$-probability for every $u\in(0,1)$, and Slutsky's theorem yields $P^\infty\{\langle\ell,P\Phi\rangle\in I_{n,\alpha}(\ell)\}\to 1-\alpha$.
\end{proof}

\paragraph{Auxiliary predictable Hellinger--displacement test}
Normalize the squared Hellinger distance by $h^2(P,Q)=\frac12\int\{(dP)^{1/2}-(dQ)^{1/2}\}^2$, put $d_{\mathrm H,i}=h(P,Q_i)$, and let $\delta_i\in[0,2B]$ be a predictable bound satisfying $\delta_i\ge\sup_x\|R_i(x)\|$. Because exact invariance $Q_iK_i=Q_i$ gives
\begin{equation}\label{eq:predictive-occupation-invariance-cancellation}
Q_iR_i=0,\qquad
PR_i=(P-Q_i)R_i,\qquad
\|PR_i\|\le 2\operatorname{TV}(P,Q_i)\delta_i\le 2^{3/2}d_{\mathrm H,i}\delta_i,
\end{equation}
using $\sup_{\|g\|_\infty\le1}|(P-Q_i)g|=2\operatorname{TV}(P,Q_i)\le 2^{3/2}d_{\mathrm H,i}$, the predictable conditions $n^{-1}\sum_{i=0}^{n-1}\delta_i^2\to0$ and $n^{-1/2}\sum_{i=0}^{n-1}d_{\mathrm H,i}\delta_i\to0$ in $P^\infty$-probability imply \mainref{eq:predictive-occupation-past-occupation-conditions}. Moreover, the Hellinger--displacement overlap admits the layer-cake representation
\[
\sum_{i=0}^{n-1}d_{\mathrm H,i}\delta_i
=\int_0^1\int_0^{2B}\sum_{i=0}^{n-1}1\{d_{\mathrm H,i}>u,\,\delta_i>v\}\,dv\,du.
\]

\subsection{Finite-continuation error, horizon rescaling, and Dirichlet completion}\label{sec:predictive-occupation-specializations-and-computation}\label{sec:predictive-occupation-finite-continuation-and-computational-error}

When we simulate a continuation path in practice, we stop after a finite horizon $N\ge n$. Let $L_{n,N}=\mathcal L_n^*\{n^{1/2}(Q_N\Phi-Q_n\Phi)\}$ be the conditional law after $N-n$ continuation steps. Coupling this continuation with its terminal limit $\Theta_\infty$, applying \mainref{eq:predictive-occupation-exact-covariance-loss} at time $N$, and conditioning at $n$ give, on every starting history with $Q_n\|\Phi\|^2<\infty$,
\begin{equation}\label{eq:predictive-occupation-finite-continuation-error}
\begin{split}
\mathsf W_{2,\mathcal H}^2\!\left\{\mathcal L_n^*(Z_n),L_{n,N}\right\}
&\le n\mathsf E_n^*\|\Theta_\infty-Q_N\Phi\|^2\\
&=\frac n{a+N+1}\mathsf E_n^*\operatorname{tr}C_\Phi(Q_N)
-n\sum_{i=N}^\infty
\frac{\mathsf E_n^*\mathfrak d_i}{(a+i+1)(a+i+2)}\\
&\le\frac{n\operatorname{tr}C_\Phi(Q_n)}{a+N+1},
\end{split}
\end{equation}
where the last inequality drops the nonnegative post-$N$ deficit and applies $\mathsf E_n^*C_\Phi(Q_N)\preceq C_\Phi(Q_n)$ from \Cref{sec:predictive-occupation-dirichlet-domination-on-every-history}. When $\sup_x\|\Phi(x)\|\le B<\infty$, this bound is at most $nB^2/(a+N+1)$, so $N/n\to\infty$ suffices for vanishing $n^{1/2}$-scale truncation error, whereas Monte Carlo error from estimating quantiles with finitely many simulated trajectories is separate.

The effect of stopping early can be seen in the Gaussian location recursion of \citet[Example~5.1]{HolmesWalker2023}. With known variance $\sigma^2>0$, each step $m\to m+1$ adds an independent $N\{0,\sigma^2/(m+1)^2\}$ innovation to the running mean. Truncating their infinite series at a fixed $N>n$ gives conditional variance $\sigma^2 T_{n,N}$, where $T_{n,N}=\sum_{k=n+1}^N k^{-2}$ and $nT_{n,N}\to1-r^{-1}$ if $N/n\to r>1$. To calculate coverage, suppose in addition that the first $n$ observations are independent $N(\mu,\sigma^2)$ draws. The initial sample mean has law $N(\mu,\sigma^2/n)$, so the equal-tailed interval for $\mu$ at step $N$ has exact coverage $2\Phi_{\mathrm N}\{z_{1-\alpha/2}(nT_{n,N})^{1/2}\}-1$, tending to $83.42\%$ at $r=2$ and nominal $95\%$. Here the mean is unbounded and the predictive measures themselves fail the martingale condition. Mixing the next Gaussian predictive over the new observation increases its variance by $\sigma^2/(m+1)^2$.

\citet[Section~3.4]{FongYiu2026parametric} approximate the unsimulated tail of a parametric recursion by a Gaussian innovation. \citet[Propositions~2--3 and Section~3.4]{AgnolettoEtAl2026Regression} apply this idea to recursive least squares. Under their Assumptions~1 and~3 the independent standardized innovations have deterministic vector weights. The fixed design is bounded with positive definite limiting second moment, and the bounded scales depend only on the design and converge to a positive constant. The conditional covariance through step $N$ is $\Sigma_n-\Sigma_N$ in their notation. Since $n\Sigma_n$ has a positive definite limit, $n(\Sigma_n-\Sigma_N)$ has $1-r^{-1}$ times that limit when $N/n\to r>1$. Their Gaussian addition restores the exact covariance at the conjugate choice of scales and the exact law then follows for Gaussian innovations.

The same fraction $1-r^{-1}$ follows for the raw quantile process of \citet[Theorem~2]{FongYiu2026quantile}. Under their Assumptions~3 and~4, write $S_j$ for the tail starting at $j$ and $G$ for their scaled Brownian bridge. When $N/n\to r>1$, $n^{1/2}S_{n+1}$ and $n^{1/2}S_{N+1}$ converge weakly in the supremum norm to $G$ and $r^{-1/2}G$, respectively. The difference is therefore tight and is independent of the second tail because the two sums use disjoint blocks of independent uniforms. Dividing the limiting finite-dimensional characteristic functions gives $(1-r^{-1})^{1/2}G$ as the limit of the difference. Rearrangement preserves the integral. Subtracting the two tail variances for the mean given by their Proposition~5 gives limiting scaled variance $(1-r^{-1})a^2/12$, with $a$ denoting their learning-rate multiplier.

In predictive regression with simulated covariates and invertible information matrices $I_i$, \citet[Theorem~1 and Lemmas~C.1--C.2]{SunFong2026} scale the score in their~(2) so that, given the past and the new covariate, the increment has covariance $I_{i-1}^{-1}-I_i^{-1}$. Summing gives $\operatorname{Cov}(\beta_N\mid\mathcal F_n)=I_n^{-1}-E(I_N^{-1}\mid\mathcal F_n)$. The amount of variation left to simulate depends on the design law, and coverage also depends on the sampling law of the fitted $\beta_n$.

Here the tail depends on the future kernels. The Dirichlet coupling controls the error at each finite horizon. Instead of returning $Q_N\Phi$ at step $N$, one can complete the continuation by drawing $D_N\sim\operatorname{DP}\{(a+N)Q_N\}$ conditionally on $\mathcal F_N$ and forming $Z^{\mathrm{comp}}_{n,N}=n^{1/2}(D_N\Phi-Q_n\Phi)$. Taking $D_N=M_N$ in the chained path coupling of \Cref{sec:predictive-occupation-dirichlet-domination-on-every-history}, where $M_N\mid\mathcal F_N\sim\operatorname{DP}\{(a+N)Q_N\}$ and $\Theta_\infty=E(M_N\Phi\mid\mathcal F_\infty)$, Hilbert orthogonality and \mainref{eq:predictive-occupation-exact-covariance-loss} applied from step $N$ yield, on every history with $Q_n\|\Phi\|^2<\infty$,
\begin{equation}\label{eq:predictive-occupation-dirichlet-completion-error}
\mathsf W_{2,\mathcal H}^2\!\left\{
\mathcal L_n^*\bigl(Z^{\mathrm{comp}}_{n,N}\bigr),\mathcal L_n^*(Z_n)\right\}
\le n\mathsf E_n^*\|M_N\Phi-\Theta_\infty\|^2
=n\sum_{i=N}^\infty\frac{\mathsf E_n^*\mathfrak d_i}{(a+i+1)(a+i+2)}.
\end{equation}
Unlike raw truncation \eqref{eq:predictive-occupation-finite-continuation-error}, Dirichlet completion supplies the remaining P\'olya innovation variance. Its squared error in this coupling equals the post-$N$ covariance loss and vanishes whenever $K_i=I$ for all $i\ge N$.

\paragraph{Minimax midpoint approximation for unknown \texorpdfstring{post-$N$}{post-N} kernels}
Fix a history $x_{1:N}\in E^N$ through time $N\ge n$ with $Q_N\|\Phi\|^2<\infty$, center at $m_N=Q_N\Phi$, and work in unscaled feature coordinates. Let $D=\mathcal L(V)\in\mathcal P_2(\mathcal H)$ be the centered Dirichlet law of $V=M_N\Phi-m_N$ ($M_N\sim\operatorname{DP}\{(a+N)Q_N\}$), with conditional Dirichlet root mean square $\varrho_N=(E\|V\|^2)^{1/2}=\{\operatorname{tr}C_\Phi(Q_N)/(a+N+1)\}^{1/2}$, and let $H=\mathcal L(V/2)$ be the half-scaled Dirichlet law. Let $\mathcal K_N$ denote the class of centered terminal feature laws $L=\mathcal L(\Theta_\infty-m_N)$ obtainable from invariant harmonic continuations $(K_i)_{i\ge N}$ starting from this fixed history. Suppose a single proposed square-integrable law $\nu\in\mathcal P_2(\mathcal H)$ must be chosen at $x_{1:N}$ without knowing the future kernels $(K_i)_{i\ge N}$, evaluated by worst-case quadratic Wasserstein distance $\sup_{L\in\mathcal K_N}\mathsf W_{2,\mathcal H}(\nu,L)$ (allowing an optimal coupling separately for each rule). Then $H$ is the unique minimax feature law in $\mathcal P_2(\mathcal H)$, with exact minimax radius $\varrho_N/2$ and worst-case squared risk $\varrho_N^2/4$.

To verify the upper bound, fix any $L\in\mathcal K_N$. By \mainref{thm:predictive-occupation-exact-covariance-loss-and-future-occupation} applied from time $N$, there is a coupling of $U\sim L$ with $V\sim D$ satisfying $E(V\mid\mathcal F_\infty)=U$ and hence $E(V\mid U)=U$ almost surely. Orthogonality gives $E\langle U,V\rangle=E\|U\|^2$, so
\[
\mathsf W_{2,\mathcal H}^2(H,L)
\le E\|U-V/2\|^2
=E\|U\|^2-E\langle U,V\rangle+\tfrac14 E\|V\|^2
=\frac{\varrho_N^2}{4}
\]
independently of the post-$N$ kernels. For the matching lower bound and uniqueness, both extreme laws belong to $\mathcal K_N$ at this same history: freezing via $K_i(x,\cdot)=Q_i$ ($i\ge N$) yields $\delta_0$, while identity continuation $K_i=I$ ($i\ge N$) yields $D$. Fix any candidate $\nu\in\mathcal P_2(\mathcal H)$ (not required to be centered or an attainable continuation). Under any coupling $(X,Y)$ of $(\nu,D)$, expanding $\|X-Y/2\|^2$ gives $\frac12\|X\|^2+\frac12\|X-Y\|^2=\|X-Y/2\|^2+\frac14\|Y\|^2$, and taking expectations gives $\frac12\mathsf W_{2,\mathcal H}^2(\nu,\delta_0)+\frac12 E\|X-Y\|^2=E\|X-Y/2\|^2+\varrho_N^2/4$. Because $(X,Y)\mapsto(X,Y/2)$ is a bijection between couplings of $(\nu,D)$ and couplings of $(\nu,H)$ with inverse $(X,Y')\mapsto(X,2Y')$, taking the infimum over couplings requires no optimal-transport regularity and yields
\[
\sup_{L\in\mathcal K_N}\mathsf W_{2,\mathcal H}^2(\nu,L)
\ge\tfrac12\mathsf W_{2,\mathcal H}^2(\nu,\delta_0)+\tfrac12\mathsf W_{2,\mathcal H}^2(\nu,D)
=\frac{\varrho_N^2}{4}+\mathsf W_{2,\mathcal H}^2(\nu,H).
\]
Hence the worst-case squared risk is at least $\varrho_N^2/4$ (radius at least $\varrho_N/2$), with equality if and only if $\nu=H$, including when $\varrho_N=0$. Because the lower bound uses only the frozen and identity suffixes, $H$ and the minimax squared risk $\varrho_N^2/4$ remain unchanged for every subclass of $\mathcal K_N$ containing $\delta_0$ and $D$, including the laws of constant-refresh suffixes $K_i=(1-u)I+uQ_i$ ($i\ge N$) with unknown $u\in[0,1]$.

In original coordinates, the midpoint law is implemented simultaneously for every square-integrable feature by returning the random probability measure $(Q_N+M_N)/2$ (with feature mean $(Q_N\Phi+M_N\Phi)/2$); uniqueness holds for the square-integrable feature law $H$, without asserting uniqueness of an implementing kernel. The midpoint equalizes the frozen-tail and identity-tail errors at radius $\varrho_N/2$: when the post-$N$ kernels are known to be $K_i=I$, full Dirichlet completion \eqref{eq:predictive-occupation-dirichlet-completion-error} is exact while halving adds error $\varrho_N/2$, and when the tail is known to be frozen, raw stopping $Q_N$ is exact. This decision guarantee concerns conditional-law approximation at a fixed history rather than frequentist coverage. Viewed from an earlier fixed start $n\le N$ with a known prefix policy and unknown invariant suffix, integrating the displayed lower bound across the same two suffix policies preserves exact minimaxity for expected conditional squared $n^{1/2}$-scaled transport risk, with value $n\mathsf E_n^*\operatorname{tr}C_\Phi(Q_N)/\{4(a+N+1)\}$. When $n\ge1$ and $Q_n\|\Phi\|^2<\infty$, a measurable assignment $h\mapsto\nu_h$ of time-$N$ feature laws attains this value only if $\nu_h$ equals the conditional midpoint law at $\mathsf P_n^*$-almost every time-$N$ history $h$. The measurable path coupling bounds the squared $\mathsf W_{2,\mathcal H}$ distance between the pooled marginal laws by this same quantity and hence by $n\operatorname{tr}C_\Phi(Q_n)/\{4(a+N+1)\}$ via $\mathsf E_n^*C_\Phi(Q_N)\preceq C_\Phi(Q_n)$, though pooling histories does not preserve the matching lower bound.

Indeed, a binary prefix shows strict separation after pooling. Take $E=\{0,1\}$, $\Phi(x)=x$, $a=n=1$, $Q_0=\operatorname{Bern}(1/2)$, initial refresh $K_0(x,\cdot)=Q_0$ (so $Q_1=\operatorname{Bern}(1/2)$ on every $x_1\in\{0,1\}$), and one identity step $K_1=I$ to $N=2$. The two branches $h_0=(x_1,0)$ and $h_1=(x_1,1)$ each occur with probability $1/2$, with $Q_2(h_0)=\frac23\delta_0+\frac13\delta_1$ ($m_0=1/3$, $Z\sim\operatorname{Beta}(1,2)$) and $Q_2(h_1)=\frac13\delta_0+\frac23\delta_1$ ($m_1=2/3$, $Z\sim\operatorname{Beta}(2,1)$). Each branch has conditional Dirichlet variance $1/18$, so the conditional midpoint $J=(m+Z)/2$ has conditional squared coupling cost $1/72$ and expected conditional minimax squared risk $1/72$. For any invariant suffix $(K_i)_{i\ge2}$, the chained coupling of \mainref{thm:predictive-occupation-exact-covariance-loss-and-future-occupation} and \Cref{sec:predictive-occupation-dirichlet-domination-on-every-history} applied from time $N=2$ on each branch $h\in\{h_0,h_1\}$ couples $Z$ with $\Theta_\infty$ so that $E(Z\mid\mathcal F_\infty)=\Theta_\infty$ and induces the branch coupling $\pi_h=\mathcal L_{2,h}^*(J,\Theta_\infty)$ with squared cost $1/72$; averaging gives the pooled coupling $\pi_{\mathrm{pool}}=\frac12\pi_{h_0}+\frac12\pi_{h_1}$ of $(\mathcal L_1^*(J),\mathcal L_1^*(\Theta_\infty))$ with cost $1/72$. If $\mathsf W_2^2\{\mathcal L_1^*(J),\mathcal L_1^*(\Theta_\infty)\}=1/72$, then $\pi_{\mathrm{pool}}$ is optimal and thus has monotone support on $\mathbb R^2$. Within each branch $h\in\{h_0,h_1\}$, $Z=2J-m$ is strictly increasing in $J$, making $\operatorname{supp}\mathcal L_{2,h}^*(Z,\Theta_\infty)$ monotone; applying the bounded scalar necessity argument of \Cref{sec:predictive-occupation-dirichlet-domination-on-every-history} from time $N=2$ (which relies only on monotonicity of the conditional coupling) forces either $\Theta_\infty=m$ almost surely or $\Theta_\infty=Z=2J-m$ almost surely on each branch. On the open overlap $(1/3,2/3)$ of the branch $J$-supports $[1/6,2/3]$ and $[1/3,5/6]$ (where both densities are strictly positive), none of the four pairs $\{1/3,2j-1/3\}\times\{2/3,2j-2/3\}$ agree on $(1/3,2/3)\setminus\{1/2\}$, and perturbing around any point of strict inequality contradicts monotonicity of $\operatorname{supp}(\pi_{\mathrm{pool}})$.

Parameterizing suffix kernels on the binary tree $\mathcal T_{\ge2}=\bigcup_{i\ge2}\{0,1\}^i$ by row probabilities $\kappa\in[0,1]^{\mathcal T_{\ge2}\times\{0,1\}}$, every-history invariance is a closed constraint at each node, so the invariant suffix set $\mathcal K_{\mathrm{inv}}$ is compact in the product topology. Finite-horizon pooled laws vary continuously in $\mathsf W_2$ on $\mathcal K_{\mathrm{inv}}$, and \eqref{eq:predictive-occupation-finite-continuation-error} gives uniform truncation error $\mathsf W_2^2\{\mathcal L_1^*(\Theta_\infty^\kappa),\mathcal L_1^*(Q_M^\kappa\Phi)\}\le\operatorname{tr}C_\Phi(Q_1)/(a+M+1)=1/\{4(M+2)\}\to0$ over $\mathcal K_{\mathrm{inv}}$. Hence $\kappa\mapsto\mathsf W_2^2\{\mathcal L_1^*(J),\mathcal L_1^*(\Theta_\infty^\kappa)\}$ is continuous on compact $\mathcal K_{\mathrm{inv}}$ and attains its maximum strictly below $1/72$, showing that the pooled minimax squared risk is strictly below the expected conditional value $1/72$.

Whether the pooled midpoint law is itself minimax depends on how far the later mean moves. Fix a history at time $n$ with $Q_n\|\Phi\|^2<\infty$ and a prefix policy up to $N\ge n$, work in unscaled feature coordinates, and write $m=Q_n\Phi$, $X=Q_N\Phi$, $Z=M_N\Phi$, and $J=(X+Z)/2$. If $X=m$ almost surely under $\mathsf P_n^*$, then $\mathcal L_n^*(J)$ is the unique minimax law in $\mathcal P_2(\mathcal H)$ for the unscaled pooled squared risk. Indeed, freezing and copying after time $N$ have the pooled laws $\delta_m$ and $\mathcal L_n^*(Z)$. For these two laws the averaging identity used above bounds the worst unscaled pooled squared risk of any candidate $\nu\in\mathcal P_2(\mathcal H)$ from below by $\frac14\mathsf E_n^*\|Z-m\|^2+\mathsf W_{2,\mathcal H}^2\{\nu,\mathcal L_n^*(J)\}$, and the pooled coupling bounds that of $\mathcal L_n^*(J)$ from above by the first term.

A small movement of the later mean already destroys pooled optimality. Let $E$ be finite, let $\Phi=f$ be real with $\operatorname{Var}_q(f)>0$ for the fixed fitted law $q=Q_n$ at time $n$, and put $e=\mathsf E_n^*|X-m|$. There are constants $c,e_0>0$, depending only on $a$, $n$, $N$, the history at time $n$, $q$, and $f$, such that whenever $0<e\le e_0$ some law has a worst unscaled pooled squared risk smaller than that of $\mathcal L_n^*(J)$ by at least $ce$. For example, if the identity step $K_1=I$ in the binary prefix above is replaced by $K_1=(1-\rho)Q_1+\rho I$ ($\rho\in(0,1]$), then $e=\rho/6$, so for every sufficiently small $\rho>0$ the pooled midpoint law is not minimax. The proof gives no explicit $e_0$, and the strict bound below $1/72$ above compares only with the expected conditional value rather than among candidate pooled laws, so the printed case $\rho=1$ remains open.

To prove the small-movement claim, subtract $m$ from $f$, so that $m=0$, and let $|f|\le B$ (with $B>0$ since $\operatorname{Var}_q(f)>0$). Put $\tau^2=\mathsf E_n^*X^2$ and $V=\frac14\mathsf E_n^*(Z-X)^2=\{\operatorname{Var}_q(f)-\tau^2\}/\{4(a+N+1)\}$. Then $\mathsf E_n^*J^2=V+\tau^2$ and $\mathsf E_n^*Z^2=4V+\tau^2$. For an invariant suffix with terminal value $\Theta$ let $r=\mathsf E_n^*(\Theta-X)^2$ and $W^2=\mathsf W_2^2\{\mathcal L_n^*(J),\mathcal L_n^*(\Theta)\}$, so that $W^2\le V$. The histories of a given length that can occur have probabilities bounded below uniformly over the kernels, since $Q_i\ge\{(a+n)/(a+i)\}q$ and the support of $Q_i$ does not grow along reachable histories. Hence $\tau^2=O(e^2)$. For the identity suffix $\Theta=Z$, and $2JZ\le2J^2+\frac12Z^2$ under any coupling gives $W^2\ge V-\frac12\tau^2=V-O(e^2)$.

It remains to find a law whose worst unscaled pooled squared risk is at most $V-ce$. For $s>0$, integrating $\{(1+s)u-v\}^2=(1+s)(u-v)^2+s(1+s)u^2-sv^2$ under an optimal coupling of $J$ and $\Theta$ (with $\mathsf E_n^*\Theta^2=r+\tau^2$) gives
\[
\mathsf W_2^2\bigl[\mathcal L_n^*\{(1+s)J\},\mathcal L_n^*(\Theta)\bigr]
\le(1+s)W^2+s(V-r)+s^2(V+\tau^2).
\]
If $r\ge3V$, the right side is at most $V-sV+s^2(V+\tau^2)$. We may therefore take $s$ to be a small multiple of $e$ once there are $c_0,e_1>0$ such that $W^2\le V-c_0e$ whenever $0<e\le e_1$ and $r<3V$.

Suppose there are no such constants. Then along some sequence of kernels $e>0$ tends to zero, $r<3V$, and $V-W^2=o(e)$ (with $N>n$ forced by $e>0$). Every-history invariance is a closed condition on the kernel rows, prefix included. By the bound \eqref{eq:predictive-occupation-finite-continuation-error} without its factor $n$, which then also covers $n=0$, both $\mathcal L_n^*(J)$ and $\mathcal L_n^*(\Theta)$ are uniform limits in $\mathsf W_2$ of laws that are continuous in finitely many rows. (For $J$, continue the prefix with the identity kernel, so that $Z$ is the terminal value on the same path as $X$.) By compactness we may assume that the kernels converge at every history. In the limit $X=0$, $W^2=V>0$, and $r\le3V$, so the pooled coupling is optimal and has monotone support. By the scalar necessity argument of \Cref{sec:predictive-occupation-dirichlet-domination-on-every-history}, on each history of positive probability at time $N$ either $\Theta=0$ almost surely or $\Theta=Z$ almost surely. This concerns the value of $f$ only, because the kernels may still move mass within its level sets. On every such history the support of $Z$ is the convex hull of the support of $f$ under $q$, and it contains a neighborhood of zero because $qf=0$ and $\operatorname{Var}_q(f)>0$. Hence the two cases cannot both occur, since they would put pairs $(z/2,0)$ and $(z'/2,z')$ with $0<z'<z$ into the support of the pooled coupling. If $\Theta=Z$ almost surely on every such history, then $r=4V$. So $\Theta=0$ almost surely in the limit, and $\mathsf E_n^*|\Theta|\to0$ along the sequence.

This makes $\mathsf E_n^*\Theta^2$ negligible compared with $\mathsf E_n^*|\Theta|$. For $I\ge N$ put $p=Q_If$. The increments of $Q_if$ after time $I$ are at most $2B/(a+i+1)$, so expanding fourth powers gives $\mathsf E_n^*(\Theta-p)^4\le44B^2(a+I)^{-1}\mathsf E_n^*(\Theta-p)^2$. Since $y^2\le\lambda|y|+y^4/\lambda^2$ for $\lambda>0$, taking $\lambda=\{88B^2/(a+I)\}^{1/2}$ yields $\mathsf E_n^*(\Theta-p)^2\le\varepsilon_I\mathsf E_n^*|\Theta-p|\le2\varepsilon_I\mathsf E_n^*|\Theta|$ with $\varepsilon_I=2\lambda\to0$ uniformly over the kernels. For fixed $I$ the lower bound on the probabilities of reachable histories gives $\mathsf E_n^*p^2=O\{(\mathsf E_n^*|p|)^2\}=O\{(\mathsf E_n^*|\Theta|)^2\}$. Since $\mathsf E_n^*\Theta^2=\mathsf E_n^*p^2+\mathsf E_n^*(\Theta-p)^2$, letting the sequence advance and then $I\to\infty$ gives $\mathsf E_n^*\Theta^2=o(\mathsf E_n^*|\Theta|)$.

Finally, take mutually independent copies $J,J'\sim\mathcal L_n^*(J)$ and $\Theta,\Theta'\sim\mathcal L_n^*(\Theta)$, and let an independent fair coin choose between the pair $(\max(J,J'),\max(\Theta,\Theta'))$ and the pair $(\min(J,J'),\min(\Theta,\Theta'))$. This is a coupling of $\mathcal L_n^*(J)$ and $\mathcal L_n^*(\Theta)$ under which, because both laws have mean zero, the product has mean $\frac14 E|J-J'|\,E|\Theta-\Theta'|\ge\{V/(4B)\}\mathsf E_n^*|\Theta|$, since $E|J-J'|\ge\mathsf E_n^*|J|\ge\mathsf E_n^*J^2/B$ and $E|\Theta-\Theta'|\ge\mathsf E_n^*|\Theta|$. As $\tau^2\le\mathsf E_n^*\Theta^2$ and $e\le\mathsf E_n^*|\Theta|$,
\[
V-W^2\ge\frac{V}{2B}\mathsf E_n^*|\Theta|-2\mathsf E_n^*\Theta^2\ge\frac{V}{4B}e
\]
far along the sequence. This contradicts $V-W^2=o(e)$.

As a direct upper-bound extension of the fixed-history problem, let $V=M_N\Phi-m_N$ and $U\sim L$ again be the centered variables of the step-$N$ coupling. Suppose $\varrho_N>0$ and extra interval information restricts the retained variance fraction $p=E\|U\|^2/\varrho_N^2$ of the unknown post-$N$ suffix to a nonempty closed interval $I\subseteq[0,1]$. Setting $t=\operatorname{proj}_I(1/2)$ and proposing $\mathcal L(tV)$ (implemented in original coordinates by $(1-t)Q_N+tM_N$), orthogonality $E\langle V,U\rangle=E\|U\|^2=p\varrho_N^2$ in the step-$N$ coupling gives
\[
\frac{\mathsf W_{2,\mathcal H}^2\{\mathcal L(tV),L\}}{\varrho_N^2}
\le t^2+(1-2t)p
=t(1-t)-2\Bigl(\frac12-t\Bigr)(t-p)
\le t(1-t)
\qquad(p\in I).
\]
In particular, when fractional post-$N$ loss is bounded by $\varepsilon\in[0,1/2]$ ($I=[1-\varepsilon,1]$), taking $t=1-\varepsilon$ reduces the worst-case normalized squared-error guarantee from full completion's $\varepsilon$ to $\varepsilon(1-\varepsilon)$, while $I=[0,1]$ recovers $t=1/2$ and $1/4$. This is a direct upper guarantee using the extra interval restriction; we do not assert sharpness of $t(1-t)$ at a given restricted start.

Finally, fix a starting history with $Q_n\|\Phi\|^2<\infty$ and horizon $N\ge n$, and set $s=a+n$, $b=a+N$, $k=N-n$, $C_i=C_\Phi(Q_i)$,
\[
F_{n,N}=\sum_{i=n}^{N-1}\frac{\mathsf E_n^*\mathcal D_i}{(a+i+1)(a+i+2)},
\qquad
D_{n,N}=n\operatorname{tr}F_{n,N}
=n\sum_{i=n}^{N-1}\frac{\mathsf E_n^*\mathfrak d_i}{(a+i+1)(a+i+2)}.
\]
In the chained coupling of \Cref{sec:predictive-occupation-dirichlet-domination-on-every-history}, property~(I3) extended from indicators to square-integrable $\Phi$ by $L^2$ approximation via the common marginal $Q_n$ gives $E(M_n\Phi\mid\mathcal F_N,M_N)=M_N\Phi$ almost surely, so $E(\widetilde Z_n\mid\mathcal F_N,M_N)=Z^{\mathrm{comp}}_{n,N}$. Using~(I2), $M_N\mid\mathcal F_N\sim\operatorname{DP}(bQ_N)$, and summing the finite potential \eqref{eq:predictive-occupation-telescoping-covariance-potential} across $n\le i<N$ yields the exact prefix second-moment and coupling-cost identities
\[
\begin{aligned}
\mathsf E_n^*\|\widetilde Z_n-Z^{\mathrm{comp}}_{n,N}\|^2&=D_{n,N},\\
\mathsf E_n^*\|Z^{\mathrm{comp}}_{n,N}\|^2&=\frac{n\operatorname{tr}C_n}{s+1}-D_{n,N},\\
\mathsf E_n^*\|n^{1/2}(Q_N\Phi-Q_n\Phi)\|^2&=\frac{nk\operatorname{tr}C_n}{b(s+1)}-\frac{b+1}{b}D_{n,N}.
\end{aligned}
\]
Here $D_{n,N}$ measures the prefix discrepancy between $Z^{\mathrm{comp}}_{n,N}$ and the initial Dirichlet draw $\widetilde Z_n$, distinct from the post-$N$ suffix error against the actual terminal law $Z_n$ in \eqref{eq:predictive-occupation-dirichlet-completion-error}.

Suppose $\sup_x\|\Phi(x)\|\le B<\infty$ and $\|C_\Phi(Q_n)-C_\Phi(P)\|_1\to0$ along a deterministic sequence of starting histories. For arbitrary horizons $N\ge n$, $\mathcal L_n^*(Z^{\mathrm{comp}}_{n,N})\to N_{\mathcal H}\{0,C_\Phi(P)\}$ (weakly, or equivalently in $\mathsf W_{2,\mathcal H}$) if and only if $D_{n,N}\to0$: sufficiency follows from $\mathsf W_{2,\mathcal H}\{\mathcal L_n^*(Z^{\mathrm{comp}}_{n,N}),\mathcal L_n^*(\widetilde Z_n)\}\le D_{n,N}^{1/2}\to0$ and \Cref{lem:predictive-occupation-dirichlet-gaussian-limit}, while necessity even from weak convergence follows from lower semicontinuity of $\|\cdot\|^2$ and the second identity above, which gives $\operatorname{tr}C_\Phi(P)\le\liminf_n\{n\operatorname{tr}C_n/(s+1)-D_{n,N}\}=\operatorname{tr}C_\Phi(P)-\limsup_n D_{n,N}$. Similarly, if $N/n\to r\in(1,\infty)$, then
\begin{equation}\label{eq:predictive-occupation-finite-horizon-gaussian-limit}
\mathsf W_{2,\mathcal H}\!\left[
L_{n,N},N_{\mathcal H}\bigl\{0,(1-r^{-1})C_\Phi(P)\bigr\}\right]\longrightarrow0
\end{equation}
(or weak convergence of $L_{n,N}$ to the same limit) holds if and only if $D_{n,N}\to0$ (while $N/n\to1$ gives $L_{n,N}\to\delta_0$ in $\mathsf W_{2,\mathcal H}$ by the step-variance sum). Indeed, for necessity, lower semicontinuity of $\|\cdot\|^2$ and the third identity above (with $nk/\{b(s+1)\}\to1-r^{-1}$ and $(b+1)/b\to1$) give $(1-r^{-1})\operatorname{tr}C_\Phi(P)\le(1-r^{-1})\operatorname{tr}C_\Phi(P)-\limsup_n D_{n,N}$, forcing $D_{n,N}\to0$. Conversely, when $D_{n,N}\to0$, the continuation martingale $n^{1/2}(Q_N-Q_n)\Phi$ has increments bounded by $2Bn^{1/2}/(a+n+1)\to0$ and predictable covariance $W_{n,N}=n\sum_{i=n}^{N-1}(C_i-\mathcal D_i)/(a+i+1)^2$. Because $(a+i+1)^{-2}\le 2/\{(a+i+1)(a+i+2)\}$, the trace expectation of the $\mathcal D_i$ sum is at most $2D_{n,N}\to0$. For each fixed $u\in\mathcal H$, \eqref{eq:predictive-occupation-continuation-doob-coordinate-bound} applied to $\langle u,\Phi\rangle$ and $\langle u,\Phi\rangle^2$ keeps $\sup_{n\le i<N}|\langle u,(C_i-C_n)u\rangle|=O_{L^1}(n^{-1/2})$, while $n\sum_{i=n}^{N-1}(a+i+1)^{-2}\to 1-r^{-1}$, so $\langle u,W_{n,N}u\rangle\to(1-r^{-1})\langle u,C_\Phi(P)u\rangle$ in $\mathsf P_n^*$-probability. By \eqref{eq:predictive-occupation-telescoping-covariance-potential}, $\mathsf E_n^*\|(I-P_m)n^{1/2}(Q_N-Q_n)\Phi\|^2\le\{n/(a+n+1)\}\operatorname{tr}\{(I-P_m)C_\Phi(Q_n)\}\to\operatorname{tr}\{(I-P_m)C_\Phi(P)\}$, which vanishes as $m\to\infty$, so \eqref{eq:predictive-occupation-scalar-martingale-clt}--\eqref{eq:predictive-occupation-hilbert-tightness-criterion} and the fourth-moment bound \eqref{eq:predictive-occupation-fourth-moment-increment} establish \eqref{eq:predictive-occupation-finite-horizon-gaussian-limit}. By the subsequence principle, both prefix criteria hold in $\mathsf S$-probability (or $\mathsf S$-almost surely) whenever $\|C_\Phi(Q_n)-C_\Phi(P)\|_1\to0$ holds in that mode.

For $N/n\to r\in(1,\infty)$ under independent sampling $P^\infty$, when $f:E\to\mathbb R$ is bounded with $\sigma^2=\operatorname{Var}_P(f)>0$, $n^{1/2}(Q_nf-\mathbb P_nf)\to0$, $\operatorname{Var}_{Q_n}(f)\to\sigma^2$, and $D_{n,N}(f)\to0$ (in particular when $\Omega_n(f)\to0$) in $P^\infty$-probability, unadjusted equal-tailed intervals formed from $Q_Nf$ therefore have limiting coverage $2\Phi_{\mathrm N}\{z_{1-\alpha/2}(1-r^{-1})^{1/2}\}-1$ ($83.42\%$ at $r=2$ and $1-\alpha=0.95$), whereas using the conditional quantiles of $Q_nf+(1-n/N)^{-1/2}(Q_Nf-Q_nf)$ restores limiting coverage $1-\alpha$. Moreover, in \mainref{eq:predictive-occupation-harmonic-update}, this rescaling always comes from a probability measure on $E$ for $N>n$. Multiplying \mainref{eq:predictive-occupation-harmonic-update} by $a+i+1$ and summing over $n\le i<N$ gives $(a+N)Q_N-(a+n)Q_n=\sum_{i=n}^{N-1}K_i(X_{i+1},\cdot)$, so $Q_N=(1-\theta_{n,N})Q_n+\theta_{n,N}\bar K_{n,N}$ with $\theta_{n,N}=(N-n)/(a+N)\in(0,1)$ and average realized update row $\bar K_{n,N}=(N-n)^{-1}\sum_{i=n}^{N-1}K_i(X_{i+1},\cdot)$. For any $\lambda\in[0,(a+N)/(N-n)]$, $Q_n+\lambda(Q_N-Q_n)=(1-\lambda\theta_{n,N})Q_n+(\lambda\theta_{n,N})\bar K_{n,N}$ is therefore a probability measure on $E$ integrating any $Q_n$- and $Q_N$-integrable $f$ to $Q_nf+\lambda(Q_Nf-Q_nf)$; in particular, $\lambda=(1-n/N)^{-1/2}$ satisfies $\lambda\theta_{n,N}=\{N(N-n)\}^{1/2}/(a+N)\le N/(a+N)<1$.

This finite-horizon algebra also identifies the exact covariance left unmatched at finite $N$. For $N>n$ ($k=N-n>0$, $b=a+N$, $s=a+n$, $m_i=Q_i\Phi$, $\Gamma_{n,N}=\operatorname{Cov}_n^*(Q_N\Phi)$, and $F=F_{n,N}$), the convex range $[0,b/k]$ suffices uniformly across histories and continuations (it need not be necessary on a given path, since a frozen path with $Q_N=Q_n$ permits any $\lambda$), and it contains both the asymptotic factor $\lambda_0=(1-n/N)^{-1/2}=(N/k)^{1/2}$ and the finite-horizon factor $\lambda_*=(b/k)^{1/2}=\{(a+N)/(N-n)\}^{1/2}$, which satisfies $\lambda_*\theta_{n,N}=(k/b)^{1/2}\in(0,1)$. As in \Cref{sec:predictive-occupation-dirichlet-domination-on-every-history}, $Q_n\|\Phi\|^2<\infty$ makes $Q_N\Phi$ square-integrable and both $\Gamma_{n,N}$ and $\mathsf E_n^*C_N$ trace-class; the law of total covariance gives $\mathsf E_n^*C_N=C_n-\Gamma_{n,N}$. Using the one-step conditional covariance $\operatorname{Cov}_i^*(m_{i+1}-m_i)=\gamma_{i+1}^2(C_i-\mathcal D_i)$ given $\mathcal F_i$ and summing the finite potential \eqref{eq:predictive-occupation-telescoping-covariance-potential} across $n\le i<N$ gives $\mathsf E_n^*L_N=\Gamma_{n,N}+(C_n-\Gamma_{n,N})/(b+1)=C_n/(s+1)-F$. Rearranging $b\Gamma_{n,N}/(b+1)=kC_n/\{(s+1)(b+1)\}-F$ and multiplying by $(b+1)/k$ yields the trace-class operator identities
\[
\lambda_*^2\Gamma_{n,N}
=\frac{C_\Phi(Q_n)}{a+n+1}-\frac{b+1}{k}F,
\qquad
\lambda_0^2\Gamma_{n,N}
=\frac{N}{a+N}\left\{\frac{C_\Phi(Q_n)}{a+n+1}-\frac{b+1}{k}F\right\}.
\]
Whenever the prefix feature deficit vanishes ($F=0$, in particular for every square-integrable $\Phi$ under identity updates $K_i=I$ on $n\le i<N$), the rescaled probability measure $Q_n+\lambda_*(Q_N-Q_n)=\{1-(k/b)^{1/2}\}Q_n+(k/b)^{1/2}\bar K_{n,N}$ matches the exact feature covariance $C_\Phi(Q_n)/(a+n+1)$ of the same-start Dirichlet draw $D\sim\operatorname{DP}\{(a+n)Q_n\}$, whereas the original factor $\lambda_0$ retains the fraction $N/(a+N)$ of that covariance. Matching covariance does not reproduce the full Dirichlet feature law for any bounded $\Phi$ ($\sup_x\|\Phi(x)\|\le B<\infty$) that is not $Q_n$-almost surely constant, even when $F=0$. Indeed, by separability of $\mathcal H$ there is a unit vector $u\in\mathcal H$ such that $f=\langle u,\Phi\rangle$ is nonconstant under $Q_n$, so $m=Q_nf<M:=\operatorname{ess\,sup}_{Q_n}f\le B$. Because $\mathsf E_n^*\bar K_{n,N}=Q_n$ gives $\bar K_{n,N}(f>M)=0$ $\mathsf P_n^*$-almost surely, we have $\bar K_{n,N}f\le M$ almost surely; since $\lambda_0\theta_{n,N}\le\lambda_*\theta_{n,N}=(k/b)^{1/2}<1$, both rescalings $\lambda\in\{\lambda_*,\lambda_0\}$ satisfy $\{Q_n+\lambda(Q_N-Q_n)\}f\le m+(k/b)^{1/2}(M-m)=:c<M$ $\mathsf P_n^*$-almost surely. On the other hand, setting $\delta=(M-c)/2>0$ and $A=\{x\in E:f(x)\ge M-\delta\}$, we have $0<p_A:=Q_n(A)<1$ (since $M-\delta>c>m=Q_nf$), and applying the Dirichlet process definition to $(A,A^c)$ \citep[proof of Proposition~1]{Ferguson1973} gives $W:=D(A)\sim\operatorname{Beta}\{sp_A,s(1-p_A)\}$. Since $Df\ge(M-\delta)-(1-W)(M-\delta+B)$ exceeds $c$ whenever $1-W<\delta/(M-\delta+B)\in(0,1)$, an event of strictly positive probability, projecting onto $u$ yields $\mathsf W_{2,\mathcal H}^2[\mathcal L_n^*(\{Q_n+\lambda(Q_N-Q_n)\}\Phi),\mathcal L(D\Phi)]\ge E\{(Df-c)_+^2\}>0$ for both $\lambda_*$ and $\lambda_0$. Moreover, neither rescaling promises finite-sample coverage or exact recovery of a general smoothed terminal law. For fixed $a>0$ and $N/n\to r\in(1,\infty)$, we have $(b+1)/k\to r/(r-1)$ and $\lambda_*/\lambda_0=(1+a/N)^{1/2}\to1$, so the factor ratio suffices to transfer the proportional-horizon Gaussian limit and leaves the coverage hypotheses unchanged.

For exact finite-sample evaluation of the truncated two-color P\'olya urn under $p=q_0=1/2$, $a=2$, and $N=2n$ (panel~C of \mainref{fig:predictive-occupation-coverage}), write $K\sim\operatorname{Bin}(n,1/2)$ for the observed count of color~$1$. Conditional on $K=k$, the P\'olya-urn continuation generates $U\mid(K=k)\sim\operatorname{Beta}(k+1,n-k+1)$ and additional color-$1$ count $J\mid(K=k,U)\sim\operatorname{Bin}(n,U)$, yielding the finite discrete forecast $Q_{2n}(1)=(1+k+J)/(2n+2)$ with distribution function $F_k$. Under the lower-quantile convention $\xi^*_{n,u}=\inf\{x:F_k(x)\ge u\}$, the closed equal-tailed interval $[\xi^*_{n,\alpha/2},\xi^*_{n,1-\alpha/2}]$ contains a target $t$ if and only if $F_k(t)\ge\alpha/2$ and $F_k(t-)<1-\alpha/2$. Summing $\Pr(K=k)$ over integers $k\in\{0,\ldots,n\}$ satisfying this criterion at $t=1/2$ gives the exact coverages in panel~C of \mainref{fig:predictive-occupation-coverage} ($86.68\%$ at $n=100$ and $84.53\%$ at $n=1{,}000$ for $\alpha=0.05$).

\subsection{Refining-grid spatial smoothing and total-variation density limits}\label{sec:predictive-occupation-refining-grid-proof}

\begin{proof}[\proofof{\mainref{prop:predictive-occupation-refining-grid-calibration}}]
In the nested refining-partition construction of \citet[Example~13]{BertiDreassiPratelliRigo2021} and \citet[Examples~3--4]{BertiDreassiLeisenPratelliRigo2023} (with $a$ denoting $c$ in Example~4), we take dyadic grids so each observation is smoothed while preserving $Q_mK_m=Q_m$. For comparison, \citet[Section~4.3]{BattistonCappello2026JMLR} study almost-c.i.d.\ recursive kernel smoothers, whereas \citet[arXiv:2607.03927v2, (2.1)--(2.2)]{ChristensenSvardalRonnebergStoltenberg2026} construct a predictive kernel density estimator that refits every past observation with the current bandwidth $h_n$ (here $X_{i+1}$ retains its earlier cell $A_i(X_{i+1})$ even as later cells narrow). When $h_n=cn^{-\gamma}$ ($0<\gamma<1$) and the kernel is bounded, symmetric, unimodal at $0$, and has finite first moment, their Theorem~2.7 shows that the weak limit of that estimator almost surely has a Lebesgue density; in one dimension, their Theorem~2.8 gives uniform density convergence, and hence convergence in total variation, for $0<\gamma<1/2$ under smoothness, second-moment, and characteristic-function conditions on the kernel. For the refining-grid continuation, part~(c) gives a limiting Lebesgue density and almost-sure total-variation convergence across all $0<\gamma<1$ when $w_i\asymp(i+1)^{-\gamma}$. Post-sampling Dirichlet smoothing over order-statistic spacings appears in \citet[Section~2]{Banks1988} and \citet[Section~2.2]{KaplanHofmann2023}. \citet[Theorem~4]{BertiDreassiLeisenPratelliRigo2023} compare working path laws on $\mathbb R^{\mathbb N}$. Part~(c) asks when the terminal draw $Q_\infty$ on $\mathbb R$ has a Lebesgue density under continuation from a supplied history. Because $Q_0$ has a strictly positive Lebesgue density $q_0$ on $\mathbb R$, every dyadic cell $A\in\mathcal A_i$ satisfies $Q_0(A)>0$; for each fixed Borel set $S\subseteq\mathbb R$, $x\mapsto K_i(x,S)=\sum_{k\in\mathbb Z}1_{[kw_i,(k+1)w_i)}(x)Q_0(S\cap[kw_i,(k+1)w_i))/Q_0([kw_i,(k+1)w_i))$ is Borel measurable, and $S\mapsto K_i(x,S)$ is a probability measure for each $x\in\mathbb R$, defining a Markov kernel independent of past observations. Inducting on $n\ge0$ in \mainref{eq:predictive-occupation-harmonic-update} gives \mainref{eq:predictive-occupation-refining-grid-density} on every history $X_{1:n}\in\mathbb R^n$. Since $J_0\le\cdots\le J_m$, each cell of $\mathcal A_m$ lies inside a single cell of $\mathcal A_i$ ($0\le i<m$), so $g_m=dQ_m/dQ_0$ is strictly positive, bounded by $M_m:=\|g_m\|_\infty<\infty$ on each history, and constant on every cell of $\mathcal A_m$; hence $Q_m(\cdot\mid A)=Q_0(\cdot\mid A)$ for all $A\in\mathcal A_m$, proving $Q_mK_m=Q_m$ on every finite history.

For part~(a), let $\sup_x\|\Phi(x)\|\le B$ and $\|\Phi(x)-\Phi(y)\|\le L_\Phi|x-y|$. Since $K_i(x,\cdot)$ is supported on $A_i(x)$ of width $w_i$, $\|R_i(x)\|\le\int K_i(x,dy)\|\Phi(y)-\Phi(x)\|\le L_\Phi w_i$, and conditional variance minimization gives
\[
\mathfrak d_i
=\int Q_i(dx)\,\operatorname{tr}\operatorname{Cov}_{Y\sim K_i(x,\cdot)}\{\Phi(Y)\}
\le\int Q_i(dx)\!\int K_i(x,dy)\|\Phi(y)-\Phi(x)\|^2
\le L_\Phi^2w_i^2.
\]
Monotonicity $w_n\le w_{n-1}\le\cdots\le w_0$ and $\sum_{i=0}^{n-1}w_i=o(n^{1/2})$ imply $nw_n\le\sum_{i=0}^{n-1}w_i=o(n^{1/2})$, so $w_n=o(n^{-1/2})\to0$, and \mainref{eq:predictive-occupation-future-loss-occupation} yields
\[
\Omega_n
\le nL_\Phi^2w_n^2\sum_{i=n}^\infty\frac1{(a+i+1)(a+i+2)}
=\frac{nL_\Phi^2w_n^2}{a+n+1}\longrightarrow0
\]
on every starting history. Meanwhile, \mainref{eq:predictive-occupation-telescoped-centering-identity} gives $n^{1/2}\|Q_n\Phi-\mathbb P_n\Phi\|\le n^{1/2}(2aB+L_\Phi\sum_{i<n}w_i)/(a+n)\to0$ on every path, so the bounded Hilbert central limit theorem gives $n^{1/2}(Q_n\Phi-P\Phi)\Rightarrow N_{\mathcal H}\{0,C_\Phi(P)\}$ under $P^\infty$. For $\Psi_2(x)=\Phi(x)\otimes\Phi(x)$, any $u,v\in\mathcal H$ with $\|u\|,\|v\|\le B$ satisfy $\|u\otimes u-v\otimes v\|_1\le\|(u-v)\otimes u\|_1+\|v\otimes(u-v)\|_1\le 2B\|u-v\|$, so $\|\Psi_2(x)\|_1\le B^2$ and $\|\Psi_2(x)-\Psi_2(y)\|_1\le 2BL_\Phi|x-y|$. Telescoping $(a+n)(Q_n\Psi_2-\mathbb P_n\Psi_2)$ therefore bounds $\|Q_n\Psi_2-\mathbb P_n\Psi_2\|_1\le(2aB^2+2BL_\Phi\sum_{i<n}w_i)/(a+n)\to0$ pathwise, and combining this with the Bochner strong law in the separable trace-class space gives $\|C_\Phi(Q_n)-C_\Phi(P)\|_1\to0$ $P^\infty$-almost surely. Along each observed path on which $\|C_\Phi(Q_n)-C_\Phi(P)\|_1\to0$, combining $\mathsf W_{2,\mathcal H}^2\{\mathcal L_n^*(Z_n),\mathcal L_n^*(\widetilde Z_n)\}\le\Omega_n\to0$ from \mainref{eq:predictive-occupation-dirichlet-wasserstein-upper-bound} with the deterministic-history Dirichlet Gaussian limit in \Cref{sec:predictive-occupation-the-conditional-gaussian-limit-and-future-occupation} yields $\mathsf W_{2,\mathcal H}[\mathcal L_n^*\{n^{1/2}(\Theta_\infty-Q_n\Phi)\},N_{\mathcal H}\{0,C_\Phi(P)\}]\to0$ $P^\infty$-almost surely. Coverage of $B_{n,\alpha}$ (when $C_\Phi(P)\ne0$) and $I_{n,\alpha}(\ell)$ (when $\langle\ell,C_\Phi(P)\ell\rangle>0$) follows from \Cref{lem:predictive-occupation-gaussian-coverage-transfer} and linear projection (\Cref{sec:predictive-occupation-conditional-terminal-calibration}). For $k_\sigma(x,y)=\exp\{-(x-y)^2/(2\sigma^2)\}$, $\|\Phi_\sigma(x)\|_{\mathcal H_\sigma}=1$ and $\|\Phi_\sigma(x)-\Phi_\sigma(y)\|_{\mathcal H_\sigma}^2=2-2\exp\{-(x-y)^2/(2\sigma^2)\}\le(x-y)^2/\sigma^2$; if $C_{\Phi_\sigma}(P)=0$, then $\Phi_\sigma(X)=P\Phi_\sigma$ $P$-almost surely, which forces $P$ to be a point mass since the displayed distance is positive for $x\ne y$. More generally, the Gaussian kernel distinguishes probability measures by \citet[Theorem~9]{SriperumbudurGrettonFukumizuScholkopfLanckriet2010}, since its spectral measure has full support on $\mathbb R$.

For part~(b), let $r=dP/dQ_0>0$ with $\psi=\log r\in C^1(\mathbb R)$ and $PM<\infty$, where $M(x)=\sup_{|y-x|\le1}|\psi'(y)|$, and suppose $w_i\downarrow0$ with $\sum_{i=0}^{n-1}w_i^2=o(n^{1/2})$. Fix a cell $A\in\mathcal A_i$ of width $w_i\le1$. For any $x,y,z\in A$, every point $u$ on the segment between $y$ and $z$ satisfies $|u-x|\le w_i\le1$, so the mean value theorem gives $|\psi(y)-\psi(z)|\le w_iM(x)$ and hence $\operatorname{osc}_A\psi:=\sup_{y,z\in A}\{\psi(y)-\psi(z)\}\le w_iM(x)$ for every $x\in A$. Since $Q_0(r\mid A)=\int_A r(z)\,Q_0(dz\mid A)$, every $y\in A$ satisfies $r(y)/Q_0(r\mid A)\ge e^{-\operatorname{osc}_A\psi}$, yielding
\[
\operatorname{TV}\bigl\{P(\cdot\mid A),Q_0(\cdot\mid A)\bigr\}
=\int_A\left\{1-\frac{r(y)}{Q_0(r\mid A)}\right\}_+Q_0(dy\mid A)
\le 1-e^{-\operatorname{osc}_A\psi}
\le w_iM(x)
\]
for every $x\in A$. For any unit vector $u\in\mathcal H$, $\langle u,\Phi\rangle$ has oscillation at most $L_\Phi w_i$ on $A$; shifting by the midpoint of its range on $A$ gives $|\int_A\langle u,\Phi\rangle\,d\{Q_0(\cdot\mid A)-P(\cdot\mid A)\}|\le(L_\Phi w_i)\operatorname{TV}\{P(\cdot\mid A),Q_0(\cdot\mid A)\}\le L_\Phi w_i^2\inf_{x\in A}M(x)\le L_\Phi w_i^2 P(M\mid A)$. Taking the supremum over $\|u\|=1$ and averaging over cells $A\in\mathcal A_i$ with weights $P(A)$ yields
\begin{equation}\label{eq:predictive-occupation-grid-smooth-drift-bound}
\|PR_i\|\le L_\Phi w_i^2 PM,\qquad
P\|R_i-PR_i\|^2\le P\|R_i\|^2\le L_\Phi^2 w_i^2.
\end{equation}
Under independent sampling $P^\infty$, rewriting \mainref{eq:predictive-occupation-telescoped-centering-identity} as
\[
(a+n)(Q_n\Phi-\mathbb P_n\Phi)
=a(Q_0\Phi-P\Phi)+\sum_{i=0}^{n-1}PR_i
+\sum_{i=0}^{n-1}\left\{R_i(X_{i+1})-PR_i-\frac an\bigl(\Phi(X_{i+1})-P\Phi\bigr)\right\}
\]
and using independence across $i=0,\ldots,n-1$ gives, for any scalar bounded $f$, the exact finite-sample mean-square identity whose expectations are evaluated by numerical quadrature in panel~D of \mainref{fig:predictive-occupation-coverage},
\begin{equation}\label{eq:predictive-occupation-grid-exact-rms}
E_P\bigl\{n(Q_nf-\mathbb P_nf)^2\bigr\}
=\frac n{(a+n)^2}\left[
\left\{a(Q_0f-Pf)+\sum_{i=0}^{n-1}PR_i\right\}^2
+\sum_{i=0}^{n-1}\operatorname{Var}_P\!\left(R_i-\frac an f\right)\right],
\end{equation}
and for Hilbert-valued $\Phi$, combining \eqref{eq:predictive-occupation-grid-smooth-drift-bound} with $n^{-1}\sum_{i<n}w_i^2\to0$ and $n^{-1/2}\sum_{i<n}w_i^2\to0$ yields $n^{1/2}\|Q_n\Phi-\mathbb P_n\Phi\|\to0$ in $L^2(P^\infty)$. Because $w_i\downarrow0$, Ces\`aro averaging gives $n^{-1}\sum_{i<n}w_i\to0$, so the pathwise telescoping bound $\|Q_n\Psi_2-\mathbb P_n\Psi_2\|_1\le(2aB^2+2BL_\Phi\sum_{i<n}w_i)/(a+n)\to0$ and the Bochner strong law still give $\|C_\Phi(Q_n)-C_\Phi(P)\|_1\to0$ $P^\infty$-almost surely. The pathwise loss bound $\Omega_n\le nL_\Phi^2w_n^2/(a+n+1)\to0$ remains valid on every history, yielding $\mathsf W_{2,\mathcal H}[\mathcal L_n^*(Z_n),N_{\mathcal H}\{0,C_\Phi(P)\}]\to0$ $P^\infty$-almost surely and the stated coverage limits by part~(b) of \mainref{thm:predictive-occupation-past-occupation-and-empirical-equivalence}.

For the continuation assertion of part~(c), fix a starting history $x_{1:n}\in\mathbb R^n$, so $M_n=\|g_n\|_\infty<\infty$ and $\mathsf E_{n,x_{1:n}}^*Q_i(A)=Q_n(x_{1:n},A)\le M_nQ_0(A)$ for all $i\ge n$ and Borel $A\subseteq\mathbb R$. Fix a compact interval $D=[-K,K]$ ($K>0$), and let $\mathcal C_i(D)=\{A\in\mathcal A_i:A\cap D\ne\varnothing\}$, which contains at most $N_i(D)\le 2K/w_i+2$ cells. On $L^2(D,Q_0)$, $(g_i|_D)_{i\ge n}$ is a martingale because $g_i$ is constant on each cell of $\mathcal A_i$ and $\mathsf E_i^*[1_{A_i(X_{i+1})}(y)/Q_0\{A_i(X_{i+1})\}]=\sum_{A\in\mathcal A_i}\{Q_i(A)/Q_0(A)\}1_A(y)=g_i(y)$. Bounding conditional variance by the conditional second moment and using $Q_n(x_{1:n},A)/Q_0(A)\le M_n$ and $Q_0(A\cap D)\le Q_0(A)$ give
\begin{equation}\label{eq:predictive-occupation-grid-local-l2-increment}
\begin{aligned}
\mathsf E_{n,x_{1:n}}^*\|g_{i+1}-g_i\|_{L^2(D,Q_0)}^2
&\le\frac1{(a+i+1)^2}\,\mathsf E_{n,x_{1:n}}^*\!\int_D\frac{1_{A_i(X_{i+1})}(y)}{Q_0\{A_i(X_{i+1})\}^2}\,Q_0(dy)\\
&=\frac1{(a+i+1)^2}\sum_{A\in\mathcal C_i(D)}\frac{Q_n(x_{1:n},A)Q_0(A\cap D)}{Q_0(A)^2}
\le\frac{M_nN_i(D)}{(a+i+1)^2}.
\end{aligned}
\end{equation}
Since $\sum_{i=0}^\infty\{w_i(a+i+1)^2\}^{-1}<\infty$, \eqref{eq:predictive-occupation-grid-local-l2-increment} is summable over $i\ge n$, so $(g_N|_D)_{N\ge n}$ is $L^2(D,Q_0)$-bounded and converges $\mathsf P_{n,x_{1:n}}^*$-almost surely and in $L^2(D,Q_0)$ (hence in $L^1(D,Q_0)$) on every interval $D=[-m,m]$ ($m\in\mathbb N$), defining a consistent nonnegative Borel limit $g_\infty$ on $\mathbb R$. By \Cref{lem:predictive-occupation-working-law-posterior-and-specified-continuation}, $(Q_N)_{N\ge n}$ is uniformly tight and converges weakly $\mathsf P_{n,x_{1:n}}^*$-almost surely to $Q_\infty=\mathcal T$. Integrating against compactly supported continuous functions identifies $Q_\infty(S)=\int_S g_\infty\,dQ_0$ first on bounded Borel sets and then on all Borel sets by monotone convergence, so $\int_{\mathbb R}g_\infty\,dQ_0=Q_\infty(\mathbb R)=1$ and $Q_\infty\ll Q_0\ll\mathrm{Leb}$ $\mathsf P_{n,x_{1:n}}^*$-almost surely. Moreover, for each $m\in\mathbb N$, $\operatorname{TV}(Q_N,Q_\infty)\le\frac12\|g_N-g_\infty\|_{L^1([-m,m],Q_0)}+\frac12 Q_N([-m,m]^c)+\frac12 Q_\infty([-m,m]^c)$; letting $N\to\infty$ via local $L^1$ convergence and Doob's uniform tail bound from the proof of \Cref{lem:predictive-occupation-working-law-posterior-and-specified-continuation} and then $m\to\infty$ gives $\operatorname{TV}(Q_N,Q_\infty)\to0$ $\mathsf P_{n,x_{1:n}}^*$-almost surely. The local-$L^2(Q_0)$ bound in \eqref{eq:predictive-occupation-grid-local-l2-increment} likewise verifies the moment hypothesis of \citet[Theorem~4]{BertiPratelliRigo2013} with $\lambda=Q_0$ and $p=2$ on the c.i.d.\ continuation tail. Each compact set lies in some $D$, and the successive predictive densities give absolute continuity of every finite tail law with respect to the corresponding product of $Q_0$. Their Theorem~1 then gives convergence in total variation.

For the external assertion of part~(c), note first that because $w_i=2^{-J_i}$ is nonincreasing, summability of $\sum_{i=0}^\infty\{w_i(a+i+1)^2\}^{-1}$ implies $\sum_{i=n}^{2n-1}\{w_i(a+i+1)^2\}^{-1}\ge n/\{w_n(a+2n+1)^2\}\to0$ and hence $nw_n\to\infty$ (the external proof below uses only $J_i\to\infty$ and $nw_n\to\infty$). Let $P\ll\mathrm{Leb}$, so $P\ll Q_0$ with Radon--Nikodym derivative $g=dP/dQ_0\in L^1(Q_0)$. Under $P^\infty$, $E_PQ_n$ has $Q_0$-density $\bar g_n=(a+n)^{-1}\{a+\sum_{i=0}^{n-1}E_{Q_0}(g\mid\sigma(\mathcal A_i))\}$. Because $J_i\to\infty$, the increasing $\sigma$-fields $\sigma(\mathcal A_i)$ generate $\mathcal B(\mathbb R)$, so Doob's $L^1(Q_0)$ martingale convergence theorem and Ces\`aro averaging give $\operatorname{TV}(E_PQ_n,P)=\frac12\|\bar g_n-g\|_{L^1(Q_0)}\to0$. Fix $K>w_0$ and put $\mathcal C_{n,K}=\mathcal C_n([-K,K])$ and $U_{n,K}=\bigcup_{A\in\mathcal C_{n,K}}A$, so $|\mathcal C_{n,K}|\le 2K/w_n+2$ and $[-K,K]\subseteq U_{n,K}$. Since both $g_n$ and $\bar g_n$ are constant on every $A\in\mathcal A_n$, $\int_{U_{n,K}}|g_n-\bar g_n|\,dQ_0=\sum_{A\in\mathcal C_{n,K}}|Q_n(A)-E_PQ_n(A)|$. For $0\le i<n$, the independent vectors $V_i=(K_i(X_{i+1},A))_{A\in\mathcal C_{n,K}}$ have nonnegative entries summing to at most $1$, so $E_P\|V_i-E_PV_i\|_2^2\le E_P\|V_i\|_2^2\le1$, and Cauchy--Schwarz gives
\[
\begin{aligned}
E_P\int_{U_{n,K}}|g_n-\bar g_n|\,dQ_0
&\le|\mathcal C_{n,K}|^{1/2}\left[\sum_{A\in\mathcal C_{n,K}}\operatorname{Var}_P\{Q_n(A)\}\right]^{1/2}\\
&\le\frac{\{|\mathcal C_{n,K}|n\}^{1/2}}{a+n}
=O\bigl\{(nw_n)^{-1/2}\bigr\}\longrightarrow0
\end{aligned}
\]
because $nw_n\to\infty$. Since $K_i(x,U_{n,K}^c)=0$ whenever $|x|\le K-w_0$, we also have $E_P\int_{U_{n,K}^c}|g_n-\bar g_n|\,dQ_0\le 2E_PQ_n(U_{n,K}^c)\le\{2a/(a+n)\}Q_0([-K,K]^c)+2P(|X|>K-w_0)$. Sending $n\to\infty$ and then $K\to\infty$ gives $E_P\operatorname{TV}(Q_n,E_PQ_n)\to0$ and hence $E_P\operatorname{TV}(Q_n,P)\to0$. Finally, altering a single coordinate of $x_{1:n}\in\mathbb R^n$ changes $Q_n$ in normalized total variation by at most $(a+n)^{-1}$; by independence the corresponding conditional expectations have range of length at most $(a+n)^{-1}$ at each step. The upper-tail bound of \citet[Theorem~6.7]{McDiarmid1989} gives $P^\infty\{\operatorname{TV}(Q_n,P)-E_P\operatorname{TV}(Q_n,P)>\varepsilon\}\le\exp\{-2\varepsilon^2(a+n)^2/n\}$ for every $\varepsilon>0$, which is summable in $n$, so the Borel--Cantelli lemma yields $\operatorname{TV}(Q_n,P)\to0$ $P^\infty$-almost surely.
\end{proof}

\paragraph{Second-order cell drift and exactness at \texorpdfstring{$\gamma=1/4$}{gamma = 1/4}}
Assume the density and log-ratio hypotheses of part~(b) of \mainref{prop:predictive-occupation-refining-grid-calibration} (without its schedule rate condition $\sum_{i<n}w_i^2=o(n^{1/2})$), namely that $Q_0$ has a strictly positive Lebesgue density $q_0$ (not assumed continuous) and $r=dP/dQ_0$ admits a strictly positive version with $\psi=\log r\in C^1(\mathbb R)$ and $PM<\infty$ for $M(x)=\sup_{|y-x|\le1}|\psi'(y)|$, and let $f:\mathbb R\to\mathbb R$ be bounded and $C^1(\mathbb R)$ with bounded derivative $f'$. Write $K_w$ for the cell kernel \mainref{eq:predictive-occupation-refining-grid-kernel} at dyadic width $w\in(0,1]$ and $A_w(x)=[a_w(x),a_w(x)+w)$ for the cell containing $x$. On each cell $A=A_w(x)$, the cell-conditional drift satisfies
\[
Q_0(f\mid A)-P(f\mid A)
=Q_0(f\mid A)-\frac{Q_0(fr\mid A)}{Q_0(r\mid A)}
=-\frac{\operatorname{Cov}_{Q_0(\cdot\mid A)}(f,r)}{Q_0(r\mid A)}.
\]
By Lebesgue's differentiation theorem, Lebesgue-almost every (hence $P$-almost every) $x\in\mathbb R$ is a Lebesgue point of $q_0\in L^1(\mathbb R)$ with $q_0(x)>0$. Because $A_w(x)\subseteq[x-w,x+w]$, the cell mean error satisfies
\[
\frac1w\int_{A_w(x)}|q_0(y)-q_0(x)|\,dy
\le\frac2{2w}\int_{x-w}^{x+w}|q_0(y)-q_0(x)|\,dy\longrightarrow0
\qquad(w\downarrow0).
\]
Consequently $\bar q_w(x):=w^{-1}Q_0\{A_w(x)\}\to q_0(x)>0$, and the rescaled conditional density $h_{w,x}(u)=q_0\{a_w(x)+wu\}/\bar q_w(x)$ on $[0,1)$ converges to $1$ in $L^1[0,1)$ as $w\downarrow0$, since $\int_0^1|h_{w,x}(u)-1|\,du\le\bar q_w(x)^{-1}[w^{-1}\int_{A_w(x)}|q_0(y)-q_0(x)|\,dy+|q_0(x)-\bar q_w(x)|]\to0$ (when $q_0$ is continuous, $h_{w,x}\to1$ uniformly on $[0,1)$ at every $x\in\mathbb R$). In particular, the coordinate variance under $h_{w,x}$ tends to $1/12$. First-order Taylor expansions of $f$ and $r$ around $x$ have remainders $o(w)$ uniformly on $A_w(x)$; centering removes constants, so $L^1[0,1)$ convergence gives $w^{-2}\operatorname{Cov}_{Q_0(\cdot\mid A_w(x))}(f,r)\to f'(x)r'(x)/12$ while $Q_0(r\mid A_w(x))\to r(x)$, yielding $w^{-2}\{Q_0(f\mid A_w(x))-P(f\mid A_w(x))\}\to -f'(x)\psi'(x)/12$ for $P$-almost every $x\in\mathbb R$ (and for every $x\in\mathbb R$ when $q_0$ is continuous). Because the cell total-variation estimate in the proof of part~(b) (which uses only $w\le1$ and these density and log-ratio hypotheses) bounds $|Q_0(f\mid A_w(x))-P(f\mid A_w(x))|\le\|f'\|_\infty w^2M(x)$ with $PM<\infty$, averaging over $P$ and applying dominated convergence yields
\begin{equation}\label{eq:predictive-occupation-grid-second-order-drift}
P(K_wf-f)=-\frac{w^2}{12}P(f'\psi')+o(w^2)\qquad(w\downarrow0).
\end{equation}

Let $w_i\downarrow0$, put $S_n=\sum_{i=0}^{n-1}w_i^2$, $\sigma^2=\operatorname{Var}_P(f)>0$, $\kappa=-P(f'\psi')/12$, and $\delta_n=\kappa S_n/(\sigma n^{1/2})$, and fix any $\alpha\in(0,1)$ with $z=z_{1-\alpha/2}$. By \eqref{eq:predictive-occupation-grid-smooth-drift-bound} and \eqref{eq:predictive-occupation-grid-exact-rms}, the centered residual sum in $n^{1/2}(Q_nf-\mathbb P_nf)$ has variance $O(S_n/n+n^{-1})\to0$ and the starting weight contributes $O(n^{-1/2})$, while $w_i\downarrow0$ still gives $\operatorname{Var}_{Q_n}(f)\to\sigma^2$ and $\Omega_n(f)\to0$, so the scaled conditional endpoints around $Q_nf$ converge $P^\infty$-almost surely to $\pm\sigma z$. By \eqref{eq:predictive-occupation-grid-second-order-drift}, the deterministic drift in $n^{1/2}(Q_nf-\mathbb P_nf)$ is $O(n^{-1/2})$ when $S_n$ stays bounded and $\{\kappa+o(1)\}S_n/n^{1/2}$ by weighted averaging when $S_n\to\infty$. Whenever $\kappa\ne0$, passing from any subsequence of $\mathbb N$ to a further subsequence along which $S_n/n^{1/2}$ converges in $[0,\infty]$ and applying the shifted sampling central limit theorem at finite limits (or escape to infinity when $S_n/n^{1/2}\to\infty$) yield, even for oscillating schedules,
\[
P^\infty\bigl\{Pf\in I_{n,\alpha}(f)\bigr\}
=\Phi_{\mathrm N}(z-\delta_n)-\Phi_{\mathrm N}(-z-\delta_n)+o(1).
\]
Now suppose $P\ne Q_0$. Since $r=e^\psi\not\equiv1$ integrates to $1$ under $Q_0$, $\psi'$ is not identically zero and by continuity has constant strict sign on some nonempty bounded open interval $(u,v)$. Letting $f(x)=\int_{-\infty}^x\tau(y)\,dy$ be the primitive of a nonnegative continuous tent $\tau$ supported in $[u,v]$ and strictly positive on an open subinterval, $f$ is bounded and $C^1(\mathbb R)$ with bounded derivative $\tau$, has $\operatorname{Var}_P(f)>0$ by full support of $P$, and satisfies $\kappa=-P(\tau\psi')/12\ne0$. Hence for each fixed $P\ne Q_0$ obeying the density and log-ratio hypotheses of part~(b), each refining dyadic schedule $w_i\downarrow0$, and any single fixed interior level $\alpha\in(0,1)$, having $P^\infty\{Pf\in I_{n,\alpha}(f)\}\to1-\alpha$ (or $\liminf_{n\to\infty}P^\infty\{Pf\in I_{n,\alpha}(f)\}\ge1-\alpha$) for every bounded $C^1$ feature $f$ with bounded derivative and $\operatorname{Var}_P(f)>0$ is equivalent to $S_n=o(n^{1/2})$ (for $w_i\asymp(i+1)^{-\gamma}$, equivalently $\gamma>1/4$); sufficiency is part~(b) and necessity uses the tent witness together with strict decrease of $t\mapsto\Phi_{\mathrm N}(z-t)-\Phi_{\mathrm N}(-z-t)$ on $[0,\infty]$. No necessity assertion is made pointwise for a feature with $\kappa=0$, and at $P=Q_0$ the cell drift vanishes identically.

For a worked example, take $Q_0=N(0,1)$, $P=N(1/2,1)$, and $f(x)=\sin x$. Then $\psi(x)=x/2-1/8$, $\psi'(x)=1/2$, $f'(x)=\cos x$, and $P(\cos X)=\operatorname{Re}E_P(e^{iX})=e^{-1/2}\cos(1/2)$, so $\kappa=-e^{-1/2}\cos(1/2)/24\approx -0.02217836<0$. By the shift formula above, at $\gamma=1/4$ ($w_i\asymp(i+1)^{-1/4}$), $S_n/n^{1/2}$ stays bounded away from zero, keeping $\limsup_{n\to\infty}P^\infty\{Pf\in I_{n,\alpha}(f)\}<1-\alpha$ for every $\alpha\in(0,1)$ even if dyadic rounding prevents a single limit; for $0<\gamma<1/4$, $S_n/n^{1/2}\to\infty$ makes the root-$n$ centering error diverge (illustrated by panel~D of \mainref{fig:predictive-occupation-coverage} at $\gamma=1/5$) and drives coverage to zero at every fixed $\alpha\in(0,1)$.

\subsection{Proof of the local coverage converse}\label{sec:predictive-occupation-local-coverage-converse-proof}

\begin{proof}[\proofof{\mainref{thm:predictive-occupation-local-coverage-converse}}]
Whenever \mainref{eq:predictive-occupation-local-non-undercoverage} holds for every $\alpha\in D$ with $(0,\alpha_0)\subseteq\overline D$ ($\alpha_0\in(0,1]$), nesting $I_{n,\alpha'}(f)\subseteq I_{n,\alpha}(f)$ ($0<\alpha\le\alpha'<1$) extends \mainref{eq:predictive-occupation-local-non-undercoverage} to every $\alpha\in(0,\alpha_0)$ by approximating $\alpha$ from above in $D\cap(\alpha,\alpha_0)$; in particular, density in $(0,1)$ ($\alpha_0=1$) extends it to all $\alpha\in(0,1)$. Write $g=(f-Pf)/\sigma$, so $Pg=0$, $Pg^2=1$, $\|g\|_\infty\le 2\|f\|_\infty/\sigma<\infty$, $P_{n,h}g=hn^{-1/2}$, and $P_{n,h}f\in I_{n,\alpha}(f)$ if and only if $hn^{-1/2}\in I_{n,\alpha}(g)$. Put $u=1-\alpha\in(0,1)$ and $J_n(u)=n^{1/2}I_{n,1-u}(g)=[n^{1/2}\xi^*_{n,(1-u)/2}(g),\,n^{1/2}\xi^*_{n,(1+u)/2}(g)]$, so \mainref{eq:predictive-occupation-local-non-undercoverage} on $(0,\alpha_0)$ states $\liminf_{n\to\infty}P_{n,h}^{\otimes n}\{h\in J_n(u)\}\ge u$ for all $h\in\mathbb R$ and $u\in(1-\alpha_0,1)$.

\paragraph{Step 1: Tightness and subsequential limit at \texorpdfstring{$h=0$}{h = 0}}
Set $T_n=n^{1/2}\mathbb P_ng$, $Y_n=n^{1/2}Q_ng$, $\mu_n=\mathcal L_n^*\{n^{1/2}(Q_\infty-Q_n)g\}$, and $D_n=\Omega_n(g)\ge0$. Under $P^\infty$, $T_n\Rightarrow N(0,1)$, and \mainref{eq:predictive-occupation-exact-covariance-loss} gives
\begin{equation}\label{eq:predictive-occupation-standardized-variance-identity}
\int_{\mathbb R}x^2\,\mu_n(dx)=\frac n{a+n+1}\operatorname{Var}_{Q_n}(g)-D_n.
\end{equation}
Without assuming \mainref{eq:predictive-occupation-one-sided-variance-ceiling}, \eqref{eq:predictive-occupation-uniform-fourth-moment} applied to $g$ bounds $\int x^4\,\mu_n(dx)\le 3\|g\|_\infty^4<\infty$ on every history, so $(\mu_n)_{n\ge1}$ lies in a deterministic compact subset of $(\mathcal P_2(\mathbb R),\mathsf W_2)$. For each fixed $u\in(0,1)$, Chebyshev's inequality and $\int x^2\,\mu_n(dx)\le\|g\|_\infty^2$ bound both endpoints of $J_n(u)-Y_n$ in magnitude by $M_u:=2^{1/2}\|g\|_\infty(1-u)^{-1/2}$. Hence $\{0\in J_n(u)\}\subseteq\{|Y_n|\le M_u\}$, so \mainref{eq:predictive-occupation-local-non-undercoverage} at $h=0$ yields $\limsup_{n\to\infty}P^{\otimes n}(|Y_n|>M_u)\le 1-u$, and sending $u\uparrow1$ (using only arbitrarily large $u\in(1-\alpha_0,1)$) proves tightness of $(Y_n)_{n\ge1}$ under $P^\infty$.

Assume part~(a)(i). From any subsequence of $\mathbb N$, extract a further subsequence along which $(T_n,Y_n,\mu_n)\Rightarrow(T,Y,\mu)$ in $\mathbb R\times\mathbb R\times(\mathcal P_2(\mathbb R),\mathsf W_2)$ under $P^{\otimes n}$, with joint limit law $R_0$. Then $T\sim N(0,1)$ under $R_0$ and $\int x\,\mu(dx)=0$ $R_0$-almost surely.

\paragraph{Step 2: Tilt transfer, width continuity, and application of \mainref{lem:predictive-occupation-gaussian-interval-uniqueness}}
Fix $h\in\mathbb R$, and write $L_{n,h}=dP_{n,h}^{\otimes n}/dP^{\otimes n}=\prod_{j=1}^n\{1+hn^{-1/2}g(X_j)\}$ for $n>h^2\|g\|_\infty^2$. Because $g$ is bounded with $Pg=0$ and $Pg^2=1$, Taylor's theorem gives $\log L_{n,h}=hT_n-\frac12 h^2\mathbb P_ng^2+O_h(n^{-1/2})=hT_n-\frac12 h^2+o_{P^\infty}(1)$, while $E_P(L_{n,h}^2)=(1+h^2/n)^n\le e^{h^2}$ gives uniform integrability and contiguity. Applying \citet[Theorem~6.6]{vanderVaart1998} to bounded continuous functionals on $\mathbb R^2\times\mathcal P_2(\mathbb R)$ shows that $(T_n,Y_n,\mu_n)$ converges in distribution under $P_{n,h}^{\otimes n}$ to the tilted law $dR_h=e^{hT-h^2/2}\,dR_0$.

For $\nu\in\mathcal P_2(\mathbb R)$ and $p\in(0,1)$, write $q_\nu(p)=\inf\{x\in\mathbb R:\nu((-\infty,x])\ge p\}$, and for $u\in(0,1)$ set $m_\nu(u)=\tfrac12[q_\nu\{(1+u)/2\}+q_\nu\{(1-u)/2\}]$ and $r_\nu(u)=\tfrac12[q_\nu\{(1+u)/2\}-q_\nu\{(1-u)/2\}]\ge0$. Each monotone map $q_\nu$ has at most countably many discontinuities on $(0,1)$, so Fubini's theorem yields a deterministic Lebesgue-full set $U_0\subseteq(0,1)$ such that, for every $u\in U_0$, both $(1-u)/2$ and $(1+u)/2$ are $R_0$-almost-sure (and by equivalence $R_h$-almost-sure) continuity points of $q_\mu$. Because weak convergence $\nu_k\to\nu$ gives $q_{\nu_k}(p)\to q_\nu(p)$ at continuity points of $q_\nu$, for every $u\in U_0$ and $h\in\mathbb R$ we obtain $(Y_n+m_{\mu_n}(u)-h,\,r_{\mu_n}(u))\Rightarrow(Y+m_\mu(u)-h,\,r_\mu(u))$ under $P_{n,h}^{\otimes n}$. The Portmanteau closed-set inequality on $\{(x,r)\in\mathbb R\times[0,\infty):|x|\le r\}$ then yields
\begin{equation}\label{eq:predictive-occupation-shift-coverage-inequality}
R_h\bigl\{|Y+m_\mu(u)-h|\le r_\mu(u)\bigr\}
\ge\limsup_{k\to\infty}P_{n_k,h}^{\otimes n_k}\bigl\{h\in J_{n_k}(u)\bigr\}\ge u.
\end{equation}
On $(\mathcal P_2(\mathbb R),\mathsf W_2)$, the quantile map $\nu\mapsto q_\nu\in L^2(0,1)$ is an isometry ($\mathsf W_2^2(\nu,\nu')=\int_0^1\{q_\nu(p)-q_{\nu'}(p)\}^2\,dp$), and taking paired half-differences $r_\nu(u)=\tfrac12[q_\nu\{(1+u)/2\}-q_\nu\{(1-u)/2\}]$ is a bounded linear map from $L^2(0,1)$ to $L^2(0,1)$. Hence $\nu\mapsto\int_0^1 r_\nu(u)^2\,du$ is continuous on $(\mathcal P_2(\mathbb R),\mathsf W_2)$. Since $W_n=\int_0^1 r_{\mu_n}(u)^2\,du$ and $(W_n-1)_+\to0$ in $P^\infty$-probability, we have $\int_0^1 r_\mu(u)^2\,du\le1$ $R_0$-almost surely, and hence $E_{R_h}\int_0^1 r_\mu(u)^2\,du\le1$ for every $h\in\mathbb R$.

Applying \mainref{lem:predictive-occupation-gaussian-interval-uniqueness} with $U=(Y,\mu)$, $C_u=Y+m_\mu(u)$, and $r_u=r_\mu(u)$ gives $Y+m_\mu(u)=T$ and $r_\mu(u)=z_{(1+u)/2}$ for Lebesgue-almost every $u\in(0,1)$, $R_0$-almost surely. Adding and subtracting identifies $Y+q_\mu(p)=T+\Phi_{\mathrm N}^{-1}(p)$ for Lebesgue-almost every $p\in(0,1)$, so the shifted law $Y+\mu$ equals $N(T,1)$ $R_0$-almost surely. Because $\int x\,\mu(dx)=0$, taking expectations yields $Y=T$ and hence $\mu=N(0,1)$ $R_0$-almost surely. Thus $\mathsf W_2(Y-T+\mu,N(0,1))=0$ at every subsequential limit, which proves $\mathsf W_2[\mathcal L_n^*\{n^{1/2}(Q_\infty f-\mathbb P_nf)\},N(0,\sigma^2)]\to0$ in $P^\infty$-probability, establishing (a)(i)~$\Rightarrow$~(a)(ii).

\paragraph{Step 3: Converse, compact uniformity, and Bayesian-bootstrap equivalence}
At any fixed $n\ge1$ and history, write $\Delta_n=\mathsf W_2[\mathcal L_n^*\{n^{1/2}(Q_\infty f-\mathbb P_nf)\},N(0,\sigma^2)]$ in original units, $\delta_n=\Delta_n/\sigma=\mathsf W_2(Y_n-T_n+\mu_n,N(0,1))$, $d_n=Y_n-T_n=n^{1/2}(Q_nf-\mathbb P_nf)/\sigma$, $v_n=\int_{\mathbb R}x^2\,\mu_n(dx)=W_n+\int_0^1 m_{\mu_n}(u)^2\,du$, and $z(u)=z_{(1+u)/2}$ on $u\in(0,1)$ (so $\int_0^1 z(u)^2\,du=1$ and $\int_0^1 m_{\mu_n}(u)\,du=0$). Pairing $(1\pm u)/2$ in the $L^2(0,1)$ quantile isometry from Step~2 gives
\[
\begin{aligned}
\delta_n^2
&=d_n^2+\int_0^1 m_{\mu_n}(u)^2\,du+\int_0^1\{r_{\mu_n}(u)-z(u)\}^2\,du\\
&=d_n^2+v_n+1-2\int_0^1 r_{\mu_n}(u)z(u)\,du
\ge d_n^2+(v_n-W_n)+(W_n^{1/2}-1)^2
\ge d_n^2+(v_n^{1/2}-1)^2,
\end{aligned}
\]
where the first inequality uses Cauchy--Schwarz ($\int_0^1 r_{\mu_n}(u)z(u)\,du\le W_n^{1/2}$) and the second uses $W_n\le v_n$. Suppose (a)(ii) holds, i.e., $\Delta_n\to0$ in $P^\infty$-probability. The paired bound immediately forces $d_n\to0$, $\int_0^1 m_{\mu_n}(u)^2\,du\to0$, $W_n\to1$ (so $(W_n-1)_+\to0$), and $v_n\to1$ in $P^\infty$-probability without any variance ceiling. Fix $\alpha\in(0,1)$ and $M<\infty$, and let $(h_n)$ be any sequence in $[-M,M]$. Since $E_P(L_{n,h_n}^2)=(1+h_n^2/n)^n\le e^{M^2}$, Cauchy--Schwarz transfers convergence in $P^{\otimes n}$-probability to $P_{n,h_n}^{\otimes n}$-probability, so the endpoints of $J_n(1-\alpha)-T_n$ converge to $\pm z_{1-\alpha/2}$ in $P_{n,h_n}^{\otimes n}$-probability, while the bounded Lindeberg central limit theorem gives $T_n-h_n=n^{1/2}(\mathbb P_ng-P_{n,h_n}g)\Rightarrow N(0,1)$ under $P_{n,h_n}^{\otimes n}$. Slutsky's theorem yields $P_{n,h_n}^{\otimes n}\{P_{n,h_n}f\in I_{n,\alpha}(f)\}\to 1-\alpha$; since $(h_n)$ in $[-M,M]$ was arbitrary, $\sup_{|h|\le M}|P_{n,h}^{\otimes n}\{P_{n,h}f\in I_{n,\alpha}(f)\}-(1-\alpha)|\to0$, establishing (a)(ii)~$\Rightarrow$~(a)(i) and the uniform-coverage claim.

To prove (a)(ii)~$\Leftrightarrow$~(a)(iii), realize the Bayesian bootstrap \citep{Rubin1981} conditionally given $X_{1:n}$ via independent unit exponentials $E_1,\ldots,E_n$ as $B_nf=(\sum_{j=1}^n E_jf(X_j))/\sum_{j=1}^n E_j$. Along $P^\infty$-almost every observed trajectory, $\operatorname{Var}_{\mathbb P_n}(f)\to\sigma^2>0$ and $\sup_x|f(x)|\le B_f<\infty$, so the conditional Lindeberg central limit theorem gives $n^{-1/2}\sum_{j=1}^n(E_j-1)\{f(X_j)-\mathbb P_nf\}\Rightarrow N(0,\sigma^2)$ while $n^{-1}\sum_{j=1}^n E_j\to1$ in probability; hence $n^{1/2}(B_nf-\mathbb P_nf)\Rightarrow N(0,\sigma^2)$ conditionally $P^\infty$-almost surely. By the Dirichlet moment formulas \citep[Theorems~3--4]{Ferguson1973}, its conditional second moment is $n\operatorname{Var}_{\mathbb P_n}(f)/(n+1)\to\sigma^2$ almost surely, upgrading convergence to $\mathsf W_2[\mathcal L_n^*\{n^{1/2}(B_nf-\mathbb P_nf)\},N(0,\sigma^2)]\to0$ $P^\infty$-almost surely. The triangle inequality in $\mathsf W_2$ proves (ii)~$\Leftrightarrow$~(iii).

\paragraph{Step 4: Part~(b) under the predictive-variance ceiling}
Pairing the quantiles of $\mu_n$ at $(1+u)/2$ and $(1-u)/2$ gives
\[
W_n
=\int_0^1 r_{\mu_n}(u)^2\,du
\le\int_0^1\bigl\{m_{\mu_n}(u)^2+r_{\mu_n}(u)^2\bigr\}\,du
=\int_{\mathbb R}x^2\,\mu_n(dx)
=\frac n{a+n+1}\operatorname{Var}_{Q_n}(g)-D_n,
\]
using \eqref{eq:predictive-occupation-standardized-variance-identity}, which is \mainref{eq:predictive-occupation-width-covariance-bound}. Under \mainref{eq:predictive-occupation-one-sided-variance-ceiling}, $W_n\le 1+o_{P^\infty}(1)$, so $(W_n-1)_+\to0$ in $P^\infty$-probability automatically. If~(iv) holds, \mainref{lem:predictive-occupation-conditional-gaussian-limit} gives $\mathsf W_2[\mathcal L_n^*\{n^{1/2}(Q_\infty f-Q_nf)\},N(0,\sigma^2)]\to0$ in $P^\infty$-probability, and shifting by $n^{1/2}(Q_nf-\mathbb P_nf)=o_{P^\infty}(1)$ yields~(ii). Conversely, put $t_n=\min\{1,(\delta_n^2-d_n^2)^{1/2}\}\in[0,1]$, $c_n=n/(a+n+1)$, and $V_n=\operatorname{Var}_{Q_n}(f)$. By Step~3, $(1-v_n^{1/2})_+\le t_n$, so $(1-v_n)_+\le 2t_n-t_n^2\le 2\delta_n$ and $(\sigma^2-\sigma^2v_n)_+\le\sigma^2(2t_n-t_n^2)\le 2\sigma\Delta_n$. Multiplying \eqref{eq:predictive-occupation-standardized-variance-identity} by $\sigma^2$ gives $\sigma^2v_n=c_nV_n-\Omega_n(f)$, equivalently the bookkeeping identity $\Omega_n(f)+(1-c_n)V_n+(\sigma^2-V_n)_+=(V_n-\sigma^2)_++\sigma^2(1-v_n)$. Since all three left-hand terms are nonnegative and $|V_n-\sigma^2|=(V_n-\sigma^2)_++(\sigma^2-V_n)_+$, both cases $V_n\ge\sigma^2$ and $V_n<\sigma^2$ yield
\[
\max\bigl\{\Omega_n(f),\,|\operatorname{Var}_{Q_n}(f)-\sigma^2|\bigr\}
\le\bigl[\operatorname{Var}_{Q_n}(f)-\sigma^2\bigr]_++\sigma^2(2t_n-t_n^2)
\le\bigl[\operatorname{Var}_{Q_n}(f)-\sigma^2\bigr]_++2\sigma\Delta_n.
\]
Hence (a)(ii) ($\Delta_n\to0$ in $P^\infty$-probability) together with \mainref{eq:predictive-occupation-one-sided-variance-ceiling} forces $n^{1/2}(Q_nf-\mathbb P_nf)\to0$, $\Omega_n(f)\to0$, and $\operatorname{Var}_{Q_n}(f)\to\sigma^2$ in $P^\infty$-probability, proving (ii)~$\Rightarrow$~(iv). Since Step~3 already equates~(ii) with~(iii) and shows that~(ii) implies \mainref{eq:predictive-occupation-local-non-undercoverage} (and compact-shift uniformity) at every $\alpha\in(0,1)$, fix any $\alpha_0\in(0,1)$ and any set $D\subseteq(0,1)$ with $(0,\alpha_0)\subseteq\overline D$; it remains only to prove that \mainref{eq:predictive-occupation-one-sided-variance-ceiling} together with \mainref{eq:predictive-occupation-local-non-undercoverage} for every fixed $h\in\mathbb R$ and every $\alpha\in D$ implies~(ii).

Define $\mathcal G\subset\mathcal P_2(\mathbb R)$ as the class of probability laws $\nu$ admitting a joint law of $(X,A,Z)$ with $X\sim\nu$, $A\in[0,1]$ almost surely, $Z\sim N(0,1)$ independent of $(X,A)$, and $X+(1-A)^{1/2}Z\sim N(0,1)$. Writing $X=\{X+(1-A)^{1/2}Z\}-(1-A)^{1/2}Z$ puts $X\in L^2$ for every $\nu\in\mathcal G$, and independence gives $E(X)=0$ and $E(X^2)=E(A)\le1$, so indeed $\mathcal G\subset\mathcal P_2(\mathbb R)$. Moreover, $\mathcal G$ is closed under weak convergence (hence in $\mathsf W_2$): if $\nu_m\in\mathcal G$ converges weakly to $\nu$ with realizations $(X_m,A_m,Z_m)$, tightness in $\mathbb R\times[0,1]\times\mathbb R$ yields a subsequential weak limit $(X,A,Z)$ with $X\sim\nu$, $A\in[0,1]$ almost surely, $Z\sim N(0,1)$ independent of $(X,A)$ (by factorization of joint characteristic functions), and $X+(1-A)^{1/2}Z\sim N(0,1)$ by continuous mapping.

Take any deterministic sequence of starting histories $x_{1:n_k}$ ($n_k\to\infty$) satisfying $[\operatorname{Var}_{Q_{n_k}}(g)-1]_+\to0$; write $n=n_k$ for brevity. Put $N_n=n+n^2$ and $\xi_{n,i}=n^{1/2}(Q_{i+1}-Q_i)g=n^{1/2}\gamma_{i+1}\{K_ig(X_{i+1})-Q_ig\}$ for $i\ge n$, and split $n^{1/2}(Q_\infty-Q_n)g=S_n+R_n$ with $S_n=\sum_{i=n}^{N_n-1}\xi_{n,i}$ and $R_n=\sum_{i=N_n}^\infty\xi_{n,i}$. By martingale orthogonality and $\operatorname{Var}_{Q_i}(K_ig)\le\operatorname{Var}_{Q_i}(g)\le\|g\|_\infty^2$,
\[
\mathsf E_n^*(R_n^2)
\le n\|g\|_\infty^2\sum_{i=N_n}^\infty\frac{1}{(a+i+1)^2}
\le\frac{n\|g\|_\infty^2}{a+N_n}
\le\frac{\|g\|_\infty^2}{n}\longrightarrow0,
\]
uniformly across all starting histories. For the finite row $(\xi_{n,i})_{n\le i<N_n}$, its predictable variance sum $A_n:=n\sum_{i=n}^{N_n-1}\gamma_{i+1}^2\operatorname{Var}_{Q_i}(K_ig)$ satisfies $0\le A_n\le\|g\|_\infty^2$ deterministically because $n\sum_{i=n}^\infty\gamma_{i+1}^2\le n/(a+n)<1$. Using $\operatorname{Var}_{Q_i}(K_ig)\le\operatorname{Var}_{Q_i}(g)$ and $|\operatorname{Var}_{Q_i}(g)-\operatorname{Var}_{Q_n}(g)|\le|Q_ig^2-Q_ng^2|+2\|g\|_\infty|Q_ig-Q_ng|$, \eqref{eq:predictive-occupation-continuation-doob-coordinate-bound} applied to $g^2$ and $g$ yields
\[
\mathsf E_n^*(A_n-1)_+
\le\bigl[\operatorname{Var}_{Q_n}(g)-1\bigr]_++\mathsf E_n^*\sup_{i\ge n}\bigl|\operatorname{Var}_{Q_i}(g)-\operatorname{Var}_{Q_n}(g)\bigr|
\le\bigl[\operatorname{Var}_{Q_n}(g)-1\bigr]_++\frac{6\|g\|_\infty^2}{(a+n)^{1/2}}\longrightarrow0.
\]
Set $\rho_n=(1-A_n)_+\in[0,1]$, which is $\mathcal F_{N_n}$-measurable, and on an extended probability space append $n$ independent fair signs $\varepsilon_1,\ldots,\varepsilon_n\in\{-1,1\}$ independent of $\mathcal F_{N_n}$ via $\eta_{n,j}=(\rho_n/n)^{1/2}\varepsilon_j$ ($1\le j\le n$). The augmented finite martingale-difference row $(\xi_{n,n},\ldots,\xi_{n,N_n-1},\eta_{n,1},\ldots,\eta_{n,n})$ has maximal increment bounded deterministically by $\max(2\|g\|_\infty,1)n^{-1/2}\to0$ and predictable variance sum $A_n+\rho_n=\max(A_n,1)$, which is bounded deterministically by $\max(\|g\|_\infty^2,1)$ and tends to $1$ in $\mathsf P_n^*$-probability because $(A_n-1)_+\to0$. By \eqref{eq:predictive-occupation-scalar-martingale-clt} in \Cref{sec:predictive-occupation-a-bounded-increment-hilbert-martingale-limit}, $S_n+\rho_n^{1/2}S'_n\Rightarrow N(0,1)$, where $S'_n=n^{-1/2}\sum_{j=1}^n\varepsilon_j\Rightarrow Z\sim N(0,1)$ is independent of $(S_n,A_n)$. Since $(S_n,A_n,S'_n)$ is tight ($\mathsf E_n^*(S_n^2)=\mathsf E_n^*(A_n)\le\|g\|_\infty^2$ and $A_n\in[0,\|g\|_\infty^2]$), every subsequential weak limit $(X,A,Z)$ satisfies $A\in[0,1]$ almost surely (as $A_n\ge0$ and $(A_n-1)_+\to0$), $Z\sim N(0,1)$ independent of $(X,A)$, and $X+(1-A)^{1/2}Z\sim N(0,1)$, so $\mathcal L(X)\in\mathcal G$. Because $\mathsf E_n^*(R_n^2)\to0$ and \eqref{eq:predictive-occupation-uniform-fourth-moment} keeps $\int x^4\,\mu_n(dx)\le 3\|g\|_\infty^4$ on every history, every subsequential $\mathsf W_2$-limit of $(\mu_n)$ lies in $\mathcal G$; compactness of $\{\nu:\int x^4\,d\nu\le 3\|g\|_\infty^4\}$ in $(\mathcal P_2(\mathbb R),\mathsf W_2)$ therefore forces $\operatorname{dist}_{\mathsf W_2}(\mu_n,\mathcal G):=\inf_{\nu\in\mathcal G}\mathsf W_2(\mu_n,\nu)\to0$.

To transfer this to random histories under \mainref{eq:predictive-occupation-one-sided-variance-ceiling}, note that $\nu\mapsto\operatorname{dist}_{\mathsf W_2}(\nu,\mathcal G)$ is $1$-Lipschitz on $(\mathcal P_2(\mathbb R),\mathsf W_2)$ and hence Borel. If $\operatorname{dist}_{\mathsf W_2}(\mu_n,\mathcal G)$ did not converge to zero in $P^\infty$-probability, there would exist $\varepsilon,\delta>0$ and a subsequence $(m_k)$ with $P^{\otimes m_k}\{\operatorname{dist}_{\mathsf W_2}(\mu_{m_k},\mathcal G)>\varepsilon\}\ge\delta$; passing to a further subsequence $(n_k)$ with $P^{\otimes n_k}\{[\operatorname{Var}_{Q_{n_k}}(g)-1]_+>1/k\}<\delta/2$ would make $\{\operatorname{dist}_{\mathsf W_2}(\mu_{n_k},\mathcal G)>\varepsilon,\,[\operatorname{Var}_{Q_{n_k}}(g)-1]_+\le 1/k\}$ nonempty for every $k$, and choosing one deterministic prefix $x_{1:n_k}$ in each would contradict the deterministic-prefix limit above. Hence $\operatorname{dist}_{\mathsf W_2}(\mu_n,\mathcal G)\to0$ in $P^\infty$-probability.

Now put $\beta=\alpha_0\in(0,1)$, $u_0=1-\beta\in(0,1)$, and $z=q_{u_0}=z_{1-\beta/2}>0$ (writing $q_u=z_{(1+u)/2}$ as in \mainref{lem:predictive-occupation-gaussian-interval-uniqueness}). By nesting from the opening paragraph, \mainref{eq:predictive-occupation-local-non-undercoverage} holds for every fixed $h\in\mathbb R$ and every $\alpha\in(0,\alpha_0)$ (i.e., $u\in(u_0,1)$). By Step~1's tightness at $h=0$ (which uses only $u\uparrow1$ inside $(u_0,1)$), from any subsequence of $\mathbb N$ we extract a further subsequence $(n_k)$ along which $(T_{n_k},Y_{n_k},\mu_{n_k})\Rightarrow(T,Y,\mu)$ under $P^{\otimes n_k}$, with joint law $R_0$ and $T\sim N(0,1)$. Because $\operatorname{dist}_{\mathsf W_2}(\mu_n,\mathcal G)\to0$ in $P^\infty$-probability and $\mathcal G$ is $\mathsf W_2$-closed, $\mu\in\mathcal G$ $R_0$-almost surely. Step~2's contiguity, Fubini, and Portmanteau arguments yield the tilted laws $dR_h=e^{hT-h^2/2}\,dR_0$ and \eqref{eq:predictive-occupation-shift-coverage-inequality} for every $h\in\mathbb R$ and every $u\in U_0\cap(u_0,1)$, a Lebesgue-full subset of $(u_0,1)$.

For any $\nu\in\mathcal G$ realized by $(X,A,Z)$ with $X+(1-A)^{1/2}Z\sim N(0,1)$, pairing $(1\pm u)/2$ via $\{(x-y)/2\}^2\le(x^2+y^2)/2$, changing variables to $A_\beta=(0,\beta/2)\cup(1-\beta/2,1)$ (Lebesgue measure $\beta$), and applying $x^2\le z^2+(x^2-z^2)_+$ together with conditional Jensen for the convex function $\phi_z(x)=(x^2-z^2)_+$ give
\[
\int_{u_0}^1 r_\nu(u)^2\,du
\le\int_{A_\beta}q_\nu(p)^2\,dp
\le\beta z^2+E\bigl\{(X^2-z^2)_+\bigr\}
\le\beta z^2+E\bigl\{(Z^2-z^2)_+\bigr\}
=\int_{u_0}^1 q_u^2\,du,
\]
using $\Pr(|Z|>z)=\beta$ so $E(Z^2\,1_{\{|Z|>z\}})=\beta z^2+E\{(Z^2-z^2)_+\}$. For any $x\in\mathbb R$ and $a\in[0,1)$, let $W=x+(1-a)^{1/2}Z\sim N(x,1-a)$: if $|x|\le z$, then $\phi_z(x)=0<E\{\phi_z(W)\}$ since $\Pr(|W|>z)>0$; if $|x|>z$, then $\phi_z(w)\ge w^2-z^2=\phi_z(x)+2x(w-x)+(w-x)^2$ for all $w\in\mathbb R$ gives $E\{\phi_z(W)\}-\phi_z(x)\ge E\{(W-x)^2\}=1-a>0$. Thus $E[\phi_z\{X+(1-A)^{1/2}Z\}\mid X,A]-\phi_z(X)>0$ everywhere on $\{A<1\}$, so equality in the chain above forces $\Pr(A<1)=0$, hence $A=1$ almost surely and $\nu=\mathcal L(X)=N(0,1)$.

Define filled intervals on $u\in(0,1)$ by $(C_u,r_u)=(T,q_u)$ for $0<u\le u_0$ and $(C_u,r_u)=(Y+m_\mu(u),r_\mu(u))$ for $u_0<u<1$; these are finite, jointly measurable functions of $(T,Y,\mu)$ independent of $h$, and \mainref{lem:predictive-occupation-gaussian-interval-uniqueness} requires no nesting. For every $h\in\mathbb R$, $R_h(|C_u-h|\le r_u)=u$ for $u\in(0,u_0]$ since $T\sim N(h,1)$ under $R_h$, and $R_h(|C_u-h|\le r_u)\ge u$ for $u\in U_0\cap(u_0,1)$ by \eqref{eq:predictive-occupation-shift-coverage-inequality}. Because $\mu\in\mathcal G$ $R_0$-almost surely (hence $R_h$-almost surely by mutual equivalence), the tail bound gives
\[
\int_0^1 r_u^2\,du
=\int_0^{u_0}q_u^2\,du+\int_{u_0}^1 r_\mu(u)^2\,du
\le\int_0^{u_0}q_u^2\,du+\int_{u_0}^1 q_u^2\,du
=1
\]
$R_h$-almost surely, so $E_{R_h}\int_0^1 r_u^2\,du\le1$ for every $h\in\mathbb R$. Applying \mainref{lem:predictive-occupation-gaussian-interval-uniqueness} with $U=(Y,\mu)$ yields $C_u=T$ and $r_u=q_u$ for Lebesgue-almost every $u\in(0,1)$, $R_0$-almost surely. On $(u_0,1)$, $r_\mu(u)=q_u$ almost everywhere forces $\int_{u_0}^1 r_\mu(u)^2\,du=\int_{u_0}^1 q_u^2\,du$ and hence equality in the tail-width chain above, so $\mu=N(0,1)$ $R_0$-almost surely by the strictness criterion. Consequently $m_\mu(u)=0$ on $(0,1)$, and $Y+m_\mu(u)=C_u=T$ for almost every $u\in(u_0,1)$ gives $Y=T$ $R_0$-almost surely. Thus $\mathsf W_2(Y-T+\mu,N(0,1))=0$ at every subsequential limit, establishing~(ii) and completing part~(b).
\end{proof}

\subsection{Necessity counterexamples: four-point inefficiency, stopped Brownian urn, and clipped-normal rule}\label{sec:predictive-occupation-single-level-counterexample-proof}

\begin{proof}[\proofof{\mainref{prop:predictive-occupation-four-point-inefficiency}}]
Write $d=(t+1)/2$, $v=(t-1)^2/4$, and $m(x)=Kf(x)=d\,\operatorname{sgn}(x)$. Because $Q_0$ is uniform on $E=\{-t,-1,1,t\}$ and $K$ preserves $\operatorname{sgn}(x)$ while replacing $|x|$ by a uniform draw from $\{1,t\}$, induction in \mainref{eq:predictive-occupation-harmonic-update} keeps the conditional distribution of $|X|$ given each sign uniform on $\{1,t\}$ under $Q_i$, so $Q_iK=Q_i$ on every finite history. Both $Q_0$ and $P$ assign positive mass to all four states.

Under $P$, direct evaluation gives $Pf=Pm=0$, $\sigma^2=Pf^2=t$, $P(fm)=d\{P(|X|=t)\cdot t+P(|X|=1)\cdot 1\}=d\cdot 2t/(t+1)=t$, $Pm^2=d^2=t+v$, and $P(m-f)^2=v$. Along the local tilts \mainref{eq:predictive-occupation-local-score-family}, $P_{n,h}m=Pm+hn^{-1/2}P(fm)/\sigma=h(t/n)^{1/2}=P_{n,h}f$ exactly. Let $N_+=\sum_{j=1}^n 1_{\{X_j>0\}}$ be the observed count of positive draws. Then $Q_n(\{1,t\})=p_n:=(a/2+N_+)/(a+n)$, so $Q_nf=d(2p_n-1)=n\mathbb P_nm/(a+n)$. Since $m$ is bounded with $P_{n,h}m=P_{n,h}f$ and $\operatorname{Var}_{P_{n,h}}(m)\to d^2$, the triangular-array Lindeberg central limit theorem yields
\[
n^{1/2}(Q_nf-P_{n,h}f)\Rightarrow N(0,d^2)\qquad\text{under }P_{n,h}^{\otimes n}.
\]
Under continuation $\mathsf P_n^*$, the sign sequence follows an unsmoothed two-color P\'olya urn with initial weights $(a/2+N_+,a/2+n-N_+)$, so its limiting positive mass $U$ has conditional law $\operatorname{Beta}(a/2+N_+,a/2+n-N_+)$ and $Q_\infty f=d(2U-1)$. Representing $U=G_1/(G_1+G_2)$ by independent gamma variables and applying the central limit theorem and delta method show that, because $p_n\to1/2$ in $P_{n,h}^{\otimes n}$-probability, $\mathcal L_n^*\{n^{1/2}(Q_\infty f-Q_nf)\}\Rightarrow N(0,d^2)$ in $P_{n,h}^{\otimes n}$-probability; combining weak convergence with exact conditional second-moment convergence $n\operatorname{Var}_n^*(Q_\infty f)=4d^2p_n(1-p_n)n/(a+n+1)\to d^2$ upgrades the limit to $\mathsf W_2[\mathcal L_n^*\{n^{1/2}(Q_\infty f-Q_nf)\},N(0,d^2)]\to0$ in $P_{n,h}^{\otimes n}$-probability. Continuity of the limiting quantiles and Slutsky's theorem therefore give $P_{n,h}^{\otimes n}\{P_{n,h}f\in I_{n,\alpha}(f)\}\to1-\alpha$ for every fixed $h\in\mathbb R$ and $\alpha\in(0,1)$.

Under $P^\infty$, $n^{1/2}(Q_nf-\mathbb P_nf)=n^{1/2}\mathbb P_n(m-f)+O(n^{-1/2})\Rightarrow N(0,v)$ since $P(m-f)=0$ and $P(m-f)^2=v$. Because $Q_n$ gives uniform magnitude conditional on sign, $Q_n(f^2)=(1+t^2)/2=d^2+v=t+2v$, so $\operatorname{Var}_{Q_n}(f)=t+2v-(Q_nf)^2\to t+2v$ in $P^\infty$-probability. Meanwhile, $\operatorname{Var}_n^*(Q_\infty f)=4d^2p_n(1-p_n)/(a+n+1)$, so \mainref{eq:predictive-occupation-exact-covariance-loss} gives
\[
\Omega_n(f)=\frac n{a+n+1}\bigl\{t+2v-(Q_nf)^2-4d^2p_n(1-p_n)\bigr\}
=\frac{nv}{a+n+1}\longrightarrow v>0.
\]
Finally, $\mathsf W_2$-continuity of the reported squared half-width gives $W_n\to d^2/\sigma^2=d^2/t=1+v/t=(t+1)^2/(4t)>1$ in $P^\infty$-probability, which diverges as $t\to\infty$.
\end{proof}

\paragraph{General fixed-partition criterion, zero-loss projection, and finite-sample calculation}
More generally, let $f:E\to\mathbb R$ be a bounded scalar feature with $\sigma^2=\operatorname{Var}_P(f)>0$, let $(A_1,\ldots,A_J)$ be a finite Borel partition with $Q_0(A_j)>0$ for every $j$ (allowing cells with $P(A_j)=0$), set $K(x,\cdot)=Q_0(\cdot\mid A_j)$ on $A_j$ (keeping the common conditional base on every history), and write $m=Kf$ with $V=\operatorname{Var}_P(m)>0$. Then $Q_nf=(aQ_0f+n\mathbb P_nm)/(a+n)$ and the limiting cell weights are Dirichlet with parameters $aQ_0(A_j)+N_{n,j}$. Writing $c_j=Q_0(f\mid A_j)$ and representing those weights as $W_j=G_j/S_n$ with independent $G_j\sim\operatorname{Gamma}\{aQ_0(A_j)+N_{n,j},1\}$ and $S_n=\sum_{j=1}^J G_j$, the identity $\sum_{j=1}^J(c_j-Q_nf)\{aQ_0(A_j)+N_{n,j}\}=0$ gives
\[
n^{1/2}(Q_\infty f-Q_nf)
=\frac{a+n}{S_n}\cdot\frac{n^{1/2}}{a+n}\sum_{j=1}^J(c_j-Q_nf)\bigl\{G_j-aQ_0(A_j)-N_{n,j}\bigr\}.
\]
Under $P_{n,h}^{\otimes n}$ for any fixed $h\in\mathbb R$, any cell with $P(A_j)=0$ has $N_{n,j}=0$ almost surely and a fixed $O(1)$-variance coordinate $G_j\sim\operatorname{Gamma}\{aQ_0(A_j),1\}$, so its scaled fluctuation $n^{-1/2}\{G_j-aQ_0(A_j)\}$ vanishes in $L^2(\mathsf P_n^*)$ and drops out of the limit; on cells with $P(A_j)>0$, $N_{n,j}/n\to P(A_j)>0$ in $P_{n,h}^{\otimes n}$-probability, so the independent-gamma central limit theorem with $S_n/(a+n)\to1$ and $Q_nf\to Pm$, together with exact conditional second-moment convergence $n\operatorname{Var}_n^*(Q_\infty f)=\{n/(a+n+1)\}\operatorname{Var}_{Q_n}(m)\to V$ in $P_{n,h}^{\otimes n}$-probability, gives $\mathcal L_n^*\{n^{1/2}(Q_\infty f-Q_nf)\}\to N(0,V)$ in $\mathsf W_2$ in $P_{n,h}^{\otimes n}$-probability for every $h\in\mathbb R$. Under $P_{n,h}^{\otimes n}$ for any fixed $h\in\mathbb R$, if $Pm\ne Pf$ then $Q_nf\to Pm\ne Pf=\lim_n P_{n,h}f$ while the interval half-width is $O_p(n^{-1/2})$, so coverage tends to zero at that very $h$; if $Pm=Pf$, then $n^{1/2}(Q_nf-P_{n,h}f)\Rightarrow N[h\{\operatorname{Cov}_P(m,f)-\sigma^2\}/\sigma,\,V]$. Because shifting a centered normal variable strictly reduces the mass of any symmetric interval, attaining $\liminf_{n\to\infty}P_{n,h}^{\otimes n}\{P_{n,h}f\in I_{n,\alpha}(f)\}\ge 1-\alpha$ at even a single prespecified nonzero tilt $h\ne0$ and a single interior level $\alpha\in(0,1)$ (and equivalently for every $h\in\mathbb R$ and every $\alpha\in(0,1)$) holds if and only if $Pm=Pf$ and $\operatorname{Cov}_P(m,f)=\sigma^2$. Testing $h=0$ alone cannot detect $\operatorname{Cov}_P(m,f)\ne\sigma^2$: for uniform $P=Q_0$ on $\{-3,-1,1,3\}$, $f(x)=x$, and within-sign uniform magnitude refresh, $m(x)=2\operatorname{sgn}(x)$ has $Pm=Pf=0$ and $V=4>0$, giving limiting coverage $1-\alpha$ at $h=0$ even though $\operatorname{Cov}_P(m,f)=4\ne 5=\sigma^2$.

When the calibration identities $Pm=Pf$ and $\operatorname{Cov}_P(m,f)=\sigma^2$ hold, $V=\sigma^2+P(m-f)^2$, $\Omega_n(f)\to D:=\sum_{j=1}^J P(A_j)\operatorname{Var}_{Q_0(\cdot\mid A_j)}(f)$, and $\operatorname{Var}_{Q_n}(f)-\sigma^2\to P(m-f)^2+D$, separating the efficiency penalty from covariance loss. In particular, $m=f$ $P$-almost surely can coexist with $D>0$: choose cells $(A_1,\ldots,A_J)$ with $Q_0(A_j)>0$ such that the cell means $c_j=Q_0(f\mid A_j)$ are not all equal, $\operatorname{Var}_{Q_0(\cdot\mid A_j)}(f)>0$ on at least one cell $A_j$, and each cell $A_j$ contains a point $x\in A_j$ with $f(x)=c_j$; then let $P$ concentrate within each $A_j$ on $\{x\in A_j:f(x)=c_j\}$ with $P(A_j)>0$ for all $j$ so that $\sigma^2=\operatorname{Var}_P(f)>0$ and $D=\sum_{j=1}^J P(A_j)\operatorname{Var}_{Q_0(\cdot\mid A_j)}(f)>0$. Then $P(m-f)^2=0$ and $V=\sigma^2$, so $W_n\to1$ and part~(a) of \mainref{thm:predictive-occupation-local-coverage-converse} holds, yet $\operatorname{Var}_{Q_n}(f)\to\sigma^2+D>\sigma^2$ and $\Omega_n(f)\to D>0$, showing directly why efficient reported width alone leaves covariance loss unidentified whereas the predictive-variance ceiling \mainref{eq:predictive-occupation-one-sided-variance-ceiling} forces both $P(m-f)^2$ and $D$ to vanish.

For global uniformity beyond local contiguity, put $g=(f-Pf)/\sigma$ and define the score-tilted family directly by $dP_c=(1+cg)\,dP$ for all slopes $c\in\mathbb R$ with $1+cg\ge0$ $P$-almost surely (whereas the local sufficient cutoff $n>h^2\|g\|_\infty^2$ at $h=n^{1/2}c$ restricts to $|c|\|g\|_\infty<1$ and can exclude valid boundary or asymmetric slopes). Because $g$ is bounded with $Pg=0$ and $Pg^2=1$, the full valid slope domain is a compact interval containing $0$ in its interior, and the identities $Pm=Pf$ and $\operatorname{Cov}_P(m,f)=\sigma^2$ give $P_cm=P_cf$ identically on that domain. More generally, for this fixed finite partition, base $Q_0$, and bounded feature $f$, let $\mathcal R$ be any nonempty family of sampling laws $R$ on $E$ satisfying $Rm=Rf$ (in particular, $\{P_c:c\in\mathcal C\}$ for any nonempty set $\mathcal C$ of valid slopes under the two identities). Then uniform exact calibration
\[
\sup_{R\in\mathcal R}\sup_{\alpha\in(0,1)}
\bigl|R^{\otimes n}\bigl\{Rf\in I_{n,\alpha}(f)\bigr\}-(1-\alpha)\bigr|
\longrightarrow0
\]
holds if and only if $\inf_{R\in\mathcal R}\operatorname{Var}_R(m)>0$. For sufficiency, suppose $\inf_{R\in\mathcal R}\operatorname{Var}_R(m)\ge v_0>0$. Given any sequence $(R_n)$ in $\mathcal R$, pass to a subsequence along which the probabilities of the grouped level sets of $m$ converge (possibly with zero limits) and $\operatorname{Var}_{R_n}(m)\to v\ge v_0>0$. Because $K$ fixes $m$ and $m^2$ on every cell and $Q_if=Q_im$, we have $Q_nf=(aQ_0f+n\mathbb P_nm)/(a+n)$, so bounded empirical concentration gives $\operatorname{Var}_{Q_n}(m)=\operatorname{Var}_{\mathbb P_n}(m)+O(n^{-1})\to v$ in $R_n^{\otimes n}$-probability, while the bounded triangular-array central limit theorem yields $n^{1/2}(Q_nf-R_nf)\Rightarrow N(0,v)$ under $R_n^{\otimes n}$. Under continuation from $Q_n$, the pushforward $m_*Q_i$ evolves as an unsmoothed P\'olya urn on the distinct values of $m$ with zero covariance loss for $m$, so the deterministic-history Gaussian limit of \Cref{sec:predictive-occupation-the-conditional-gaussian-limit-and-future-occupation} (\mainref{lem:predictive-occupation-conditional-gaussian-limit}) gives $\mathsf W_2[\mathcal L_n^*\{n^{1/2}(Q_\infty f-Q_nf)\},N(0,v)]\to0$ in $R_n^{\otimes n}$-probability without requiring positive limiting cell masses. Continuity of the $N(0,v)$ quantiles gives $R_n^{\otimes n}\{R_nf\in I_{n,\alpha}(f)\}\to1-\alpha$ for each fixed $\alpha\in(0,1)$. For any $\varepsilon>0$, a finite grid $0=\alpha_0<\alpha_1<\cdots<\alpha_M=1$ of mesh at most $\varepsilon$ together with nesting of the closed equal-tailed intervals and the trivial bounds $0$ and $1$ at the ends gives $\limsup_{n\to\infty}\sup_{\alpha\in(0,1)}|R_n^{\otimes n}\{R_nf\in I_{n,\alpha}(f)\}-(1-\alpha)|\le\varepsilon$ (without asserting uniform convergence of extreme quantiles); letting $\varepsilon\downarrow0$ and applying the subsequence principle yield uniformity over $\mathcal R\times(0,1)$. Conversely, suppose $\inf_{R\in\mathcal R}\operatorname{Var}_R(m)=0$. If $m$ takes only one value, $I_{n,\alpha}(f)$ is a singleton with coverage $1$ of $Rf$; otherwise the distinct cell means have minimum gap $\delta>0$, and for independent $X,X'\sim R$,
\[
1-\max_b R(m=b)
\le R^{\otimes 2}\{m(X)\ne m(X')\}
\le\frac{2\operatorname{Var}_R(m)}{\delta^2}.
\]
Choosing $R_n\in\mathcal R$ with $\operatorname{Var}_{R_n}(m)=o(n^{-1})$ and letting $b_n$ attain $\max_b R_n(m=b)$, a union bound gives an event of $R_n^{\otimes n}$-probability $1-o(1)$ on which $m(X_1)=\cdots=m(X_n)=b_n$. Grouping the Dirichlet parameters by equal cell means yields the deterministic grouped Dirichlet parameter measure $a\,m_*Q_0+n\delta_{b_n}$ on that event (even when several cells share $b_n$), making the entire continuation interval $I_{n,\alpha}(f)$ deterministic there; hence for any fixed $\alpha\in(0,1)$ coverage of $R_nf$ is within $o(1)$ of either $0$ or $1$, keeping $|R_n^{\otimes n}\{R_nf\in I_{n,\alpha}(f)\}-(1-\alpha)|\ge\min(\alpha,1-\alpha)-o(1)$ and ruling out uniform exact coverage (without necessarily ruling out conservative coverage). In \mainref{prop:predictive-occupation-four-point-inefficiency}, $g=f/t^{1/2}$ gives the full valid slope domain $|c|\le t^{-1/2}$, on which $\operatorname{Var}_{P_c}(m)=d^2-tc^2\ge d^2-1>0$, so that four-point example calibrates uniformly over the entire valid score interval and all $\alpha\in(0,1)$; likewise, in the zero-loss projection example below, all valid slopes $|c|\le(2\varepsilon)^{1/2}$ satisfy $\operatorname{Var}_{P_c}(m)=1-2\varepsilon c^2\ge 1-4\varepsilon^2>0$. These uniformity conclusions are specific to the fixed-partition class and carry no implication for arbitrary adaptive rules or statistical efficiency.

The same fixed-partition framework also yields calibrated inefficient intervals with zero covariance loss ($D=0$). Take $E=\{-1,0,1\}\times\{-1,1\}$, $S=\{-1,1\}\times\{-1,1\}$, $f(x^{(1)},x^{(2)})=x^{(1)}$, and $Q_0$ uniform on $S$, and define the deterministic projection $\pi:E\to S$ by $\pi(0,s)=(s,s)$ and $\pi(x)=x$ for $x\in S$, with kernel $K(x,\cdot)=\delta_{\pi(x)}$. Partitioning $E$ into the four inverse images $A_z=\pi^{-1}(\{z\})$ ($z\in S$) gives $Q_0(A_z)=1/4>0$ and $Q_0(\cdot\mid A_z)=\delta_z$ on each cell, so $K(x,\cdot)=Q_0(\cdot\mid A_z)$ for $x\in A_z$ (every cell has zero within-cell base variance, hence $D=0$). Under $P$, let a generic draw $X=(X^{(1)},X^{(2)})$ have $X^{(1)}\in\{-1,0,1\}$ with masses $(\varepsilon,1-2\varepsilon,\varepsilon)$ ($\varepsilon\in(0,1/2)$) independent of fair $X^{(2)}\in\{-1,1\}$. Then $P(A_z)>0$ for every $z\in S$, $Pf=0$, $\sigma^2=2\varepsilon$, and $m(X)=Kf(X)=X^{(1)}+1_{\{X^{(1)}=0\}}X^{(2)}\in\{-1,1\}$ satisfies $Pm=0$, $P(fm)=2\varepsilon=\sigma^2$, and $V=\operatorname{Var}_P(m)=1$. Because $K$ fixes every point of $S=\operatorname{supp}(Q_0)$ and maps $E$ into $S$, induction in \mainref{eq:predictive-occupation-harmonic-update} keeps $\operatorname{supp}(Q_i)\subseteq S$ and $Q_iK=Q_i$ on every history, and continuation from $Q_n$ is an unsmoothed P\'olya urn on $S$, so $\Omega_n(f)=0$ identically. Applying the fixed-partition criterion above (equivalently, noting that $Q_n$ is the P\'olya--Dirichlet predictive of the projected i.i.d.\ sample $\pi(X_1),\ldots,\pi(X_n)$ and each local tilt \mainref{eq:predictive-occupation-local-score-family} reweights only by $x^{(1)}$, so $P_{n,h}m=P_{n,h}f$) yields exact limiting coverage at every level and fixed $h$, even though $\Omega_n(f)=0$, $\operatorname{Var}_{Q_n}(f)\to1>2\varepsilon$, $W_n\to(2\varepsilon)^{-1}>1$, and $n^{1/2}(Q_nf-\mathbb P_nf)\Rightarrow N(0,1-2\varepsilon)$.

For the finite-sample check in panel~C of \mainref{fig:predictive-occupation-coverage} at $t=3$, $h=0$, and $a=2$, we have $K=N_+\sim\operatorname{Bin}(n,1/2)$, $U\mid(K=k)\sim\operatorname{Beta}(k+1,n-k+1)$, and $Q_\infty f=4U-2$, whose equal-tailed interval contains $Pf=0$ if and only if $\alpha/2\le\Pr(U\le 1/2\mid K=k)\le 1-\alpha/2$ (identical to the full unsmoothed two-color P\'olya urn at $p=q_0=1/2$). Weighting this indicator by $\Pr(K=k)$ yields the exact integer-sum coverages $94.31\%$ at $n=100$ and $94.63\%$ at $n=1{,}000$ ($\alpha=0.05$).

More generally, suppose $K\sim\operatorname{Bin}(n,p)$ ($n\ge1$, $0<p<1$) with point masses $p_k=\Pr(K=k)$ and distribution function $F(k)=\Pr(K\le k)$ extended to $k\in\mathbb Z$ ($p_k=0$ outside $\{0,\ldots,n\}$, $F(k)=0$ for $k<0$, $F(k)=1$ for $k\ge n$), let $U\mid(K=k)\sim\operatorname{Beta}(k+1,n-k+1)$, and suppose the target and reported posterior variable share the same strictly increasing affine transform of $p$ and $U$. Put $M=\max_{0\le k\le n}p_k$ and $u=\alpha/2\in(0,1/2)$. Writing $G(k)=\Pr\{\operatorname{Bin}(n+1,p)\le k\}$ on $k\in\mathbb Z$, the order-statistic identity for $\operatorname{Beta}(k+1,n-k+1)$ gives $\Pr(U\le p\mid K=k)=1-G(k)$, while conditioning on the $(n+1)$-th Bernoulli($p$) draw yields
\[
G(k)=(1-p)F(k)+pF(k-1)=F(k)-pp_k=F(k-1)+(1-p)p_k
\qquad(k\in\mathbb Z).
\]
Because $U\mid(K=k)$ has a strictly positive continuous density on $(0,1)$, the closed equal-tailed $(1-\alpha)$-interval covers the target if and only if $u\le 1-G(k)\le 1-u$, equivalently $u\le G(k)\le 1-u$. Set $L=\min\{k\in\mathbb Z:G(k)\ge u\}\in\{0,\ldots,n+1\}$ and $U_0=\max\{k\in\mathbb Z:G(k)\le 1-u\}\in\{-1,\ldots,n\}$. Since $G(L-1)<u<1-u$, we have $U_0\ge L-1$, so the exact finite-sample coverage is $C:=\Pr\{u\le G(K)\le 1-u\}=F(U_0)-F(L-1)$, including the empty-acceptance case $U_0=L-1$. By definition of $L$ and $U_0$, $G(L-1)<u\le G(L)$ and $G(U_0)\le 1-u<G(U_0+1)$, which via the two identities for $G$ give
\[
-(1-p)p_L\le F(L-1)-u<pp_{L-1},
\qquad
-pp_{U_0}\le 1-F(U_0)-u<(1-p)p_{U_0+1}.
\]
Because $C-(1-\alpha)=-\{F(L-1)-u\}-\{1-F(U_0)-u\}$, summing these inequalities yields the exact largest-mass coverage error bound
\[
-M<C-(1-\alpha)\le M.
\]
For the fair-sign law $p=1/2$, this bound is sharp at every $n\ge1$ when closed boundary ties are included. For even $n=2j$ ($j\ge1$), the unique mode $j$ satisfies $G(j)=1/2$, so for $u\in(G(j-1),1/2)$ only $k=j$ is accepted ($C=M$) and $C-(1-\alpha)\uparrow M$ as $u\uparrow 1/2$, while strict inequality $C-(1-\alpha)<M$ holds at every interior $u\in(0,1/2)$ because equality would force $L=U_0=j$ and $u=G(j)=1-u$. For odd $n=2j+1$ ($j\ge0$), the two modal counts satisfy $p_j=p_{j+1}=M$, $G(j)=(1-M)/2$, and $G(j+1)=(1+M)/2$; at the closed tie $u=(1-M)/2$ ($1-\alpha=M$), both modal counts $\{j,j+1\}$ are accepted, attaining $C-(1-\alpha)=2M-M=+M$, whereas $u\downarrow(1-M)/2$ yields empty acceptance ($U_0=j=L-1$, $C=0$) with $C-(1-\alpha)\downarrow -M$. Thus the error bound $M$ is sharp as a supremum over levels for even $n$ and as an attained maximum for odd $n$.

\begin{proof}[\proofof{\mainref{prop:predictive-occupation-single-level-counterexample}}]
Because the repeat time $\tau_{\mathrm{rep}}(x_1,x_2,\ldots)=\inf\{j\ge2:x_j\in\{x_1,\ldots,x_{j-1}\}\}$ and the subsequent crossing index $\tau_{\mathrm{exit}}=\inf\{i\ge\tau_{\mathrm{rep}}:(\tau_{\mathrm{rep}}-1)^{1/2}|(Q_i-Q_{\tau_{\mathrm{rep}}-1})g|\ge z_0\}$ are stopping times with respect to $(\mathcal F_i)_{i\ge0}$, choosing $K_i=I$ for $i<\tau_{\mathrm{exit}}$ and $K_i(x,\cdot)=Q_i$ for $i\ge\tau_{\mathrm{exit}}$ defines a Borel measurable strategy satisfying $Q_iK_i=Q_i$ on every finite history.

Under $P=\operatorname{Unif}[0,1]$ and every tilted law $P_{n,h}$ ($n>h^2$), each observation is diffuse, so $X_1,\ldots,X_n$ are almost surely pairwise distinct. Along every distinct sample prefix $X_{1:n}$, $\tau_{\mathrm{rep}}>n$, so $Q_n=(aQ_0+n\mathbb P_n)/(a+n)$, $n^{1/2}|Q_ng-\mathbb P_ng|\le 2an^{1/2}/(a+n)\to0$, and $\operatorname{Var}_{Q_n}(g)=1-(Q_ng)^2\to1$ both $P^\infty$-almost surely and in $P_{n,h}^{\otimes n}$-probability, while $n^{1/2}(Q_ng-P_{n,h}g)\Rightarrow N(0,1)$ under $P_{n,h}^{\otimes n}$.

Fix a sequence of prefixes $x_{1:n}$, each with distinct observations, such that $Q_ng\to0$. Under $\mathsf P_{n,x_{1:n}}^*$, the event $A_n=\{X_{n+1}\in\{x_1,\ldots,x_n\}\}$ has probability $n/(a+n)\to1$. On $A_n$, $\tau_{\mathrm{rep}}=n+1$, so $k=\tau_{\mathrm{rep}}-1=n$, the reference mean is $Q_ng$, and the continuation coincides with the unmodified P\'olya urn $(Q^{\mathrm{id}}_i)_{i\ge n}$ started from $(a+n)Q_n$ and frozen at $\sigma_n=\inf\{i\ge n+1:n^{1/2}|(Q^{\mathrm{id}}_i-Q_n)g|\ge z_0\}$. Because $\mathsf P_{n,x_{1:n}}^*(A_n^c)=a/(a+n)\to0$, $\mathcal L_n^*\{n^{1/2}(Q_\infty-Q_n)g\}$ differs in total variation by at most $a/(a+n)$ from the law of $U_n:=n^{1/2}(Q^{\mathrm{id}}_{\sigma_n\wedge\infty}-Q_n)g$ (where $Q^{\mathrm{id}}_{\sigma_n\wedge\infty}=\lim_{i\to\infty}Q^{\mathrm{id}}_{\sigma_n\wedge i}$).

Embed the unmodified urn martingale $M_n(t)$ on $t\in[0,1]$ by setting $t_i=1-(a+n)/(a+i)$ for $i\ge n$, $M_n(t_i)=n^{1/2}(Q^{\mathrm{id}}_i-Q_n)g$ ($M_n(1)=\lim_{i\to\infty}M_n(t_i)$), and taking right-continuous piecewise-constant paths on $[0,1]$. Its jumps have magnitude at most $2n^{1/2}/(a+n+1)\to0$, \eqref{eq:predictive-occupation-continuation-doob-coordinate-bound} gives $\sup_{i\ge n}|Q^{\mathrm{id}}_ig-Q_ng|=O_{\mathsf P_n^*}(n^{-1/2})$, and for each $t\in[0,1]$ and $i(n,t)=\max\{i\ge n:t_i\le t\}$ (or $i=\infty$ at $t=1$), the predictable quadratic variation satisfies
\[
n\sum_{r=n}^{i(n,t)-1}\frac{1-(Q^{\mathrm{id}}_rg)^2}{(a+r+1)^2}
=t+o_{\mathsf P_n^*}(1).
\]
The convergence of the predictable quadratic variation is uniform by monotonicity, and its terminal value is at most $n/(a+n)<1$. By \citet[Theorem~22.17(ii)]{Kallenberg2021}, the martingale on its predictable variance clock is uniformly approximated up to that terminal value, in probability, by a Brownian motion. The jump bound above verifies the small-jump condition. Returning to the times $t_i$ by continuity of Brownian paths gives $M_n\Rightarrow B$ in the Skorokhod space $D[0,1]$, where $(B_t)_{t\in[0,1]}$ is standard Brownian motion. On $\{\tau<1\}$ the strong Markov property and reflection \citep[Theorem~14.11 and Lemma~14.14]{Kallenberg2021} imply that $B$ crosses the boundary it hits immediately after $\tau$, almost surely. Also $\Pr(\max_{0\le t\le1}|B_t|=z_0)=0$, so the stopped-value functional $\omega\mapsto\omega(\inf\{t\in[0,1]:|\omega(t)|\ge z_0\}\wedge1)$ (checking $t>0$ for $M_n$, where $|M_n(t_{n+1})|\le 2n^{1/2}/(a+n+1)<z_0$ for large $n$) is continuous at $B$-almost every path. Hence $U_n\Rightarrow U:=B_{\tau\wedge1}$, and the uniform fourth-moment bound \eqref{eq:predictive-occupation-uniform-fourth-moment} upgrades $\mathcal L_n^*\{n^{1/2}(Q_\infty-Q_n)g\}\to\mathcal L(U)$ to $\mathsf W_2$ along every distinct prefix sequence with $Q_ng\to0$, hence in $P^\infty$-probability and in $P_{n,h}^{\otimes n}$-probability.

By symmetry and the reflection principle, $U$ is supported on $[-z_0,z_0]$, with equal point masses $\frac12\Pr(\tau\le1)$ at $-z_0$ and $+z_0$ and positive continuous interior density $f_U(x)=\sum_{m=-\infty}^\infty(-1)^m\phi(x-2mz_0)$ on $(-z_0,z_0)$, where $\phi=\Phi_{\mathrm N}'$. Indeed, extend a test function on this interval by successive odd reflections at the endpoints. On $\{\tau\le1\}$ its conditional expectation at $B_1$ given the first hit and its time is zero by symmetry. Integrating the extension against $\phi$ and folding back each reflected interval gives the series; integrating over $(-z_0,z_0)$ gives $\Pr(\tau>1)=1-2\alpha_0+4\sum_{m=1}^\infty(-1)^{m-1}\{1-\Phi_{\mathrm N}((2m+1)z_0)\}$, whose double-hitting correction at $1-\alpha_0=0.95$ ($z_0\approx1.9600$) is strictly positive and below $10^{-8}$ (so $\Pr(\tau>1)>1-2\alpha_0=0.9000$). Positivity follows by conditioning on an interior endpoint, since the Brownian bridge has positive probability of staying in a tube about the straight segment to that endpoint. Because $\{|B_1|>z_0\}\subset\{\tau\le1\}$ and $\Pr(\tau\le1,\,|B_1|<z_0)>0$ (paths hitting $\pm z_0$ before $t=1$ have positive conditional probability of ending in $(-z_0,z_0)$), we have $\frac12\Pr(\tau\le1)>\frac12\Pr(|B_1|>z_0)=\alpha_0/2$, equivalently $\Pr(|U|<z_0)=\Pr(\tau>1)<1-\alpha_0$. Thus $\Pr(U\le -z_0)=\frac12\Pr(\tau\le1)>\alpha_0/2$ while $\Pr(U\le -z_0-\varepsilon)=0$ for all $\varepsilon>0$, and $\Pr(U\le z_0-\varepsilon)<1-\frac12\Pr(\tau\le1)<1-\alpha_0/2$ for all $\varepsilon\in(0,z_0)$ while $\Pr(U\le z_0)=1$, so the quantile function of $U$ is continuous at $\alpha_0/2$ and $1-\alpha_0/2$ with values $-z_0$ and $+z_0$, respectively. Consequently the scaled endpoints of $n^{1/2}\{I_{n,\alpha_0}(g)-Q_ng\}$ converge to $\pm z_0$ in $P_{n,h}^{\otimes n}$-probability, and $n^{1/2}(Q_ng-P_{n,h}g)\Rightarrow N(0,1)$ gives \mainref{eq:predictive-occupation-single-level-exact-coverage} for every fixed $h\in\mathbb R$. Meanwhile, $\mathsf W_2$ convergence and optional stopping give $n\operatorname{Var}_n^*(Q_\infty g)\to E(U^2)=E(\tau\wedge1)<1$, so \eqref{eq:predictive-occupation-standardized-variance-identity} yields $\Omega_n(g)\to 1-E(\tau\wedge1)>0$. More generally, for any nominal level $u=1-\alpha\in(0,1)$, the limiting half-width $r_U(u)$ satisfies $r_U(u)=z_0$ for all $u\ge\Pr(\tau>1)$ (giving constant limiting coverage $1-\alpha_0$), while for $0<u<\Pr(\tau>1)$, $r_U(u)\in(0,z_0)$ solves $\int_{-r_U(u)}^{r_U(u)}f_U(x)\,dx=u$; because $\int_{-r}^r f_U(x)\,dx=\Pr(\tau>1,\,|B_1|\le r)<\Pr(|B_1|\le r)=2\Phi_{\mathrm N}(r)-1$ for every $r\in(0,z_0)$, we have $r_U(u)>z_{(1+u)/2}$ and strict overcoverage $2\Phi_{\mathrm N}\{r_U(u)\}-1>u$ for every $u<1-\alpha_0$.
\end{proof}

\paragraph{Delayed stopping on a sparse barrier set approaching confidence one}
Can a sequence of fixed tested levels $1-\alpha_j\uparrow1$ replace density on an upper interval $(1-\alpha_0,1)$ in \mainref{thm:predictive-occupation-local-coverage-converse}(b)? One adaptation of the stopped Brownian rule above shows that mere accumulation at confidence one does not suffice. Keep the diffuse sign setup ($E=[0,1]$, $P=Q_0=\operatorname{Unif}[0,1]$, $a>0$, $g(x)=2\,1_{\{x>1/2\}}-1$), the pre-repeat reference index $k=\tau_{\mathrm{rep}}-1$, and the variance clock $t_i=1-(a+k)/(a+i)$ ($i\ge k$) from \mainref{prop:predictive-occupation-single-level-counterexample}. Set $z_j=3\cdot 10^j$, $\alpha_j=2\overline\Phi_{\mathrm N}(z_j)$ (where $\overline\Phi_{\mathrm N}=1-\Phi_{\mathrm N}$) for $j\ge0$, and $S=\{\pm z_j:j\ge0\}$, which is closed and locally finite in $\mathbb R$. Write $H_i=k^{1/2}(Q_i-Q_k)g$ for $i\ge k$, and let $i_0=\inf\{i\ge\tau_{\mathrm{rep}}:t_i\ge1/2\}$. Run $K_i=I$ until the first repeat and through the first step $i_*\ge i_0$ whose observed segment $[\min(H_{i_*},H_{i_*+1}),\,\max(H_{i_*},H_{i_*+1})]$ meets $S$, then switch to complete refresh $K_r(x,\cdot)=Q_r$ for all $r\ge i_*+1$. At each step $r$, whether any observed segment with $i_0\le i\le r-1$ met $S$ is a Borel function of $X_{1:r}$, so this predictable all-history strategy preserves $Q_rK_r=Q_r$ on every finite history without depending on $n$ or $h$.

For standard Brownian motion $(B_t)_{t\in[0,1]}$, put $\tau=\inf\{t\in[1/2,1]:B_t\in S\}\wedge1$ and $U=B_\tau$. Fix any $x=z_j=3\cdot10^j\ge3$. If $U>x$, then $B_{1/2}>x$ (otherwise continuity on $[1/2,\tau]$ would force a stop at $x\in S$ first), giving $\Pr(U>x)\le\Pr(B_{1/2}>x)=\overline\Phi_{\mathrm N}(2^{1/2}x)<\overline\Phi_{\mathrm N}(x)$. Conversely, $\Pr(\max_{0\le t\le1}B_t\ge x)=2\overline\Phi_{\mathrm N}(x)$ by reflection. A path hitting $x$ by time $1$ can fail to satisfy $U\ge x$ only if either (i) it already hits $x$ by time $1/2$ (probability $2\overline\Phi_{\mathrm N}(2^{1/2}x)$ by reflection), or (ii) $\max_{0\le t\le1/2}B_t<x$ and it stops at $\tau\in[1/2,1)$ on a barrier $s\in S\cap(-\infty,x)$ before rising to $x$ by time $1$; because every $s\in S\cap(-\infty,x)$ obeys $s\le x/10$ (including $-3<0.3$ at $j=0$), the strong Markov property at $\tau$ and reflection over remaining time $1-\tau\le1/2$ bound this second error by $2\overline\Phi_{\mathrm N}(0.9\cdot 2^{1/2}x)$. Shifting the Gaussian tail integral yields $\overline\Phi_{\mathrm N}(\theta x)/\overline\Phi_{\mathrm N}(x)\le e^{-(\theta^2-1)x^2/2}$ for every $\theta>1$ and $x>0$. Applying this at $\theta=2^{1/2}$ and $\theta=0.9\cdot 2^{1/2}$ to each barrier $x=z_j$ (where $z_j\ge3$, and $2-2e^{-u^2/2}-2e^{-0.31u^2}>1$ for all $u\ge3$) yields
\[
\begin{aligned}
\Pr(U\ge z_j)
&\ge 2\overline\Phi_{\mathrm N}(z_j)-2\overline\Phi_{\mathrm N}(2^{1/2}z_j)-2\overline\Phi_{\mathrm N}(0.9\cdot 2^{1/2}z_j)\\
&\ge\bigl(2-2e^{-z_j^2/2}-2e^{-0.31z_j^2}\bigr)\overline\Phi_{\mathrm N}(z_j)
>\overline\Phi_{\mathrm N}(z_j).
\end{aligned}
\]
Combining both sides and using symmetry gives $\Pr(U>z_j)<\alpha_j/2<\Pr(U\ge z_j)$ and $\Pr(U<-z_j)<\alpha_j/2<\Pr(U\le-z_j)$, so the quantile function of $U$ is continuous at $\alpha_j/2$ and $1-\alpha_j/2$ with values $-z_j$ and $+z_j$ for every $j\ge0$.

Now fix any deterministic sequence of distinct prefixes $x_{1:n}$ with $Q_ng\to0$. As in the proof of \mainref{prop:predictive-occupation-single-level-counterexample}, the unstopped unmodified-urn martingale $M_n$ started from $(a+n)Q_n$ on the clock $t_i=1-(a+n)/(a+i)$ converges in law to $B$ in $D[0,1]$ with maximal jump at most $2n^{1/2}/(a+n+1)\to0$, and linearly interpolating $M_n$ between grid times changes it uniformly by at most that maximal jump, so the interpolated unstopped paths converge to $B$ in $C[0,1]$. On the next-draw repeat event $A_n=\{X_{n+1}\in\{x_1,\ldots,x_n\}\}$ (which has $\mathsf P_{n,x_{1:n}}^*$-probability $n/(a+n)\to1$), we have $k=\tau_{\mathrm{rep}}-1=n$, reference center $Q_ng$, first tested grid clock $t_{i_0}\downarrow1/2$, and the continuation coincides with the unmodified urn frozen at the first step $i_*\ge i_0$ whose observed segment meets $S$, so $\mathcal L_n^*\{n^{1/2}(Q_\infty-Q_n)g\}$ differs in total variation by at most $a/(a+n)\to0$ from the law of the stopped endpoint $U_n$ of $M_n$. Because $S$ is countable, closed, and locally finite, $B$ almost surely misses $S$ at $t=1/2$ and $t=1$, stays at positive distance from $S$ on $[1/2,1]$ when $\tau=1$, and crosses the hit barrier immediately after $\tau$ when $\tau<1$ (by strong Markov and reflection). Hence the stopped-endpoint functional is continuous at $B$-almost every path and the discrete overshoot vanishes with the maximal jump, giving $U_n\Rightarrow U$; the fourth-moment bound \eqref{eq:predictive-occupation-uniform-fourth-moment} upgrades $\mathcal L_n^*\{n^{1/2}(Q_\infty-Q_n)g\}\to\mathcal L(U)$ to $\mathsf W_2$ along every deterministic distinct prefix sequence with $Q_ng\to0$. Because sample prefixes are almost surely distinct under $P^\infty$ and each $P_{n,h}^{\otimes n}$ with $Q_ng\to0$ and $\operatorname{Var}_{Q_n}(g)=1-(Q_ng)^2\to1$, this $\mathsf W_2$ convergence holds in $P^\infty$-probability and in $P_{n,h}^{\otimes n}$-probability. Quantile continuity at $\alpha_j/2$ and $1-\alpha_j/2$ and Slutsky's theorem then give $P_{n,h}^{\otimes n}\{P_{n,h}g\in I_{n,\alpha_j}(g)\}\to 2\Phi_{\mathrm N}(z_j)-1=1-\alpha_j$ for every fixed $j\ge0$ and every fixed $h\in\mathbb R$, while optional stopping and \eqref{eq:predictive-occupation-standardized-variance-identity} yield $\Omega_n(g)\to 1-E(U^2)=1-E(\tau)>0$ in $P^\infty$-probability. This single example rules out replacing upper-interval density by mere accumulation at confidence one, without classifying arbitrary sparse sets or asserting uniform or triangular-level coverage.

\paragraph{Complementary clipped-normal rule: exact coverage up to a chosen cutoff}
While \mainref{prop:predictive-occupation-single-level-counterexample} strictly overcovers every nominal level $1-\alpha<1-\alpha_0$, a complementary adapted mixture rule on the same diffuse sign setup achieves \emph{exact} limiting coverage $1-\alpha$ simultaneously at every fixed level up to $1-\alpha_0$ (and $1-\alpha_0<1-\alpha$ above it) across all fixed local tilts, while retaining strictly positive covariance loss. Take $E=[0,1]$, $P=Q_0=\operatorname{Unif}[0,1]$, $a>0$, and $g(x)=2\,1_{\{x>1/2\}}-1$ as in \mainref{prop:predictive-occupation-single-level-counterexample}, so $Pg=0$, $\sigma^2=\operatorname{Var}_P(g)=1$, $\|g\|_\infty=1$, and $\operatorname{Var}_{Q_i}(g)=1-(Q_ig)^2$ on every history. Fix any $\alpha_0\in(0,1)$, set $c=z_{1-\alpha_0/2}=\Phi_{\mathrm N}^{-1}(1-\alpha_0/2)>0$ and $F(z)=\max\{-c,\min(z,c)\}$, and define the backward-heat convolution
\[
u(t,x)=E\bigl[F\bigl\{x+(1-t)^{1/2}Z\bigr\}\bigr]\qquad(0\le t<1,\ x\in\mathbb R,\ Z\sim N(0,1)).
\]
Then $u(0,0)=0$ by symmetry, $u$ solves $u_t=-u_{xx}/2$, and differentiating under the Gaussian convolution using $F'(z)=1_{\{|z|<c\}}$ almost everywhere gives $u_x(t,x)=\Pr\{|x+(1-t)^{1/2}Z|<c\}\in[0,1]$; moreover, for every $\varepsilon\in(0,1)$, all partial derivatives of $u$ of positive orders are uniformly bounded on $[0,1-\varepsilon]\times\mathbb R$.

Define one all-history strategy in \mainref{eq:predictive-occupation-harmonic-update} (independent of $n$ and $h$) as follows. Use $K_i=I$ until the first repeated observation occurs, including the step that absorbs it. In contrast to \mainref{prop:predictive-occupation-single-level-counterexample} (which recorded the pre-repeat index $j-1$), let $k=\tau_{\mathrm{rep}}=\inf\{j\ge2:X_j\in\{X_1,\ldots,X_{j-1}\}\}$ count the repeat itself, and put $b=a+k$, $m_i=Q_ig$, $t_i=1-b/(a+i)$ for $i\ge k$ (so $t_k=0$ and $t_i\uparrow1$), and $L_k=0$. At each step $i\ge k$, before observing $X_{i+1}$, set
\[
\lambda_i=u_x(t_i,L_i)\in[0,1],\qquad
K_i(x,\cdot)=\lambda_i\delta_x+(1-\lambda_i)Q_i,
\]
and after observing $X_{i+1}$, set $d_i=b^{1/2}\{g(X_{i+1})-m_i\}/(a+i+1)$ and $L_{i+1}=L_i+d_i$. Because $K_ig(x)=\lambda_ig(x)+(1-\lambda_i)m_i$, we have $b^{1/2}(m_{i+1}-m_i)=\lambda_id_i$. Every quantity determining $K_i$ at step $i$ is a Borel function of $X_{1:i}$, and both $I$ and $K_i$ satisfy $Q_iK_i=Q_i$ on every finite history.

Work under $\mathsf P_k^*$ after any triangular sequence of repeat-at-$k$ histories with $k\to\infty$ and $m_k\to0$. Here $\mathsf E_i^*d_i=0$, $|d_i|\le 2b^{-1/2}$, and with $s=a+i\ge b$ and $v_i:=\mathsf E_i^*(d_i^2)$,
\[
v_i=\frac{b(1-m_i^2)}{(s+1)^2}\le\frac{b}{s(s+1)}=\Delta t_i:=t_{i+1}-t_i,
\qquad
\Delta t_i-v_i=\frac{b}{(s+1)^2}\left(\frac1s+m_i^2\right)\ge0.
\]
Since $b^{1/2}(m_{\ell+1}-m_\ell)=\lambda_\ell d_\ell$ with $\lambda_\ell\in[0,1]$, martingale orthogonality and $\mathsf E_k^*m_i=m_k$ give $b\mathsf E_k^*\{(m_i-m_k)^2\}=\sum_{\ell=k}^{i-1}\mathsf E_k^*(\lambda_\ell^2 d_\ell^2)\le\sum_{\ell=k}^{i-1}\Delta t_\ell=t_i=1-b/s$, so $1/s$ cancels cleanly:
\[
\frac1s+\mathsf E_k^*(m_i^2)\le\frac1s+m_k^2+\frac{t_i}{b}=m_k^2+\frac1b.
\]
Using $b/(s+1)^2\le\Delta t_i$, every step obeys $0\le\mathsf E_k^*(\Delta t_i-v_i)\le\Delta t_i(m_k^2+1/b)$; summing these nonnegative shortfalls across any finite segment and applying monotone convergence give
\[
0\le\mathsf E_k^*\sum_{i=k}^\infty(\Delta t_i-v_i)\le m_k^2+\frac1b\longrightarrow0.
\]
Since $\sum_{i=k}^\infty v_i\le\sum_{i=k}^\infty\Delta t_i=1$, $L_i$ converges almost surely and in $L^2(\mathsf P_k^*)$ to $L_\infty=\sum_{i=k}^\infty d_i$. Truncating at $k+k^2$ leaves tail second moment at most $\sum_{i\ge k+k^2}\Delta t_i=b/(b+k^2)\to0$, while the finite row $(d_i)_{k\le i<k+k^2}$ has maximal increment at most $2b^{-1/2}\to0$ and predictable variance bounded by $1$ and converging to $1$ in $L^1(\mathsf P_k^*)$ (since $1-\sum_{i=k}^{k+k^2-1}v_i=(1-t_{k+k^2})+\sum_{i=k}^{k+k^2-1}(\Delta t_i-v_i)$); hence \eqref{eq:predictive-occupation-scalar-martingale-clt} gives $L_\infty\Rightarrow Z\sim N(0,1)$.

Fix $\varepsilon\in(0,1/2)$ and let $j=\max\{i\ge k:t_i\le 1-\varepsilon\}$, so $1-t_j<\varepsilon+(b+1)^{-1}$. For every $k\le i<j$, both $t_i$ and $t_{i+1}$ lie in $[0,1-\varepsilon]$, where derivatives of $u$ through order three are uniformly bounded by a constant depending only on $\varepsilon$ (and $c$). Expanding $u(t_{i+1},L_{i+1})-u(t_i,L_i)$ using $u_t=-u_{xx}/2$ and $u_x(t_i,L_i)=\lambda_i$, then summing over $k\le i<j$ with $u(t_k,L_k)=u(0,0)=0$ and $\sum_{i=k}^{j-1}\lambda_id_i=b^{1/2}(m_j-m_k)$, gives
\[
\begin{aligned}
b^{1/2}(m_j-m_k)-u(t_j,L_j)
&=-\frac12\sum_{i=k}^{j-1}u_{xx}(t_i,L_i)\bigl\{d_i^2-\mathsf E_i^*(d_i^2)\bigr\}\\
&\quad+\frac12\sum_{i=k}^{j-1}u_{xx}(t_i,L_i)\bigl\{\Delta t_i-\mathsf E_i^*(d_i^2)\bigr\}
-\sum_{i=k}^{j-1}R_i,
\end{aligned}
\]
with $|R_i|\le C_\varepsilon\{|d_i|^3+\Delta t_i|d_i|+(\Delta t_i)^2\}$. The centered quadratic martingale has second moment at most $C_\varepsilon^2\sum_{i=k}^{j-1}\mathsf E_k^*(d_i^4)\le C_\varepsilon^2(4/b)\sum_{i=k}^\infty\mathsf E_k^*(d_i^2)\le 4C_\varepsilon^2/b\to0$, and the predictable clock-drift term is bounded in magnitude by $\frac12 C_\varepsilon\sum_{i=k}^\infty(\Delta t_i-v_i)$, whose expectation vanishes by the shortfall bound above. Because $d_i^2\le 4b/(a+i+1)^2\le 4\Delta t_i$, $|d_i|\le 2b^{-1/2}$, and $\Delta t_i\le(b+1)^{-1}$ hold pathwise with $\sum_{i=k}^{j-1}\Delta t_i\le1$, the remainders obey the pathwise bounds $\sum_{i=k}^{j-1}|d_i|^3\le 8b^{-1/2}$, $\sum_{i=k}^{j-1}\Delta t_i|d_i|\le 2b^{-1/2}$, and $\sum_{i=k}^{j-1}(\Delta t_i)^2\le(b+1)^{-1}$, giving $\sum_{i=k}^{j-1}|R_i|\le C_\varepsilon\{10b^{-1/2}+(b+1)^{-1}\}\to0$. Hence $\mathsf E_k^*|b^{1/2}(m_j-m_k)-u(t_j,L_j)|\to0$. Past $j$, $\lambda_i\in[0,1]$ gives $\mathsf E_k^*\{b^{1/2}(m_\infty-m_j)\}^2\le 1-t_j$ and $\mathsf E_k^*(L_\infty-L_j)^2\le 1-t_j$, while $1$-Lipschitz continuity of $F$ gives $\mathsf E_k^*|u(t_j,L_j)-F(L_\infty)|\le(1-t_j)^{1/2}(E|Z|+1)$. Sending $k\to\infty$ and then $\varepsilon\downarrow0$ yields $b^{1/2}(m_\infty-m_k)-F(L_\infty)\to0$ in $L^1(\mathsf P_k^*)$, hence $b^{1/2}(m_\infty-m_k)\Rightarrow F(Z)$. Applying \eqref{eq:predictive-occupation-uniform-fourth-moment} at time $k$ and rescaling by $(b/k)^2=(1+a/k)^2$ yields $\mathsf E_k^*\{b^{1/2}(m_\infty-m_k)\}^4\le 3(1+a/k)^2$, giving uniform integrability of squares and hence $\mathsf W_2[\mathcal L_k^*\{b^{1/2}(m_\infty-m_k)\},\mathcal L\{F(Z)\}]\to0$ along every triangular sequence of repeat-at-$k$ histories with $k\to\infty$ and $m_k\to0$.

Now fix any sequence of distinct external prefixes $x_{1:n}$ with $m_n=Q_ng\to0$. Under $\mathsf P_{n,x_{1:n}}^*$, the next-draw repeat event $A_n=\{X_{n+1}\in\{x_1,\ldots,x_n\}\}$ has probability $n/(a+n)\to1$. On $A_n$, $k=n+1$, $b=a+n+1$ satisfies $b/n\to1$, and each of the $n$ branches $X_{n+1}=x_r$ ($1\le r\le n$) satisfies $|m_{n+1}(x_{1:n},x_r)-m_n|\le 2/(a+n+1)$, so $\max_{1\le r\le n}|m_{n+1}(x_{1:n},x_r)|\to0$. Applying the triangular-sequence limit to a maximizing branch gives $\max_{1\le r\le n}\mathsf W_2[\mathcal L_{n+1,x_{1:n}x_r}^*\{n^{1/2}(m_\infty-m_n)\},\mathcal L\{F(Z)\}]\to0$ after the uniform $O(n^{-1/2})$ recentering and $(n/b)^{1/2}\to1$ rescaling. On $A_n^c$ (probability $a/(a+n)$), Cauchy--Schwarz and \eqref{eq:predictive-occupation-uniform-fourth-moment} bound $\mathsf E_n^*[\{n^{1/2}(m_\infty-m_n)\}^2 1_{A_n^c}]\le\{3a/(a+n)\}^{1/2}\to0$. Averaging optimal branch couplings on $A_n$ and an independent coupling on $A_n^c$ by convexity of $\mathsf W_2^2$ gives $\mathsf W_2[\mathcal L_n^*\{n^{1/2}(Q_\infty-Q_n)g\},\mathcal L\{F(Z)\}]\to0$, and therefore convergence in $P^\infty$-probability and in $P_{n,h}^{\otimes n}$-probability for every fixed $h\in\mathbb R$.

The clipped law $V=F(Z)$ has standard normal density on $(-c,c)$ and point masses $\alpha_0/2$ at $-c$ and $+c$. Its lower quantile function $q_V(p)=\inf\{x\in\mathbb R:\Pr(V\le x)\ge p\}$ equals $F\{\Phi_{\mathrm N}^{-1}(p)\}$ for every $p\in(0,1)$ and is continuous everywhere on $(0,1)$, including both boundary points $p=\alpha_0/2$ and $p=1-\alpha_0/2$: at $c$, $\Pr(V\le c-\varepsilon)\le\Phi_{\mathrm N}(c-\varepsilon)<1-\alpha_0/2$ for every $\varepsilon>0$ (with equality for $0<\varepsilon\le 2c$ and zero for $\varepsilon>2c$) while $\Pr(V\le c)=1$, so the flat portion at $c$ begins at $1-\alpha_0/2$ rather than jumping across it, and symmetrically at $-c$. Under $P^\infty$ and each fixed tilt $P_{n,h}^{\otimes n}$, sample prefixes are almost surely distinct, on which $Q_ng=n\mathbb P_ng/(a+n)$ satisfies $n^{1/2}|Q_ng-\mathbb P_ng|\le an^{1/2}/(a+n)\to0$ and $\operatorname{Var}_{Q_n}(g)=1-(Q_ng)^2\le1$; hence $Q_ng\to0$ and $\operatorname{Var}_{Q_n}(g)\to1$ in $P_{n,h}^{\otimes n}$-probability and $P^\infty$-almost surely (verifying \mainref{eq:predictive-occupation-one-sided-variance-ceiling}), while $n^{1/2}(Q_ng-P_{n,h}g)\Rightarrow N(0,1)$ under $P_{n,h}^{\otimes n}$. Continuity of $q_V$ and Slutsky's theorem therefore give centered scaled interval endpoints $n^{1/2}\{\xi^*_{n,\alpha/2}(g)-Q_ng\}\to -F(z_{1-\alpha/2})$ and $n^{1/2}\{\xi^*_{n,1-\alpha/2}(g)-Q_ng\}\to F(z_{1-\alpha/2})$ in $P_{n,h}^{\otimes n}$-probability and limiting coverage
\[
P_{n,h}^{\otimes n}\bigl\{P_{n,h}g\in I_{n,\alpha}(g)\bigr\}
\longrightarrow\Pr\bigl\{|Z|\le F(z_{1-\alpha/2})\bigr\}
=\min(1-\alpha,\,1-\alpha_0)
\]
for every fixed $h\in\mathbb R$ and every fixed $\alpha\in(0,1)$: exact limiting coverage $1-\alpha$ for every $\alpha\in[\alpha_0,1)$ (including $\alpha=\alpha_0$) and strict undercoverage $1-\alpha_0<1-\alpha$ for every $\alpha\in(0,\alpha_0)$. Finally, $\mathsf W_2$ convergence and \eqref{eq:predictive-occupation-standardized-variance-identity} yield $\Omega_n(g)\to 1-E\{F(Z)^2\}=E\{(Z^2-c^2)_+\}>0$ in $P^\infty$-probability. Thus, whereas \mainref{prop:predictive-occupation-single-level-counterexample} strictly overcovers below $1-\alpha_0$, this single rule achieves exact calibration throughout $(0,1-\alpha_0]$ while still carrying strictly positive covariance loss.

\paragraph{Bounded tilt ranges fail under both ceilings}
On the same diffuse sign setup ($E=[0,1]$, $P=Q_0=\operatorname{Unif}[0,1]$, $a>0$, $g(x)=2\,1_{\{x>1/2\}}-1$), fix any $M\ge0$ and set $c=M+2>0$ and $F(z)=\max\{-c,\min(z,c)\}$. Define one predictable all-history strategy in \mainref{eq:predictive-occupation-harmonic-update} (independent of $n$, $h$, and $\alpha$): use $K_i=I$ through the first repeated observation at time $k=\tau_{\mathrm{rep}}$ (including the step that absorbs it); from step $k$ onward, run the clipped-normal backward-heat mixture above with cutoff $c=M+2$ if $(k-1)^{1/2}|Q_{k-1}g|\le1$, and otherwise keep $K_i=I$ for all $i\ge k$. For each fixed $k$ the test uses only $X_{1:k-1}$. Whether the first repeat has occurred by step $i$ and its time if it has are determined by $X_{1:i}$, so every kernel $K_i$ is a Borel function of $X_{1:i}$ satisfying $Q_iK_i=Q_i$ on every finite history. Under $P^\infty$ and each fixed tilt $P_{n,h}^{\otimes n}$ ($n>h^2$), sample prefixes are almost surely distinct, on which $Q_n=(aQ_0+n\mathbb P_n)/(a+n)$ gives $n^{1/2}|Q_ng-\mathbb P_ng|\le an^{1/2}/(a+n)\to0$ and $\operatorname{Var}_{Q_n}(g)=1-(Q_ng)^2\le1$ tending to $1$ ($P^\infty$-almost surely and in $P_{n,h}^{\otimes n}$-probability), verifying both the predictive-variance ceiling \mainref{eq:predictive-occupation-one-sided-variance-ceiling} and the reported-width bound $(W_n-1)_+\to0$ via \mainref{eq:predictive-occupation-width-covariance-bound}.

Fix any sequence of distinct prefixes $x_{1:n}$ with $Q_ng\to0$, and put $T_n=n^{1/2}Q_ng$, $\mu_n=\mathcal L_{n,x_{1:n}}^*\{n^{1/2}(Q_\infty-Q_n)g\}$, and $\nu_n=1_{\{|T_n|\le1\}}\mathcal L\{F(Z)\}+1_{\{|T_n|>1\}}N(0,1)$ ($Z\sim N(0,1)$). On the next-draw repeat event $A_n=\{X_{n+1}\in\{x_1,\ldots,x_n\}\}$ (probability $n/(a+n)\to1$), every repeating branch $X_{n+1}=x_r$ ($1\le r\le n$) has $k=n+1$ and the same pre-repeat statistic $(k-1)^{1/2}|Q_{k-1}g|=|T_n|$, so all $n$ branches make the identical continuation choice. Along any subsequence with $|T_n|\le1$, the clipped-normal restart proof above (using \eqref{eq:predictive-occupation-uniform-fourth-moment} on the exceptional event $A_n^c$ of probability $a/(a+n)\to0$) gives $\mathsf W_2[\mu_n,\mathcal L\{F(Z)\}]\to0$. Along any subsequence with $|T_n|>1$, every branch in $A_n$ continues as an unmodified P\'olya urn from $(a+n+1)Q_{n+1}$ with $\max_{1\le r\le n}|Q_{n+1}g-Q_ng|\le 2/(a+n+1)\to0$ and $\operatorname{Var}_{Q_{n+1}}(g)\to1$, so applying \Cref{lem:predictive-occupation-dirichlet-gaussian-limit} uniformly across the $n$ branches, recentering by $O(n^{-1/2})$, and bounding $A_n^c$ by \eqref{eq:predictive-occupation-uniform-fourth-moment} and convexity of $\mathsf W_2^2$ yield $\mathsf W_2\{\mu_n,N(0,1)\}\to0$. By the subsequence principle, $\mathsf W_2(\mu_n,\nu_n)\to0$ along every distinct prefix sequence with $Q_ng\to0$, hence in $P^\infty$-probability and in $P_{n,h}^{\otimes n}$-probability for every fixed $h\in\mathbb R$.

Fix any $|h|\le M$ and $\alpha\in(0,1)$, and set $r=z_{1-\alpha/2}>0$. Under $P_{n,h}^{\otimes n}$, $n^{1/2}P_{n,h}g=h$ and $T_n=n^{1/2}\mathbb P_ng+O(n^{-1/2})\Rightarrow T\sim N(h,1)$. Because the lower quantile functions of both $F(Z)$ and $N(0,1)$ are continuous on $(0,1)$, $\mathsf W_2(\mu_n,\nu_n)\to0$ in $P_{n,h}^{\otimes n}$-probability shows that the centered scaled endpoints $n^{1/2}\{\xi^*_{n,\alpha/2}(g)-Q_ng\}$ and $n^{1/2}\{\xi^*_{n,1-\alpha/2}(g)-Q_ng\}$ differ from $-r_n$ and $+r_n$ by $o_{P_{n,h}^{\otimes n}}(1)$, where $r_n=1_{\{|T_n|\le1\}}\min(r,c)+1_{\{|T_n|>1\}}r$. Whenever $|h|\le M$ and $|t|\le1$, we have $|h-t|\le M+1<M+2=c$, so $|h-t|\le\min(r,c)$ holds if and only if $|h-t|\le r$, and every decision boundary has zero probability under the continuous law $T\sim N(h,1)$. Slutsky's theorem and the Portmanteau theorem therefore yield
\[
\begin{aligned}
P_{n,h}^{\otimes n}\bigl\{P_{n,h}g\in I_{n,\alpha}(g)\bigr\}
&\longrightarrow\Pr\bigl\{|T|\le1,\,|h-T|\le\min(r,c)\bigr\}\\
&\quad+\Pr\bigl\{|T|>1,\,|h-T|\le r\bigr\}\\
&=\Pr\bigl(|h-T|\le r\bigr)=1-\alpha
\end{aligned}
\]
for every fixed $\alpha\in(0,1)$ and every $|h|\le M$. Nevertheless, under $P^\infty$ ($h=0$), $T_n\Rightarrow T\sim N(0,1)$ and $\mathsf W_2(\mu_n,\nu_n)\to0$ together with \eqref{eq:predictive-occupation-standardized-variance-identity} give
\[
\begin{aligned}
\Omega_n(g)
&=\frac{n}{a+n+1}\operatorname{Var}_{Q_n}(g)-\int_{\mathbb R}x^2\,\mu_n(dx)\\
&=E\bigl\{(Z^2-c^2)_+\bigr\}1_{\{|T_n|\le1\}}+o_{P^\infty}(1)
\Longrightarrow E\bigl\{(Z^2-c^2)_+\bigr\}1_{\{|T|\le1\}},
\end{aligned}
\]
which is strictly positive with probability $\Pr(|T|\le1)>0$, so $\Omega_n(g)\not\to0$ in $P^\infty$-probability and conclusions~(ii)--(iv) of \mainref{thm:predictive-occupation-local-coverage-converse} fail.

\section{Finite-interior calibration and the boundary trigger}\label{sec:predictive-occupation-interior-and-boundary-proofs}

\subsection{Interior finite-state calibration}\label{sec:predictive-occupation-interior-truth-and-diffuse-trigger-proof}

We now prove \mainref{thm:predictive-occupation-interior-truth-calibration}. The transfer results of \citet[Theorems~1--2]{BertiCrimaldiPratelliRigo2009} require absolute continuity on the infinite sequence, together with uniform integrability or control of a conditional density error. Even in a two-color P\'olya urn the limiting frequency has a continuous beta law, so the event that it equals the fixed sampling probability has working probability zero and sampling probability one. We transfer events only over a window of length proportional to $n$. The argument has two ingredients. On a finite interior, $n^{1/2}$-tightness of the forecast makes continuation over a relative window mutually contiguous with external sampling (\Cref{lem:predictive-occupation-local-mutual-contiguity}). Under the hybrid law that samples a prefix externally and then continues it, the kernel displacements are martingale differences, so their vanishing sum forces their vanishing size and, with it, the covariance deficit (\Cref{lem:predictive-occupation-empirical-centering-vanishing-displacement}). The second ingredient holds on any standard Borel space; the first relies on the finite interior, and the boundary trigger of \Cref{sec:predictive-occupation-the-stopped-continuation-law} shows what happens when it fails.

Let $E=\{1,\ldots,d\}$, write probability vectors as columns, fix $a>0$, any initial probability vector $q_0\in\Delta_d$, and a full-support sampling probability vector $p\in\Delta_d^\circ$ with $p_{\min}=\min_{x\in E}p_x>0$, and consider any invariant harmonic rule specified on every finite history by predictable row-stochastic matrices $K_i$ (with every row $x\in E$ defined as a probability vector on $E$, including at states with $q_i(x)=0$, without continuity, reversibility, or convergence assumptions) satisfying $K_i^Tq_i=q_i$ and
\[
q_{i+1}=q_i+\gamma_{i+1}(K_i^Te_{X_{i+1}}-q_i),\qquad \gamma_{i+1}=(a+i+1)^{-1}.
\]
Take the coordinate feature $\Phi(x)=e_x$, write $\widehat p_n$ for the empirical probability vector, $\Sigma_0=\operatorname{diag}(p)-pp^T$, and let $\mathfrak d_i$ and $\Omega_n$ denote the trace deficit and weighted future covariance deficit in \mainrange{eq:predictive-occupation-covariance-deficit}{eq:predictive-occupation-future-loss-occupation} for $\Phi$.

\begin{lemma}\label{lem:predictive-occupation-local-mutual-contiguity}
In the finite-state invariant harmonic setup above ($E=\{1,\ldots,d\}$, $a>0$, $q_0\in\Delta_d$, $p\in\Delta_d^\circ$, and predictable row-stochastic $K_i$ satisfying $K_i^Tq_i=q_i$ on every history), fix $\kappa>1$, set $N=\lfloor\kappa n\rfloor$, and let $F_n:E^N\to[0,b]$ be measurable functions of the first $N$ observations with a deterministic bound $b<\infty$. Under external i.i.d.\ sampling from $p$, if $n^{1/2}\|q_n-p\|_2=O_{P^\infty}(1)$, then
\begin{equation}\label{eq:predictive-occupation-local-contiguity-equivalence}
\mathsf E_n^*F_n\longrightarrow0\quad\text{in }P^\infty\text{-probability}
\qquad\Longleftrightarrow\qquad
E_PF_n\longrightarrow0.
\end{equation}
\end{lemma}

\begin{proof}
Put $\Delta_i=q_i-p$ and $V_i=\|\Delta_i\|_2^2$. We first establish a conditional $L^2$ window bound valid under both laws and on every starting history, without assuming $q_0\in\Delta_d^\circ$. Set $c=1+2d$. Under continuation $\mathsf P_n^*$, $q_i$ is a vector martingale with $\|K_i^Te_x\|_2^2\le1$, so $\mathsf E_i^*V_{i+1}=V_i+\gamma_{i+1}^2\mathsf E_i^*\|K_i^Te_{X_{i+1}}-q_i\|_2^2\le V_i+\gamma_{i+1}^2$. Under external sampling $P^\infty$, invariance $K_i^Tq_i=q_i$ on every history gives the exact recursion
\[
\Delta_{i+1}=(I-\gamma_{i+1}K_i^T)\Delta_i+\gamma_{i+1}\zeta_{i+1},\qquad
\zeta_{i+1}=K_i^T(e_{X_{i+1}}-p),
\]
with $E_P(\zeta_{i+1}\mid\mathcal F_i)=0$ and $E_P(\|\zeta_{i+1}\|_2^2\mid\mathcal F_i)\le 1$. Because $\|K_i^T\|_{2\to2}\le\|K_i\|_F\le d^{1/2}$, $\gamma_{i+1}<1$, and $2d^{1/2}+d\le 1+2d=c$, conditional orthogonality gives
\[
E_P(V_{i+1}\mid\mathcal F_i)
\le(1+d^{1/2}\gamma_{i+1})^2V_i+\gamma_{i+1}^2
\le(1+c\gamma_{i+1})V_i+\gamma_{i+1}^2.
\]
Hence, under either conditional expectation $E_i\in\{\mathsf E_i^*,E_P(\cdot\mid\mathcal F_i)\}$, $E_iV_{i+1}\le(1+c\gamma_{i+1})V_i+\gamma_{i+1}^2$ for all $i\ge0$. For any integers $1\le m\le N'$, set $A_m=1$ and $A_i=\prod_{j=m}^{i-1}(1+c\gamma_{j+1})$ for $m<i\le N'$. Since $\log A_i\le c\sum_{j=m}^{i-1}(j+1)^{-1}\le c\int_m^i x^{-1}\,dx\le c\log(N'/m)$ gives $1\le A_i\le(N'/m)^c$ and $\sum_{j=m}^{i-1}\gamma_{j+1}^2\le\sum_{j=m}^{i-1}\{j(j+1)\}^{-1}<1/m$, dividing by $A_{j+1}$ and iterating conditional expectations give $E(V_i\mid\mathcal F_m)\le(N'/m)^c(V_m+1/m)$ for all $m\le i\le N'$. Summing over $m\le i<N'$ yields, under both laws,
\[
E\!\left(\sum_{i=m}^{N'-1}V_i\Bigm|\mathcal F_m\right)
\le\frac{N'-m}{m}\left(\frac{N'}{m}\right)^c(mV_m+1).
\]

Now fix $L>0$, set $G_n(L)=\{nV_n\le L\}\in\mathcal F_n$, and take $n\ge\max\{1,4L/p_{\min}^2\}$. On $G_n(L)$, every coordinate satisfies $|q_n(x)-p_x|\le(L/n)^{1/2}\le p_{\min}/2$, hence $q_n(x)\ge p_{\min}/2$. Because $q_{i+1}\ge(1-\gamma_{i+1})q_i$ coordinatewise at every step, telescoping from $n$ to any $i\in\{n,\ldots,N\}$ yields, on every extension of a prefix $x_{1:n}\in G_n(L)$,
\[
q_i(x)\ge\frac{a+n}{a+i}q_n(x)\ge\frac{a+n}{a+\kappa n}\cdot\frac{p_{\min}}{2}>\frac{p_{\min}}{2\kappa}=:\rho>0.
\]
Consequently, for each prefix $x_{1:n}\in G_n(L)$, the continuation law $\mathsf P_{n,x_{1:n}}^*$ and the external law $P^{\otimes(N-n)}$ on $X_{n+1:N}$ are mutually absolutely continuous with strictly positive likelihood ratio $\prod_{i=n}^{N-1}q_i(X_{i+1})/p(X_{i+1})>0$ and reciprocal. Since $p_x\ge p_{\min}>\rho$ as well, every extension from $x_{1:n}\in G_n(L)$ obeys both $\chi^2(q_i\Vert p)\le V_i/\rho$ and $\chi^2(p\Vert q_i)\le V_i/\rho$ for $n\le i<N$.

Fix $x_{1:n}\in G_n(L)$, and let $(\nu,\mu)$ be either $(\mathsf P_{n,x_{1:n}}^*,P^{\otimes(N-n)})$ or $(P^{\otimes(N-n)},\mathsf P_{n,x_{1:n}}^*)$ on $X_{n+1:N}$, with one-step likelihood ratio $r_{i+1}$ and partial product $\Lambda_j=\prod_{i=n}^{j-1}r_{i+1}$ ($\Lambda_n=1$, $\Lambda_N=d\nu/d\mu$). For every $n\le i<N$, $E_\mu(r_{i+1}^2\mid\mathcal F_i)\le 1+V_i/\rho$ and $1+u\le e^u$ give $E_\mu(r_{i+1}^2e^{-V_i/\rho}\mid\mathcal F_i)\le1$. Iterating conditional expectations over $i=N-1,\ldots,n$ yields the damped second-moment bound
\[
E_\mu\!\left\{\left(\frac{d\nu}{d\mu}\right)^2\exp\!\left(-\frac1\rho\sum_{i=n}^{N-1}V_i\right)\right\}\le1.
\]
Meanwhile, applying the conditional $L^2$ window bound at $m=n$ and $N'=N$ on $G_n(L)$ gives $E_\nu(\sum_{i=n}^{N-1}V_i)\le(\kappa-1)\kappa^c(L+1)=:C(\kappa,L)$. Fix $M>0$ and set $B_M=\{\sum_{i=n}^{N-1}V_i\le M\}$. Splitting $E_\nu(F_n)=E_\mu\{F_n(d\nu/d\mu)1_{B_M}\}+E_\nu(F_n1_{B_M^c})$, applying Cauchy--Schwarz on $B_M$ (using $E_\mu(F_n^2)\le bE_\mu(F_n)$ and $\exp(\rho^{-1}\sum_{i=n}^{N-1}V_i)\le e^{M/\rho}$) together with Markov's inequality on $B_M^c$, and adding the trivial bound $b\,1\{nV_n>L\}$ outside $G_n(L)$ yield, for every prefix $x_{1:n}\in E^n$ and $n\ge\max\{1,4L/p_{\min}^2\}$,
\begin{equation}\label{eq:predictive-occupation-contiguity-cs-bounds}
\begin{aligned}
\mathsf E_n^*F_n
&\le e^{M/(2\rho)}\bigl\{b\,E_P(F_n\mid\mathcal F_n)\bigr\}^{1/2}
+\frac{b\,C(\kappa,L)}{M}+b\,1\{nV_n>L\},\\
E_P(F_n\mid\mathcal F_n)
&\le e^{M/(2\rho)}\bigl\{b\,\mathsf E_n^*F_n\bigr\}^{1/2}
+\frac{b\,C(\kappa,L)}{M}+b\,1\{nV_n>L\}.
\end{aligned}
\end{equation}
Because $nV_n=O_{P^\infty}(1)$ and $0\le E_P(F_n\mid\mathcal F_n)\le b$ (so $E_P(F_n\mid\mathcal F_n)\to0$ in $P^\infty$-probability if and only if $E_PF_n\to0$), choosing $L$ so that $\sup_{n\ge1}P^\infty(nV_n>L)$ is arbitrarily small, then choosing $M$ so that $b\,C(\kappa,L)/M$ is arbitrarily small, and sending $n\to\infty$ in \eqref{eq:predictive-occupation-contiguity-cs-bounds} establish both implications in \eqref{eq:predictive-occupation-local-contiguity-equivalence}.
\end{proof}

The next lemma is stated on a general space. For $\kappa>1$ and $N=\lfloor\kappa n\rfloor$, let $\mathsf H_n$ denote the \emph{hybrid law} of $X_{1:N}$ that draws $X_{1:n}$ i.i.d.\ from $P$ and then draws $X_{n+1:N}$ from the continuation law $\mathsf P_{n,X_{1:n}}^*$. Thus $E_{\mathsf H_n}F=E_P\mathsf E_n^*F$ for bounded measurable $F$ of the first $N$ observations. We say that \emph{window contiguity} holds at $\kappa$ if $\mathsf H_n(A_n)\to0$ for every sequence of events $A_n\in\mathcal F_N$ with $P^\infty(A_n)\to0$.

\begin{lemma}\label{lem:predictive-occupation-empirical-centering-vanishing-displacement}
Let $E$ be a standard Borel space, let $\Phi:E\to\mathcal H$ be Borel with $\sup_x\|\Phi(x)\|\le B$, and consider any invariant harmonic rule \eqref{eq:predictive-occupation-invariant-recursion}, with hybrid law $\mathsf H_n$ as above, kernel residual $R_i=K_i\Phi-\Phi$, and trace deficit $\mathfrak d_i$ for $\Phi$.
\begin{romanenum}
\item On every history, $\mathfrak d_i\le2B\{Q_i\|R_i\|^2\}^{1/2}$.
\item Fix $\kappa>1$ and $N=\lfloor\kappa n\rfloor$. If $n^{1/2}\|Q_n\Phi-\mathbb P_n\Phi\|\to0$ in $P^\infty$-probability and window contiguity holds at $\kappa$, then
\begin{equation}\label{eq:predictive-occupation-expected-displacement-vanishes}
\frac1n\sum_{j=n}^{N-1}E_{\mathsf H_n}\bigl(Q_j\|R_j\|^2\bigr)\longrightarrow0,
\qquad
\frac1n\sum_{j=n}^{N-1}E_P\mathsf E_n^*\mathfrak d_j\longrightarrow0.
\end{equation}
\item If the second limit in \eqref{eq:predictive-occupation-expected-displacement-vanishes} holds for every $\kappa>1$, then $\Omega_n\to0$ in $P^\infty$-probability.
\end{romanenum}
\end{lemma}

\begin{proof}
For part~(i), invariance gives $Q_iK_i\Phi=Q_i\Phi$, so $\Phi$ and $K_i\Phi$ have the same $Q_i$-mean and
\[
\mathfrak d_i=\operatorname{tr}C_\Phi(Q_i)-\operatorname{tr}\operatorname{Cov}_{Q_i}(K_i\Phi)
=Q_i\|\Phi\|^2-Q_i\|K_i\Phi\|^2.
\]
Write $\|\cdot\|_{Q_i}$ for the norm of $L^2(Q_i;\mathcal H)$. Conditional Jensen's inequality and invariance give $\|K_i\Phi\|_{Q_i}\le\|\Phi\|_{Q_i}\le B$, and the triangle inequality gives
\[
\mathfrak d_i
=\bigl(\|\Phi\|_{Q_i}-\|K_i\Phi\|_{Q_i}\bigr)\bigl(\|\Phi\|_{Q_i}+\|K_i\Phi\|_{Q_i}\bigr)
\le2B\,\|\Phi-K_i\Phi\|_{Q_i}.
\]

For part~(ii), consider first a scalar feature $\Phi=g$. For $k=i+1\le m$ the scaled martingale increment $m^{1/2}Y_{m,k}$ in the proof of \citet[Theorem~3.3]{BertiPratelliRigo2004} is
\[
g(X_{i+1})-(i+1)Q_{i+1}g+iQ_ig
=-R_i(X_{i+1})+a(Q_{i+1}-Q_i)g
\]
under the harmonic update. The last term sums to a bounded difference. The first part of their theorem assumes almost sure convergence of $\sum_{k=1}^m Y_{m,k}^2$. Here we transfer convergence of the sum of Hilbert-valued displacements over a finite window and deduce that the normalized quadratic variation tends to zero in mean.

Put $S_j=\sum_{i<j}R_i(X_{i+1})$. The telescoping in \mainref{eq:predictive-occupation-telescoped-centering-identity} gives
\[
S_j=(a+j)(Q_j\Phi-\mathbb P_j\Phi)+a(\mathbb P_j\Phi-Q_0\Phi),
\]
so the centering hypothesis at times $n$ and $N$, together with $N/n\to\kappa$, gives $n^{-1/2}\|S_N-S_n\|\to0$ in $P^\infty$-probability. The events $\{\|S_N-S_n\|>\varepsilon n^{1/2}\}$ belong to $\mathcal F_N$, so window contiguity transfers this convergence to $\mathsf H_n$-probability. Under $\mathsf H_n$ and for $n\le j<N$, $X_{j+1}$ has conditional law $Q_j$ given $\mathcal F_j$, and invariance gives $Q_jR_j=0$. The increments $R_j(X_{j+1})$ of $S_j$ over the window are therefore Hilbert martingale differences of norm at most $2B$. Applying the general fourth-moment bound from \eqref{eq:predictive-occupation-fourth-moment-increment} with deterministic norm bound $2Bn^{-1/2}$ on each of the $N-n\le(\kappa-1)n$ scaled window increments (total squared bound at most $4B^2(\kappa-1)$) gives
\[
E_{\mathsf H_n}\bigl\|n^{-1/2}(S_N-S_n)\bigr\|^4\le 48B^4(\kappa-1)^2.
\]
A sequence that tends to zero in probability and is bounded in $L^4$ tends to zero in $L^2$. Martingale orthogonality then yields the first limit in \eqref{eq:predictive-occupation-expected-displacement-vanishes}:
\[
\frac1n\sum_{j=n}^{N-1}E_{\mathsf H_n}\bigl(Q_j\|R_j\|^2\bigr)
=E_{\mathsf H_n}\bigl\|n^{-1/2}(S_N-S_n)\bigr\|^2\longrightarrow0.
\]
Part~(i), Jensen's inequality, and the Cauchy--Schwarz inequality over the window give
\[
\frac1n\sum_{j=n}^{N-1}E_{\mathsf H_n}\mathfrak d_j
\le2B(\kappa-1)^{1/2}\,\Bigl\{\frac1n\sum_{j=n}^{N-1}E_{\mathsf H_n}\bigl(Q_j\|R_j\|^2\bigr)\Bigr\}^{1/2}
\longrightarrow0,
\]
and $E_{\mathsf H_n}\mathfrak d_j=E_P\mathsf E_n^*\mathfrak d_j$ for $n\le j<N$.

For part~(iii), split the series in \mainref{eq:predictive-occupation-future-loss-occupation} at $N=\lfloor\kappa n\rfloor$ and use $\mathfrak d_i\le B^2$ beyond it:
\[
\Omega_n\le\frac1n\sum_{j=n}^{N-1}\mathsf E_n^*\mathfrak d_j+\frac{B^2n}{a+N+1}
\le\frac1n\sum_{j=n}^{N-1}\mathsf E_n^*\mathfrak d_j+\frac{B^2}{\kappa}.
\]
The first term is nonnegative and its $P^\infty$-expectation tends to zero, so $P^\infty(\Omega_n>2B^2/\kappa)\to0$ for every $\kappa>1$.
\end{proof}

\begin{proof}[\proofof{\mainref{thm:predictive-occupation-interior-truth-calibration}}]
For part~(a), the occupation equivalence in \Cref{sec:predictive-occupation-the-conditional-gaussian-limit-and-future-occupation} uses only $0\le\mathfrak d_i\le1$ and shows that $\Omega_n\to0$ in $P^\infty$-probability if and only if $\mathsf E_n^*F_n^{\kappa,t}\to0$ in $P^\infty$-probability for every $\kappa>1$ and $t>0$, where $F_n^{\kappa,t}=n^{-1}\sum_{i=n}^{\lfloor\kappa n\rfloor}1\{\mathfrak d_i>t\}$. Under $n^{1/2}\|q_n-p\|_2=O_{P^\infty}(1)$, \Cref{lem:predictive-occupation-local-mutual-contiguity} shows that $\mathsf E_n^*F_n^{\kappa,t}\to0$ in $P^\infty$-probability if and only if $E_PF_n^{\kappa,t}\to0$. If $n^{-1}\sum_{i<n}E_P\mathfrak d_i\to0$, then, setting $N=\lfloor\kappa n\rfloor$, Markov's inequality gives
\[
E_PF_n^{\kappa,t}
\le\frac1{nt}\sum_{i=n}^N E_P\mathfrak d_i
\le\frac{N+1}{nt}\cdot\frac1{N+1}\sum_{i=0}^N E_P\mathfrak d_i
\longrightarrow0
\]
for every $\kappa>1$ and $t>0$. Conversely, suppose $E_PF_n^{2,t}\to0$ for every $t>0$. Covering $[0,n)$ by $[0,\lfloor n2^{-K}\rfloor)$ and the $K$ dyadic windows $[\lfloor n2^{-k}\rfloor,\lfloor n2^{-k+1}\rfloor)$ ($1\le k\le K$) gives
\begin{equation}\label{eq:predictive-occupation-dyadic-window-cover}
\frac1nE_P\sum_{i<n}1\{\mathfrak d_i>t\}
\le2^{-K}+\sum_{k=1}^K2^{-k}E_PF_{\lfloor n2^{-k}\rfloor}^{2,t}+o(1),
\end{equation}
so letting $n\to\infty$ and then $K\to\infty$ proves $n^{-1}E_P\sum_{i<n}1\{\mathfrak d_i>t\}\to0$; using $\mathfrak d_i\le t+1\{\mathfrak d_i>t\}$ and letting $t\downarrow0$ gives $n^{-1}\sum_{i<n}E_P\mathfrak d_i\to0$. Since $0\le n^{-1}\sum_{i<n}\mathfrak d_i\le1$, convergence in expectation to zero is equivalent to convergence to zero in $P^\infty$-probability.

For part~(b), suppose first that (i) holds, so each coordinate indicator $e_j$ ($1\le j\le d$) satisfies \mainref{eq:predictive-occupation-local-non-undercoverage} along its tilted family in \mainref{eq:predictive-occupation-local-score-family}, where $\sigma_j^2=p_j(1-p_j)>0$ because $p\in\Delta_d^\circ$ and $d\ge2$. Step~1 of \Cref{sec:predictive-occupation-local-coverage-converse-proof} at $h=0$ uses only the uniform bound $\operatorname{Var}_{Q_n}(e_j)\le1$ to show that $n^{1/2}\{q_n(j)-p_j\}$ is tight under $P^\infty$, which implies $q_n(j)\to p_j$ and $\operatorname{Var}_{Q_n}(e_j)=q_n(j)\{1-q_n(j)\}\to\sigma_j^2$ in $P^\infty$-probability. Consequently \mainref{eq:predictive-occupation-one-sided-variance-ceiling} holds for each $e_j$, and part~(b) of \mainref{thm:predictive-occupation-local-coverage-converse} yields $n^{1/2}\{q_n(j)-\widehat p_n(j)\}\to0$ in $P^\infty$-probability for all $1\le j\le d$, proving (i)~$\Rightarrow$~(ii).

Next, assume (ii), so $n^{1/2}(q_n-\widehat p_n)\to0$ in $P^\infty$-probability. The central limit theorem for $\widehat p_n$ gives $n^{1/2}(q_n-p)\Rightarrow N_{\mathbb R^d}(0,\Sigma_0)$; in particular, $n^{1/2}\|q_n-p\|_2=O_{P^\infty}(1)$, and $q_n\to p$ in $P^\infty$-probability gives trace-norm covariance consistency $\|C_\Phi(q_n)-\Sigma_0\|_1\to0$. \Cref{lem:predictive-occupation-local-mutual-contiguity}, applied to indicators $F_n=1_{A_n}$ and followed by bounded convergence, shows that window contiguity holds at every $\kappa>1$. \Cref{lem:predictive-occupation-empirical-centering-vanishing-displacement} with $B=1$ therefore gives $\Omega_n\to0$ in $P^\infty$-probability, and the Gaussian equivalences \eqref{eq:predictive-occupation-conditional-limit-equivalences} yield $\mathsf W_2[\mathcal L_n^*\{n^{1/2}(q_\infty-q_n)\},N_{\mathbb R^d}(0,\Sigma_0)]\to0$ in $P^\infty$-probability. Since $d\ge2$, $\Sigma_0\ne0$ for interior $p$, so \Cref{lem:predictive-occupation-gaussian-coverage-transfer} gives $P^\infty\{p\in B_{n,\alpha}\}\to1-\alpha$, and projecting onto any fixed nonconstant contrast $f\in\mathbb R^d$ ($f^T\Sigma_0f>0$) yields $\mathsf W_2[\mathcal L_n^*\{n^{1/2}f^T(q_\infty-\widehat p_n)\},N(0,f^T\Sigma_0f)]\to0$ in $P^\infty$-probability and hence all conclusions of \mainref{thm:predictive-occupation-local-coverage-converse} (in particular (ii)~$\Rightarrow$~(i)).

To establish (ii)~$\Rightarrow$~(iii) and the $L^1$ Frobenius bound, fix $\kappa>1$ and $N=\lfloor\kappa n\rfloor$. For the coordinate feature, $Q_j\|R_j\|^2=\sum_xq_j(x)\|K_j^Te_x-e_x\|_2^2\ge\min_xq_j(x)\,\|K_j-I\|_F^2$. The coordinatewise bound $q_{j+1}\ge(1-\gamma_{j+1})q_j$ gives $q_j\ge\{(a+n)/(a+j)\}q_n\ge q_n/\kappa$ for $n\le j\le N$. On the event $G_n=\{\min_xq_n(x)\ge p_{\min}/2\}\in\mathcal F_n$, whose $P^\infty$-probability tends to one, $\|K_j-I\|_F^2\le(2\kappa/p_{\min})Q_j\|R_j\|^2$ throughout the window; always, $\|K_j-I\|_F^2\le2d$. With $F_n'=n^{-1}\sum_{j=n}^{N-1}\|K_j-I\|_F^2\le2d(\kappa-1)$, the first limit in \eqref{eq:predictive-occupation-expected-displacement-vanishes} gives
\[
E_P\mathsf E_n^*F_n'=E_{\mathsf H_n}F_n'
\le\frac{2\kappa}{p_{\min}}\cdot\frac1n\sum_{j=n}^{N-1}E_{\mathsf H_n}\bigl(Q_j\|R_j\|^2\bigr)
+2d(\kappa-1)P^\infty(G_n^c)\longrightarrow0.
\]
Hence $\mathsf E_n^*F_n'\to0$ in $P^\infty$-probability, and the reverse implication in \eqref{eq:predictive-occupation-local-contiguity-equivalence} gives $E_PF_n'\to0$. Taking $\kappa=2$ and repeating the dyadic cover \eqref{eq:predictive-occupation-dyadic-window-cover} with $\|K_i-I\|_F^2/(2d)$ in place of the indicators proves $n^{-1}\sum_{i<n}E_P\|K_i-I\|_F^2\to0$ and hence (iii).

For (iii)~$\Leftrightarrow$~(iv), $n^{1/2}(\widehat p_n-p)=O_{P^\infty}(1)$ makes $n^{1/2}\|q_n-p\|_2=O_{P^\infty}(1)$ equivalent to $n^{1/2}\|q_n-\widehat p_n\|_2=O_{P^\infty}(1)$. Writing $u_i=1-\min_x K_i(x,x)\in[0,1]$ for row-stochastic $K_i$, we have $u_i^2\le\|K_i-I\|_F^2\le 2du_i^2\le 2du_i$, so $(n^{-1}\sum_{i<n}u_i)^2\le n^{-1}\sum_{i<n}\|K_i-I\|_F^2\le 2d\,n^{-1}\sum_{i<n}u_i$, equating the two Ces\`aro conditions.

Finally, assume (iii) and put $S_j=\sum_{i<j}(K_i-I)^Te_{X_{i+1}}=(a+j)(q_j-\widehat p_j)+a(\widehat p_j-q_0)$, so $j^{-1/2}\|S_j\|_2=O_{P^\infty}(1)$ as $j\to\infty$. Fix $\delta\in(0,1)$ and set $k=\lfloor\delta n\rfloor$. Over $[k,n)$, the martingale sum $n^{-1/2}\sum_{i=k}^{n-1}(K_i-I)^T(e_{X_{i+1}}-p)$ has conditional second-moment sum bounded by $n^{-1}\sum_{i<n}\|K_i-I\|_F^2\le 2d$, which tends to zero in $P^\infty$-probability and hence in $L^1(P^\infty)$, while invariance $K_i^Tq_i=q_i$ and Cauchy--Schwarz bound the predictable drift norm by
\[
\Bigl\|n^{-1/2}\sum_{i=k}^{n-1}(K_i-I)^T(p-q_i)\Bigr\|_2
\le\left(\frac1n\sum_{i=0}^{n-1}\|K_i-I\|_F^2\right)^{1/2}
\left(\sum_{i=k}^{n-1}\|q_i-p\|_2^2\right)^{1/2}.
\]
For $n$ large enough that $k\ge1$ and $n/k\le 2/\delta$, the conditional $L^2$ window bound from the proof of \Cref{lem:predictive-occupation-local-mutual-contiguity} applied under $P^\infty$ from $m=k$ to $N'=n$ gives
\[
E_P\!\left(\sum_{i=k}^{n-1}\|q_i-p\|_2^2\Bigm|\mathcal F_k\right)
\le\frac{n-k}{k}\left(\frac{n}{k}\right)^{1+2d}\bigl(k\|q_k-p\|_2^2+1\bigr)
\le\left(\frac{2}{\delta}\right)^{2+2d}\bigl(k\|q_k-p\|_2^2+1\bigr).
\]
Because $k\|q_k-p\|_2^2=O_{P^\infty}(1)$, conditional Markov's inequality on $\{k\|q_k-p\|_2^2\le L\}$ gives $\sum_{i=k}^{n-1}\|q_i-p\|_2^2=O_{P^\infty}(1)$ at each fixed $\delta\in(0,1)$, so $n^{-1/2}\|S_n-S_k\|_2\to0$ in $P^\infty$-probability. Since $n^{-1/2}\|S_k\|_2\le\delta^{1/2}(k^{-1/2}\|S_k\|_2)$, sending $n\to\infty$ and then $\delta\downarrow0$ gives $n^{-1/2}\|S_n\|_2\to0$ and hence $n^{1/2}\|q_n-\widehat p_n\|_2\to0$ in $P^\infty$-probability, proving (iii)~$\Rightarrow$~(ii).

For part~(c), apply the same argument to the scalar feature $f$, with $B=\max_x|f(x)|$ and $Q_n\Phi-\mathbb P_n\Phi=f^T(q_n-\widehat p_n)$. Window contiguity again follows from $n^{1/2}\|q_n-p\|_2=O_{P^\infty}(1)$, which also gives $C_f(q_n)\to f^T\Sigma_0f$ in $P^\infty$-probability. \Cref{lem:predictive-occupation-empirical-centering-vanishing-displacement} shows that the weighted future covariance deficit of $f$ tends to zero in $P^\infty$-probability, and \eqref{eq:predictive-occupation-conditional-limit-equivalences} gives the conditional limit $N(0,f^T\Sigma_0f)$ for $n^{1/2}f^T(q_\infty-q_n)$ in quadratic Wasserstein distance. The limit has a continuous, strictly increasing distribution function, so the scaled conditional quantiles of $f^Tq_\infty$ at levels $\alpha/2$ and $1-\alpha/2$ converge in $P^\infty$-probability to the corresponding normal quantiles. Since $n^{1/2}f^T(q_n-p)=n^{1/2}f^T(\widehat p_n-p)+o_{P^\infty}(1)\Rightarrow N(0,f^T\Sigma_0f)$, Slutsky's theorem gives equal-tailed coverage $1-\alpha$.
\end{proof}

\paragraph{The role of window contiguity}
\Cref{lem:predictive-occupation-empirical-centering-vanishing-displacement} shows, on any standard Borel space and for any bounded feature, that empirical centering in $P^\infty$-probability forces $\Omega_n\to0$ in $P^\infty$-probability whenever window contiguity holds at every $\kappa>1$. The finite interior enters \mainref{thm:predictive-occupation-interior-truth-calibration} by supplying this contiguity from $n^{1/2}$-tightness of the full forecast vector; the Frobenius conclusion also uses the reverse direction of \Cref{lem:predictive-occupation-local-mutual-contiguity} and the coordinate lower bound. The boundary trigger in \Cref{sec:predictive-occupation-the-stopped-continuation-law} breaks contiguity through a state of zero external probability. In part~(c), tightness of the full vector likewise cannot be replaced by centering of the contrast alone, even at $p\in\Delta_d^\circ$.

\paragraph{Contrast centering without full-vector tightness}
On $E=\{1,2,3\}$, fix $q_0\in\Delta_3^\circ$, put $\pi_0=q_0(2)/\{q_0(2)+q_0(3)\}$, and let $K^{\mathrm b}$ fix state~$1$ and redraw states $2$ and $3$ from $\pi_0\delta_2+(1-\pi_0)\delta_3$. Fix integers $n_1\ge3$ and $n_{k+1}=n_k^3$ ($k\ge1$), with $L_k=\lceil n_k^{3/4}\rceil$, $T_k=n_k+L_k$, and $U_k=T_k+n_k^2<n_{k+1}$ so the windows $[n_k,U_k)$ are disjoint. Let $\mathcal E_k\in\mathcal F_{T_k}$ be the event that at least one test observation among $X_{n_k+1},\ldots,X_{T_k}$ falls in $\{2,3\}$ and the fraction of those $\{2,3\}$-observations equal to $2$ lies within $n_k^{-1/4}$ of $\pi_0$. Apply complete refresh $K_i(x,\cdot)=Q_i$ for $T_k\le i<U_k$ on $\mathcal E_k$, and apply $K^{\mathrm b}$ at all other steps. Both kernels preserve $q_i(2)/\{q_i(2)+q_i(3)\}=\pi_0$, so exact invariance $Q_iK_i=Q_i$ holds on every history. Let $p\in\Delta_3^\circ$ satisfy $p(2)/\{p(2)+p(3)\}\ne\pi_0$, and take $f=1_{\{1\}}$.

Under $P^\infty$, a binomial number of the $L_k$ test observations, with success probability $1-p(1)>0$, falls in $\{2,3\}$, and each such draw equals $2$ independently with probability $p(2)/\{p(2)+p(3)\}\ne\pi_0$. By Hoeffding's inequality, $P^\infty(\mathcal E_k)\le C\exp(-cL_k)$ for all large $k$, so the total external refresh count $F'=\sum_{k=1}^\infty n_k^2 1_{\mathcal E_k}$ satisfies $E_P(F'^2)<\infty$. Because $K^{\mathrm b}f=f$, \mainref{eq:predictive-occupation-telescoped-centering-identity} gives $|f^T(q_n-\widehat p_n)|\le(a+F')/(a+n)$, whence $nE_P|f^T(q_n-\widehat p_n)|^2\to0$, $f^Tq_n\to p(1)$ $P^\infty$-almost surely, and $n^{1/2}f^T(q_n-p)\Rightarrow N[0,p(1)\{1-p(1)\}]$. Full-vector tightness fails because $q_n(2)\to\{1-p(1)\}\pi_0\ne p(2)$ almost surely.

Under continuation $\mathsf P_{n_k}^*$ from an observed path along which $f^Tq_n\to p(1)$, $|q_i(1)-q_{n_k}(1)|\le L_k/(a+n_k)\to0$ across $n_k\le i<T_k$, so each test draw enters $\{2,3\}$ with conditional probability at least $\{1-p(1)\}/2$ for all large $k$ and then equals $2$ with conditional probability $\pi_0$; Hoeffding's inequality gives $\mathsf P_{n_k}^*(\mathcal E_k^c)\to0$. By martingale orthogonality at $T_k$, $q_{U_k}=q_{T_k}$ on $\mathcal E_k$, and the variance ceiling $\mathsf E_j^*|f^T(q_\infty-q_j)|^2\le(a+j+1)^{-1}$ from \mainref{eq:predictive-occupation-exact-covariance-loss},
\[
n_k\mathsf E_{n_k}^*\bigl|f^T(q_\infty-q_{n_k})\bigr|^2
\le\frac{n_kL_k}{(a+n_k)^2}
+\frac{n_k}{a+U_k+1}
+\frac{n_k}{a+T_k+1}\mathsf P_{n_k}^*(\mathcal E_k^c)
\longrightarrow0.
\]
Hence $v_k:=\mathsf E_{n_k}^*|f^T(q_\infty-q_{n_k})|^2=o(n_k^{-1})$ $P^\infty$-almost surely. By the exact covariance-loss identity \mainref{eq:predictive-occupation-exact-covariance-loss},
\[
\Omega_{n_k}(f)=\frac{n_k\,q_{n_k}(1)\{1-q_{n_k}(1)\}}{a+n_k+1}-n_kv_k\longrightarrow p(1)\{1-p(1)\}>0
\]
$P^\infty$-almost surely. Equivalently, the scaled centered continuation law $\mathcal L_{n_k}^*\{n_k^{1/2}f^T(q_\infty-q_{n_k})\}$ collapses to $\delta_0$ in $\mathsf W_2$, so its $\mathsf W_2$ distance to $N[0,p(1)\{1-p(1)\}]$ converges $P^\infty$-almost surely to $[p(1)\{1-p(1)\}]^{1/2}>0$. Chebyshev's inequality places the equal-tailed continuation interval for $f^Tp$ inside $f^Tq_{n_k}\pm(4v_k/\alpha)^{1/2}$, driving coverage to zero along $n_k$ by the continuous nondegenerate sampling limit and defeating all three conclusions of part~(c) of \mainref{thm:predictive-occupation-interior-truth-calibration} despite $p\in\Delta_3^\circ$ and mean-square centering of $f$.

The next proposition shows that the $n^{1/2}$-tightness requirement in parts~(b)(iii) and~(b)(iv) of \mainref{thm:predictive-occupation-interior-truth-calibration} is likewise indispensable even on a binary interior simplex.

\begin{proposition}\label{prop:predictive-occupation-binary-tightness-necessity}
On $E=\{1,2\}$ with $p=q_0=(1/2,1/2)^T$ and $a>0$, put $N_0=1$ and $N_k=2^{16k4^k}$ ($k\ge1$). For each $k\ge1$, let $J_k=1+\{\sum_{m=1}^k 2^{m-1}1_{\{X_m=1\}}\bmod k\}\in\{1,\ldots,k\}$, $r_k=k4^{J_k}$, and $[A_k,B_k)=[N_k2^{-3r_k},N_k2^{-r_k})$, and update \mainref{eq:predictive-occupation-harmonic-update} with $K_i(x,\cdot)=Q_i$ whenever $i\in[A_k,B_k)$ for some $k\ge1$ and $K_i=I$ otherwise. Then $(K_i)_{i\ge0}$ is a predictable invariant strategy satisfying $P^\infty\{K_i\ne I\}\to0$, $E_P[n^{-1}\sum_{i<n}\{1-\min_x K_i(x,x)\}]\to0$, $q_n\to p$ in $P^\infty$-probability, and $\Omega_{N_k}\to0$ pathwise, yet for every $\alpha\in(0,1)$, $P^\infty(p\in B_{N_k,\alpha})\to0$ and $P^\infty\{p_1\in I_{N_k,\alpha}(e_1)\}\to0$ as $k\to\infty$.
\end{proposition}

\begin{proof}
For every $k\ge1$ and $j\in\{1,\ldots,k\}$, $3k4^j\le 3k4^k<16k4^k-16(k-1)4^{k-1}$, so $A_k>\max(k,N_{k-1})$ and $J_k$ is $\mathcal F_k$-measurable and hence $\mathcal F_i$-measurable for all $i\ge A_k$, making $(K_i)_{i\ge0}$ predictable and $Q_i$-invariant on every history. Moreover, for $1\le j<j'\le k$, $3k4^j<k4^{j'}$, so the $k$ candidate intervals $[N_k2^{-3k4^j},N_k2^{-k4^j})$ are pairwise disjoint. Under $P^\infty$, $\sum_{m=1}^k 2^{m-1}1_{\{X_m=1\}}$ is uniform on $\{0,\ldots,2^k-1\}$, so $\max_{1\le j\le k}P^\infty(J_k=j)\le 2^{-k}\lceil 2^k/k\rceil\le 2/k$. Disjointness implies $P^\infty(u_i=1)\le 2/k$ for all $N_{k-1}\le i<N_k$ (where $u_i=1_{\{K_i\ne I\}}$ and $0\le1-\min_x K_i(x,x)\le u_i$), whence $P^\infty(u_i=1)\to0$, $E_P(n^{-1}\sum_{i<n}u_i)\to0$, and $\operatorname{TV}(q_n,\widehat p_n)\le(a+\sum_{i<n}u_i)/(a+n)\to0$ in $P^\infty$-probability. Because $A_{k+1}/N_k\to\infty$, we also have $\Omega_{N_k}\le N_k/(a+A_{k+1}+1)\to0$ on every history.

Write $q_i$ for $q_i(1)$ and $Y_m=1_{\{X_m=1\}}-1/2$. Since updates on $[N_{k-1},A_k)$ and $[B_k,N_k)$ are identity steps while $q_{B_k}=q_{A_k}$,
\[
(a+N_k)\bigl(q_{N_k}-1/2\bigr)
=\frac{a+B_k}{a+A_k}\left\{(a+N_{k-1})\bigl(q_{N_{k-1}}-1/2\bigr)+\sum_{m=N_{k-1}+1}^{A_k}Y_m\right\}
+\sum_{m=B_k+1}^{N_k}Y_m.
\]
Condition on the $\sigma$-field $\mathcal G_k$ generated by $(X_m)_{1\le m\le N_{k-1}}$ and $(X_m)_{B_k<m\le N_k}$, which fixes $J_k$, $A_k$, and $B_k$ ($k\ge2$, so $N_{k-1}\ge k$ and $A_k-N_{k-1}\ge A_k/2$). Conditionally, $\sum_{m=N_{k-1}+1}^{A_k}Y_m$ is a shifted $\operatorname{Binomial}(A_k-N_{k-1},1/2)$ whose point masses are bounded by $CA_k^{-1/2}$, while the event $\{N_k^{1/2}|q_{N_k}-1/2|\le R\}$ restricts that sum to an interval of length $2R\{(a+N_k)/N_k^{1/2}\}\{(a+A_k)/(a+B_k)\}\le C'_R N_k^{1/2}A_k/B_k$. Hence, for every $R<\infty$,
\[
P^\infty\bigl(N_k^{1/2}|q_{N_k}-1/2|\le R\mid\mathcal G_k\bigr)
\le C''_R\bigl(A_k^{-1/2}+N_k^{1/2}A_k^{1/2}/B_k\bigr)
=C''_R\bigl(A_k^{-1/2}+2^{-r_k/2}\bigr)\longrightarrow0
\]
uniformly in $J_k$ as $k\to\infty$, so the unconditional probability also tends to zero. Meanwhile, \mainref{eq:predictive-occupation-exact-covariance-loss} bounds $\operatorname{Var}_{N_k}^*(q_\infty)\le\{4(a+N_k+1)\}^{-1}$ on every history, so Chebyshev's inequality bounds $N_k^{1/2}R_{N_k,\alpha}$ and the $N_k^{1/2}$-scaled distances of both endpoints of $I_{N_k,\alpha}(e_1)$ from $q_{N_k}$ by deterministic constants $R_\alpha<\infty$, sending both $P^\infty(p\in B_{N_k,\alpha})$ and $P^\infty\{p_1\in I_{N_k,\alpha}(e_1)\}$ to zero.
\end{proof}

\subsection{The trigger clock and stopped continuation law}\label{sec:predictive-occupation-the-stopped-continuation-law}

We first prove a general null-trigger mixture proposition on any standard Borel space and then deduce \mainref{prop:predictive-occupation-terminal-mixture-and-strict-undercoverage} and the accompanying deficit and variance assertions of \mainref{sec:predictive-occupation-perfect-external-centering-need-not-control-future-occupation}, together with a supplementary Hellinger consistency estimate.

\begin{proposition}\label{prop:predictive-occupation-general-null-trigger}
Let $E$ be a standard Borel space, fix $a>0$, an initial opinion $Q_0$, an integer $k\ge1$, and a Borel set $A\subseteq E$ with $0<Q_0(A)<1$, put $\eta=aQ_0(A)>0$, and update \mainref{eq:predictive-occupation-harmonic-update} with $K_i=I$ while $\sum_{m=1}^i 1_A(X_m)<k$ and $K_i(x,\cdot)=Q_i$ once $\sum_{m=1}^i 1_A(X_m)\ge k$. Let $P$ be any distribution on $E$ with $P(A)=0$, and let $\Phi:E\to\mathcal H$ satisfy $\sup_x\|\Phi(x)\|\le B<\infty$. Along $P^\infty$-almost every observed sequence,
\begin{equation}\label{eq:predictive-occupation-general-trigger-limit}
\mathsf W_{2,\mathcal H}\!\left\{
\mathcal L_n^*(Z_n),\mathcal L\bigl(V_{k,\eta}^{1/2}G\bigr)\right\}\longrightarrow0,\qquad
\Omega_n\longrightarrow\frac{\eta}{k+\eta}\operatorname{tr}C_\Phi(P),
\end{equation}
where $V_{k,\eta}\sim\operatorname{Beta}(k,\eta)$ and $G\sim N_{\mathcal H}\{0,C_\Phi(P)\}$ are independent. For every $\alpha\in(0,1)$, $P^\infty(P\Phi\in B_{n,\alpha})\to\Pr(\|G\|\le q_{k,\eta,\alpha})<1-\alpha$ whenever $C_\Phi(P)\ne0$ (with $q_{k,\eta,\alpha}$ the $(1-\alpha)$-quantile of $V_{k,\eta}^{1/2}\|G\|$), and $P^\infty\{\langle\ell,P\Phi\rangle\in I_{n,\alpha}(\ell)\}\to 2\Phi_{\mathrm N}(c_{k,\eta,\alpha})-1<1-\alpha$ whenever $\sigma_\ell^2=\langle\ell,C_\Phi(P)\ell\rangle>0$ (where $\Pr(V_{k,\eta}^{1/2}Z\le c_{k,\eta,\alpha})=1-\alpha/2$ for $Z\sim N(0,1)$ independent of $V_{k,\eta}$).
\end{proposition}

\begin{proof}
Both $I$ and $Q_i$ preserve $Q_i$, and $\{\sum_{m=1}^i 1_A(X_m)\ge k\}\in\mathcal F_i$, defining an invariant harmonic strategy on every history. Under $P^\infty$ with $P(A)=0$, $A$ never occurs externally almost surely; on every $A$-free prefix $x_{1:n}$, $Q_n=(aQ_0+n\mathbb P_n)/(a+n)$, $n^{1/2}\|Q_n\Phi-\mathbb P_n\Phi\|\le 2aBn^{1/2}/(a+n)\to0$, and along $P^\infty$-almost every history, $\|C_\Phi(R_{n,0})-C_\Phi(P)\|_1\to0$ and $\|C_\Phi(Q_n)-C_\Phi(P)\|_1\to0$ by the Bochner strong law on $\Phi$ and $\Phi\otimes\Phi$, where $R_{n,0}:=Q_n(\cdot\mid A^c)=\{aQ_0(\cdot\cap A^c)+n\mathbb P_n\}/s_n$ and $s_n=a+n-\eta$.

Fix any deterministic sequence of $A$-free prefixes with $\|C_\Phi(R_{n,0})-C_\Phi(P)\|_1\to0$. Under continuation $\mathsf P_n^*$, before the $k$-th hit of $A$ the updates are identity steps from $(a+n)Q_n=\eta Q_0(\cdot\mid A)+s_nR_{n,0}$. In the gamma representation \citep[Section~2]{Ferguson1973}, the two independent group totals are independent of the proportions within the groups. Applied on finite refinements of $\{A,A^c\}$, this gives the following construction up to the $k$-th hit of $A$. Draw $D_n\sim\operatorname{Beta}(\eta,s_n)$, an independent P\'olya urn $(R_{n,j})_{j\ge0}$ on $A^c$ of initial mass $s_n$ and base $R_{n,0}$, a separate independent P\'olya urn on $A$ with mass $\eta$ and base $Q_0(\cdot\mid A)$, and conditionally independent $\operatorname{Bernoulli}(D_n)$ indicators selecting the urn for each draw. Thus conditional on $D_n$, the total number $J_n$ of $A^c$-draws before the $k$-th hit of $A$ is a sum of $k$ independent $\operatorname{Geometric}(D_n)$ failure counts on $\mathbb N_0$, and $J_n$ is independent of the entire sequence $(R_{n,j})_{j\ge0}$. When $k=1$, the hazard after $j$ misses is directly $\eta/(s_n+\eta+j)$, giving $\mathsf P_n^*(J_n\ge\lfloor s_nx\rfloor)=\prod_{j<\lfloor s_nx\rfloor}\{1-\eta/(s_n+\eta+j)\}\to(1+x)^{-\eta}$ for $x\ge0$. More generally, for any $k\ge1$, $s_nD_n\Rightarrow\Gamma_\eta\sim\operatorname{Gamma}(\eta,1)$, and for fixed $t>0$, $\mathsf E_n^*\{\exp(-tJ_n/s_n)\mid D_n\}=[D_n/\{1-(1-D_n)e^{-t/s_n}\}]^k\Rightarrow\{\Gamma_\eta/(\Gamma_\eta+t)\}^k=E\{\exp(-t\Gamma_k/\Gamma_\eta)\mid\Gamma_\eta\}$ with independent $\Gamma_k\sim\operatorname{Gamma}(k,1)$, so convergence of expectations of these bounded transforms gives $J_n/s_n\Rightarrow\Gamma_k/\Gamma_\eta$ and $J_n/(s_n+J_n)\Rightarrow\Gamma_k/(\Gamma_k+\Gamma_\eta)=:V_{k,\eta}\sim\operatorname{Beta}(k,\eta)$.

At stopping step $\tau_n=n+J_n+k$, $(a+\tau_n)Q_{\tau_n}=(s_n+J_n)R_{n,J_n}+(\eta+k)\widetilde\nu_n$ for a probability measure $\widetilde\nu_n$ on $A$, so $\Theta_\infty=Q_{\tau_n}\Phi$ satisfies $\sup_{J_n\ge0}n^{1/2}\|(\Theta_\infty-Q_n\Phi)-(R_{n,J_n}-R_{n,0})\Phi\|\le 2B(2\eta+k)n^{1/2}/s_n\to0$. For any deterministic integer sequence $j_n\ge0$ with $j_n/(s_n+j_n)\to v\in(0,1)$, applying \eqref{eq:predictive-occupation-finite-horizon-gaussian-limit} to the identity urn $(R_{n,j})_{j\ge0}$ started at mass $s_n\sim n$ and horizon $s_n+j_n\sim s_n/(1-v)$ gives $d_{\mathrm{BL},\mathcal H}[\mathcal L\{n^{1/2}(R_{n,j_n}-R_{n,0})\Phi\},\mathcal L(v^{1/2}G)]\to0$. By compactness of $[\varepsilon,1-\varepsilon]$ ($\varepsilon\in(0,1/2)$), this convergence is uniform over $j$ with $j/(s_n+j)\in[\varepsilon,1-\varepsilon]$; conditioning on the independent clock $J_n$, letting $n\to\infty$, and sending $\varepsilon\downarrow0$ via $\Pr(V_{k,\eta}\in(0,1))=1$ give $\mathcal L_n^*(Z_n)\Rightarrow\mathcal L(V_{k,\eta}^{1/2}G)$. The uniform fourth-moment bound \eqref{eq:predictive-occupation-uniform-fourth-moment} upgrades weak convergence to $\mathsf W_{2,\mathcal H}$, and taking second moments in \mainref{eq:predictive-occupation-exact-covariance-loss} with $E(V_{k,\eta})=k/(k+\eta)$ gives $\Omega_n\to\{\eta/(k+\eta)\}\operatorname{tr}C_\Phi(P)$. Finally, because $0<V_{k,\eta}<1$ almost surely and $\|G\|$ ($C_\Phi(P)\ne0$) and $|Z|$ have strictly increasing continuous distribution functions on $[0,\infty)$ (\Cref{lem:predictive-occupation-gaussian-coverage-transfer}), $\Pr(V_{k,\eta}^{1/2}\|G\|\le r)>\Pr(\|G\|\le r)$ and $\Pr(|V_{k,\eta}^{1/2}Z|\le r)>\Pr(|Z|\le r)$ for every $r>0$, forcing $q_{k,\eta,\alpha}$ and $c_{k,\eta,\alpha}$ strictly below the corresponding quantiles of $\|G\|$ and $|Z|$ and proving strict undercoverage via $n^{1/2}(Q_n\Phi-P\Phi)\Rightarrow G$ and Slutsky's theorem.
\end{proof}

\begin{proof}[\proofof{\mainref{prop:predictive-occupation-terminal-mixture-and-strict-undercoverage}}]
Take $E=\{1,2,3\}$, $A=\{3\}$, $k=1$, $q_0\in\Delta_3^\circ$ with $\eta=aq_0(3)>0$, $p=(1/2,1/2,0)^T$, and $f=(1,-1,0)^T$, so $Pf=0$ and $\operatorname{Var}_P(f)=1$. Along $P^\infty$-almost every history, state~$3$ never occurs, $q_n=(aq_0+n\widehat p_n)/(a+n)$, $nE_P\|q_n-\widehat p_n\|_2^2=a^2E_P\|q_0-\widehat p_n\|_2^2\cdot n/(a+n)^2\to0$, and $h^2(p,q_n)\le\{q_n(1)-1/2\}^2+\{q_n(2)-1/2\}^2+q_n(3)/2$ with $q_n(3)=\eta/(a+n)$ gives $E_Ph^4(p,q_n)\le C(n+1)^{-2}$ and $\sum_{n=0}^\infty P^\infty\{h(p,q_n)>\varepsilon\}\le\sum_{n=0}^\infty\min\{1,C\varepsilon^{-4}(n+1)^{-2}\}\le C'\varepsilon^{-2}$. By contrast, if $p(3)>0$, state~$3$ first appears at a finite step $\tau<\infty$ $P^\infty$-almost surely, freezing $q_n=q_\tau$ for all $n\ge\tau$; if $p(3)=1$, $q_1(3)<1$ because $q_0\in\Delta_3^\circ$, while if $0<p(3)<1$, $q_\tau(3)=(\eta+1)/(a+\tau)$ takes distinct values on $\{\tau=1\}$ and $\{\tau=2\}$ with positive $P^\infty$-probability, so $q_n$ is inconsistent for $p$.

Under $p=(1/2,1/2,0)^T$, \Cref{prop:predictive-occupation-general-null-trigger} with $k=1$ gives $\tau_n=n+J_n+1$, \mainref{eq:predictive-occupation-trigger-waiting-time} ($\mathsf P_n^*(\tau_n/n>t)=\mathsf P_n^*\{J_n\ge\lfloor n(t-1)\rfloor\}\to t^{-\eta}$ for $t\ge1$), \mainrange{eq:predictive-occupation-trigger-future-occupation-limit}{eq:predictive-occupation-trigger-variance-comparison}, and \mainrange{eq:predictive-occupation-trigger-terminal-mixture-limit}{eq:predictive-occupation-trigger-limiting-coverage}, with $E(V_\eta^{1/2}Z)^2=(1+\eta)^{-1}$ and $E(V_\eta^{1/2}Z)^4=E(V_\eta^2)E(Z^4)=6/\{(1+\eta)(2+\eta)\}>3/(1+\eta)^2$.
\end{proof}

\subsection{Diffuse repeat triggers, countable identity noncontiguity, and countable full-support collapse}\label{sec:predictive-occupation-infinite-space-contiguity-proofs}

We now establish the three infinite-space comparisons summarized in \mainref{rem:predictive-occupation-infinite-space-contiguity-limits}.

\begin{proposition}\label{prop:predictive-occupation-diffuse-repeat-trigger}
Let $E$ be a Polish space, let $P=Q_0$ be a diffuse Borel probability measure on $E$, fix $a>0$, and define $\tau(x_1,x_2,\ldots)=\inf\{m\ge2:x_m\in\{x_1,\ldots,x_{m-1}\}\}$ ($\inf\varnothing=\infty$). Update \mainref{eq:predictive-occupation-harmonic-update} by $K_i=I$ when $\tau(x_{1:i})>i$ and $K_i(x,\cdot)=Q_i$ when $\tau(x_{1:i})\le i$. Then $Q_iK_i=Q_i$ on every history, window contiguity fails at every $\kappa>1$, and for every Borel map $\Phi:E\to\mathcal H$ with $\sup_x\|\Phi(x)\|\le B<\infty$, $n^{1/2}\|Q_n\Phi-\mathbb P_n\Phi\|\to0$ $P^\infty$-almost surely, yet for every $\alpha\in(0,1)$,
\[
\begin{aligned}
P^\infty(P\Phi\in B_{n,\alpha})&\longrightarrow0
\quad\text{whenever }C_\Phi(P)\ne0,\\
P^\infty\bigl\{\langle\ell,P\Phi\rangle\in I_{n,\alpha}(\ell)\bigr\}&\longrightarrow0
\quad\text{whenever }\langle\ell,C_\Phi(P)\ell\rangle>0.
\end{aligned}
\]
\end{proposition}

\begin{proof}
Because the diagonal of $E\times E$ is closed, $\{x_{1:i}\in E^i:\tau(x_{1:i})\le i\}$ is Borel for every $i\ge0$, and both $I$ and $Q_i$ preserve $Q_i$, defining a measurable invariant harmonic rule on every history. Since $P$ is diffuse, $P^\infty(\tau<\infty)=0$: along $P^\infty$-almost every trajectory, all observations are pairwise distinct, $Q_n=(aQ_0+n\mathbb P_n)/(a+n)$ coincides with the P\'olya--Dirichlet forecast, $n^{1/2}\|Q_n\Phi-\mathbb P_n\Phi\|\le 2aBn^{1/2}/(a+n)\to0$, and $n^{1/2}(Q_n\Phi-P\Phi)\Rightarrow N_{\mathcal H}\{0,C_\Phi(P)\}$. For the event $A_n=\{X_{n+1}\in\{X_1,\ldots,X_n\}\}\in\mathcal F_{\lfloor\kappa n\rfloor}$ ($\kappa>1$), diffuseness gives $P^\infty(A_n)=0$. From any prefix $h=x_{1:n}$ with pairwise distinct coordinates, however, $Q_n(h)=(aQ_0+n\mathbb P_n)/(a+n)$ assigns mass $n/(a+n)$ to $\{x_1,\ldots,x_n\}$, so $\mathsf P_{n,h}^*(A_n)=n/(a+n)\to1$ and $\mathsf H_n(A_n)=n/(a+n)\to1$, refuting window contiguity.

On $A_n$ from such a distinct prefix $h$, step $n$ still has $\tau(h)>n$ and applies $K_n=I$, whereas every step $i\ge n+1$ has $\tau(h,X_{n+1:i})=n+1\le i$ and applies $K_i(x,\cdot)=Q_i$, freezing $Q_i=Q_{n+1}$ for all $i\ge n+1$. Thus $\Theta_\infty=Q_{n+1}\Phi$ $\mathsf P_{n,h}^*$-almost surely on $A_n$, with $\|\Theta_\infty-Q_n\Phi\|=\|\Phi(X_{n+1})-Q_n\Phi\|/(a+n+1)\le 2B/(a+n+1)$. Fix $\alpha\in(0,1)$ and take $n$ large enough that $a/(a+n)<\alpha/2$ (hence $n/(a+n)>1-\alpha/2>1-\alpha$). Then $\mathsf P_{n,h}^*\{\|\Theta_\infty-Q_n\Phi\|\le 2B/(a+n+1)\}\ge\mathsf P_{n,h}^*(A_n)>1-\alpha$, so $R_{n,\alpha}\le 2B/(a+n+1)$. Similarly, for $\ell\in\mathcal H$ and $\varepsilon_n=2\|\ell\|B/(a+n+1)$, $\mathsf P_{n,h}^*\{\langle\ell,\Theta_\infty\rangle\le\langle\ell,Q_n\Phi\rangle+\varepsilon_n\}\ge n/(a+n)>1-\alpha/2$ and $\mathsf P_{n,h}^*\{\langle\ell,\Theta_\infty\rangle<\langle\ell,Q_n\Phi\rangle-\varepsilon_n\}\le a/(a+n)<\alpha/2$, trapping $I_{n,\alpha}(\ell)\subseteq[\langle\ell,Q_n\Phi\rangle-\varepsilon_n,\langle\ell,Q_n\Phi\rangle+\varepsilon_n]$. Because $n^{1/2}R_{n,\alpha}\to0$ and $n^{1/2}\varepsilon_n\to0$ $P^\infty$-almost surely while $\|G\|$ ($C_\Phi(P)\ne0$) and $\langle\ell,G\rangle$ ($\langle\ell,C_\Phi(P)\ell\rangle>0$) for $G\sim N_{\mathcal H}\{0,C_\Phi(P)\}$ have atomless distributions at zero (\Cref{lem:predictive-occupation-gaussian-coverage-transfer}), both external coverage probabilities converge to zero.
\end{proof}

\begin{proposition}\label{prop:predictive-occupation-countable-identity-noncontiguity}
Let $E=\mathbb N_0$, let $P$ be any probability measure on $\mathbb N_0$ with infinite support, let $Q_0$ be any probability measure on $\mathbb N_0$ (including $Q_0=P$), fix $a>0$, and run the identity rule $K_i(x,\cdot)=\delta_x$ ($i\ge0$). Then there exist events $A_n\in\mathcal F_{2n}$ such that $P^\infty(A_n)\to0$ and $\mathsf H_n(A_n)\to1$, so window contiguity fails at $\kappa=2$; nevertheless, for every Borel map $\Phi:\mathbb N_0\to\mathcal H$ with $\sup_x\|\Phi(x)\|<\infty$ (including $\Phi(x)=e_x\in\ell^2(\mathbb N_0)$) and every $\alpha\in(0,1)$, $P^\infty(P\Phi\in B_{n,\alpha})\to1-\alpha$ whenever $C_\Phi(P)\ne0$ and $P^\infty\{\langle\ell,P\Phi\rangle\in I_{n,\alpha}(\ell)\}\to1-\alpha$ whenever $\langle\ell,C_\Phi(P)\ell\rangle>0$.
\end{proposition}

\begin{proof}
Enumerate $\operatorname{supp}(P)=\{x_0,x_1,\ldots\}$ in increasing order. For each integer $J\ge1$, partition $\mathbb N_0$ into $\mathcal B^{(J)}=(B^{(J)}_0,\ldots,B^{(J)}_J)$ by setting $B^{(J)}_j=\{x_j\}$ for $0\le j\le J-1$ and $B^{(J)}_J=\mathbb N_0\setminus\{x_0,\ldots,x_{J-1}\}$, so $p^{(J)}_j:=P(B^{(J)}_j)>0$ for every $0\le j\le J$. Fix $J\ge1$, suppress the superscript $(J)$ on $B_j$ and $p=(p_0,\ldots,p_J)^T\in\Delta_{J+1}^\circ$, write $\widehat p_n$, $r_n$, and $q_{0,\mathcal B}$ for the $(J+1)$-dimensional cell-frequency vectors of $X_{1:n}$, $X_{n+1:2n}$, and $Q_0$ on $\mathcal B^{(J)}$, and define the window Pearson statistic
\[
T_{n,J}=n\sum_{j=0}^J\frac{(r_{n,j}-p_j)^2}{p_j}.
\]
Under $P^\infty$, $X_{n+1:2n}\sim P^{\otimes n}$ gives $T_{n,J}\Rightarrow\chi_J^2$ as $n\to\infty$. Under $\mathsf H_n$, finite-partition aggregation of $\operatorname{DP}(aQ_0+n\mathbb P_n)$ generates the cell counts $nr_n$ of $X_{n+1:2n}$ given $X_{1:n}$ by drawing $W_n\mid X_{1:n}\sim\operatorname{Dirichlet}(aq_{0,\mathcal B}+n\widehat p_n)$ and then sampling $nr_n\mid(X_{1:n},W_n)\sim\operatorname{Multinomial}(n,W_n)$. Putting $q_{n,\mathcal B}=(aq_{0,\mathcal B}+n\widehat p_n)/(a+n)$, we have $n^{1/2}\|q_{n,\mathcal B}-\widehat p_n\|_2\le 2^{1/2}an^{1/2}/(a+n)\to0$ and
\[
n^{1/2}(r_n-p)=U_{n,1}+U_{n,2}+U_{n,3}+o(1),
\]
where $U_{n,1}=n^{1/2}(\widehat p_n-p)$, $U_{n,2}=n^{1/2}(W_n-q_{n,\mathcal B})$, and $U_{n,3}=n^{1/2}(r_n-W_n)$. Put $\Sigma_{\mathcal B}=\operatorname{diag}(p)-pp^T$. Under $\mathsf H_n$, $U_{n,1}\Rightarrow N(0,\Sigma_{\mathcal B})$ and $q_{n,\mathcal B}\to p$ almost surely; along each path with $q_{n,\mathcal B}\to p$, the Dirichlet central limit theorem gives $E_{\mathsf H_n}\{\exp(iu^TU_{n,2})\mid X_{1:n}\}\to\exp(-\frac12 u^T\Sigma_{\mathcal B}u)$ for every $u\in\mathbb R^{J+1}$. Consequently $W_n\to p$ in $\mathsf H_n$-probability, and applying the multinomial Lindeberg central limit theorem along almost surely convergent subsequences gives $E_{\mathsf H_n}\{\exp(iv^TU_{n,3})\mid X_{1:n},W_n\}\to\exp(-\frac12 v^T\Sigma_{\mathcal B}v)$ in $\mathsf H_n$-probability for every $v\in\mathbb R^{J+1}$. Conditioning successively on $(X_{1:n},W_n)$ and $X_{1:n}$ with bounded convergence yields $(U_{n,1},U_{n,2},U_{n,3})\Rightarrow(G_1,G_2,G_3)$ for independent $G_1,G_2,G_3\sim N(0,\Sigma_{\mathcal B})$, so $n^{1/2}(r_n-p)\Rightarrow N(0,3\Sigma_{\mathcal B})$ and $T_{n,J}\Rightarrow 3\chi_J^2$ under $\mathsf H_n$.

Set $\alpha_J=\Pr(\chi_J^2>2J)$ and $\beta_J=\Pr(3\chi_J^2>2J)=\Pr(\chi_J^2>\frac23 J)$. Since $E(\chi_J^2)=J$ and $\operatorname{Var}(\chi_J^2)=2J$, Chebyshev's inequality gives $\alpha_J\to0$ and $\beta_J\to1$ as $J\to\infty$. Because $2J$ is a continuity point of both $\chi_J^2$ and $3\chi_J^2$, there exist strictly increasing integers $1\le n_1<n_2<\cdots$ such that $|P^\infty(T_{n,J}>2J)-\alpha_J|\le 1/J$ and $|\mathsf H_n(T_{n,J}>2J)-\beta_J|\le 1/J$ for all $n\ge n_J$. Setting $J(n)=\max\{J\ge1:n_J\le n\}$ for $n\ge n_1$ gives $J(n)\to\infty$, $n\ge n_{J(n)}$, and events $A_n=\{T_{n,J(n)}>2J(n)\}\in\mathcal F_{2n}$ satisfying $P^\infty(A_n)\le\alpha_{J(n)}+1/J(n)\to0$ and $\mathsf H_n(A_n)\ge\beta_{J(n)}-1/J(n)\to1$. Meanwhile, for $K_i=I$, $\Omega_n=0$ identically on every history, $n^{1/2}\|Q_n\Phi-\mathbb P_n\Phi\|\to0$ pathwise, and $\|C_\Phi(Q_n)-C_\Phi(P)\|_1\le 6B^2\operatorname{TV}(Q_n,P)\to0$ $P^\infty$-almost surely by $\ell^1$ convergence of empirical count frequencies, so \mainref{lem:predictive-occupation-conditional-gaussian-limit}, \Cref{lem:predictive-occupation-gaussian-coverage-transfer}, and linear projection establish nominal coverage of $B_{n,\alpha}$ and $I_{n,\alpha}(\ell)$.
\end{proof}

\begin{proposition}\label{prop:predictive-occupation-countable-full-sequence-collapse}
On $E=\mathbb N_0$, fix $a>0$, let $P\{x\}=Q_0\{x\}=c_0(x+1)^{-17/16}$ ($x\in\mathbb N_0$) with normalizing constant $c_0>0$, set $E_j=\{X_j+1>j^8,\,X_j\in\{X_1,\ldots,X_{j-1}\}\}$ ($j\ge1$), and update \mainref{eq:predictive-occupation-harmonic-update} with $K_i(x,\cdot)=Q_i$ whenever some $1\le j\le i<j^2$ satisfies $E_j$ and $K_i=I$ otherwise. Then $Q_iK_i=Q_i$ on every finite history, every finite history has strictly positive $P^{\otimes n}$-probability, and $n^{1/2}\operatorname{TV}(Q_n,\mathbb P_n)\to0$ both $P^\infty$-almost surely and in $L^2(P^\infty)$; nevertheless, for every Borel map $\Phi:\mathbb N_0\to\mathcal H$ with $\sup_x\|\Phi(x)\|\le B<\infty$ (including $\Phi(x)=e_x\in\ell^2(\mathbb N_0)$) and every $\alpha\in(0,1)$, $\Omega_n(\Phi)\to\operatorname{tr}C_\Phi(P)$ $P^\infty$-almost surely, $P^\infty(P\Phi\in B_{n,\alpha})\to0$ whenever $C_\Phi(P)\ne0$, and $P^\infty\{\langle\ell,P\Phi\rangle\in I_{n,\alpha}(\ell)\}\to0$ whenever $\langle\ell,C_\Phi(P)\ell\rangle>0$.
\end{proposition}

\begin{proof}
At step $i\ge0$, $E_j\in\mathcal F_j\subseteq\mathcal F_i$ for every $1\le j\le i$, so $(K_i)_{i\ge0}$ is predictable and preserves $Q_i$ on every history, and $P^{\otimes n}(\{x_{1:n}\})=\prod_{m=1}^n P\{x_m\}>0$ for every $x_{1:n}\in\mathbb N_0^n$. Under $P^\infty$,
\[
P^\infty(E_j)
\le(j-1)\sum_{x+1>j^8}P\{x\}^2
=O\bigl\{j(j^8)^{-18/16}\bigr\}
=O(j^{-8}),
\]
so $F:=\sum_{j=1}^\infty j^2 1_{E_j}$ satisfies $\|F\|_{L^2(P^\infty)}\le\sum_{j=1}^\infty j^2\{P^\infty(E_j)\}^{1/2}<\infty$ by Minkowski's inequality. Because at most $F$ updates ever use $K_i\ne I$, telescoping $(a+n)(Q_n-\mathbb P_n)$ bounds $\operatorname{TV}(Q_n,\mathbb P_n)\le(a+F)/(a+n)$, giving $n^{1/2}\operatorname{TV}(Q_n,\mathbb P_n)\to0$ $P^\infty$-almost surely and in $L^2(P^\infty)$, $n^{1/2}(Q_n\Phi-P\Phi)\Rightarrow N_{\mathcal H}\{0,C_\Phi(P)\}$, and $\|C_\Phi(Q_n)-C_\Phi(P)\|_1\le 6B^2\operatorname{TV}(Q_n,P)\to0$ $P^\infty$-almost surely.

For $n\ge2$, let $S_n=\{X_m:1\le m\le n,\,X_m+1>(2n)^8\}$ and $M_n=\sum_{m=1}^n 1\{X_m+1>(2n)^8\}$. Because $\sum_{x+1>(2n)^8}P\{x\}\sim 16c_0\{(2n)^8\}^{-1/16}=c_1n^{-1/2}$ ($c_1>0$), $M_n$ is binomial with mean asymptotic to $c_1n^{1/2}$; the multiplicative Chernoff bound $P^\infty\{M_n\le\frac12 E_P(M_n)\}\le\exp\{-\frac18 E_P(M_n)\}$ and the Borel--Cantelli lemma give $M_n\ge\frac13 c_1n^{1/2}$ eventually $P^\infty$-almost surely. Every nonfrozen update at an index with $X_m+1>(2n)^8$ adds unit mass on $S_n$ to $(a+n)Q_n$ and frozen updates add nonnegative mass, so $(a+n)Q_n(S_n)\ge M_n-F\ge c_2n^{1/2}$ eventually $P^\infty$-almost surely for $c_2=c_1/4>0$.

Put $r_n=\lceil n^{3/4}\rceil$ and take $n$ large enough that $n+r_n<\min(2n,n^2)$ and $Q_n(S_n)\ge\frac12 c_2n^{-1/2}$. Along any continuation from $X_{1:n}$, $(a+i)Q_i(S_n)\ge(a+n)Q_n(S_n)$ gives $Q_i(S_n)\ge c_3n^{-1/2}$ ($c_3>0$) throughout $n\le i<n+r_n$, so the event $H_n=\{\text{some }j\in\{n+1,\ldots,n+r_n\}\text{ has }X_j\in S_n\}\in\mathcal F_{n+r_n}$ satisfies $\mathsf P_n^*(H_n^c)\le(1-c_3n^{-1/2})^{r_n}\le\exp(-c_3n^{1/4})$. Whenever $X_j\in S_n$ for such a $j$, we have $X_j\in\{X_1,\ldots,X_n\}\subseteq\{X_1,\ldots,X_{j-1}\}$ and $X_j+1>(2n)^8>j^8$, so $E_j$ holds and freezes $K_i(x,\cdot)=Q_i$ across $j\le i<j^2$, which covers all $i\in[n+r_n,n^2)$ because $j^2\ge(n+1)^2>n^2$. Splitting $\Theta_\infty-Q_n\Phi$ at $n+r_n$ and $n^2$ and applying martingale orthogonality and \mainref{eq:predictive-occupation-exact-covariance-loss} on $H_n^c$ and after $n^2$ yield, eventually $P^\infty$-almost surely,
\[
n\mathsf E_n^*\|\Theta_\infty-Q_n\Phi\|^2
\le\frac{4B^2nr_n}{(a+n+1)^2}+\frac{B^2n\exp(-c_3n^{1/4})}{a+n+r_n+1}+\frac{B^2n}{a+n^2+1}\longrightarrow0.
\]
Thus $\Omega_n(\Phi)=\sigma_n^2-\mathsf E_n^*\|Z_n\|^2\to\operatorname{tr}C_\Phi(P)$ $P^\infty$-almost surely, and Chebyshev quantile trapping as in \Cref{prop:predictive-occupation-diffuse-repeat-trigger} sends $P^\infty(P\Phi\in B_{n,\alpha})\to0$ ($C_\Phi(P)\ne0$) and $P^\infty\{\langle\ell,P\Phi\rangle\in I_{n,\alpha}(\ell)\}\to0$ ($\langle\ell,C_\Phi(P)\ell\rangle>0$).
\end{proof}
\section{Sampling and resampling covariance under persistent smoothing}\label{sec:predictive-occupation-sampling-and-resampling-covariance-under-persistent-smoothing}

\subsection{Setup and tangent coordinates}\label{sec:predictive-occupation-setup-and-tangent-coordinates}

Let $E=\{1,\ldots,d\}$, with $d\ge2$, and write probability vectors as columns. Let $\Delta_d^\circ$ denote the open simplex. Suppose $K(q)$ is a measurable row-stochastic matrix for every $q\in\Delta_d^\circ$, satisfying
\begin{equation}\label{eq:predictive-occupation-state-dependent-invariance}
K(q)^Tq=q.
\end{equation}

Fix $a>0$ and $q_0\in\Delta_d^\circ$. The recursion in \mainref{thm:predictive-occupation-sampling-resampling-covariance-order} is
\begin{equation}\label{eq:predictive-occupation-state-dependent-recursion}
q_{n+1}=q_n+\frac{K(q_n)^Te_{X_{n+1}}-q_n}{a+n+1},
\end{equation}
where $e_x$ is the $x$-th coordinate vector. Because $q_{n+1}\ge\{1-(a+n+1)^{-1}\}q_n$ coordinatewise, we have $q_n\in\Delta_d^\circ$ for every $n\ge0$ and on every finite history. Along a simulated continuation where $X_{n+1}\mid\mathcal F_n\sim q_n$, \eqref{eq:predictive-occupation-state-dependent-invariance} makes $(q_n)$ a bounded vector martingale. Its terminal vector therefore exists almost surely and in $L^2$.

On the open simplex the multinomial natural score is $e_x-q$, since its Fisher inner product with any tangent vector $v$ is $\sum_j(1_{\{j=x\}}-q_j)v_j/q_j=v_x/q_x$. Thus invariance gives the score update with gain $K(q)^T$ on the tangent space. The gain can vary with $q$ and need not be symmetric, whereas \citet[Section~5.3]{FongYiu2026parametric} discuss a fixed scalar or positive definite matrix gain.

Under the external law $P_p^\infty$ (with expectation $E_p$), suppose $X_1,X_2,\ldots$ are i.i.d.\ with an interior probability vector $p$, and assume
\begin{equation}\label{eq:predictive-occupation-external-consistency-assumption}
q_n\longrightarrow p\quad\text{almost surely}.
\end{equation}

Assume also that $K$ is continuous at $p$. Let
\[
T=\{v\in\mathbb R^d:\mathbf1^Tv=0\},\qquad d_T=d-1,
\]
and choose a $d\times d_T$ matrix $U$ whose columns form an orthonormal basis of $T$. Put
\begin{equation}\label{eq:predictive-occupation-tangent-matrices}
\begin{split}
\Sigma_0&=\operatorname{diag}(p)-pp^T,\\
A&=U^TK(p)^TU,\qquad \Sigma=U^T\Sigma_0U,\\
\Gamma&=U^TK(p)^T\Sigma_0K(p)U.
\end{split}
\end{equation}

The matrix $K(p)^T$ maps $T$ into itself, because $K(p)\mathbf1=\mathbf1$. Since $\Sigma_0$ has range $T$,
\begin{equation}\label{eq:predictive-occupation-continuation-covariance-factorization}
\Gamma=A\Sigma A^T.
\end{equation}

The matrix $\Sigma$ is positive definite: for $u\ne0$, the function represented by $Uu$ is nonconstant and has positive variance under the interior vector $p$. The stability assumption in \mainref{thm:predictive-occupation-sampling-resampling-covariance-order} is
\begin{equation}\label{eq:predictive-occupation-stability-assumption}
\min\{\operatorname{Re}\beta:\beta\in\operatorname{spec}(A)\}>\frac12.
\end{equation}

It implies that $A$ is invertible and hence that $\Gamma$ is positive definite. All covariance comparisons below are in these orthonormal tangent coordinates; in the coordinate-free notation of \mainref{thm:predictive-occupation-sampling-resampling-covariance-order}, $A$, $A^T=U^TK(p)U$, $\Sigma$, and $\Gamma$ represent $K(p)^T|_T$, its Euclidean adjoint $A^*=\Pi_TK(p)|_T$, $\Sigma_0|_T$, and $A\Sigma A^*$ in the orthonormal basis $U$, so their meaning is independent of the choice of $U$.

\subsection{The external stochastic-approximation limit}\label{sec:predictive-occupation-the-external-stochastic-approximation-limit}

The external conditional mean of the unscaled increment in \eqref{eq:predictive-occupation-state-dependent-recursion} is
\begin{equation}\label{eq:predictive-occupation-external-mean-field}
F(q)=K(q)^Tp-q=-K(q)^T(q-p),
\end{equation}
where the second equality follows from every-history invariance $K(q)^Tq=q$. Because $F(q)$ is linear in $q-p$ once $K(q)^T$ is fixed, no Taylor expansion of $K$ is needed. Define $\theta_n=U^T(q_n-p)$ and $\gamma_{n+1}=(a+n+1)^{-1}$. Since $p-q_n\in T$ and $U U^T$ is the identity on $T$, \eqref{eq:predictive-occupation-state-dependent-recursion} and \eqref{eq:predictive-occupation-external-mean-field} give the exact tangent recursion
\begin{equation}\label{eq:predictive-occupation-tangent-recursion}
\theta_{n+1}=(I_{d_T}-\gamma_{n+1}A_n)\theta_n+\gamma_{n+1}\xi_{n+1},
\end{equation}
where
\begin{equation}\label{eq:predictive-occupation-tangent-drift-and-noise}
A_n=U^TK(q_n)^TU,
\qquad
\xi_{n+1}=U^TK(q_n)^T(e_{X_{n+1}}-p).
\end{equation}

The predictable matrices $A_n$ are uniformly bounded, and the innovation $\xi_{n+1}$ is an external martingale difference of Euclidean norm at most two, since $K(q_n)^Te_x$ and $K(q_n)^Tp$ are probability vectors. By \eqref{eq:predictive-occupation-external-consistency-assumption} and continuity of $K$ at the single point $p$, $A_n\to A=U^TK(p)^TU$ almost surely, and the conditional noise covariance satisfies
\begin{equation}\label{eq:predictive-occupation-noise-conditional-covariance}
\Gamma_n:=E_p(\xi_{n+1}\xi_{n+1}^T\mid\mathcal F_n)
=U^TK(q_n)^T\Sigma_0K(q_n)U
\longrightarrow\Gamma
\quad\text{almost surely},
\end{equation}
with deterministic limits $A$ and $\Gamma\succ0$.

We now prove the sampling central limit theorem from \eqref{eq:predictive-occupation-tangent-recursion}--\eqref{eq:predictive-occupation-noise-conditional-covariance} and \eqref{eq:predictive-occupation-stability-assumption} using only continuity of $K$ at $p$ and $A_n\to A$ almost surely.

\paragraph{Contracting norm and localization}
Fix $1/2<\rho<\rho'<\min\{1,\min\operatorname{Re}\operatorname{spec}(A)\}$. Because every eigenvalue of $-(A-\rho'I_{d_T})$ has strictly negative real part, Lyapunov's theorem supplies a symmetric positive definite matrix $G$ such that $\langle x,Ax\rangle_G\ge\rho'|x|_G^2$ for all $x\in\mathbb R^{d_T}$, where $\langle x,y\rangle_G=x^TGy$ and $|x|_G=\langle x,x\rangle_G^{1/2}$. Choose $\varepsilon>0$ with $\rho'-\varepsilon>\rho$. Expanding the square shows that there is a deterministic integer $k_0\ge1$ such that
\[
|(I_{d_T}-\gamma_{k+1}A')x|_G
\le(1-\rho\gamma_{k+1})|x|_G
\quad\text{for all }k\ge k_0\text{ and }\|A'-A\|_G\le\varepsilon.
\]
For each integer $N\ge k_0$, define the stopping time $\sigma_N=\inf\{k\ge N:\|A_k-A\|_G>\varepsilon\}$, put $\widetilde A_k=A_k1\{k<\sigma_N\}+A1\{k\ge\sigma_N\}$, and let $(\widetilde\theta_k)_{k\ge N}$ solve $\widetilde\theta_{k+1}=(I_{d_T}-\gamma_{k+1}\widetilde A_k)\widetilde\theta_k+\gamma_{k+1}\xi_{k+1}$ from the bounded initial state $\widetilde\theta_N=\theta_N$. Then $\widetilde A_k$ is predictable, $\|\widetilde A_k-A\|_G\le\varepsilon$ for all $k\ge N$, $\widetilde A_k\to A$ almost surely as $k\to\infty$, $\widetilde\theta_n=\theta_n$ on $\{\sigma_N=\infty\}$, and $P_p^\infty(\sigma_N<\infty)\to0$ as $N\to\infty$.

\paragraph{Second-moment bound and constant-matrix comparison}
By the contraction bound and martingale-difference orthogonality,
\[
E_p|\widetilde\theta_{k+1}|_G^2
\le(1-\rho\gamma_{k+1})^2E_p|\widetilde\theta_k|_G^2+C\gamma_{k+1}^2,
\qquad k\ge N.
\]
For $1<d'<2\rho$ the coefficient is eventually at most $1-d'/k$. Thus, as in \citet[Lemma~1]{Chung1954}, induction gives $E_p|\widetilde\theta_k|_G^2\le C_N/k$ for all $k\ge N$.

For symmetric $A$ the original recursion also fits \citet[Theorem~2.2]{Fabian1968} directly. With $j=k+1\ge1$ take $U_j=\theta_{j-1}$, filtration $\mathcal F_{j-1}$, $\alpha=\beta=1$, predictable drift matrix $j A_{j-1}/(a+j)$, innovation $V_j=j\xi_j/(a+j)$, identity multiplier and zero remainder. The innovations are bounded and their conditional covariance converges almost surely to $\Gamma$.

Even for nonsymmetric $A$, the same indexing puts \eqref{eq:predictive-occupation-tangent-recursion} into~(0.2.C0) of \citet[Remark~0.2]{Berger1986} with $\beta=1$, $\delta=0$ and $T_j=T=0$ in his notation. The drift matrices converge almost surely to $A$, and $\|e^{-tA}\|_G\le e^{-\rho't}<e^{-\rho t}$ for $t>0$. No rate of convergence or moment bound on the iterates is needed. For $X_{n,i}=n^{-1/2}V_i$ with filtration $\mathcal F_i$, conditional centering and boundedness give (5.1) and the Lindeberg condition (5.3) of his Theorem~5.1. Ces\`aro convergence of the conditional covariances in the new coordinates gives both the trace and projection limits (5.2) and (5.4). Boundedness also gives his~(2.23).

By his Corollary~2.7 and Remarks~2.5 and~2.8, the limit of $n^{1/2}U_{n+1}$ is given by (2.25) at time one. Back in Euclidean coordinates, let $W$ be Brownian motion with covariance $\Gamma$ at time one. Integration by parts gives the limit $\int_0^1 s^{A-I_{d_T}}\,dW(s)$ since $s^{A-I_{d_T}}W(s)$ has $L^2$ norm $O(s^{\rho-1/2})$ at zero. Its covariance $\int_0^1 s^{A-I_{d_T}}\Gamma s^{A^T-I_{d_T}}\,ds$ equals $V$ in \eqref{eq:predictive-occupation-lyapunov-solution} by $s=e^{-t}$. Our direct proof adapts the localization and constant-drift comparison of \citet[pp.~1329--1330]{Fabian1968} to the norm $|\cdot|_G$.

The second-moment bound also suffices to apply \citet[Theorem~2.1]{Fort2015}. In (2.1) of that paper take the linear drift $-A\theta$, leaving $(A-A_k)\theta_k$ as the first remainder and the second zero. This gives the smoothness in C1 even at a tie in a Metropolis acceptance probability. For C2 use the bounded martingale differences $\xi_{k+1}$ with conditional covariance tending to $\Gamma\succ0$ and the events $\{\sigma_N>k\}$, which decrease to $\{\sigma_N=\infty\}$ for fixed $N$. These limiting events have probability tending to one as $N\to\infty$ by $A_k\to A$ almost surely. For C3, Cauchy--Schwarz gives
\[
\gamma_{k+1}^{-1/2}E_p\bigl\{1_{\{\sigma_N=\infty\}}\|(A-A_k)\theta_k\|\bigr\}
\le C_N\bigl(E_p\|A-\widetilde A_k\|_G^2\bigr)^{1/2}\longrightarrow0.
\]
The harmonic step satisfies C4(b) with unit multiplier since $\min\operatorname{Re}\operatorname{spec}(A)>1/2$.

For a direct proof, set $\Pi_{j,n}=\prod_{i=j}^{n-1}(I_{d_T}-\gamma_{i+1}A)$ for $n\ge j\ge N$; these products are deterministic and satisfy $\|\Pi_{j,n}\|_G\le C(j/n)^\rho$. Variation of constants gives
\[
\widetilde\theta_n
=\Pi_{N,n}\theta_N
+\sum_{k=N}^{n-1}\gamma_{k+1}\Pi_{k+1,n}\xi_{k+1}
+\sum_{k=N}^{n-1}\gamma_{k+1}\Pi_{k+1,n}(A-\widetilde A_k)\widetilde\theta_k.
\]
Since $\rho>1/2$, the initial term satisfies $\|\Pi_{N,n}\theta_N\|_G=O(n^{-\rho})=o(n^{-1/2})$. By Cauchy--Schwarz and the second-moment bound for $\widetilde\theta_k$, the perturbation sum has $L^1$ norm at most
\[
C_Nn^{-\rho}\sum_{k=N}^{n-1}k^{\rho-3/2}\varepsilon_k,\qquad
\varepsilon_k:=\bigl(E_p\|A-\widetilde A_k\|_G^2\bigr)^{1/2}\longrightarrow0,
\]
where $\varepsilon_k\to0$ by bounded convergence. If we split the sum at a fixed index $L\ge N$, send $n\to\infty$, and then send $L\to\infty$, we see that the perturbation sum is $o(n^{-1/2})$ in $L^1$.

\paragraph{Deterministic products and martingale limit}
Increasing $N$ if necessary so that $\gamma_{i+1}\|A\|_G<1/2$ for all $i\ge N$, the commuting matrix logarithms yield
\[
\Pi_{j,n}=(j/n)^A\{I_{d_T}+O(1/j)\}
\quad\text{uniformly for }n\ge j\ge N.
\]
After multiplication by $n^{1/2}$, the martingale array $\sum_{k=N}^{n-1}n^{1/2}\gamma_{k+1}\Pi_{k+1,n}\xi_{k+1}$ has increments bounded in norm by $Cn^{1/2-\rho}N^{\rho-1}\to0$, and its predictable covariance is deterministically bounded. Replacing $\Gamma_k$ by $\Gamma$ creates an error bounded in norm by
\[
Cn^{1-2\rho}\sum_{k=N}^{n-1}k^{2\rho-2}\|\Gamma_k-\Gamma\|\longrightarrow0
\quad\text{almost surely}.
\]
For the remaining deterministic covariance sum $n\sum_{k=N}^{n-1}\gamma_{k+1}^2\Pi_{k+1,n}\Gamma\Pi_{k+1,n}^T$, the initial slice with $k/n<\delta$ has norm at most $C\delta^{2\rho-1}+o(1)$. On $k/n\ge\delta$, the expansion $\Pi_{k+1,n}=(k/n)^A\{I_{d_T}+O(1/k)\}$ gives a Riemann sum converging, as $n\to\infty$ and then $\delta\downarrow0$, to
\[
\int_0^1 x^{A-I_{d_T}}\Gamma x^{A^T-I_{d_T}}\,dx
=\int_0^\infty e^{-Bt}\Gamma e^{-B^Tt}\,dt,
\qquad B=A-\frac12I_{d_T}.
\]
Applying \eqref{eq:predictive-occupation-scalar-martingale-clt} in \Cref{sec:predictive-occupation-a-bounded-increment-hilbert-martingale-limit} along each unit vector in $\mathbb R^{d_T}$ and invoking the Cram\'er--Wold device gives $n^{1/2}\widetilde\theta_n\Rightarrow N_{d_T}(0,V)$ for each fixed $N$. Finally, for any bounded Lipschitz function $g$, $|E_pg(n^{1/2}\theta_n)-E_pg(n^{1/2}\widetilde\theta_n)|\le2\|g\|_\infty P_p^\infty(\sigma_N<\infty)$; letting $n\to\infty$ at fixed $N$ and then $N\to\infty$ establishes
\begin{equation}\label{eq:predictive-occupation-external-lyapunov-limit}
n^{1/2}\theta_n\Rightarrow N_{d_T}(0,V),
\qquad
BV+VB^T=\Gamma,
\qquad B=A-\frac12I_{d_T},
\end{equation}
where, since the eigenvalues of $B$ have positive real parts, the unique solution is the positive definite matrix
\begin{equation}\label{eq:predictive-occupation-lyapunov-solution}
V=\int_0^\infty e^{-Bt}\Gamma e^{-B^Tt}\,dt.
\end{equation}

In the covariance formula of \citet[Part~II, Theorem~13(2) and remark, p.~334]{BenvenisteMetivierPriouret1990}, the harmonic step contributes the shift $I_{d_T}/2$. With drift derivative $-A$ and noise covariance $\Gamma$, their matrix in the exponential is $-B$, giving \eqref{eq:predictive-occupation-lyapunov-solution}. We next calculate the uncertainty generated by the same rule along a simulated continuation.

\subsection{The conditional continuation limit}\label{sec:predictive-occupation-the-conditional-continuation-limit}

For discrete Metropolis--Hastings updates, \citet[arXiv:2507.08629v2, Propositions~1--2 and Section~6]{AgnolettoRigonDunson2026} obtain a conditional normal limit with smoothed-feature covariance along working-law paths and ask about coverage under repeated sampling. To compare the two covariances we need this limit along observed paths generated by $P_p^\infty$.

As in the parametric argument of \citet[Theorems~2--3]{FongYiu2026parametric}, we first prove a limit for deterministic starting points and then use consistency of the fitted center. Here the innovations are bounded and their covariance is determined by the invariant kernel. Consider deterministic initial states $u_n\in\Delta_d^\circ$ with $u_n\to p$. Start the predictive continuation at calendar time $n$, writing its states as $Z_{n,0}=u_n,Z_{n,1},\ldots$. Thus
\begin{equation}\label{eq:predictive-occupation-continuation-dynamics}
\begin{split}
Y_{n,j}\mid Z_{n,0},\ldots,Z_{n,j-1}&\sim Z_{n,j-1},\\
Z_{n,j}-Z_{n,j-1}
&=\frac{K(Z_{n,j-1})^Te_{Y_{n,j}}-Z_{n,j-1}}{a+n+j}.
\end{split}
\end{equation}

Let $Z_{n,\infty}$ be its almost-sure terminal vector. The process is a bounded martingale, and its increments have norm at most $2/(a+n+j)$. Orthogonality of increments, followed by Doob's inequality, gives
\begin{equation}\label{eq:predictive-occupation-continuation-start-doob-bound}
E\sup_{j\ge0}\|Z_{n,j}-u_n\|^2
\le16\sum_{j\ge1}(a+n+j)^{-2}
\le\frac{C_a}{n}.
\end{equation}

To justify the infinite supremum, first apply these inequalities up to a finite horizon and then use monotone convergence. Since $u_n\to p$, equation~\eqref{eq:predictive-occupation-continuation-start-doob-bound} implies
\begin{equation}\label{eq:predictive-occupation-continuation-uniform-convergence}
\sup_{j\ge0}\|Z_{n,j}-p\|\longrightarrow0
\quad\text{in probability}.
\end{equation}

Define the tangent covariance map
\begin{equation}\label{eq:predictive-occupation-tangent-covariance-map}
G(q)=U^TK(q)^T\{\operatorname{diag}(q)-qq^T\}K(q)U.
\end{equation}

The map $G$ is bounded on $\Delta_d^\circ$ and continuous at $p$, with $G(p)=\Gamma$. For the scaled terminal martingale $n^{1/2}U^T(Z_{n,\infty}-u_n)$, the predictable quadratic variation is
\begin{equation}\label{eq:predictive-occupation-continuation-quadratic-variation}
W_n=n\sum_{j\ge1}(a+n+j)^{-2}G(Z_{n,j-1}).
\end{equation}

Since $n\sum_{j\ge1}(a+n+j)^{-2}\to1$, continuity of $G$ at $p$ and \eqref{eq:predictive-occupation-continuation-uniform-convergence} yield
\begin{equation}\label{eq:predictive-occupation-quadratic-variation-limit}
W_n\longrightarrow\Gamma\quad\text{in probability}.
\end{equation}

Specifically, on the event $\{\sup_{j\ge0}\|Z_{n,j}-p\|\le\delta\}$, we can bound $\|W_n-\Gamma n\sum_{j\ge1}(a+n+j)^{-2}\|$ by $n\sum_{j\ge1}(a+n+j)^{-2}\sup_{\|q-p\|\le\delta}\|G(q)-\Gamma\|$, while the complementary event has probability tending to zero by \eqref{eq:predictive-occupation-continuation-uniform-convergence}, so letting $n\to\infty$ and then $\delta\downarrow0$ gives \eqref{eq:predictive-occupation-quadratic-variation-limit}.

Next, we truncate the martingale sum at $j=n^2$. Each scaled increment has norm at most $2n^{1/2}/(a+n+1)\to0$, and the remaining tail after $j=n^2$ satisfies
\begin{equation}\label{eq:predictive-occupation-continuation-tail-truncation}
nE\|Z_{n,\infty}-Z_{n,n^2}\|^2
\le4n\sum_{j>n^2}(a+n+j)^{-2}
=O(n^{-1}),
\end{equation}
so the predictable quadratic variation beyond $j=n^2$ also tends to zero in $L^1$. Applying \eqref{eq:predictive-occupation-scalar-martingale-clt} along every fixed unit vector in $\mathbb R^{d_T}$ up to $j=n^2$ and invoking the Cram\'er--Wold device gives
\begin{equation}\label{eq:predictive-occupation-deterministic-start-continuation-limit}
n^{1/2}U^T(Z_{n,\infty}-u_n)
\Rightarrow N_{d_T}(0,\Gamma)
\quad\text{whenever }u_n\to p.
\end{equation}

Now consider an observed sample path under $P_p^\infty$. Because $K(q)$ depends only on the current opinion $q$ and the step weight depends only on $a+n+j$, the continuation law from $X_{1:n}$ depends only on $(n,q_n)$. Along every observed path satisfying $q_n\to p$, we can therefore apply \eqref{eq:predictive-occupation-deterministic-start-continuation-limit} with $u_n=q_n$. Thus, writing $q_{n,\infty}$ (denoted $q_\infty$ in the main text when the starting index $n$ is fixed by $\mathcal L_n^*$) for the terminal continuation from the observed history,
\begin{equation}\label{eq:predictive-occupation-observed-history-continuation-limit}
\mathsf W_2\!\left[
\mathcal L_n^*\{n^{1/2}U^T(q_{n,\infty}-q_n)\},
N_{d_T}(0,\Gamma)
\right]\longrightarrow0
\quad\text{almost surely under }P_p^\infty.
\end{equation}

Here the upgrade from weak convergence in \eqref{eq:predictive-occupation-deterministic-start-continuation-limit} to quadratic Wasserstein convergence in \eqref{eq:predictive-occupation-observed-history-continuation-limit} follows from the history-uniform fourth-moment bound \eqref{eq:predictive-occupation-uniform-fourth-moment} applied to $\Phi(x)=e_x$, which makes $\|n^{1/2}U^T(q_{n,\infty}-q_n)\|^2$ uniformly integrable under $\mathcal L_n^*$ and ensures convergence of second moments along every path with $q_n\to p$. By contradiction along a violating sequence $(n_k,u_k)$ with $n_k\to\infty$ and $u_k\to p$, the deterministic-start $\mathsf W_2$ convergence is uniform over late nearby starts (for every $\varepsilon>0$ there exist $\delta>0$ and $n_0$ such that $\mathsf W_2[\mathcal L\{n^{1/2}U^T(Z_{n,\infty}-u)\},N_{d_T}(0,\Gamma)]<\varepsilon$ whenever $n\ge n_0$, $u\in\Delta_d^\circ$ and $\|u-p\|<\delta$), using no spectral assumption on $A$ and allowing singular $\Gamma$, so it transfers immediately under any external law with $q_n\to p$ almost surely or in probability in the matching mode. Convergence in \eqref{eq:predictive-occupation-observed-history-continuation-limit} holds almost surely under $P_p^\infty$ because the kernel has the state-dependent form $K(q_n)$ and $q_n\to p$ almost surely by \eqref{eq:predictive-occupation-external-consistency-assumption}, whereas the separate external sampling limit \eqref{eq:predictive-occupation-external-lyapunov-limit} retains both its spectral and almost-sure consistency hypotheses and is a convergence in distribution under $P_p^\infty$.

\subsection{Covariance order and equality}\label{sec:predictive-occupation-covariance-order-and-equality}

Take a stationary pair $(X,Y)$ with $X\sim p$ and $Y\mid X\sim K(p)(X,\cdot)$. For a function vector $f\in\mathbb R^d$, stationarity and conditional variance decomposition give
\begin{equation}\label{eq:predictive-occupation-markov-contraction-variance}
\begin{split}
\operatorname{Var}_p\{f(X)\}
-\operatorname{Var}_p\{K(p)f(X)\}
&=E\{\operatorname{Var}(f(Y)\mid X)\}\\
&\ge0.
\end{split}
\end{equation}

Applying this to $f=Uu$ proves
\begin{equation}\label{eq:predictive-occupation-stationary-covariance-order}
\Sigma\succeq\Gamma.
\end{equation}

For the external comparison we follow \citet[Part~I, proof of Proposition~4]{BenvenisteMetivierPriouret1990}. The score has mean $U^T(p-q)$ and covariance $\Sigma$ in tangent coordinates. With mean derivative $-I_{d_T}$, their condition~(3.2.5) is \eqref{eq:predictive-occupation-stability-assumption} and the optimal gain is $I_{d_T}$ with covariance $\Sigma$. For gain $A$ their (3.2.7) is the covariance equation in \eqref{eq:predictive-occupation-external-lyapunov-limit}. Subtracting $B\Sigma+\Sigma B^T=A\Sigma+\Sigma A^T-\Sigma$ from both sides and using \eqref{eq:predictive-occupation-continuation-covariance-factorization} gives their excess covariance equation,
\begin{equation}\label{eq:predictive-occupation-lyapunov-difference}
\begin{split}
B(V-\Sigma)+(V-\Sigma)B^T
&=A\Sigma A^T-A\Sigma-\Sigma A^T+\Sigma\\
&=(A-I_{d_T})\Sigma(A^T-I_{d_T}).
\end{split}
\end{equation}

Inverting the stable Lyapunov operator yields
\begin{equation}\label{eq:predictive-occupation-excess-covariance-integral}
V-\Sigma=
\int_0^\infty e^{-Bt}(A-I_{d_T})\Sigma(A^T-I_{d_T})e^{-B^Tt}\,dt
\succeq0.
\end{equation}

Together, \eqref{eq:predictive-occupation-stationary-covariance-order} and \eqref{eq:predictive-occupation-excess-covariance-integral} establish
\begin{equation}\label{eq:predictive-occupation-three-way-covariance-order}
V\succeq\Sigma\succeq\Gamma.
\end{equation}

If $V=\Gamma$, the order forces $V=\Sigma$. If $V=\Sigma$, equation~\eqref{eq:predictive-occupation-lyapunov-difference} gives
$(A-I_{d_T})\Sigma(A^T-I_{d_T})=0$. Positive definiteness of $\Sigma$ then implies $A=I_{d_T}$. Conversely, $A=I_{d_T}$ gives $\Gamma=\Sigma$, and uniqueness of the Lyapunov solution gives $V=\Sigma$.

Finally, $A=I_{d_T}$ means that $K(p)^T$ fixes $T$ pointwise. Invariance also gives $K(p)^Tp=p$. Since $\mathbf1^Tp=1$,
\[
\mathbb R^d=T\oplus\operatorname{span}(p),
\]
so $K(p)^T=I_d$. This proves the equivalence
\begin{equation}\label{eq:predictive-occupation-equality-characterization}
V=\Gamma
\quad\Longleftrightarrow\quad
V=\Sigma
\quad\Longleftrightarrow\quad
K(p)=I_d.
\end{equation}

For linear drift $-A$ and noise covariance $\Gamma$ the optimal-gain bound of \citet[Theorem~2.1(iii)]{DevrajMeyn2017} is $A^{-1}\Gamma(A^{-1})^T=\Sigma$. Here $V\succeq\Sigma$ compares Gaussian limit covariances for the last iterate without assuming convergence of rescaled second moments. For fixed linear drift, bounded centered i.i.d.\ innovations of covariance $\Gamma$ and gains $j^{-\alpha}$ with $1/2<\alpha<1$, the arithmetic average attains the same benchmark \citep[Theorem~1(a)]{PolyakJuditsky1992}. For our harmonic gains the ratio of the gain difference to the squared current gain tends to one, whereas their (4) requires zero. The same recursion's conditional terminal covariance and its Markov contraction supply the other side of \eqref{eq:predictive-occupation-three-way-covariance-order}.

\subsection{Credible intervals, reversible modes, and continuation ellipsoids}\label{sec:predictive-occupation-credible-intervals-and-reversible-modes}\label{sec:predictive-occupation-ellipsoid-coverage-proof}

We prove \mainref{cor:predictive-occupation-persistent-scalar-coverage}. Fix a nonconstant function vector $f$, and put $u=U^Tf$. The asymptotic sampling and continuation variances of $f^Tq_n$ are
\[
V_f=u^TVu>0,\qquad \Gamma_f=u^T\Gamma u>0.
\]

We use the two Gaussian limits as in the proof of \citet[Corollary~1(i)]{WangFongFrazier2026}, here for the terminal draw. The conditional Gaussian limit in \eqref{eq:predictive-occupation-observed-history-continuation-limit} implies convergence of each fixed posterior quantile, since its limiting distribution is nondegenerate and continuous. Combining this with the external central limit theorem proves that an equal-tailed nominal $1-\alpha$ credible interval for $f^Tp$ has limiting coverage
\begin{equation}\label{eq:predictive-occupation-persistent-smoothing-coverage}
2\Phi_{\mathrm N}\!\left\{z_{1-\alpha/2}(\Gamma_f/V_f)^{1/2}\right\}-1
\le1-\alpha,
\qquad 0<\alpha<1.
\end{equation}

For the exact equality condition, \eqref{eq:predictive-occupation-excess-covariance-integral} gives
\[
u^T(V-\Sigma)u
=\int_0^\infty\|\Sigma^{1/2}(A^T-I_{d_T})e^{-B^Tt}u\|^2\,dt.
\]
If this vanishes, continuity of its nonnegative integrand at zero and positive definiteness of $\Sigma$ imply $A^Tu=u$. Conversely, that identity gives $e^{-B^Tt}u=e^{-t/2}u$, so the integral vanishes and $u^T\Gamma u=u^T\Sigma u$. Since $V-\Gamma=(V-\Sigma)+(\Sigma-\Gamma)$ is a sum of positive semidefinite matrices,
\begin{equation}\label{eq:predictive-occupation-calibrated-contrast-space}
\ker(V-\Gamma)=\ker(V-\Sigma)=\ker(A^T-I_{d_T}).
\end{equation}
For $u=U^Tf$, $A^Tu=u$ says that $K(p)f-f$ is constant, since $UU^Tf$ differs from $f$ by a constant and $K(p)\mathbf1=\mathbf1$. Stationarity makes that constant zero. This proves \mainref{eq:predictive-occupation-scalar-calibration-characterization}. Strict increase of the normal distribution function in \eqref{eq:predictive-occupation-persistent-smoothing-coverage} proves the coverage equality assertion.

If $K(p)$ is irreducible, a real fixed function attains its maximum at every state reachable from a maximizing state, and hence is constant. Thus $V-\Gamma$ is positive definite on $T$ and every nonconstant contrast strictly undercovers. More generally, positive stationary masses exclude transient states: a closed class has no outgoing stationary flux and therefore no incoming flux, and every state of a finite chain reaches a closed class. With $c$ closed communicating classes, fixed functions are precisely the functions constant on each class. Equation~\eqref{eq:predictive-occupation-calibrated-contrast-space} therefore gives $\operatorname{rank}(V-\Gamma)=\operatorname{rank}(V-\Sigma)=d-c$. A reducible non-identity kernel may preserve nonconstant class indicators and calibrate those contrasts.

Let $f$ be a nonconstant real eigenfunction with $pf=0$ and $K(p)f=\beta f$. Then $\beta$ is real and, under \eqref{eq:predictive-occupation-stability-assumption}, $\beta>1/2$. The tangent functional vector $u=U^Tf$ satisfies $A^Tu=\beta u$. Indeed, subtracting an arbitrary constant from a function does not affect its tangent functional, and $K(p)$ preserves constants. Evaluating \eqref{eq:predictive-occupation-external-lyapunov-limit} in direction $u$ gives
\begin{equation}\label{eq:predictive-occupation-reversible-mode-variances}
\Gamma_f=\beta^2\operatorname{Var}_p(f),
\qquad
V_f=\frac{\beta^2}{2\beta-1}\operatorname{Var}_p(f).
\end{equation}

Hence \eqref{eq:predictive-occupation-persistent-smoothing-coverage} reduces to
\begin{equation}\label{eq:predictive-occupation-reversible-mode-coverage-formula}
2\Phi_{\mathrm N}\bigl\{z_{1-\alpha/2}(2\beta-1)^{1/2}\bigr\}-1.
\end{equation}

The excess over efficient sampling variance is
\begin{equation}\label{eq:predictive-occupation-reversible-mode-excess-variance}
V_f-\operatorname{Var}_p(f)
=\frac{(1-\beta)^2}{2\beta-1}\operatorname{Var}_p(f).
\end{equation}

\paragraph{Coverage of continuation ellipsoids}
We next prove \mainref{cor:predictive-occupation-continuation-ellipsoids} in the orthonormal tangent coordinates fixed above. The stability assumption makes $A$ invertible, so $\Gamma=A\Sigma A^T$ is positive definite. The proposed shape matrix is positive definite for every $n\ge1$ because of its $n^{-1}I_{d_T}$ term, and continuity of $K$ at $p$ makes it converge to $\Gamma$ almost surely. More generally, take any positive definite $\widehat\Gamma_n\to\Gamma$ in external probability.

Conditional continuation convergence and the continuous mapping theorem give
\[
\mathcal L_n^*\!\left[
 n\{U^T(q_\infty-q_n)\}^T\widehat\Gamma_n^{-1}\{U^T(q_\infty-q_n)\}
\right]\Rightarrow\chi_{d_T}^2
\]
along every observed path on which both \eqref{eq:predictive-occupation-observed-history-continuation-limit} and $\widehat\Gamma_n\to\Gamma$ hold. Since the $\chi_{d_T}^2$ distribution function is continuous and strictly increasing on $(0,\infty)$, its values at $c_{d_T,\alpha}\pm\varepsilon$ bracket $1-\alpha$, so conditional weak convergence yields $c_{n,\alpha}\to c_{d_T,\alpha}$ $P_p^\infty$-almost surely whenever $\widehat\Gamma_n\to\Gamma$ almost surely (in particular, for the plug-in shape by continuity of $K$ at $p$); for a general positive definite shape converging only in $P_p^\infty$-probability, applying the same pathwise argument along an almost surely convergent further subsequence of any subsequence gives $c_{n,\alpha}\to c_{d_T,\alpha}$ in $P_p^\infty$-probability. Right-continuity of the conditional distribution function at its $(1-\alpha)$-quantile $c_{n,\alpha}$ ensures $\mathsf P_n^*(q_\infty\in E_{n,\alpha})\ge 1-\alpha$ on every finite history; by P\'olya's theorem, the conditional distribution functions converge uniformly to the continuous $\chi_{d_T}^2$ distribution function in the matching mode, so $\mathsf P_n^*(q_\infty\in E_{n,\alpha})\to 1-\alpha$ in that mode even when the finite-sample continuation law has atoms.

Externally, the central limit theorem and Slutsky's theorem yield
\[
n\{U^T(q_n-p)\}^T\widehat\Gamma_n^{-1}\{U^T(q_n-p)\}
\Rightarrow\sum_{j=1}^{d_T}\nu_jZ_j^2.
\]
Since $d_T\ge1$ and $\nu_j\ge1$ for all $j$ by \eqref{eq:predictive-occupation-three-way-covariance-order}, the distribution of $\sum_{j=1}^{d_T}\nu_jZ_j^2$ is continuous, so $c_{n,\alpha}\to c_{d_T,\alpha}$ in $P_p^\infty$-probability and Slutsky's theorem give $P_p^\infty(p\in E_{n,\alpha})\to\Pr(\sum_{j=1}^{d_T}\nu_jZ_j^2\le c_{d_T,\alpha})$ without requiring independence between $q_n$ and $c_{n,\alpha}$. Because $\sum_{j=1}^{d_T}\nu_jZ_j^2\ge\sum_{j=1}^{d_T}Z_j^2$ pointwise, this limit is at most $\Pr(\sum_{j=1}^{d_T}Z_j^2\le c_{d_T,\alpha})=1-\alpha$. Suppose $\nu_j>1$ for some $j$. Taking $z_j\in((c_{d_T,\alpha}/\nu_j)^{1/2},c_{d_T,\alpha}^{1/2})$ and taking all other coordinates $z_i$ ($i\ne j$) sufficiently close to zero gives a nonempty open set in $\mathbb R^{d_T}$ on which $\sum_{i=1}^{d_T}z_i^2<c_{d_T,\alpha}<\sum_{i=1}^{d_T}\nu_iz_i^2$. That open set has positive standard normal probability, so the inequality is strict. Otherwise $\nu_1=\cdots=\nu_{d_T}=1$, which holds if and only if $V=\Gamma$, and hence if and only if $K(p)=I_d$ by \eqref{eq:predictive-occupation-equality-characterization}.

For the ordinary Euclidean credible ball $B_{n,\alpha}$, $\|q-q'\|_2^2=\|U^T(q-q')\|_2^2$ for all $q,q'\in\Delta_d$. Since $\Gamma\succ0$ on $T$, the distribution function of $\sum_{j=1}^{d_T}\lambda_j(\Gamma)Z_j^2$ is continuous and strictly increasing on $(0,\infty)$, so pathwise quantile bracketing from \Cref{lem:predictive-occupation-gaussian-coverage-transfer} along the probability-one event \eqref{eq:predictive-occupation-observed-history-continuation-limit} shows that $nR_{n,\alpha}^2$ converges $P_p^\infty$-almost surely (in particular, in $P_p^\infty$-probability) to the unique $(1-\alpha)$-quantile $r_\alpha^2>0$ of $\sum_{j=1}^{d_T}\lambda_j(\Gamma)Z_j^2$, and Slutsky's theorem gives $P_p^\infty(p\in B_{n,\alpha})\to\Pr\{\sum_{j=1}^{d_T}\lambda_j(V)Z_j^2\le r_\alpha^2\}$. Because $V\succeq\Gamma\succ0$, the Courant--Fischer min--max theorem gives $\lambda_j(V)\ge\lambda_j(\Gamma)>0$ for every $1\le j\le d_T$. Coupling both sums with the same independent $Z_1,\ldots,Z_{d_T}\sim N(0,1)$ gives $\sum_{j=1}^{d_T}\lambda_j(V)Z_j^2\ge\sum_{j=1}^{d_T}\lambda_j(\Gamma)Z_j^2$ pointwise and hence limiting coverage at most $1-\alpha$. If $K(p)\ne I_d$, then $V\ne\Gamma$ and $\sum_{j=1}^{d_T}\{\lambda_j(V)-\lambda_j(\Gamma)\}=\operatorname{tr}(V-\Gamma)>0$, so $a:=\lambda_{j_0}(V)>b:=\lambda_{j_0}(\Gamma)>0$ for some $j_0$; on the positive-probability event $\{\sum_{j\ne j_0}\lambda_j(V)Z_j^2<\varepsilon,\ r_\alpha^2/a<Z_{j_0}^2<(r_\alpha^2-\varepsilon)/b\}$ with $\varepsilon=\{(a-b)/(2a)\}r_\alpha^2>0$, we have $\sum_{j=1}^{d_T}\lambda_j(\Gamma)Z_j^2<r_\alpha^2<\sum_{j=1}^{d_T}\lambda_j(V)Z_j^2$, making the inequality strict.

All matrix inverses in $E_{n,\alpha}$ act on the $(d-1)$-dimensional tangent space $T$, since the ambient simplex covariance vanishes in the constant direction $\mathbf1$.

\subsection{Global external consistency}\label{sec:predictive-occupation-global-consistency-proof}

\begin{proof}[\proofof{\mainref{lem:predictive-occupation-global-consistency}}]
Put $e_n=q_n-p$, $Z_n=\|e_n\|^2$, and $\gamma_{n+1}=(a+n+1)^{-1}$. The unscaled increment $\Delta_{n+1}=K(q_n)^Te_{X_{n+1}}-q_n$ has Euclidean norm at most two, because both terms are probability vectors. Invariance gives $E_p(\Delta_{n+1}\mid\mathcal F_n)=-K(q_n)^Te_n$. Expanding the squared error and applying \mainref{eq:predictive-occupation-global-radial-coercivity} yields
\[
E_p(Z_{n+1}\mid\mathcal F_n)
\le Z_n-2\kappa_0\gamma_{n+1}Z_n+4\gamma_{n+1}^2.
\]
The consistency conclusion already follows from \citet[Theorem~1]{Blum1954}. Use $x=q-p$ and $f(x)=\|x\|^2$ as in his Example~I, which assumes a particular drift. For $q\in\Delta_d^\circ$ take $Y_x=K(q)^Te_X-q$ with $X\sim p$. Then $U(x)=2\langle x,E_p Y_x\rangle\le-2\kappa_0\|x\|^2$. Elsewhere in $\mathbb R^d$ put $Y_x=-x/(1+\|x\|)$, so $U(x)=-2\|x\|^2/(1+\|x\|)$. Thus $U$ is bounded away from zero on the negative side outside each ball about zero, and $V_a(x)=2E_p\|Y_x\|^2\le8$ everywhere in his notation. The gains have divergent sum and summable squares, and the iterates stay in $\Delta_d^\circ$ by convexity. Taking target $p$ and response $-Y_{q-p}$ also gives the vector criterion of \citet[Theorem~1 and its vector extension]{Gladyshev1965}. Under continuation $X\sim q$ gives zero mean instead.

The displayed bound is the almost-supermartingale inequality of \citet[Theorem~1]{RobbinsSiegmund1971}, with zero multiplicative error and summable additive error. Indeed, let $b_n=4\sum_{k=n+1}^\infty(a+k)^{-2}$. Then $b_n\to0$ and $Y_n=Z_n+b_n$ is a nonnegative supermartingale satisfying
\[
E_p(Y_{n+1}\mid\mathcal F_n)
\le Y_n-2\kappa_0\gamma_{n+1}Z_n.
\]
Hence $Y_n$ converges almost surely, and taking expectations and summing gives $2\kappa_0 E_p\sum_{n\ge0}\gamma_{n+1}Z_n\le E_pY_0<\infty$. Thus $Z_n$ has an almost-sure limit and $\sum_{n\ge0}\gamma_{n+1}Z_n<\infty$ almost surely; since $\sum_n\gamma_{n+1}=\infty$, that limit must be zero.
\end{proof}

\paragraph{Symmetric proposals}
Consider the Metropolis--Hastings kernel in \mainref{eq:predictive-occupation-persistent-mh-kernel} with connected symmetric proposal $H$ and maximum off-diagonal row sum $\rho_{\max}$. Since $0\le K(q)_{i,j}\le H_{i,j}=H_{j,i}$ for $i\ne j$, both off-diagonal row and column sums of $K(q)$ are at most $\rho_{\max}$, so Gershgorin's theorem gives $v^T\{K(q)+K(q)^T\}v\ge 2(1-2\rho_{\max})\|v\|^2$ and \mainref{lem:predictive-occupation-global-consistency} yields $q_n\to p$ almost surely whenever $\rho_{\max}<1/2$. Moreover, $q\mapsto K(q)$ is continuous on $\Delta_d^\circ$, connectedness makes $K(p)$ irreducible, and reversibility places $\operatorname{spec}(A)\subset[1-2\rho_{\max},1)$. Whenever $\rho_{\max}<1/4$ (or $\rho_{\max}<1/2$ with $\min\operatorname{spec}(A)>1/2$), \mainref{thm:predictive-occupation-sampling-resampling-covariance-order}, \mainref{cor:predictive-occupation-persistent-scalar-coverage}, and \mainref{cor:predictive-occupation-continuation-ellipsoids} give strict asymptotic undercoverage of $I_{n,\alpha}(f)$ for every nonconstant $f$ and of $E_{n,\alpha}$ and $B_{n,\alpha}$.

\subsection{Persistent within-cell smoothing on a partitioned space}\label{sec:predictive-occupation-within-cell-wedge-proof}

On a general standard Borel space $E$ equipped with a finite Borel partition $(A_1,\ldots,A_J)$ satisfying $Q_0(A_j),P(A_j)>0$ for every $j$, consider \mainref{eq:predictive-occupation-harmonic-update} with the $Q_i$-invariant within-cell kernel
\begin{equation}\label{eq:predictive-occupation-within-cell-kernel}
K_i(x,\cdot)=c\delta_x+(1-c)Q_i(\cdot\mid A_j)\qquad(x\in A_j,\ 1\le j\le J).
\end{equation}
At $c=0$, the cell laws stay fixed at $Q_0(\cdot\mid A_j)$ \citep[Example~11]{BertiDreassiPratelliRigo2021}, whereas for $0<c\le1$ the full transition follows from their Theorem~4 together with the relaxation in Example~16. For $\Phi:E\to\mathcal H$ with $\sup_x\|\Phi(x)\|\le B<\infty$, decompose $C_\Phi(P)=\Sigma_{\mathrm b}+\Sigma_{\mathrm w}$ into $\Sigma_{\mathrm b}=\sum_{j=1}^J P(A_j)\{P(\Phi\mid A_j)-P\Phi\}\otimes\{P(\Phi\mid A_j)-P\Phi\}$ and $\Sigma_{\mathrm w}=\sum_{j=1}^J P(A_j)C_\Phi\{P(\cdot\mid A_j)\}$, and for $\ell\in\mathcal H$ put $\sigma_{\mathrm b,\ell}^2=\langle\ell,\Sigma_{\mathrm b}\ell\rangle$ and $\sigma_{\mathrm w,\ell}^2=\langle\ell,\Sigma_{\mathrm w}\ell\rangle$.

\begin{proposition}\label{prop:predictive-occupation-within-cell-covariance-wedge}
Under independent sampling $P^\infty$ with \eqref{eq:predictive-occupation-within-cell-kernel}, for every $0<c\le1$ we have $\mathsf W_{2,\mathcal H}\{\mathcal L_n^*(Z_n),N_{\mathcal H}(0,\Gamma)\}\to0$ $P^\infty$-almost surely with $\Gamma=\Sigma_{\mathrm b}+c^2\Sigma_{\mathrm w}$; whenever $C_\Phi(P)\ne0$, the scaled ball radius satisfies $n^{1/2}R_{n,\alpha}\to q_{\Gamma,\alpha}>0$ $P^\infty$-almost surely (and in particular in $P^\infty$-probability) for every $\alpha\in(0,1)$, where $q_{\Gamma,\alpha}$ is the $(1-\alpha)$-quantile of $\|G_\Gamma\|$ for $G_\Gamma\sim N_{\mathcal H}(0,\Gamma)$. When $1/2<c\le1$, we also have $n^{1/2}(Q_n\Phi-P\Phi)\Rightarrow N_{\mathcal H}(0,V)$, where
\begin{equation}\label{eq:predictive-occupation-within-cell-covariances}
V=\Sigma_{\mathrm b}+\frac{c^2}{2c-1}\Sigma_{\mathrm w}
\succeq C_\Phi(P)\succeq
\Sigma_{\mathrm b}+c^2\Sigma_{\mathrm w}=\Gamma,
\end{equation}
with $V=C_\Phi(P)=\Gamma$ at $c=1$. For every $\alpha\in(0,1)$ and $1/2<c\le1$, whenever $C_\Phi(P)\ne0$, $P^\infty(P\Phi\in B_{n,\alpha})\to\Pr(\|G_V\|\le q_{\Gamma,\alpha})\le1-\alpha$ for $G_V\sim N_{\mathcal H}(0,V)$, with equality at $c=1$ and, for $1/2<c<1$, strict inequality if and only if $\Sigma_{\mathrm w}\ne0$; and whenever $\sigma_{\mathrm b,\ell}^2+\sigma_{\mathrm w,\ell}^2>0$,
\begin{equation}\label{eq:predictive-occupation-within-cell-coverage}
P^\infty\bigl\{\langle\ell,P\Phi\rangle\in I_{n,\alpha}(\ell)\bigr\}
\longrightarrow
2\Phi_{\mathrm N}\!\left[z_{1-\alpha/2}\left\{
\frac{\sigma_{\mathrm b,\ell}^2+c^2\sigma_{\mathrm w,\ell}^2}
{\sigma_{\mathrm b,\ell}^2+c^2\sigma_{\mathrm w,\ell}^2/(2c-1)}
\right\}^{1/2}\right]-1\le1-\alpha,
\end{equation}
with equality at $c=1$ and, for $1/2<c<1$, strict inequality if and only if $\sigma_{\mathrm w,\ell}^2>0$.
\end{proposition}

\begin{proof}
The fixed partition rule of \citet[Example~11]{BertiDreassiPratelliRigo2021} retains only the between-cell variance \citep[Example~2]{BertiPratelliRigo2021}. We keep its P\'olya urn for the labels \citep[Theorem~8]{BertiDreassiLeisenPratelliRigo2023kernel} and update the cell laws.

Put $a_j=aQ_0(A_j)>0$, $p_j=P(A_j)>0$, $P_j=P(\cdot\mid A_j)$, and $\mu_j=P_j\Phi$ ($1\le j\le J$). By the law of total covariance across $(A_1,\ldots,A_J)$, $C_\Phi(P)=\sum_{j=1}^J p_j\{C_\Phi(P_j)+\mu_j\otimes\mu_j\}-(P\Phi)\otimes(P\Phi)=\Sigma_{\mathrm b}+\Sigma_{\mathrm w}$. On every finite history $X_{1:n}\in E^n$, $K_i(x,A_j)=1_{A_j}(x)$ gives $(a+n)Q_n(A_j)=a_j+N_{n,j}>0$, where $N_{n,j}=\sum_{i=1}^n1_{A_j}(X_i)$. Thus $S_{n,j}:=Q_n(\cdot\mid A_j)$ is well defined and measurable in the history, and integrating \eqref{eq:predictive-occupation-within-cell-kernel} against $Q_i$ on each $A_j$ yields $Q_iK_i=Q_i$ on every history. The full update also follows from \citet[Theorem~4 and Example~16]{BertiDreassiPratelliRigo2021}. Take their base measure to be $Q_i$, their kernel to be the identity, and, with $\gamma=1/(a+i+1)$ and $A(y)$ the cell of $y$, put
\[
f(y,z)=1-\gamma+\gamma(1-c)\frac{1_{A(y)}(z)}{Q_i\{A(y)\}}.
\]
This symmetric function can exceed one. The relaxation in Example~16 applies since $0\le f\le1+1/\min_j a_j$ by the cell mass identity above and $\int f(y,z)Q_i(dz)=1-\gamma c$. The resulting measure $f(y,z)Q_i(dz)+\gamma c\delta_y(dz)$ is nonnegative and is precisely the next forecast after observing $y$.

When $X_{n+1}\notin A_j$, $S_{n+1,j}=S_{n,j}$; when $X_{n+1}\in A_j$ is the $(m+1)$-st visit to $A_j$ ($m=N_{n,j}$), $(a+n+1)Q_{n+1}(\cdot\cap A_j)=(a_j+m+1-c)S_{n,j}+c\delta_{X_{n+1}}$, so dividing by $a_j+m+1$ gives the exact local visit recursion
\begin{equation}\label{eq:predictive-occupation-within-cell-local-recursion}
S^{(j)}_{m+1}=S^{(j)}_m+\eta_{j,m}\bigl(\delta_{Y_{j,m+1}}-S^{(j)}_m\bigr),\qquad
\eta_{j,m}=\frac c{a_j+m+1},\qquad S^{(j)}_0=Q_0(\cdot\mid A_j),
\end{equation}
with $S_{n,j}=S^{(j)}_{N_{n,j}}$, where $Y_{j,1},Y_{j,2},\ldots$ denotes the stream of observations falling in $A_j$. For a stream drawn from its own predictions, the identity kernel and $m\eta_{j,m}\to c$ give the variance factor $c^2$ in the scalar conditional Gaussian limit in probability of \citet[Theorem~1 with~(10)]{BertiPratelliRigo2021}. We must also combine the streams at their random visit counts and compare with independent sampling.

Under external sampling $P^\infty$, let $L_i\in\{1,\ldots,J\}$ be the cell index of $X_i$. We may realize $X_i=Y_{L_i,N_{i,L_i}}$ using an i.i.d.\ label sequence $(L_i)_{i\ge1}$ with $\Pr(L_i=j)=p_j$ and $J$ mutually independent i.i.d.\ streams $(Y_{j,m})_{m\ge1}\sim P_j^\infty$, independent of $(L_i)_{i\ge1}$. Fix $0<c\le1$ and $j\in\{1,\ldots,J\}$. Because $0<\eta_{j,m}<1$, $\sum_{m\ge0}\eta_{j,m}=\infty$, and $\sum_{m\ge0}\eta_{j,m}^2<\infty$, applying the Robbins--Siegmund supermartingale argument of \Cref{sec:predictive-occupation-global-consistency-proof} to \eqref{eq:predictive-occupation-within-cell-local-recursion} gives $S^{(j)}_m\Phi\to\mu_j$ and $S^{(j)}_mg\to P_jg$ almost surely for each fixed bounded Borel $g:E\to\mathbb R$ (without requiring $c>1/2$), whence $\|C_\Phi(S^{(j)}_m)-C_\Phi(P_j)\|_1\to0$ almost surely by the finite-rank projection-tail bound of \Cref{sec:predictive-occupation-conditional-terminal-calibration}. Because $N_{n,j}/n\to p_j>0$ and $q_{n,j}:=Q_n(A_j)=(a_j+N_{n,j})/(a+n)\to p_j$ $P^\infty$-almost surely, it follows for all $0<c\le1$ that $S_{n,j}\Phi\to\mu_j$ and $\|C_\Phi(S_{n,j})-C_\Phi(P_j)\|_1\to0$ $P^\infty$-almost surely for every $1\le j\le J$.

To prove the conditional continuation limit for any $0<c\le1$, fix a history $h=X_{1:n}$ at step $n$ and put $m_{n,j}=N_{n,j}$. At each step $i\ge n$, we can generate $X_{i+1}\sim Q_i=\sum_{j=1}^J Q_i(A_j)S_{i,j}$ by first drawing the cell index $L_{i+1}$ from the $J$-color P\'olya urn with weights $(a_1+N_{i,1},\ldots,a_J+N_{i,J})$ and then, given $L_{i+1}=j$, advancing the $j$-th within-cell martingale $M^{(j)}_{k+1}=M^{(j)}_k+\{c/(a_j+m_{n,j}+k+1)\}(\delta_{Y^*_{j,k+1}}-M^{(j)}_k)$ ($k\ge0$, $M^{(j)}_0=S_{n,j}$) via a draw $Y^*_{j,k+1}\sim M^{(j)}_k$. Under $\mathsf P_{n,h}^*$, the cell-index sequence and the $J$ processes $(M^{(j)}_k)_{k\ge0}$ are mutually independent, and the limiting cell weights $W^*=(W^*_1,\ldots,W^*_J)\sim\operatorname{Dirichlet}\{(a+n)q_{n,1},\ldots,(a+n)q_{n,J}\}$ satisfy $W^*_j>0$ almost surely, so every cell is visited infinitely often and $\Theta_\infty=\sum_{j=1}^J W^*_j\Theta^*_{j,\infty}$ $\mathsf P_{n,h}^*$-almost surely, where $\Theta^*_{j,\infty}=\lim_{k\to\infty}M^{(j)}_k\Phi$, giving the decomposition $n^{1/2}(\Theta_\infty-Q_n\Phi)=\sum_{j=1}^J n^{1/2}(W^*_j-q_{n,j})S_{n,j}\Phi+\sum_{j=1}^J n^{1/2}W^*_j(\Theta^*_{j,\infty}-S_{n,j}\Phi)$ on every history. Now take any observed sample path along which $m_{n,j}/n\to p_j>0$ (so $m_{n,j}>0$ for all $j$ at all large $n$), $q_{n,j}\to p_j$, $S_{n,j}\Phi\to\mu_j$, and $\|C_\Phi(S_{n,j})-C_\Phi(P_j)\|_1\to0$ for all $1\le j\le J$, an event of $P^\infty$-probability one. Along that path, $n^{1/2}(W^*-q_n)\Rightarrow N_{\mathbb R^J}\{0,\operatorname{diag}(p)-pp^T\}$, so $W^*_j\to p_j$ in $\mathsf P_{n,h}^*$-probability and $\sum_{j=1}^J n^{1/2}(W^*_j-q_{n,j})S_{n,j}\Phi\Rightarrow N_{\mathcal H}(0,\Sigma_{\mathrm b})$. In cell $j$, Doob's inequality gives $\mathsf E_{n,h}^*\sup_{k\ge0}|M^{(j)}_kg-S_{n,j}g|^2\le 16c^2/(a_j+m_{n,j})\to0$ for bounded $|g|\le1$, so $\sup_{k\ge0}\|C_\Phi(M^{(j)}_k)-C_\Phi(P_j)\|_1\to0$ in $\mathsf P_{n,h}^*$-probability, while $m_{n,j}\sum_{k=0}^\infty\{c/(a_j+m_{n,j}+k+1)\}^2\to c^2$. Truncating at $k=m_{n,j}^2$ as in \eqref{eq:predictive-occupation-continuation-tail-truncation} and applying the bounded-increment martingale central limit theorem on finite-rank projections (with projection-tail second moments controlled by $\operatorname{tr}\{(I-P_r)C_\Phi(S_{n,j})\}\to\operatorname{tr}\{(I-P_r)C_\Phi(P_j)\}$) gives $m_{n,j}^{1/2}(\Theta^*_{j,\infty}-S_{n,j}\Phi)\Rightarrow N_{\mathcal H}\{0,c^2C_\Phi(P_j)\}$. For $n$ large enough that every $m_{n,j}>0$, factoring $n^{1/2}W^*_j=W^*_j(n/m_{n,j})^{1/2}m_{n,j}^{1/2}$ in
\[
n^{1/2}(\Theta_\infty-Q_n\Phi)
=\sum_{j=1}^J n^{1/2}(W^*_j-q_{n,j})S_{n,j}\Phi
+\sum_{j=1}^J W^*_j\left(\frac n{m_{n,j}}\right)^{1/2}m_{n,j}^{1/2}\bigl(\Theta^*_{j,\infty}-S_{n,j}\Phi\bigr),
\]
mutual independence and Slutsky's theorem give conditional weak convergence to $N_{\mathcal H}(0,\Gamma)$ with $\Gamma=\Sigma_{\mathrm b}+c^2\Sigma_{\mathrm w}$, and \eqref{eq:predictive-occupation-uniform-fourth-moment} upgrades this to $\mathsf W_{2,\mathcal H}$ convergence $P^\infty$-almost surely. Whenever $C_\Phi(P)\ne0$, $c>0$ gives $\Gamma\ne0$, so $\|G_\Gamma\|$ has a continuous, strictly increasing distribution function on $[0,\infty)$ (by the proof of \Cref{lem:predictive-occupation-gaussian-coverage-transfer}), and pathwise quantile bracketing at $q_{\Gamma,\alpha}\pm\varepsilon$ along the probability-one event yields $n^{1/2}R_{n,\alpha}\to q_{\Gamma,\alpha}>0$ $P^\infty$-almost surely.

Assume now that $1/2<c\le1$ for the external sampling limit and coverage comparison. Fix $j\in\{1,\ldots,J\}$ and unroll \eqref{eq:predictive-occupation-within-cell-local-recursion} as
\[
S^{(j)}_m\Phi-\mu_j
=w_{j,m,0}\bigl(S^{(j)}_0\Phi-\mu_j\bigr)
+\sum_{l=1}^m w_{j,m,l}\bigl\{\Phi(Y_{j,l})-\mu_j\bigr\},
\]
where $w_{j,m,0}=\prod_{r=0}^{m-1}(1-\eta_{j,r})=O(m^{-c})=o(m^{-1/2})$ (using $c>1/2$) and $w_{j,m,l}=\eta_{j,l-1}\prod_{r=l}^{m-1}(1-\eta_{j,r})=O(m^{-c}l^{c-1})$. At a deterministic visit count the sampling limit for each scalar projection of positive variance under $P_j$ is the one in \citet[Theorem~9]{Chung1954}, with the offset $a_j$ treated in \Cref{sec:predictive-occupation-an-exact-covariance-interpretation-for-deterministic-interventions}. The Hilbert-space limit at a fixed count also follows from \citet[Corollary~2.7 and Remark~2.8]{Berger1986}, with drift operator $cI$ and limiting noise covariance $c^2C_\Phi(P_j)$. Apply the argument of \Cref{sec:predictive-occupation-the-external-stochastic-approximation-limit} on the closure of the range of $C_\Phi(P_j)$. The orthogonal component consists only of the initial error multiplied by $w_{j,m,0}=o(m^{-1/2})$.

To obtain the limit directly, note that $s^{(j)}_m=\sum_{l=1}^m w_{j,m,l}^2$ satisfies $s^{(j)}_0=0$, $s^{(j)}_{m+1}=(1-\eta_{j,m})^2s^{(j)}_m+\eta_{j,m}^2$, and $ms^{(j)}_m\to c^2/(2c-1)$, while $\max_{1\le l\le m}m^{1/2}w_{j,m,l}\to0$. Applying the Lindeberg central limit theorem on finite-rank projections $P_r\mathcal H$, together with $\sup_{m\ge1}E_P\|(I-P_r)m^{1/2}(S^{(j)}_m\Phi-\mu_j)\|^2\le C[\|(I-P_r)(S^{(j)}_0\Phi-\mu_j)\|^2+\operatorname{tr}\{(I-P_r)C_\Phi(P_j)\}]\to0$ as $r\to\infty$, yields $m^{1/2}(S^{(j)}_m\Phi-\mu_j)\Rightarrow G^{(j)}\sim N_{\mathcal H}\{0,c^2C_\Phi(P_j)/(2c-1)\}$ as $m\to\infty$. Writing $Q_n\Phi-P\Phi=\sum_{j=1}^J(q_{n,j}-p_j)\mu_j+\sum_{j=1}^J q_{n,j}(S^{(j)}_{N_{n,j}}\Phi-\mu_j)$ and $W_n=\sum_{j=1}^J n^{1/2}q_{n,j}(S^{(j)}_{N_{n,j}}\Phi-\mu_j)$ (well defined even when $N_{n,j}=0$), condition on $\mathcal G_{\mathrm{lab}}=\sigma(L_1,L_2,\ldots)$. Along $P^\infty$-almost every label trajectory, $N_{n,j}\to\infty$, $N_{n,j}/n\to p_j>0$, and $q_{n,j}\to p_j$ for each $j$; once $N_{n,j}>0$ for all $1\le j\le J$, we may factor $W_n=\sum_{j=1}^J q_{n,j}(n/N_{n,j})^{1/2}\cdot N_{n,j}^{1/2}(S^{(j)}_{N_{n,j}}\Phi-\mu_j)$, and because $(S^{(1)}_m),\ldots,(S^{(J)}_m)$ are mutually independent and independent of $\mathcal G_{\mathrm{lab}}$, along each such label trajectory the conditional law of $W_n$ given $\mathcal G_{\mathrm{lab}}$ converges weakly to $\sum_{j=1}^J p_j^{1/2}G^{(j)}\sim N_{\mathcal H}\{0,c^2\Sigma_{\mathrm w}/(2c-1)\}$. Meanwhile, $n^{1/2}\sum_{j=1}^J(q_{n,j}-p_j)\mu_j=n^{1/2}\sum_{j=1}^J(N_{n,j}/n-p_j)\mu_j+O(n^{-1/2})$ is $\mathcal G_{\mathrm{lab}}$-measurable and converges in law to $N_{\mathcal H}(0,\Sigma_{\mathrm b})$. Conditioning characteristic functions on $\mathcal G_{\mathrm{lab}}$ and applying bounded convergence therefore gives $n^{1/2}(Q_n\Phi-P\Phi)\Rightarrow N_{\mathcal H}(0,V)$ with $V$ in \eqref{eq:predictive-occupation-within-cell-covariances}.

Because $V-C_\Phi(P)=\{(1-c)^2/(2c-1)\}\Sigma_{\mathrm w}\succeq0$ and $C_\Phi(P)-\Gamma=(1-c^2)\Sigma_{\mathrm w}\succeq0$ for $1/2<c\le1$ (with equality at $c=1$), \eqref{eq:predictive-occupation-within-cell-covariances} holds, and quantile transfer as in \eqref{eq:predictive-occupation-persistent-smoothing-coverage} yields \eqref{eq:predictive-occupation-within-cell-coverage}, with equality at $c=1$ and, for $1/2<c<1$, strict inequality if and only if $\sigma_{\mathrm w,\ell}^2>0$. Finally, suppose $C_\Phi(P)\ne0$, so $V\succeq\Gamma\ne0$. Combining $n^{1/2}R_{n,\alpha}\to q_{\Gamma,\alpha}>0$ $P^\infty$-almost surely with $n^{1/2}\|Q_n\Phi-P\Phi\|\Rightarrow\|G_V\|$ (the distribution function of $\|G_V\|$ is continuous on $[0,\infty)$) via Slutsky's theorem and the Portmanteau theorem yields $P^\infty(P\Phi\in B_{n,\alpha})\to\Pr(\|G_V\|\le q_{\Gamma,\alpha})$. Ordering the eigenvalues $\lambda_1(M)\ge\lambda_2(M)\ge\cdots\ge0$ of $M\in\{V,\Gamma\}$ decreasingly, min--max gives $\lambda_j(V)\ge\lambda_j(\Gamma)$ for all $j\ge1$, so coupling $\|G_V\|^2=\sum_{j\ge1}\lambda_j(V)Z_j^2$ and $\|G_\Gamma\|^2=\sum_{j\ge1}\lambda_j(\Gamma)Z_j^2$ with independent $Z_j\sim N(0,1)$ gives $\Pr(\|G_V\|\le q_{\Gamma,\alpha})\le 1-\alpha$, with equality when $c=1$ or $\Sigma_{\mathrm w}=0$ ($V=\Gamma$). If $1/2<c<1$ and $\Sigma_{\mathrm w}\ne0$, then $\operatorname{tr}(V-\Gamma)=\{2c^2(1-c)/(2c-1)\}\operatorname{tr}\Sigma_{\mathrm w}>0$, so $a:=\lambda_{j_0}(V)>b:=\lambda_{j_0}(\Gamma)\ge0$ for some $j_0\ge1$. Set $\varepsilon=\{(a-b)/(2a)\}q_{\Gamma,\alpha}^2>0$ and $S_{-j_0}=\sum_{j\ne j_0}\lambda_j(V)Z_j^2$; choosing $M>j_0$ with $\sum_{j>M}\lambda_j(V)<\varepsilon/4$, Markov's inequality on the tail $j>M$ and small values of $Z_j^2$ for $j\le M$ ($j\ne j_0$) give $\Pr(S_{-j_0}<\varepsilon)>0$, and intersecting with the independent event $\{q_{\Gamma,\alpha}^2/a<Z_{j_0}^2<(q_{\Gamma,\alpha}^2-\varepsilon)/b\}$ (with $(q_{\Gamma,\alpha}^2-\varepsilon)/0=+\infty$) yields $\|G_\Gamma\|^2<q_{\Gamma,\alpha}^2<\|G_V\|^2$ with positive probability, proving $\Pr(\|G_V\|\le q_{\Gamma,\alpha})<1-\alpha$.
\end{proof}

\subsection{Critical and subcritical spectral collapse and binary product proposals}\label{sec:predictive-occupation-spectral-threshold-collapse-proof}

Consider first the scalar refresh rule in \mainref{eq:predictive-occupation-global-invariant-family} extended to $0<c\le1/2$. For a nonconstant contrast $u$, put $x_i=u^Tq_{i-1}$, $\theta=u^Tp$ and $\epsilon_i=\theta-u^Te_{X_i}$. Under $P_p^\infty$ these errors are independent, centered and bounded, with common variance $\sigma^2=u^T\Sigma_0 u>0$ by interiority. Then
\[
x_{i+1}=x_i-\{x_i-\theta+\epsilon_i\}/(i b_i),\qquad b_i=(a+i)/(ci).
\]
For the unshifted recursion ($a=0$), take drift $x\mapsto cx$ after centering and errors $c\epsilon_i$ in \citet[Theorems~1--2]{MajorRevesz1973} to obtain the critical normal limit and the slower almost sure convergence. Their representation~(6) is discussed by \citet[pp.~1201--1202]{LaiRobbins1979} for constant $b_i$, here $1/c$. For every $a>0$ we can use \citet[Theorem~4(ii)--(iii)]{LaiRobbins1979} with slope one since $b_i-1/c=O(i^{-1})$ satisfies their~(2.6). At $c=1/2$ their~(1.21) gives $(n/\log n)^{1/2}u^T(q_n-p)\Rightarrow N(0,\sigma^2/4)$. For $R>0$ the event in \mainref{eq:predictive-occupation-spectral-collapse} confines this variable to an interval of radius $R\|u\|/(\log n)^{1/2}$, whose probability tends to zero.

For $0<c<1/2$, it suffices to show that the almost sure limit at scale $n^c$ has no atom at zero. Write $\pi_n=\prod_{i=1}^n\{1-c/(a+i)\}\sim Dn^{-c}$ with $D>0$, since the remainders in the logarithmic expansion are summable. Then
\[
\frac{u^T(q_n-p)}{\pi_n}
=u^T(q_0-p)-\sum_{i=1}^n\frac{c\epsilon_i}{(a+i)\pi_i}
\longrightarrow S\quad\text{almost surely}.
\]
Indeed, the independent centered summands have square-summable weights of order $i^{c-1}$. Since each weight is nonzero, the largest atom of every summand has mass $r=\max_t P_p^\infty(\epsilon_1=t)<1$. For any sequence of constants the probabilities that the summands differ from the corresponding constants sum to infinity. Hence $S$ has no atoms \citep[Theorem~XIII]{Levy1931}. To see this directly, fix $z\in\mathbb R$. Given all observations except $X_{n+1}$, the event $S=z$ specifies at most one value of $\epsilon_{n+1}$. Hence $P_p^\infty(S=z\mid\mathcal F_n)\le r$ by iterated conditioning. These probabilities converge almost surely to $1_{\{S=z\}}$, which must therefore vanish. It follows that $n^{1/2}|u^T(q_n-p)|\to\infty$ almost surely. Divergence of the scaled second moment \citep[Appendix~A.1]{DevrajMeyn2017} alone cannot establish escape in probability.

This reduction uses a fixed real projection that obeys the scalar recursion at every state. A possibly complex left eigenvector $w^*A=\lambda w^*$ at $p$ need not yield a closed recursion away from $p$. With only continuity of $K$ at $p$ and no assumption that $q_n\to p$, we localize backward over $[\lfloor n/L\rfloor,n)$ on the event that $n^{1/2}\|q_n-p\|$ is bounded.

\begin{proof}[\proofof{\mainref{thm:predictive-occupation-spectral-threshold-collapse}}]
In the orthonormal tangent coordinates of \Cref{sec:predictive-occupation-setup-and-tangent-coordinates}, write $\theta_i=U^T(q_i-p)$ ($i\ge0$), so $\|\theta_i\|_2=\|q_i-p\|_2$, and put $\zeta_{i+1}=U^T(e_{X_{i+1}}-p)$ and $B_i=\{(i+1)/(a+i+1)\}U^TK(q_i)^TU$. Under $P_p^\infty$, $(\zeta_i)_{i\ge1}$ are bounded i.i.d.\ centered vectors in $\mathbb R^{d_T}$ with positive definite covariance $\Sigma=U^T\Sigma_0U\succ0$, $\|B_i\|_{2\to2}\le C_0<\infty$ for all $i\ge0$, and invariance $K(q_i)^Tq_i=q_i$ gives
\begin{equation}\label{eq:predictive-occupation-critical-window-recursion}
\theta_{i+1}=\theta_i+\frac{B_i}{i+1}(\zeta_{i+1}-\theta_i).
\end{equation}
Fix $R<\infty$ and $L>1$, set $k=\lfloor n/L\rfloor$, and put $E_n=\{n^{1/2}\|\theta_n\|_2\le R\}$. On $[k,n)$, the forward martingale sums $\sum_{i=k}^{j-1}(i+1)^{-1}B_i\zeta_{i+1}$ have $L^2$-maximal norm $O(n^{-1/2})$ by Doob's inequality, hence so do the backward noise tails $\sum_{i=j}^{n-1}(i+1)^{-1}B_i\zeta_{i+1}$. Summing \eqref{eq:predictive-occupation-critical-window-recursion} backward from $n$ to $j\in[k,n]$ bounds $\|\theta_j\|_2\le\|\theta_n\|_2+\max_{k\le r\le n}\|\sum_{i=r}^{n-1}(i+1)^{-1}B_i\zeta_{i+1}\|_2+\sum_{i=j}^{n-1}C_0(i+1)^{-1}\|\theta_i\|_2$; absorbing the $i=j$ term once $k+1>2C_0$ and iterating backward across $j\in[k,n)$ with $\prod_{i=k}^{n-1}\{1-C_0/(i+1)\}^{-1}=O_L(1)$ yield
\begin{equation}\label{eq:predictive-occupation-backward-window-localization}
1_{E_n}\max_{k\le j\le n}n^{1/2}\|\theta_j\|_2=O_{P_p^\infty}(1).
\end{equation}

Set $\Pi_{j,n}=\prod_{i=j}^{n-1}\{I_{d_T}-A/(i+1)\}$ for $k\le j\le n$, so $\sup_{k\le j\le n}\|\Pi_{j,n}\|_{2\to2}=O_L(1)$ and $\Pi_{j,n}=(j/n)^A+o(1)$ uniformly on $k\le j\le n$ as $n\to\infty$. Unrolling \eqref{eq:predictive-occupation-critical-window-recursion} from $k$ to $n$ gives $n^{1/2}\theta_n=H_{n,L}+W_{n,L}+\Delta^{\mathrm{dr}}_{n,L}+\Delta^{\mathrm{no}}_{n,L}$, where $H_{n,L}=n^{1/2}\Pi_{k,n}\theta_k$, $W_{n,L}=n^{1/2}\sum_{i=k}^{n-1}(i+1)^{-1}\Pi_{i+1,n}A\zeta_{i+1}$, $\Delta^{\mathrm{dr}}_{n,L}=n^{1/2}\sum_{i=k}^{n-1}(i+1)^{-1}\Pi_{i+1,n}(A-B_i)\theta_i$, and $\Delta^{\mathrm{no}}_{n,L}=n^{1/2}\sum_{i=k}^{n-1}(i+1)^{-1}\Pi_{i+1,n}(B_i-A)\zeta_{i+1}$. For any $M<\infty$, define the stopping time $\tau_M=\inf\{i\ge k:n^{1/2}\|\theta_i\|_2>M\}$. Because $K$ is continuous at $p$ and $(i+1)/(a+i+1)\to1$, the deterministic bound
\[
\varepsilon_{n,M}:=\sup_{\substack{k\le i<n,\ q\in\Delta_d^\circ\\ \|q-p\|_2\le Mn^{-1/2}}}
\left\|\frac{i+1}{a+i+1}U^TK(q)^TU-A\right\|_{2\to2}\longrightarrow0
\]
holds as $n\to\infty$ at each fixed $M$. On $\{\tau_M\ge n\}$, $\|\Delta^{\mathrm{dr}}_{n,L}\|_2\le C_L M\varepsilon_{n,M}\to0$, while the stopped martingale sum $\Delta^{\mathrm{no}}_{n,L,M}:=n^{1/2}\sum_{i=k}^{n-1}1_{\{i<\tau_M\}}(i+1)^{-1}\Pi_{i+1,n}(B_i-A)\zeta_{i+1}$ agrees with $\Delta^{\mathrm{no}}_{n,L}$ on $\{\tau_M\ge n\}$ and satisfies $E_p\|\Delta^{\mathrm{no}}_{n,L,M}\|_2^2\le C'_L\varepsilon_{n,M}^2\to0$ unconditionally without conditioning on $E_n$. By \eqref{eq:predictive-occupation-backward-window-localization}, $\lim_{M\to\infty}\limsup_{n\to\infty}P_p^\infty(E_n\cap\{\tau_M<n\})=0$, so $1_{E_n}(\|\Delta^{\mathrm{dr}}_{n,L}\|_2+\|\Delta^{\mathrm{no}}_{n,L}\|_2)\to0$ in $P_p^\infty$-probability.

Because the matrices $\Pi_{i+1,n}A$ are deterministic, $W_{n,L}$ is independent of $\mathcal F_k$ and hence independent of $H_{n,L}$. For fixed $L$ the summands have norm $O_L(n^{-1/2})$ and their covariance sum converges by a Riemann sum. Thus the Lindeberg central limit theorem gives $W_{n,L}\Rightarrow N_{d_T}(0,V_L)$ as $n\to\infty$, where
\[
V_L=\int_{1/L}^1 x^{A-I_{d_T}}A\Sigma A^T x^{A^T-I_{d_T}}\,dx.
\]
Choose a complex left eigenvector $w^*A=\lambda w^*$ ($w\in\mathbb C^{d_T}\setminus\{0\}$) for the assumed eigenvalue $\lambda\ne0$ with $\operatorname{Re}\lambda\le1/2$. Then $w^*\Sigma w>0$ and
\[
w^*V_Lw=|\lambda|^2(w^*\Sigma w)\int_{1/L}^1 x^{2\operatorname{Re}\lambda-2}\,dx\longrightarrow\infty
\qquad(L\to\infty),
\]
diverging as $\log L$ at the critical threshold $\operatorname{Re}\lambda=1/2$ and algebraically as $L^{1-2\operatorname{Re}\lambda}$ when $\operatorname{Re}\lambda<1/2$ (fixing $L$ and letting $n\to\infty$ first, then sending $L\to\infty$, which yields no general rate in $n$). Hence $\lambda_{\max}(V_L)\to\infty$ as $L\to\infty$. Projecting onto a real unit eigenvector $u_L\in\mathbb R^{d_T}$ with $u_L^TV_Lu_L=\lambda_{\max}(V_L)$, uniform convergence of the distribution functions of $u_L^TW_{n,L}$ to $N\{0,\lambda_{\max}(V_L)\}$ and independence of $W_{n,L}$ from $H_{n,L}$ yield
\[
\limsup_{n\to\infty}P_p^\infty(E_n)
\le\limsup_{n\to\infty}P_p^\infty\bigl(|u_L^TH_{n,L}+u_L^TW_{n,L}|\le R+1\bigr)
\le 2\Phi_{\mathrm N}\!\left\{\frac{R+1}{\lambda_{\max}(V_L)^{1/2}}\right\}-1.
\]
Sending $L\to\infty$ proves \mainref{eq:predictive-occupation-spectral-collapse}. Finally, continuation orthogonality bounds $n\mathsf E_n^*\|q_\infty-q_n\|_2^2\le 4n\sum_{i=n}^\infty(a+i+1)^{-2}\le C_a$ on every history, so Markov's inequality gives $n^{1/2}R_{n,\alpha}\le(C_a/\alpha)^{1/2}$ pathwise and $P_p^\infty(p\in B_{n,\alpha})\le P_p^\infty\{n^{1/2}\|q_n-p\|_2\le(C_a/\alpha)^{1/2}\}\to0$.
\end{proof}

\paragraph{Independent coordinate flips on fixed-dimension binary tables}
In the supplementary code of \citet{AgnolettoRigonDunson2026} (\texttt{classification/Functions\_Class.cpp} and \texttt{classification/class\_lambda.R}), binary proposals multiply independent coordinate flips, flipping ten covariates at probability $1/4$ alongside a tuned response flip rate, step exponent $2/3$, and averaging over ten data permutations. Here we keep the independent flips but use a common rate, the unit harmonic step, one observation order and infinite continuation. The tuned response, power step and permutation averaging are outside this calculation.

On $E=\{0,1\}^k$ ($d=2^k$, fixed $k\ge1$) with $0<\delta<1/2$, the independent coordinate-flip proposal $H_{\mathrm{prod}}(x,y)=\delta^{\|x-y\|_1}(1-\delta)^{k-\|x-y\|_1}$ is symmetric with strictly positive entries and off-diagonal row sum $\rho_{\max}=1-(1-\delta)^k$. At $p=2^{-k}\mathbf1$, $p_y/p_x=1$ for all $x,y\in\{0,1\}^k$, so $K(p)=H_{\mathrm{prod}}$. Because $H_{\mathrm{prod}}$ is the $k$-fold tensor power of $\bigl(\begin{smallmatrix}1-\delta&\delta\\ \delta&1-\delta\end{smallmatrix}\bigr)$, whose eigenvectors $(1,1)^T$ and $(1,-1)^T$ have eigenvalues $1$ and $1-2\delta$, the Walsh characters $\chi_S(x)=(-1)^{\sum_{m\in S}x_m}$ ($S\subseteq\{1,\ldots,k\}$) form an orthogonal eigenbasis of $K(p)$, with $T=\operatorname{span}\{\chi_S:S\ne\varnothing\}$ and eigenvalues $\beta_{|S|}=(1-2\delta)^{|S|}\in(0,1)$ of multiplicity $\binom{k}{|S|}$ ($1\le|S|\le k$). Thus $\min\operatorname{spec}(A)=(1-2\delta)^k>0$: when $(1-2\delta)^k\le1/2$ (including $\delta=1/4$ for all $k\ge1$, critical at $k=1$ and subcritical for $k\ge2$), \mainref{thm:predictive-occupation-spectral-threshold-collapse} yields $P_p^\infty(p\in B_{n,\alpha})\to0$; when $(1-2\delta)^k>1/2$, $(1-\delta)^k>(1-2\delta)^k>1/2$ gives $\rho_{\max}<1/2$, so \mainref{lem:predictive-occupation-global-consistency} gives $q_n\to p$ $P_p^\infty$-almost surely and \mainref{thm:predictive-occupation-sampling-resampling-covariance-order}, \mainref{cor:predictive-occupation-persistent-scalar-coverage}, and \mainref{cor:predictive-occupation-continuation-ellipsoids} give positive limiting coverage strictly below $1-\alpha$ for $B_{n,\alpha}$, $E_{n,\alpha}$, and every nonconstant contrast. For $k=1$, each nonconstant contrast is an invertible affine function of the first coordinate. In the collapse regime its equal-tailed interval also has vanishing coverage, since both endpoints differ from the predictive mean by $O(n^{-1/2})$ by the same conditional second-moment bound. At $p=2^{-k}\mathbf1$, $\min_{x,y}K(p)(x,y)/p_y=2^k\delta^k=(2\delta)^k$, giving the minorization threshold $(2\delta)^k\ge 1-g^{-1}$ in \mainref{rem:predictive-occupation-compensating-gain}.
\section{Predictive inference under an adaptive intervention budget}\label{sec:predictive-occupation-predictive-inference-under-an-adaptive-occupation-budget}

\subsection{Bounded feature operators and coherent intervention families}\label{sec:predictive-occupation-two-coherent-intervention-models}

Throughout this appendix, we set $\gamma_{n+1}=(a+n+1)^{-1}$ with $a>0$, and fix a deterministic nondecreasing budget $m:\mathbb N_0\to[0,\infty)$ satisfying $m(n)=o(n)$. On a standard Borel space $E$, we consider $K_i=(1-u_i)I+u_iM_i$, where $M_i$ is a predictable $Q_i$-invariant Markov kernel ($Q_iM_i=Q_i$) and the predictable weights $u_i$ obey
\begin{equation}\label{eq:predictive-occupation-every-history-budget}
0\le u_i\le1,
\qquad S_n^{\mathrm{int}}:=\sum_{i<n}u_i\le m(n)
\quad\text{on every history and for every }n.
\end{equation}

Suppose $\Psi:E\to\mathcal H_0$ is a Borel map into a separable real Hilbert space $\mathcal H_0$ with $\sup_x\|\Psi(x)\|_{\mathcal H_0}\le B<\infty$, and suppose \mainref{eq:predictive-occupation-feature-operator-criterion} holds, so that $(\nu M_i)\Psi=L_i(\nu\Psi)$ with $\|L_i(h)\|_{\mathcal H_0\to\mathcal H_0}\le L<\infty$ for every finite history $h\in E^i$ ($i\ge0$) and every finite signed Borel measure $\nu$ on $E$ with $\nu(E)=0$. Testing \mainref{eq:predictive-occupation-feature-operator-criterion} on $\nu=\delta_y-\delta_z$ ($y,z\in E$) and integrating back against any zero-mass finite signed Borel measure $\nu$ shows that this condition is equivalent to the row criterion that $M_i\Psi(y)-L_i\Psi(y)$ is constant in $y\in E$ (for all $y\in E$, including $Q_i$-null rows), with $Q_i$-invariance fixing the constant as $(I-L_i)Q_i\Psi$. Moreover, the drift norm bound below uses only pointwise existence of a bounded linear operator $L_i$ with $\|L_i\|\le L$ at each history (because the drift $P(K_i-I)\Psi=u_iP(M_i-I)\Psi$ is already measurable from predictability of $K_i$, requiring no operator-valued selection theorem). Write $\Phi(x)=c_0+T\Psi(x)$ for a fixed $c_0\in\mathcal H$ and bounded linear map $T:\mathcal H_0\to\mathcal H$ into a separable real Hilbert space $\mathcal H$, so $\sup_x\|\Phi(x)\|_{\mathcal H}\le B_\Phi:=\|c_0\|_{\mathcal H}+\|T\|B<\infty$ and $(Q-Q')\Phi=T(Q\Psi-Q'\Psi)$ for all probability measures $Q,Q'$ on $E$. Three concrete families satisfy \mainref{eq:predictive-occupation-feature-operator-criterion}:

\begin{enumerate}
\item \emph{General-space refresh.} Take $\mathcal H_0=\mathcal H$, $\Psi=\Phi$, and
\begin{equation}\label{eq:predictive-occupation-refresh-kernel-update}
K_i(x,\cdot)=(1-u_i)\delta_x+u_iQ_i,
\qquad
Q_{i+1}=Q_i+\gamma_{i+1}(1-u_i)(\delta_{X_{i+1}}-Q_i).
\end{equation}
This is \citet[(1) and (4)]{BertiDreassiPratelliRigo2021} with $\alpha(y)=\delta_y$ and predictable weight $q_i=1-\gamma_{i+1}(1-u_i)$ on the previous forecast. Their rule allows $q_i=1$, so that $u_i=1$ freezes the forecast. Here $M_i(x,\cdot)=Q_i$, so $(\nu M_i)\Psi=\nu(E)(Q_i\Psi)=0$ whenever $\nu(E)=0$, giving $L_i=0$ ($L=0$).
\item \emph{Arbitrary finite-state invariant matrices.} Let $E=\{1,\ldots,d\}$, write probabilities as columns, take $\Psi(x)=e_x\in\mathbb R^d$ ($B=1$), and let $M_i$ be any predictable row-stochastic matrix satisfying $M_i^Tq_i=q_i$ (without continuity, reversibility, spectral-gap, or differentiability assumptions), updating by
\begin{equation}\label{eq:predictive-occupation-finite-state-kernel-update}
K_i=(1-u_i)I+u_iM_i,
\qquad
q_{i+1}=q_i+\gamma_{i+1}(K_i^Te_{X_{i+1}}-q_i).
\end{equation}
Here we have $(\nu M_i)\Psi=M_i^T(\nu\Psi)$ for every signed vector $\nu$, with $\|M_i^T\|_{2\to2}\le\|M_i\|_F\le d^{1/2}$, so \mainref{eq:predictive-occupation-feature-operator-criterion} holds with $L=d^{1/2}$; moreover, if $q_0\in\Delta_d^\circ$, then $q_{i+1}\ge(1-\gamma_{i+1})q_i$ keeps $q_i\in\Delta_d^\circ$ on every finite history.
\item \emph{Discrete symmetric-proposal Metropolis--Hastings.} Extending the fixed-proposal discrete update of \citet[arXiv:2507.08629v2, Definition~1]{AgnolettoRigonDunson2026} to history-dependent proposals, let $E=\mathbb N_0$ (or a finite set), take $\Psi(x)=e_x\in\ell^2(E)$ ($B=1$), and let $H^{(i)}$ be a predictable symmetric row-stochastic proposal ($H^{(i)}_{x,y}=H^{(i)}_{y,x}$). Set $M_i(x,y)=H^{(i)}_{x,y}\min\{1,q_i(y)/q_i(x)\}$ for $y\ne x$ and $M_i(x,x)=1-\sum_{y\ne x}M_i(x,y)$ when $q_i(x)>0$, and set $M_i(x,\cdot)=\delta_x$ when $q_i(x)=0$. On every history, $M_i$ is measurable and satisfies $q_i(x)M_i(x,y)=\min\{q_i(x),q_i(y)\}H^{(i)}_{x,y}$ for all $x\ne y$, including when $q_i(x)=0$ or $q_i(y)=0$, so $M_i$ is $q_i$-reversible. Moreover, $\sum_{y\in E}M_i(x,y)=1$, and symmetry of $H^{(i)}$ gives $\sum_{x\in E}M_i(x,y)\le M_i(y,y)+\sum_{x\ne y}H^{(i)}_{x,y}=M_i(y,y)+\sum_{x\ne y}H^{(i)}_{y,x}\le2$. By the Cauchy--Schwarz inequality, every $z\in\ell^2(E)$ therefore satisfies
\[
\|M_i^Tz\|_{\ell^2}^2
\le\sum_{y\in E}\left(\sum_{x\in E}M_i(x,y)\right)\left(\sum_{x\in E}M_i(x,y)|z_x|^2\right)
\le 2\sum_{x\in E}|z_x|^2\sum_{y\in E}M_i(x,y)=2\|z\|_{\ell^2}^2,
\]
which bounds $\|M_i^T\|_{\ell^2\to\ell^2}\le 2^{1/2}$ ($L=2^{1/2}$) regardless of the cardinality of $E$ and without lower bounds on $q_0$ or $p$. Since every finite signed measure $\nu$ on $E$ belongs to $\ell^1(E)\subseteq\ell^2(E)$ and $(\nu M_i)(y)=\sum_{x\in E}\nu(x)M_i(x,y)$ converges absolutely in $\ell^1(E)$, we have $(\nu M_i)\Psi=M_i^T(\nu\Psi)$ for $L_i=M_i^T$. Moreover, when an unclipped Metropolis--Hastings kernel $K_i$ is formed directly from $H^{(i)}$ with supremum off-diagonal mass $r_i=\sup_{x\in E}\sum_{y\ne x}H^{(i)}_{x,y}$, setting $u_i=r_i$ and $\widetilde H^{(i)}=r_i^{-1}\{H^{(i)}-(1-r_i)I\}$ when $r_i>0$ produces a symmetric stochastic proposal whose Metropolis--Hastings kernel $M_i$ satisfies $K_i=(1-r_i)I+r_iM_i$ and $\|M_i^T\|_{\ell^2\to\ell^2}\le 2^{1/2}$ on every history (and $\|M_i^T\|_{2\to2}\le d^{1/2}$ for asymmetric proposals on $E=\{1,\ldots,d\}$).
\end{enumerate}

The mixture form $K_i=(1-u_i)I+u_iM_i$ covers every predictable $Q_i$-invariant Markov kernel $K_i$ on a standard Borel space $E$ (where the diagonal is measurable) that admits a predictable scalar bound $u_i\in[0,1]$ satisfying $K_i(x,\{x\}^c)\le u_i$ for every $x\in E$ and $\sum_{i<n}u_i\le m(n)$ (requiring a supplied predictable bound rather than an unqualified supremum over $E$, which need not be measurable in the history): setting $M_i=u_i^{-1}\{K_i-(1-u_i)I\}$ when $u_i>0$ and $M_i=I$ when $u_i=0$ defines a predictable $Q_i$-invariant Markov kernel with $K_i=(1-u_i)I+u_iM_i$, bringing the rule under \mainref{prop:predictive-occupation-sqrt-budget-calibration}. For \mainref{thm:predictive-occupation-coverage-under-adaptive-sublinear-intervention-budgets}, \mainref{eq:predictive-occupation-feature-operator-criterion} remains an additional requirement; on a countable discrete space $E$ with $\Psi(x)=e_x\in\ell^2(E)$, if both off-diagonal row sums $\sum_{y\ne x}K_i(x,y)\le u_i$ and off-diagonal column sums $\sum_{x\ne y}K_i(x,y)\le u_i$ hold for every $x,y\in E$, then every column sum of $M_i$ is at most $2$ (and $1$ when $u_i=0$), so the same Cauchy--Schwarz bound yields $\|M_i^T\|_{\ell^2\to\ell^2}\le 2^{1/2}$ ($L=2^{1/2}$) without requiring $K_i$ to be of Metropolis--Hastings form.

Comparing $K_i$ and $K_{i-1}$ with the identity bounds their uniform total-variation difference by $u_i+u_{i-1}$ and cumulative change through step $n$ by $2m(n+1)$. This gives the numerical waning condition in \citet[Assumption~4.1]{LaitinenVihola2026} at scale $n$, and at scale $n^{1/2}$ when $m(n)=o(n^{1/2})$. Their Theorem~4.4 and Lemma~6.2 and the increasingly rare adaptations of \citet[Algorithm~1 and Theorem~1]{ChimisovLatuszynskiRoberts2018} concern chains with a common stationary target. Here $K_i$ smooths a fresh observation and need neither mix across $E$ nor preserve a fixed target.

All these rules preserve the current forecast, so the stationarity criterion of \citet[Theorem~3.1]{BertiPratelliRigo2012} gives c.i.d.\ sequences under their working laws, as in \mainref{sec:predictive-occupation-two-laws-and-one-predictive-strategy}. For external i.i.d.\ observations from $P$, define $\Delta_n=Q_n\Psi-P\Psi\in\mathcal H_0$, $e_n=\|\Delta_n\|_{\mathcal H_0}$, and the lifetime error exceedance count $N_\varepsilon(e)=\sum_{n\ge0}1\{e_n>\varepsilon\}$ ($\varepsilon>0$). We prove
\begin{equation}\label{eq:predictive-occupation-intervention-moment-bounds}
E_Pe_n^2\le\frac{C}{n+1},
\qquad
E_Pe_n^4\le\frac{C}{(n+1)^2},
\qquad
E_PN_\varepsilon(e)\le C\varepsilon^{-2},\quad\varepsilon>0.
\end{equation}

Because $e_0\le2B$, the constants depend only on $a$, the budget function $m$, the feature bound $B$, and the deterministic operator bound $L$, uniformly over $Q_0$, the admissible adaptive intervention policy, and the sampling distribution $P$. In the finite-state model, if $p_j\ge b>0$, the same expected lifetime error-exceedance bound holds for Hellinger error, with a constant also depending on $b$.

\subsection{A fourth-moment lemma for adaptive perturbations}\label{sec:predictive-occupation-a-fourth-moment-lemma-for-adaptive-perturbations}

The next lemma bounds fourth moments along a dyadic block recursion under any deterministic sublinear budget.

\begin{lemma}\label{lem:predictive-occupation-fourth-moments-under-adaptive-perturbations}
Fix $a>0$, and suppose an $(\mathcal F_n)$-adapted sequence $(U_n)_{n\ge0}$ in a separable real Hilbert space $\mathcal H_0$ satisfies
\begin{equation}\label{eq:predictive-occupation-perturbed-recursion}
U_{n+1}=U_n+\frac{u_nD_nU_n}{a+n}+\zeta_{n+1},
\end{equation}
where $D_n$ is predictable with $\|D_n\|\le L$, $\zeta_{n+1}$ is a martingale difference with a fixed deterministic norm bound, and \eqref{eq:predictive-occupation-every-history-budget} holds. If $U_0$ has finite fourth moment, then
\begin{equation}\label{eq:predictive-occupation-perturbed-fourth-moment}
E\|U_n\|^4\le C(n+1)^2.
\end{equation}

\end{lemma}

\begin{proof}
Let $N$ be dyadic and set $Z_j=\sum_{i=N}^{j-1}\zeta_{i+1}$. Summing \eqref{eq:predictive-occupation-perturbed-recursion}, using the budget, and taking the maximum over the block gives the pathwise inequality
\begin{equation}\label{eq:predictive-occupation-dyadic-block-inequality}
\sup_{N\le j\le2N}\|U_j\|
\le\|U_N\|+\sup_{N\le j\le2N}\|Z_j\|
+\delta_N\sup_{N\le j\le2N}\|U_j\|,
\qquad
\delta_N=\frac{Lm(2N)}{a+N}\longrightarrow0.
\end{equation}

A bounded-increment Hilbert martingale has
\begin{equation}\label{eq:predictive-occupation-block-martingale-fourth-moment}
\left\|\sup_{N\le j\le2N}\|Z_j\|\right\|_{L^4}
\le CN^{1/2}.
\end{equation}

Summing the increment bound \eqref{eq:predictive-occupation-fourth-moment-increment} across $N\le i<2N$ with $E\|Z_i\|^2\le C(i-N)$ gives $E\|Z_{2N}\|^4\le CN^2$, and Doob's $L^4$ maximal inequality applied to the nonnegative submartingale $\|Z_j\|$ yields \eqref{eq:predictive-occupation-block-martingale-fourth-moment}.

Since $\delta_N\to0$, we have $\delta_N<1$ for all sufficiently large dyadic $N$, and rearranging \eqref{eq:predictive-occupation-dyadic-block-inequality} gives $\sup_{N\le j\le2N}\|U_j\|\le(1-\delta_N)^{-1}(\|U_N\|+\sup_{N\le j\le2N}\|Z_j\|)$. Setting $v_k=\|U_{2^k}\|_{L^4}/2^{k/2}$, the $L^4$ triangle inequality and \eqref{eq:predictive-occupation-block-martingale-fourth-moment} give
\begin{equation}\label{eq:predictive-occupation-dyadic-recursion}
v_{k+1}\le\frac{v_k+C}{2^{1/2}(1-\delta_{2^k})}.
\end{equation}

Because $2^{-1/2}(1-\delta_{2^k})^{-1}<1$ for all sufficiently large $k$, we obtain $\sup_k v_k<\infty$, and applying \eqref{eq:predictive-occupation-dyadic-block-inequality} within each dyadic block $[2^k,2^{k+1}]$ establishes \eqref{eq:predictive-occupation-perturbed-fourth-moment} after absorbing finitely many initial indices into $C$.
\end{proof}

\subsection{Learning and lifetime error exceedances}\label{sec:predictive-occupation-learning-and-predictive-occupation}

Under the operator criterion in \mainref{eq:predictive-occupation-feature-operator-criterion}, set $U_n=(a+n)\Delta_n$ with $\Delta_n=Q_n\Psi-P\Psi$ as above, and $\zeta_{n+1}=K_n\Psi(X_{n+1})-PK_n\Psi$. Because $K_n$ is a Markov kernel and $\sup_x\|\Psi(x)\|_{\mathcal H_0}\le B$, $\zeta_{n+1}$ is an external Hilbert martingale difference of norm at most $2B$. Since $Q_nK_n=Q_n$ and $(P-Q_n)(E)=0$, applying \mainref{eq:predictive-occupation-feature-operator-criterion} to $\nu=P-Q_n$ gives
\[
PK_n\Psi-Q_n\Psi=(P-Q_n)\{(1-u_n)I+u_nM_n\}\Psi
=-\bigl\{I-u_n(I-L_n)\bigr\}\Delta_n,
\]
and hence $E_P(\Delta_{n+1}\mid\mathcal F_n)=\{I-\gamma_{n+1}+\gamma_{n+1}u_n(I-L_n)\}\Delta_n$. Multiplying by $a+n+1$ yields the exact perturbation recursion
\begin{equation}\label{eq:predictive-occupation-finite-state-error-recursion}
U_{n+1}=U_n+\frac{u_n(I-L_n)U_n}{a+n}+\zeta_{n+1},
\end{equation}
which reduces in the refresh family \eqref{eq:predictive-occupation-refresh-kernel-update} ($L_n=0$, $\xi_{n+1}=\Phi(X_{n+1})-P\Phi$) to
\begin{equation}\label{eq:predictive-occupation-refresh-error-recursion}
U_{n+1}=U_n+\frac{u_nU_n}{a+n}+(1-u_n)\xi_{n+1},
\end{equation}
and in the finite-state and countable symmetric Metropolis--Hastings families ($\Psi(x)=e_x$, $L_n=M_n^T$) to $\zeta_{n+1}=K_n^T(e_{X_{n+1}}-p)$. Because $\|I-L_n\|_{\mathcal H_0\to\mathcal H_0}\le 1+L$ deterministically on every history and $\|U_0\|\le 2aB$, \Cref{lem:predictive-occupation-fourth-moments-under-adaptive-perturbations} applies directly to \eqref{eq:predictive-occupation-finite-state-error-recursion}. Division by $(a+n)^4$ gives the fourth-moment bound in \eqref{eq:predictive-occupation-intervention-moment-bounds}, and Cauchy--Schwarz gives the second-moment bound.

For scalar sample means, finiteness of the expected count at every positive threshold is complete convergence \citep[Section~2(iii)]{HsuRobbins1947}. For i.i.d.\ observations of finite variance, \citet[Corollary~5.7]{Muller1972} gives the limit law of $\varepsilon^2N_\varepsilon(e)$ as $\varepsilon\downarrow0$ (after scaling for positive variance), and $\varepsilon^2E_PN_\varepsilon(e)$ tends to the variance \citep[p.~173]{Heyde1975}. For a fixed estimator satisfying a uniform approximation condition, \citet[Sections~7A--B]{HjortFenstad1992} give a limit in distribution for the scaled count (their count is $Q_\varepsilon$), compute the mean of that limit, and state without proof that the scaled expected counts converge to that mean under conditions simpler than those of their Section~6. Here we need a bound on the expectation itself at every threshold, uniform over $P$ and the admissible adaptive policies and valid in Hilbert space.

\citet[Section~2.1]{Hutter2003} bounds the expected number of deviations above $\varepsilon$ by the sum of mean squared errors divided by $\varepsilon^2$. Here the bound on $E_Pe_n^2$ is of order $(n+1)^{-1}$ and need not be summable. We recover the same order in $\varepsilon$ by splitting the fourth-moment bound at the time scale $\varepsilon^{-2}$.

Because $e_n\le 2B$, $N_\varepsilon(e)=0$ for $\varepsilon\ge 2B$, and for every $\varepsilon>0$,
\begin{equation}\label{eq:predictive-occupation-expected-occupation-sum}
E_PN_\varepsilon(e)
\le\sum_{n\ge0}\min\left\{1,\frac{C}{\varepsilon^4(n+1)^2}\right\}
\le C'\varepsilon^{-2}.
\end{equation}

Splitting the sum at order $\varepsilon^{-2}$ proves the last inequality. The finite-horizon bound up to time $N$ is $C\min\{N,\varepsilon^{-2}\}$. This argument also proves $e_n\to0$ almost surely (on $E=\mathbb N_0$ with $\Psi(x)=e_x\in\ell^2(\mathbb N_0)$, coordinatewise convergence of probability vectors also gives $\|q_n-p\|_1\to0$). The fourth moment is needed for this deduction: the second-moment estimate alone would give a divergent harmonic bound for the lifetime error exceedance count.

For finite-state Hellinger distance on $E=\{1,\ldots,d\}$,
\begin{equation}\label{eq:predictive-occupation-finite-state-hellinger-bound}
h^2(p,q)=\frac12\sum_j
\frac{(p_j-q_j)^2}{(p_j^{1/2}+q_j^{1/2})^2}
\le\frac{\|p-q\|_2^2}{2b}
\quad\text{when }\min_jp_j\ge b.
\end{equation}

Squaring \eqref{eq:predictive-occupation-finite-state-hellinger-bound} when $\min_jp_j\ge b>0$ gives $E_Ph^4(p,q_n)\le(4b^2)^{-1}E_P\|p-q_n\|_2^4\le C_b(n+1)^{-2}$, which proves the stated Hellinger exceedance bound by the summation in \eqref{eq:predictive-occupation-expected-occupation-sum}, whereas on general and countable spaces \eqref{eq:predictive-occupation-intervention-moment-bounds} controls exceedances in the declared Hilbert feature norm.

\paragraph{Small-threshold exceedance limit for a fixed sampling law}
The nonasymptotic estimate \eqref{eq:predictive-occupation-expected-occupation-sum} holds at every threshold $\varepsilon>0$ uniformly over $P$, $Q_0$, and admissible adaptive policies. At a fixed external i.i.d.\ sampling law $P$ and $a>0$, the adaptive policies also retain the sample mean's small-threshold exceedance limit law and exact asymptotic constant. Let $\Phi:E\to\mathcal H$ be a bounded Borel feature into a separable real Hilbert space $\mathcal H$ ($\sup_x\|\Phi(x)\|_{\mathcal H}\le B_\Phi<\infty$) and define the lifetime feature-norm exceedance count
\[
N_\varepsilon(\Phi)=\sum_{n\ge0}1\bigl\{\|Q_n\Phi-P\Phi\|_{\mathcal H}>\varepsilon\bigr\}
\qquad(\varepsilon>0),
\]
which coincides with $N_\varepsilon(e)$ when $\Phi=\Psi$. Suppose that predictable $Q_i$-invariant mixtures $K_i=(1-u_i)I+u_iM_i$ obey the every-history budget \eqref{eq:predictive-occupation-every-history-budget} in either of two regimes: \textup{(i)}~\mainref{eq:predictive-occupation-feature-operator-criterion} holds for bounded $\Psi:E\to\mathcal H_0$ with $\Phi=c_0+T\Psi$ and $m(n)=o(n)$, or \textup{(ii)}~$(M_i)$ are arbitrary predictable $Q_i$-invariant kernels and $m(n)=o(n^{1/2})$. Let $(B_t)_{t\ge0}$ be a continuous centered $\mathcal H$-valued Brownian motion with time-one covariance $C_\Phi(P)$ (no variance floor is required; when $C_\Phi(P)=0$, $B_t\equiv0$). Then, as $\varepsilon\downarrow0$,
\[
\begin{aligned}
\varepsilon^2 N_\varepsilon(\Phi)&\Longrightarrow\int_0^\infty 1\{\|B_t\|_{\mathcal H}>t\}\,dt,\\
\varepsilon^2 E_PN_\varepsilon(\Phi)&\longrightarrow\operatorname{tr}C_\Phi(P)
=E\int_0^\infty 1\{\|B_t\|_{\mathcal H}>t\}\,dt.
\end{aligned}
\]
Including $n=0$ changes $\varepsilon^2N_\varepsilon(\Phi)$ by at most $\varepsilon^2$. For scalar sample means, the nondegenerate limit law is that of \citet[Corollary~5.7]{Muller1972}, and the limit of $\varepsilon^2E_PN_\varepsilon(\Phi)$ is that of \citet[p.~173]{Heyde1975}. In regime~\textup{(ii)}, the pathwise bound \eqref{eq:predictive-occupation-general-budget-tv-and-feature} verifies the uniform approximation condition of \citet[(2.6)--(2.7)]{HjortFenstad1992}, so for $\mathcal H=\mathbb R^p$ and nonsingular $C_\Phi(P)$ the limiting count law follows from their Section~7B. The proof below uses approximation by the sample mean only at each fixed time, as \eqref{eq:predictive-occupation-intervention-empirical-equivalence-proof} supplies in regime~\textup{(i)}. It covers Hilbert-valued features and singular or zero $C_\Phi(P)$, and it proves convergence of expectations, which \citet[Section~7B]{HjortFenstad1992} state without proof for a fixed estimator, from the fourth-moment tail bound.

To prove both limits, verify first that both regimes supply $n^{1/2}(Q_n-\mathbb P_n)\Phi\to0$ in $P^\infty$-probability and a constant $M<\infty$ with $\sup_{n\ge1}n^2E_P\|Q_n\Phi-P\Phi\|_{\mathcal H}^4\le M$. In regime~\textup{(i)}, these follow from \eqref{eq:predictive-occupation-intervention-empirical-equivalence-proof} and the fourth-moment bound in \eqref{eq:predictive-occupation-intervention-moment-bounds} (using $\|Q_n\Phi-P\Phi\|_{\mathcal H}\le\|T\|e_n$). In regime~\textup{(ii)}, the pathwise displacement bound \eqref{eq:predictive-occupation-general-budget-tv-and-feature} gives $n^{1/2}\|(Q_n-\mathbb P_n)\Phi\|_{\mathcal H}\le 2B_\Phi n^{1/2}\{a+m(n)\}/(a+n)\to0$, and combining its fourth power with the i.i.d.\ empirical fourth-moment bound $E_P\|\mathbb P_n\Phi-P\Phi\|_{\mathcal H}^4\le 48B_\Phi^4n^{-2}$ yields the same uniform $O(n^{-2})$ fourth-moment bound. Both \eqref{eq:predictive-occupation-intervention-empirical-equivalence-proof} and \eqref{eq:predictive-occupation-general-budget-tv-and-feature} are proved below without using the present limits.

Set $n_\varepsilon(t)=\lceil t/\varepsilon^2\rceil$ for $t>0$, so that
\[
\begin{aligned}
\varepsilon^2N_\varepsilon(\Phi)
&=\varepsilon^21\{\|Q_0\Phi-P\Phi\|_{\mathcal H}>\varepsilon\}\\
&\quad+\int_0^\infty 1\bigl\{\|Q_{n_\varepsilon(t)}\Phi-P\Phi\|_{\mathcal H}>\varepsilon\bigr\}\,dt.
\end{aligned}
\]
Write $A_{\varepsilon,d,D}$ and $A_{d,D}$ for the integrals over $[d,D]$ ($0<d<D<\infty$) of $1\{\|Q_{n_\varepsilon(t)}\Phi-P\Phi\|_{\mathcal H}>\varepsilon\}$ and $1\{\|B_t\|_{\mathcal H}>t\}$, respectively, and $A=\int_0^\infty 1\{\|B_t\|_{\mathcal H}>t\}\,dt$. For each $t>0$, $B_t$ has the same law as $t^{1/2}B_1$, so $\Pr(\|B_t\|_{\mathcal H}>t)=\Pr(\|B_1\|_{\mathcal H}^2>t)$ and Tonelli's theorem gives
\[
EA=\int_0^\infty\Pr(\|B_1\|_{\mathcal H}^2>t)\,dt
=E\|B_1\|_{\mathcal H}^2=\operatorname{tr}C_\Phi(P).
\]
Likewise, Fubini's theorem yields $\int_d^D\Pr(\|B_t\|_{\mathcal H}=t)\,dt=\int_d^D\Pr(\|B_1\|_{\mathcal H}^2=t)\,dt=0$, so $\Pr(\|B_t\|_{\mathcal H}=t)=0$ for Lebesgue-almost every $t\in[d,D]$ even when $C_\Phi(P)$ is singular or zero. Fix an integer $k\ge1$ and any $t_1,\ldots,t_k\in[d,D]$, and put $n_j=n_\varepsilon(t_j)$. Writing
\[
\begin{aligned}
\varepsilon n_j(Q_{n_j}\Phi-P\Phi)
&=\varepsilon\sum_{i=1}^{n_j}\{\Phi(X_i)-P\Phi\}\\
&\quad+(\varepsilon^2n_j)^{1/2}n_j^{1/2}(Q_{n_j}-\mathbb P_{n_j})\Phi,
\end{aligned}
\]
decomposing the empirical sums into independent blocks across the ordered distinct values of $\{t_1,\ldots,t_k\}$, and applying the bounded Hilbert central limit theorem together with $\varepsilon^2n_j\to t_j$ and empirical tracking give $(\varepsilon n_j\|Q_{n_j}\Phi-P\Phi\|_{\mathcal H}-\varepsilon^2n_j)_{j=1}^k\Rightarrow(\|B_{t_j}\|_{\mathcal H}-t_j)_{j=1}^k$ in $\mathbb R^k$. Because the orthant $(0,\infty)^k$ has boundary contained in $\bigcup_{j=1}^k\{z_j=0\}$, the portmanteau theorem implies
\[
P^\infty\!\left(\bigcap_{j=1}^k\bigl\{\|Q_{n_j}\Phi-P\Phi\|_{\mathcal H}>\varepsilon\bigr\}\right)
\longrightarrow\Pr\!\left(\bigcap_{j=1}^k\bigl\{\|B_{t_j}\|_{\mathcal H}>t_j\bigr\}\right)
\]
for Lebesgue-almost every $(t_1,\ldots,t_k)\in[d,D]^k$. Integrating over $[d,D]^k$ by Fubini and bounded convergence yields $E_P(A_{\varepsilon,d,D}^k)\to E(A_{d,D}^k)$ for every integer $k\ge1$. Since $A_{\varepsilon,d,D}$ and $A_{d,D}$ take values in $[0,D-d]$, polynomial approximation gives $A_{\varepsilon,d,D}\Rightarrow A_{d,D}$ and $E_PA_{\varepsilon,d,D}\to EA_{d,D}$ as $\varepsilon\downarrow0$.

Finally, the omitted lower tail plus $n=0$ contributes at most $d+\varepsilon^2$ to $\varepsilon^2N_\varepsilon(\Phi)$ (and at most $d$ to $A$), while Markov's inequality and the fourth-moment bound give $P^\infty(\|Q_{n_\varepsilon(t)}\Phi-P\Phi\|_{\mathcal H}>\varepsilon)\le M/(\varepsilon^4 n_\varepsilon(t)^2)\le M/t^2$ for $t>0$ and hence upper-tail expectation at most $\int_D^\infty Mt^{-2}\,dt=M/D$ (and $E\{(\|B_1\|_{\mathcal H}^2-D)_+\}\to0$ for $A$). Thus
\[
\begin{aligned}
E_P\bigl|\varepsilon^2N_\varepsilon(\Phi)-A_{\varepsilon,d,D}\bigr|&\le d+\varepsilon^2+M/D,\\
E|A-A_{d,D}|&\le d+E\bigl\{(\|B_1\|_{\mathcal H}^2-D)_+\bigr\}.
\end{aligned}
\]
Comparing expectations directly, and comparing $E_Pg\{\varepsilon^2N_\varepsilon(\Phi)\}$ with $Eg(A)$ for any bounded Lipschitz $g:\mathbb R\to\mathbb R$, then letting $\varepsilon\downarrow0$ followed by $d\downarrow0$ and $D\to\infty$, establishes both $\varepsilon^2E_PN_\varepsilon(\Phi)\to\operatorname{tr}C_\Phi(P)$ and $\varepsilon^2N_\varepsilon(\Phi)\Rightarrow A$.

\subsection{Lifetime error exceedances and adaptive intervention overlap}\label{sec:predictive-occupation-occupation-controls-adaptive-selection-of-the-exceptional-updates}

In converting counts to cumulative loss, \citet[proof of Theorem~A.1]{DannLattimoreBrunskill2017} split an integral of exceedance counts at a threshold. Here the total weight above each threshold is bounded both by the budget and, since $u_i\le1$, by the count itself. Thus pathwise
\begin{equation}\label{eq:predictive-occupation-budget-layer-cake}
S_n^{\mathrm{int}}=\int_0^1\sum_{i<n}1\{u_i>t\}\,dt,
\qquad
\sum_{i<n}u_ie_i
\le\int_0^\infty\min\{m(n),N_t(e)\}\,dt.
\end{equation}

Inequality \eqref{eq:predictive-occupation-expected-occupation-sum} holds for every $t>0$, with $N_t(e)=0$ for $t\ge 2B$. Thus Tonelli and the elementary integral of $\min\{m,Ct^{-2}\}$ give
\begin{equation}\label{eq:predictive-occupation-overlap-bound}
E_P\sum_{i<n}u_ie_i\le2\{Cm(n)\}^{1/2}.
\end{equation}

The bound in \eqref{eq:predictive-occupation-overlap-bound} holds even when the weights $u_i$ are chosen adaptively from $\mathcal F_i$ and concentrate on steps where $e_i$ is large.

Multiplying the update by $a+i+1$ and summing yields
\begin{equation}\label{eq:predictive-occupation-intervention-telescoping}
(a+n)Q_n=aQ_0+\sum_{i<n}\delta_{X_{i+1}}
+\sum_{i<n}\{K_i(X_{i+1},\cdot)-\delta_{X_{i+1}}\}.
\end{equation}

Integrating $\Psi$ against $K_i(X_{i+1},\cdot)-\delta_{X_{i+1}}=u_i\{M_i(X_{i+1},\cdot)-\delta_{X_{i+1}}\}$, invariance $Q_i(M_i-I)=0$ and \mainref{eq:predictive-occupation-feature-operator-criterion} give conditional drift
\[
u_iP(M_i-I)\Psi=u_i(P-Q_i)(M_i-I)\Psi=u_i(I-L_i)\Delta_i,
\]
whose norm is at most $\Lambda u_ie_i$ with $\Lambda=1+L$, while the centered correction $M_n^{\mathrm{mart}}:=\sum_{i<n}u_i\{(M_i-I)\Psi(X_{i+1})-P(M_i-I)\Psi\}$ is a sum of bounded Hilbert martingale differences of conditional second moment at most $\beta^2u_i^2\le\beta^2u_i$ ($\beta:=2B$). To obtain an explicit $L^2$ bound directly from \eqref{eq:predictive-occupation-finite-state-error-recursion} with sharp gap dependence (without relying on fourth moments or dyadic maximal blocks), put $t_i=a+i$ and for this estimate replace sublinearity by the following condition. Suppose there exist $0\le\rho<1$ and an integer $N\ge1$ with $t_N=a+N\ge2$ such that $2\Lambda S_i^{\mathrm{int}}\le\rho t_i$ on every history for all $i\ge N$ (which holds for every sublinear budget $m(i)=o(i)$ at any $\rho\in(0,1)$ for large enough $N$, and for any linear budget $m(i)\le\lambda i$ with $2\Lambda\lambda<1$ at $\rho=2\Lambda\lambda$ and $N=\max\{1,\lceil 2-a\rceil\}$). Set
\[
D:=\max\!\left\{\frac{t_N^2}{t_N-1},\;\frac{1}{1-\rho}\right\},
\qquad
w_i:=\exp\!\left(-\frac{2\Lambda S_i^{\mathrm{int}}}{t_i}\right),
\qquad
Y_i:=w_i\|U_i\|^2.
\]
For every $i\ge N$, $e^{-\rho}\le w_i\le1$, and $S_{i+1}^{\mathrm{int}}=S_i^{\mathrm{int}}+u_i$ makes $w_{i+1}$ $\mathcal F_i$-measurable. Applying $\log(1+x)\le x$ at $x=\Lambda u_i/t_i$ produces an exact next-prefix cancellation:
\[
\log\!\left\{\frac{w_{i+1}}{w_i}\Bigl(1+\frac{\Lambda u_i}{t_i}\Bigr)^2\right\}
\le-\frac{2\Lambda S_{i+1}^{\mathrm{int}}}{t_{i+1}}+\frac{2\Lambda(S_i^{\mathrm{int}}+u_i)}{t_i}
=\frac{2\Lambda S_{i+1}^{\mathrm{int}}}{t_it_{i+1}}
\le\frac{\rho}{t_i},
\]
using the slope bound at $i+1>N$. Because $U_{i+1}=U_i+u_i(I-L_i)U_i/t_i+\zeta_{i+1}$ with $\|\zeta_{i+1}\|\le\beta$, conditional orthogonality and $w_{i+1}\le1$ give $E_P(Y_{i+1}\mid\mathcal F_i)\le\exp(\rho/t_i)Y_i+\beta^2$ for all $i\ge N$. For any $t\ge2$, $e^{1/t}\le(1-1/t)^{-1}=t/(t-1)$, so convexity of $\rho\mapsto(t-1)e^{\rho/t}$ on $[0,1]$ yields $(t-1)e^{\rho/t}\le t-1+\rho$. Since $E_PY_N\le\beta^2t_N^2\le\beta^2D(t_N-1)$ and $1\le D(1-\rho)$, induction yields $E_PY_i\le\beta^2D(t_i-1)$ for every $i\ge N$.

Fix $n\ge1$, put $r_n=\min\{m(n),n\}$ (so $S_n^{\mathrm{int}}\le r_n$ pathwise) and $j=\max(N,\lceil r_n\rceil)$, and split $\sum_{i=0}^{n-1}u_ie_i$ into three ranges.
(i)~On $0\le i<\min(n,N)$, $e_i\le\beta$ gives $\sum_{i=0}^{\min(n,N)-1}u_ie_i\le\beta\min(N,r_n)\le\beta(Nr_n)^{1/2}$ pathwise.
(ii)~On $N\le i<\min(n,j)$ (nonempty only when $j=\lceil r_n\rceil>N\ge1$, so $j-1<r_n$), we have $w_i\ge e^{-\rho}$ and $(t_i-1)/t_i^2<1/t_i<1/i$, so $\|e_i\|_{L^2(P^\infty)}\le\beta(e^\rho D/i)^{1/2}$; Minkowski's inequality and $\sum_{i=N}^{j-1}i^{-1/2}\le\int_0^{j-1}x^{-1/2}\,dx=2(j-1)^{1/2}<2r_n^{1/2}$ give $\|\sum_{i=N}^{\min(n,j)-1}u_ie_i\|_{L^2(P^\infty)}\le 2\beta(e^\rho D r_n)^{1/2}$.
(iii)~On $j\le i<n$ (when $n>j$), $t_i\ge2$ gives $e^{\rho/t_i}\le e^{1/t_i}\le t_i/(t_i-1)\le 1+2/t_i<(t_{i+1}/t_i)^2$, so dividing $E_P(Y_{i+1}\mid\mathcal F_i)\le e^{\rho/t_i}Y_i+\beta^2$ by $t_{i+1}^2$ yields $E_P(Y_{i+1}/t_{i+1}^2\mid\mathcal F_i)\le Y_i/t_i^2+\beta^2/t_{i+1}^2$. Multiplying by the $\mathcal F_i$-measurable nonnegative factor $r_n-S_{i+1}^{\mathrm{int}}$, taking expectations, and telescoping over $j\le i<n$ give
\[
\sum_{i=j}^{n-1}E_P\!\left(\frac{u_iY_i}{t_i^2}\right)
\le E_P\!\left\{\frac{(r_n-S_j^{\mathrm{int}})Y_j}{t_j^2}\right\}
+r_n\beta^2\sum_{i=j}^{n-1}\frac1{t_{i+1}^2}
\le\frac{r_n\beta^2(D+1)}{t_j},
\]
using $E_PY_j\le\beta^2Dt_j$ and $\sum_{i=j}^{n-1}t_{i+1}^{-2}<\sum_{i=j}^{n-1}(t_it_{i+1})^{-1}<t_j^{-1}$. Since $w_i\ge e^{-\rho}$, $\sum_{i=j}^{n-1}u_i\le r_n$, and $t_j>j\ge r_n$, pathwise Cauchy--Schwarz yields
\[
E_P\!\left(\sum_{i=j}^{n-1}u_ie_i\right)^2
\le r_n\sum_{i=j}^{n-1}E_P(u_ie_i^2)
\le e^\rho r_n\sum_{i=j}^{n-1}E_P\!\left(\frac{u_iY_i}{t_i^2}\right)
\le e^\rho\beta^2(D+1)r_n.
\]
Combining the three drift ranges with $\|a(Q_0\Psi-\mathbb P_n\Psi)\|\le\beta a$ and martingale orthogonality $E_P\|M_n^{\mathrm{mart}}\|^2\le\beta^2E_P(S_n^{\mathrm{int}})\le\beta^2r_n$ in \eqref{eq:predictive-occupation-intervention-telescoping} by Minkowski's inequality gives, for every $n\ge1$ and $\Phi(x)=c_0+T\Psi(x)$,
\begin{equation}\label{eq:predictive-occupation-intervention-empirical-equivalence-proof}
\begin{aligned}
&\Bigl[E_P\left\|n^{1/2}\{\mu_\Phi(Q_n)-\mu_\Phi(\mathbb P_n)\}\right\|^2\Bigr]^{1/2}
\\
&\quad\le\frac{2B\|T\|n^{1/2}}{a+n}\Bigl[a+\bigl\{1+\Lambda\bigl(N^{1/2}+2(e^\rho D)^{1/2}+\{e^\rho(D+1)\}^{1/2}\bigr)\bigr\}r_n^{1/2}\Bigr],
\end{aligned}
\end{equation}
uniformly over $Q_0$, $P$, and all admissible predictable policies, with explicit scaling of order $(a+N)^{1/2}+(1-\rho)^{-1/2}$.

Under a strict linear slope $2\Lambda m(i)\le\rho(a+i)$ ($i\ge N$, $0\le\rho<1$), \eqref{eq:predictive-occupation-intervention-empirical-equivalence-proof} keeps the $n^{1/2}$-scale $L^2(P^\infty)$ centering error uniformly $O(1)$ without forcing it to vanish or producing calibration. Indeed, for constant refresh $u_i\equiv u\in(0,1/2)$ ($c=1-u\in(1/2,1)$, $L=0$, $Q_0=P$, $\operatorname{Var}_P(f)=v>0$), iterating the linear recursion gives $Q_nf-Pf=\sum_{i=0}^{n-1}\alpha_{n,i}\{f(X_{i+1})-Pf\}$ with observation weights $\alpha_{n,i}=\{c/(a+i+1)\}\prod_{k=i+1}^{n-1}\{1-c/(a+k+1)\}$ summing to $1-\prod_{i=0}^{n-1}\{1-c/(a+i+1)\}\to1$; independence therefore gives $n\operatorname{Cov}_P(Q_nf,\mathbb P_nf)=v\sum_{i=0}^{n-1}\alpha_{n,i}\to v$, which together with $n\operatorname{Var}_P(Q_nf)\to vc^2/(2c-1)=v(1-u)^2/(1-2u)$ from \Cref{sec:predictive-occupation-an-exact-covariance-interpretation-for-deterministic-interventions} yields $nE_P\{(Q_nf-\mathbb P_nf)^2\}\to vu^2/(1-2u)>0$ (and $(v/4)\log n+O(1)$ at the boundary $u=1/2$, showing why the bound depends on $(1-\rho)^{-1/2}$).

At the critical linear slope $2(1+L)\lambda=1$, a short binary construction shows that bounded $n^{1/2}$-scale $L^2(P^\infty)$ centering error fails across the entire range $0\le L\le1$ (we make no necessity assertion here for $L>1$). Take $E=\{-1,+1\}$, $P=\operatorname{Unif}\{-1,+1\}$, $\Psi(y)=\Phi(y)=y$ ($B=1$), $a>0$, arbitrary $Q_0$, and constant weight $u_i\equiv u:=\{2(1+L)\}^{-1}\in[1/4,1/2]$. Writing $q_i=Q_i\Psi\in[-1,1]$ and $\ell_i=\min\{L,(1-|q_i|)/(1+|q_i|)\}\in[0,L]$, define $M_i(y,\cdot)=(1+\ell_i)Q_i-\ell_i\delta_y$. Because $(1+\ell_i)(1-|q_i|)/2\ge\ell_i$, every row of $M_i$ is a probability vector on every history, $Q_iM_i=Q_i$, and $(\nu M_i)\Psi=-\ell_i(\nu\Psi)$ gives operator norm $|L_i|=\ell_i\le L$. Putting $c_i=1-u(1+\ell_i)\in[1/2,1)$, the mean updates by $q_{i+1}=\alpha_iq_i+\delta_iX_{i+1}$ with $\alpha_i=1-c_i/(t_i+1)$ and $\delta_i=c_i/(t_i+1)$, where $L\le1$ implies $0\le c_i-1/2=u(L-\ell_i)\le 2u|q_i|\le|q_i|$. Independence of $X_{i+1}$ gives
\[
(t_i+1)E_P(q_{i+1}^2\mid\mathcal F_i)-t_iq_i^2=(1-2c_i)q_i^2+\frac{c_i^2(1+q_i^2)}{t_i+1}\le\frac{2}{t_i+1},
\]
so summing yields $E_P(q_i^2)=O\{t_i^{-1}\log(i+2)\}$. For the fourth moment, expanding $E_P(q_{i+1}^4\mid\mathcal F_i)=\alpha_i^4q_i^4+6\alpha_i^2\delta_i^2q_i^2+\delta_i^4$ and using $(t_i+1)^2\alpha_i^4\le(t_i+1/2)^4/(t_i+1)^2<t_i^2+1/2$ (valid for all $t_i>0$ since $c_i\ge1/2$) and $q_i^4\le q_i^2$ give
\[
(t_i+1)^2E_P(q_{i+1}^4\mid\mathcal F_i)\le t_i^2q_i^4+7q_i^2+\frac{1}{(t_i+1)^2},
\]
whence $E_P(q_i^4)=O\{t_i^{-2}\log^2(i+2)\}$. By H\"older's inequality, both $E_P|q_i|^3\le(E_Pq_i^4)^{3/4}$ and $E_P|q_i|/(t_i+1)\le(E_Pq_i^2)^{1/2}/(t_i+1)$ are summable over $i\ge0$. Because $0\le(2c_i-1)q_i^2\le 2|q_i|^3$ and $0\le c_i^2(1+q_i^2)-1/4\le 3|q_i|$, the exact second-moment difference satisfies $(t_i+1)E_P(q_{i+1}^2)-t_iE_P(q_i^2)=\{4(t_i+1)\}^{-1}+O(E_P|q_i|^3+E_P|q_i|/(t_i+1))$, giving $t_nE_P(q_n^2)=\frac14\log n+O(1)$ and hence unbounded $nE_P\{(q_n-\mathbb P_n\Psi)^2\}=\frac14\log n+O\{(\log n)^{1/2}\}$.

Under the sublinear budget $m(n)=o(n)$, $r_n/n\le m(n)/n\to0$ in \eqref{eq:predictive-occupation-intervention-empirical-equivalence-proof} sends the $n^{1/2}$-scale $L^2(P^\infty)$ centering error to zero and proves \mainref{eq:predictive-occupation-intervention-empirical-equivalence}; sublinearity also remains required below for $\Omega_n\to0$, trace-covariance consistency, and the conditional Gaussian and coverage limits. The bounded Hilbert-valued empirical central limit theorem then establishes $n^{1/2}(Q_n\Phi-P\Phi)\Rightarrow N_{\mathcal H}\{0,C_\Phi(P)\}$.

To see that the $\{m(n)/n\}^{1/2}$ centering rate in \eqref{eq:predictive-occupation-intervention-empirical-equivalence-proof} is sharp even in $L^1(P^\infty)$, let $R(0)=0$ and let $R(n)=o(n)$ be any nondecreasing integer budget with increments $u_i=R(i+1)-R(i)\in\{0,1\}$. On $E=\{0,1\}$ take $P=Q_0=\operatorname{Bernoulli}(1/2)$, $f(x)=\Psi(x)=\Phi(x)=x$, and $M_i(x,\cdot)=Q_i$ ($L=0$). The $R(n)$ refresh steps leave the opinion unchanged. Given the observations at all other steps, $Q_nf$ is fixed, so
\[
n^{1/2}(Q_nf-\mathbb P_nf)=C_n-n^{-1/2}W_n,\qquad
W_n=\sum_{i<n:\,u_i=1}(X_{i+1}-1/2),
\]
where $C_n$ is fixed conditionally and $W_n$ is an independent symmetric sum. Symmetry and convexity give $E|W_n+c|\ge E|W_n|$ for every constant $c$. For $r=R(n)>0$, summing the positive half of the centered binomial law gives $E|W_n|=r2^{-r}\binom{r-1}{\lfloor(r-1)/2\rfloor}$. Indeed the sum telescopes by $(2j-r)\binom rj=r\{\binom{r-1}{j-1}-\binom{r-1}j\}$. Using $4^{-k}\binom{2k}k\ge(4k)^{-1/2}$ for $k\ge1$ (by induction) for even and odd $r$, and treating $r=0,1$ directly, gives
\[
\|n^{1/2}(Q_nf-\mathbb P_nf)\|_{L^2(P^\infty)}
\ge \|n^{1/2}(Q_nf-\mathbb P_nf)\|_{L^1(P^\infty)}
\ge n^{-1/2}E|W_n|\ge 2^{-3/2}\{R(n)/n\}^{1/2}.
\]

More generally, if a separate learning theorem supplies $E N_t(e)\le At^{-\kappa}$, $\kappa>1$, the same proof gives
\begin{equation}\label{eq:predictive-occupation-modular-occupation-transfer}
E\sum_{i<n}u_ie_i
\le\frac{\kappa}{\kappa-1}A^{1/\kappa}
m(n)^{1-1/\kappa}.
\end{equation}

This gives the general power-tail form of the exceedance-overlap bound \eqref{eq:predictive-occupation-overlap-bound}; for the verified exponent $\kappa=2$, every sublinear intervention budget suffices.

\subsection{Conditional terminal calibration}\label{sec:predictive-occupation-conditional-terminal-calibration}

Under predictive continuation, $\mu_\Phi(Q_n)=Q_n\Phi$ is a bounded Hilbert martingale with norm bound $B_\Phi=\|c_0\|_{\mathcal H}+\|T\|B<\infty$ (or $B=\sup_x\|\Phi(x)\|$ for a general bounded feature $\Phi$) and has a terminal limit $\Theta_\infty=\lim_i Q_i\Phi$. More generally, for every bounded Hilbert feature $\Psi$ with terminal limit $\Theta_{\Psi,\infty}=\lim_i Q_i\Psi$, the unit-harmonic-gain variance ceiling gives
\begin{equation}\label{eq:predictive-occupation-harmonic-variance-ceiling}
\mathsf E_n^*\|\Theta_{\Psi,\infty}-Q_n\Psi\|^2
\le\frac{Q_n\|\Psi-Q_n\Psi\|^2}{a+n+1}.
\end{equation}

This follows by taking traces in \mainref{eq:predictive-occupation-exact-covariance-loss} and dropping the nonnegative deficit series.

For a current law $Q$ and invariant kernel $K$, let
\[
D_\Phi(Q,K)=C_\Phi(Q)-\operatorname{Cov}_{X\sim Q}\{K\Phi(X)\}\succeq0.
\]

For the refresh model, $D_\Phi=(2u-u^2)C_\Phi(Q)$. More generally, on any standard Borel space $E$, for any $Q$-invariant Markov kernel $M$ ($QM=Q$), $K=(1-u)I+uM$ with $0\le u\le1$, and any bounded Borel feature $\Phi:E\to\mathcal H$ with $\sup_x\|\Phi(x)\|\le B_\Phi$, let $Y=\Phi(X)-Q\Phi$ and $Z=M\Phi(X)-Q\Phi$ under $X\sim Q$. Invariance and conditional Jensen's inequality give $E\|Z\|^2\le E\|Y\|^2=\operatorname{tr}C_\Phi(Q)$. Therefore
\begin{equation}\label{eq:predictive-occupation-finite-state-deficit-trace}
\begin{aligned}
\operatorname{tr}D_\Phi(Q,K)
&=E\|Y\|^2-E\|Y+u(Z-Y)\|^2\\
&\le2u\{E\|Y\|^2\}^{1/2}\{E\|Z-Y\|^2\}^{1/2}
\le4u\operatorname{tr}C_\Phi(Q)\le4B_\Phi^2u.
\end{aligned}
\end{equation}

Thus any general-space $Q_i$-invariant mixture intervention $K_i=(1-u_i)I+u_iM_i$ satisfies $\mathfrak d_i=\operatorname{tr}D_\Phi(Q_i,K_i)\le4B_\Phi^2u_i$. Summation by parts applied to the every-history budget gives
\begin{equation}\label{eq:predictive-occupation-budget-future-occupation}
\sup_{\text{histories}}\;
n\sum_{i\ge n}\frac{u_i}{(a+i+1)(a+i+2)}\longrightarrow0.
\end{equation}

For example, the left side is at most a constant times $\sup_{t\ge n}m(t)/(a+t)$, which tends to zero. The same assertion holds with denominator $(a+i+1)^2$.

\paragraph{Sharp future-loss envelope and relative covariance retention}
More precisely, fix $a>0$, a starting history $x_{1:n}$ ($n\ge0$, taking $n\ge1$ when writing $\Omega_n$), a Borel feature $\Phi:E\to\mathcal H$ with finite starting second moment $Q_n\|\Phi\|^2<\infty$, and any $\varepsilon\ge0$ such that the every-history budget satisfies $m(j)/(a+j)\le\varepsilon$ for all $j\ge n$. Then the terminal continuation covariance obeys the directionwise relative Loewner bound
\[
\{1-F(\varepsilon)\}C_\Phi(Q_n)
\preceq(a+n+1)\operatorname{Cov}_n^*(\Theta_\infty)
\preceq C_\Phi(Q_n),
\]
and for $n\ge1$ taking traces yields
\[
\Omega_n\le\frac{n}{a+n+1}F(\varepsilon)\operatorname{tr}C_\Phi(Q_n),
\]
which gives the bounded-feature corollary $\Omega_n\le B_\Phi^2\frac{n}{a+n+1}F(\varepsilon)$ whenever $\sup_x\|\Phi(x)\|\le B_\Phi<\infty$. Here $F(0)=0$, $F(\varepsilon)=1$ for $\varepsilon\ge1/2$, and for $0<\varepsilon<1/2$, with $b=1-2\varepsilon$ and $t>1$ the unique root of $b(2t+t^{-2})=3$,
\[
F(\varepsilon)=1-\frac{b^2}{3}\left(\frac{4}{t}-\frac{1}{t^4}\right).
\]
Expanding $t=1+\delta$ in $2t+t^{-2}=3+3\delta^2+O(\delta^3)=3/b=3+6\varepsilon+O(\varepsilon^2)$ yields $(t-1)^2\sim 2\varepsilon$ and $F(\varepsilon)=1-b^2\{1-2\delta^2+O(\delta^3)\}\sim 8\varepsilon$ as $\varepsilon\downarrow0$. This relative bound needs only $Q_n\|\Phi\|^2<\infty$ at the fixed starting history (no uniform feature bound or operator condition) and shows directly what fraction $1-F(\varepsilon)$ of starting covariance survives adaptive smoothing in every direction.

To prove the upper bound, set $g(u)=1-(1-2u)_+^2$ (concave and nondecreasing on $[0,1]$), put $s=a+n+1$ for the loss clock, and define the step weights $w_i=sg(u_i)/\{(a+i+1)(a+i+2)\}$ ($i\ge n$). Along any continuation path, define $v:[1,\infty)\to[0,1]$ by $v(x)=u_{n+k}$ on $[1+k/s,\,1+(k+1)/s)$ ($k\ge0$). Because $\int_{1+k/s}^{1+(k+1)/s}x^{-2}\,dx=s/\{(s+k)(s+k+1)\}$, we have $\sum_{i=n}^\infty w_i=\int_1^\infty g\{v(x)\}x^{-2}\,dx$. At every grid point $x_k=1+k/s$ ($k\ge0$), the budget clock $a+n+k=s+k-1$ yields
\[
\int_1^{x_k}v(y)\,dy=\frac{S_{n+k}^{\mathrm{int}}-S_n^{\mathrm{int}}}{s}
\le\frac{\varepsilon(s+k-1)-S_n^{\mathrm{int}}}{s}
=\varepsilon x_k-\frac{S_n^{\mathrm{int}}+\varepsilon}{s}
\le\varepsilon x_k,
\]
where the nonnegative clock-and-prefix slack $(S_n^{\mathrm{int}}+\varepsilon)/s$ is relaxed to zero; linear interpolation on each cell $[x_k,x_{k+1}]$ extends $\int_1^xv\le\varepsilon x$ to all $x\ge1$. The endpoint cases $\varepsilon=0$ ($v=0$ almost everywhere) and $\varepsilon\ge1/2$ ($g(v)\le1$) give $\sum_{i=n}^\infty w_i\le F(\varepsilon)$ immediately. For $0<\varepsilon<1/2$, $2t+t^{-2}$ increases strictly from $3$ to $\infty$ on $[1,\infty)$, giving a unique root $t>1$; set $v^*(x)=(1-bx^2/t^2)/2\in[\varepsilon,1/2)$ on $[1,t]$ and $v^*(x)=\varepsilon$ on $(t,\infty)$, which obeys $\int_1^tv^*=\varepsilon t$ and $\int_1^xv^*=\varepsilon x$ for $x\ge t$. Put $A(x)=\int_1^x(v-v^*)$ (so $A(1)=0$, $|A(x)|\le x$, and $A(x)\le0$ on $[t,\infty)$) and $h(x)=g'\{v^*(x)\}/x^2$, which equals $4b/t^2$ on $[1,t]$ and $4b/x^2$ on $[t,\infty)$. Concavity of $g$ and integration by parts on $[1,R]$ ($R>t$) yield
\[
\int_1^R\frac{g\{v(x)\}-g\{v^*(x)\}}{x^2}\,dx
\le\int_1^Rh(x)A'(x)\,dx
=\frac{4bA(R)}{R^2}+8b\int_t^R\frac{A(x)}{x^3}\,dx
\le\frac{4bA(R)}{R^2}\longrightarrow0
\]
as $R\to\infty$, establishing the pathwise budget bound $\sum_{i=n}^\infty w_i\le\int_1^\infty g\{v^*(x)\}x^{-2}\,dx=F(\varepsilon)$.

Now fix any direction $\ell\in\mathcal H$, and put $c_i=\langle\ell,C_\Phi(Q_i)\ell\rangle$ and $d_i=\langle\ell,\mathcal D_i\ell\rangle$ ($\mathsf E_n^*Q_i\|\Phi\|^2=Q_n\|\Phi\|^2<\infty$ keeps $c_i<\infty$ $\mathsf P_n^*$-almost surely). For $Y_\ell=\langle\ell,\Phi(X)-Q_i\Phi\rangle$ and $Z_\ell=\langle\ell,M_i\Phi(X)-Q_i\Phi\rangle$ ($X\sim Q_i$), conditional Jensen's inequality and invariance give $\|Z_\ell\|_{L^2(Q_i)}\le\|Y_\ell\|_{L^2(Q_i)}$, so the reverse triangle inequality yields $\|(1-u_i)Y_\ell+u_iZ_\ell\|_{L^2(Q_i)}\ge(1-2u_i)_+\|Y_\ell\|_{L^2(Q_i)}$ and hence $0\le d_i\le g(u_i)c_i$ $\mathsf P_n^*$-almost surely. Define the predictable remainder $R_i=F(\varepsilon)-\sum_{j=n}^{i-1}w_j$ ($i\ge n$, with $R_n=F(\varepsilon)$). Because $u_n,\ldots,u_i$ are $\mathcal F_i$-measurable and $\sum_{j=n}^\infty w_j\le F(\varepsilon)$ pathwise, both $R_i$ and $R_{i+1}=R_i-w_i$ are $\mathcal F_i$-measurable and satisfy $R_i\ge R_{i+1}\ge0$ on every path. Combining $\mathsf E_i^*c_{i+1}\le c_i$ from \mainref{eq:predictive-occupation-covariance-recursion} with $R_{i+1}\ge0$ gives
\[
\mathsf E_i^*(R_{i+1}c_{i+1})+\frac{sd_i}{(a+i+1)(a+i+2)}
\le R_{i+1}\mathsf E_i^*c_{i+1}+w_ic_i
\le(R_{i+1}+w_i)c_i=R_ic_i.
\]
Taking $\mathsf E_n^*$, telescoping over $n\le i<N$ (dropping $\mathsf E_n^*(R_Nc_N)\ge0$), and letting $N\to\infty$ yield $s\sum_{i=n}^\infty\mathsf E_n^*d_i/\{(a+i+1)(a+i+2)\}\le F(\varepsilon)c_n$. Substituting into \mainref{eq:predictive-occupation-exact-covariance-loss} proves the relative Loewner bound, and summing over an orthonormal basis of $\mathcal H$ yields the trace bound and bounded-feature corollary.

For fixed $a>0$ and $B_\Phi>0$, the constant $F(\varepsilon)$ is sharp as a universal supremum over varying starting sizes $n$, sublinear budgets $m$ satisfying $m(j)/(a+j)\le\varepsilon$ ($j\ge n$), and admissible policies, and two states suffice (with $\operatorname{tr}C_\Phi(Q_n)=B_\Phi^2$ on the balanced start below, making both the relative bound and its bounded-feature corollary sharp). Take $E=\{-B_\Phi,+B_\Phi\}$, $\Phi(x)=x$, and balanced $Q_0=\frac12(\delta_{-B_\Phi}+\delta_{+B_\Phi})$. The case $\varepsilon=0$ is trivial via $u_i\equiv0$; assume $\varepsilon>0$ and let $v^*$ be the optimizer above for $\varepsilon\in(0,1/2)$ and $v^*\equiv1/2$ for $\varepsilon\ge1/2$. Fix $T>1$ and an even integer $n\ge2$, take a balanced prefix $x_{1:n}$ with $u_i=0$ for $i<n$ (so $S_n^{\mathrm{int}}=0$ and $q_n:=Q_n\{+B_\Phi\}=1/2$), and build the lower-bound schedule on the distinct budget clock $a+n$: put $N_n=\lfloor(T-1)(a+n)\rfloor$, $J=n+N_n$, $I_k=[1+k/(a+n),\,1+(k+1)/(a+n))$,
\[
u_{n+k}=(a+n)\int_{I_k}v^*(x)\,dx\in[0,1/2]\quad(0\le k<N_n),
\qquad u_i=0\quad(i\ge J).
\]
Then $S_{n+r}^{\mathrm{int}}=(a+n)\int_1^{1+r/(a+n)}v^*\le\varepsilon(a+n+r)$ for $1\le r\le N_n$, so this deterministic policy obeys the nondecreasing sublinear budget $m(j)=0$ ($j\le n$) and $m(j)=\varepsilon\{a+\min(j,J)\}$ ($j>n$) on every history, with $m(j)/(a+j)\le\varepsilon$ for all $j\ge n$. At $q=Q\{+B_\Phi\}$, let $M_q=I$ for $q\in\{0,1\}$ and otherwise transfer mass $\min(q,1-q)$ each way ($M_q(+B_\Phi,-B_\Phi)=\min(q,1-q)/q$, $M_q(-B_\Phi,+B_\Phi)=\min(q,1-q)/(1-q)$); then $M_q$ is $Q$-reversible and gives trace deficit $\mathfrak d_i=B_\Phi^2H(q_i,u_i)$ with
\[
H(q,u)=4q(1-q)\left[1-\left\{1-\frac{u}{\max(q,1-q)}\right\}^2\right]=8ur-\frac{4u^2r}{1-r},
\qquad r=\min(q,1-q)\in[0,1/2].
\]
Since $H(1/2,u)=g(u)$ and $0\le\partial H/\partial r=8u-4u^2/(1-r)^2\le4$ for all $u,r\in[0,1/2]$, we have $0\le g(u)-H(q,u)\le 4|q-1/2|$. Under $\mathsf P_n^*$ from $q_n=1/2$, \eqref{eq:predictive-occupation-harmonic-variance-ceiling} gives $\mathsf E_n^*|q_i-1/2|\le\frac12(a+n+1)^{-1/2}$ for all $i\ge n$. On each cell $I_k$, concavity of $g$ gives $g(u_{n+k})\ge(a+n)\int_{I_k}g\{v^*(x)\}\,dx$, while every $x\in I_k$ satisfies $x\ge(a+n+k)/(a+n)$ and hence $(a+n+1)(a+n)x^2/\{(a+n+k+1)(a+n+k+2)\}\ge(a+n)/(a+n+2)$. Summing over $0\le k<N_n$ therefore yields
\[
\frac{a+n+1}{nB_\Phi^2}\Omega_n
\ge\frac{a+n}{a+n+2}\int_1^{1+N_n/(a+n)}\frac{g\{v^*(x)\}}{x^2}\,dx-\frac{2}{(a+n+1)^{1/2}}.
\]
Letting $n\to\infty$ along even integers and then $T\to\infty$ sends the right-hand side to $F(\varepsilon)$. This sharpness is a universal supremum over varying starts, budgets, and policies rather than fixed-$n$ or fixed-budget attainment, and implies no rate for frequentist coverage.

To verify trace-covariance consistency before applying \mainref{lem:predictive-occupation-conditional-gaussian-limit} (without requiring products of $\Psi$ coordinates to satisfy \mainref{eq:predictive-occupation-feature-operator-criterion}), note from the signed-measure telescope \eqref{eq:predictive-occupation-intervention-telescoping} that, on every history and for every $n\ge1$,
\[
(a+n)(Q_n-\mathbb P_n)
=a(Q_0-\mathbb P_n)+\sum_{i<n}u_i\{M_i(X_{i+1},\cdot)-\delta_{X_{i+1}}\},
\]
and hence
\begin{equation}\label{eq:predictive-occupation-general-budget-tv-and-feature}
\operatorname{TV}(Q_n,\mathbb P_n)\le\frac{a+m(n)}{a+n},\qquad
\|(Q_n-\mathbb P_n)\Phi\|\le\frac{2B_\Phi\{a+m(n)\}}{a+n}.
\end{equation}
Under $m(n)=o(n)$, each bounded Borel scalar function $g:E\to\mathbb R$ satisfies $|Q_ng-\mathbb P_ng|\le2\|g\|_\infty\operatorname{TV}(Q_n,\mathbb P_n)\to0$, so the strong law gives $Q_ng\to Pg$ $P^\infty$-almost surely separately for each fixed $g$. Let $P_j$ be increasing finite-rank orthogonal projections on $\mathcal H$ converging strongly to $I$. For any positive covariance operator $C$ with $\operatorname{tr}C\le B_\Phi^2$ and $r=\operatorname{tr}\{(I-P_j)C\}$, factoring the off-diagonal blocks through $C^{1/2}$ and using the Hilbert--Schmidt inequality gives
\[
\|C-P_jCP_j\|_1\le r+2B_\Phi r^{1/2}.
\]
Applying almost-sure scalar convergence $Q_ng\to Pg$ to finitely many basis-coordinate products and to $g_j(x)=\|(I-P_j)\Phi(x)\|^2$ (with $\operatorname{tr}\{(I-P_j)C_\Phi(Q_n)\}\le Q_ng_j$ and $Pg_j\to0$ as $j\to\infty$) yields $\|C_\Phi(Q_n)-C_\Phi(P)\|_1\to0$ $P^\infty$-almost surely (on $E=\mathbb N_0$ with $\Phi(x)=e_x\in\ell^2(\mathbb N_0)$, $\|q_n-p\|_1\to0$ provides a second direct route via $\|\operatorname{diag}(q_n)-q_nq_n^T-\operatorname{diag}(p)+pp^T\|_1\le 3\|q_n-p\|_1$). Along each observed path on which $\|C_\Phi(Q_n)-C_\Phi(P)\|_1\to0$, combining the deterministic-sequence limit \Cref{lem:predictive-occupation-dirichlet-gaussian-limit} with the pathwise bound $\mathsf W_{2,\mathcal H}\{\mathcal L_n^*(Z_n),\mathcal L_n^*(\widetilde Z_n)\}\le\Omega_n^{1/2}$ from \mainref{eq:predictive-occupation-dirichlet-wasserstein-upper-bound} and \eqref{eq:predictive-occupation-budget-future-occupation} gives
\begin{equation}\label{eq:predictive-occupation-intervention-conditional-wasserstein}
\mathsf W_{2,\mathcal H}\!\left[
\mathcal L_n^*\bigl\{n^{1/2}(\Theta_\infty-Q_n\Phi)\bigr\},
N_{\mathcal H}\{0,C_\Phi(P)\}\right]\longrightarrow0
\end{equation}
$P^\infty$-almost surely, matching the external limit from \eqref{eq:predictive-occupation-intervention-empirical-equivalence-proof}. Applying part~(b) of \mainref{thm:predictive-occupation-past-occupation-and-empirical-equivalence} (\Cref{lem:predictive-occupation-gaussian-coverage-transfer}) yields $P^\infty(P\Phi\in B_{n,\alpha})\to1-\alpha$ whenever $C_\Phi(P)\ne0$ and $P^\infty\{\langle\ell,P\Phi\rangle\in I_{n,\alpha}(\ell)\}\to1-\alpha$ whenever $\langle\ell,C_\Phi(P)\ell\rangle>0$, completing the proof of \mainref{thm:predictive-occupation-coverage-under-adaptive-sublinear-intervention-budgets}, while \Cref{lem:predictive-occupation-working-law-posterior-and-specified-continuation} identifies $\Theta_\infty=Q_\infty\Phi$ $\mathsf P_{n,h}^*$-almost surely under any Polish realization of $E$.

On $E=\mathbb N_0$ with $\Psi(x)=e_x\in\ell^2(\mathbb N_0)$, taking $\mathcal H=\mathbb R$, $c_0=1$, and $Tz=-\langle 1_A,z\rangle$ for any finite subset $A\subset\mathbb N_0$ gives $\Phi(x)=1_{A^c}(x)$ with $C_\Phi(P)=P(A)\{1-P(A)\}$, directly calibrating the equal-tailed continuation interval for the complementary tail probability $P(A^c)$ whenever $0<P(A)<1$. In the finite-state coordinate specialization $E=\{1,\ldots,d\}$, $I_{n,\alpha}(f)$ coincides with \mainref{eq:predictive-occupation-scalar-continuation-interval}, and at interior $p$ its calibration also follows from part~(c) of \mainref{thm:predictive-occupation-interior-truth-calibration}.

\begin{proof}[\proofof{\mainref{prop:predictive-occupation-sqrt-budget-calibration}}]
Suppose we drop \mainref{eq:predictive-occupation-feature-operator-criterion} and consider any $Q_i$-invariant mixture $K_i=(1-u_i)I+u_iM_i$ on a standard Borel space $E$. Whenever $m(n)=o(n)$, \eqref{eq:predictive-occupation-budget-future-occupation} and \eqref{eq:predictive-occupation-general-budget-tv-and-feature} still give $\Omega_n\to0$ uniformly over histories, $\|C_\Phi(Q_n)-C_\Phi(P)\|_1\to0$ $P^\infty$-almost surely, and \eqref{eq:predictive-occupation-intervention-conditional-wasserstein} for every bounded Borel map $\Phi:E\to\mathcal H$. If in addition $m(n)=o(n^{1/2})$, then the second inequality in \eqref{eq:predictive-occupation-general-budget-tv-and-feature} gives $n^{1/2}\|(Q_n-\mathbb P_n)\Phi\|\le 2B_\Phi n^{1/2}\{a+m(n)\}/(a+n)\to0$ on every history, so part~(b) of \mainref{thm:predictive-occupation-past-occupation-and-empirical-equivalence} yields asymptotic coverage $1-\alpha$ under $P^\infty$ for $B_{n,\alpha}$ when $C_\Phi(P)\ne0$ and for $I_{n,\alpha}(\ell)$ when $\langle\ell,C_\Phi(P)\ell\rangle>0$.
\end{proof}

\subsection{A general-space budget boundary}\label{sec:predictive-occupation-redraw-budget-boundary}

We next show that without \mainref{eq:predictive-occupation-feature-operator-criterion}, the budget rate $m(n)=o(n^{1/2})$ cannot be relaxed to $O(n^{1/2})$ across general $Q_i$-invariant mixtures, because a kernel that leaves the observed atoms fixed can preserve $Q_i$ on every history while redrawing almost every new observation from $Q_0$ under a diffuse sampling distribution $P$.

\begin{proposition}\label{prop:predictive-occupation-redraw-budget-boundary}
Let $E=[0,1]$, let $Q_0=\operatorname{Unif}[0,1]$, and fix $a>0$. For each finite history $x_{1:i}$, set $S_i=\{x_1,\ldots,x_i\}$ and define
\[
M_i(x,\cdot)=
\begin{cases}
\delta_x,&x\in S_i,\\
Q_0,&x\notin S_i.
\end{cases}
\]
Let $(u_i)_{i\ge0}$ be deterministic weights in $[0,1]$ with $m(n)=\sum_{i<n}u_i=o(n)$, and update $Q_i$ by \mainref{eq:predictive-occupation-harmonic-update} with $K_i=(1-u_i)I+u_iM_i$. Then $Q_iK_i=Q_i$ on every history. For any diffuse sampling distribution $P$ on $[0,1]$ and bounded Borel $f$ with $\sigma^2=\operatorname{Var}_P(f)>0$, set $\beta=Q_0f-Pf$ and let $\Theta_\infty=\lim_{j\to\infty}Q_jf$ under continuation. The conditional law of $n^{1/2}(\Theta_\infty-Q_nf)$ converges to $N(0,\sigma^2)$ in quadratic Wasserstein distance $P^\infty$-almost surely. For $\alpha\in(0,1)$, let $I_{n,\alpha}(f)$ be the interval between the conditional $\alpha/2$ and $1-\alpha/2$ quantiles of $\Theta_\infty$. If $m(n)/n^{1/2}\to c\in[0,\infty)$, then $n^{1/2}(Q_nf-Pf)\Rightarrow N(c\beta,\sigma^2)$, and this interval has limiting external coverage
\begin{equation}\label{eq:predictive-occupation-redraw-boundary-coverage}
P^\infty\{Pf\in I_{n,\alpha}(f)\}
\longrightarrow
\Phi_{\mathrm N}(z_{1-\alpha/2}-c\beta/\sigma)
-\Phi_{\mathrm N}(-z_{1-\alpha/2}-c\beta/\sigma).
\end{equation}
This limit is below $1-\alpha$ whenever $c\beta\ne0$. If instead $m(n)/n^{1/2}\to\infty$ and $\beta\ne0$, the coverage tends to zero.
\end{proposition}

\begin{proof}
The kernel is Borel measurable in the history and the next state. Inductively, $Q_i$ is a mixture of $Q_0$ and atoms supported on $S_i$: its update adds a multiple of $(1-u_i)\delta_{x_{i+1}}+u_iM_i(x_{i+1},\cdot)$. Since $Q_0(S_i)=0$ and $M_i$ fixes every point of $S_i$, we have $Q_0M_i=Q_0$ and $\delta_xM_i=\delta_x$ for all $x\in S_i$, so $Q_iM_i=Q_i$ and hence $Q_iK_i=Q_i$ on every history. Because $(u_i)$ is deterministic, observed and simulated continuations share the same cumulative budget without reset.

Under $P^\infty$, since $P$ is diffuse, we have $X_{i+1}\notin S_i$ for every $i\ge0$ almost surely. Telescoping the recursion therefore gives
\begin{equation}\label{eq:predictive-occupation-redraw-forecast}
(a+n)Q_n=\{a+m(n)\}Q_0+\sum_{i<n}(1-u_i)\delta_{X_{i+1}}.
\end{equation}
Subtracting the empirical feature mean yields
\[
(a+n)(Q_nf-\mathbb P_nf)
=a(Q_0f-\mathbb P_nf)+\beta m(n)
-\sum_{i<n}u_i\{f(X_{i+1})-Pf\}.
\]
The centered sum has variance $\sigma^2\sum_{i<n}u_i^2\le\sigma^2m(n)$. For $B=\|f\|_\infty$, it follows that
\begin{equation}\label{eq:predictive-occupation-redraw-centering-shift}
E_P\left|n^{1/2}(Q_nf-\mathbb P_nf)
-\frac{\beta n^{1/2}m(n)}{a+n}\right|
\le\frac{n^{1/2}\{2aB+\sigma m(n)^{1/2}\}}{a+n}\longrightarrow0.
\end{equation}
The empirical central limit theorem gives the asserted shifted sampling limit when $m(n)/n^{1/2}\to c$.

Since $m(n)=o(n)$, the general-space argument in \Cref{sec:predictive-occupation-conditional-terminal-calibration} gives $C_f(Q_n)\to\sigma^2$ $P^\infty$-almost surely and $\sup_h\Omega_n(h)\to0$, hence the stated $P^\infty$-almost-sure conditional Gaussian limit. Its positive variance gives convergence of the centered and scaled conditional quantiles to $\sigma z_u$ for $u\in(0,1)$. Combining those limits with \eqref{eq:predictive-occupation-redraw-centering-shift} proves \eqref{eq:predictive-occupation-redraw-boundary-coverage} by Slutsky's theorem. When $c\beta\ne0$, shifting a standard normal variable away from zero strictly reduces the probability assigned to $[-z_{1-\alpha/2},z_{1-\alpha/2}]$. If instead $m(n)/n^{1/2}\to\infty$ and $\beta\ne0$, then $|n^{1/2}(Q_nf-Pf)|\to\infty$ in $P^\infty$-probability by \eqref{eq:predictive-occupation-redraw-centering-shift} while the scaled endpoints of $I_{n,\alpha}(f)$ around $Q_nf$ converge to $\pm\sigma z_{1-\alpha/2}$, so $P^\infty\{Pf\in I_{n,\alpha}(f)\}\to0$.
\end{proof}

The same calculation completes \Cref{prop:predictive-occupation-redraw-budget-boundary} for any deterministic actual sublinear spend $m(n)=\sum_{i<n}u_i=o(n)$, including oscillating ratios $r_n=m(n)/n^{1/2}$. Because $|\{n^{1/2}/(a+n)-n^{-1/2}\}m(n)|\le a n^{-1/2}\{m(n)/n\}\to0$, \eqref{eq:predictive-occupation-redraw-centering-shift} gives $n^{1/2}(Q_nf-Pf)=n^{1/2}(\mathbb P_nf-Pf)+\beta r_n+o_{P^\infty}(1)$, while the scaled conditional endpoints around $Q_nf$ still converge $P^\infty$-almost surely to $\pm\sigma z$ ($z=z_{1-\alpha/2}$). Set $H(t)=\Phi_{\mathrm N}(z-t)-\Phi_{\mathrm N}(-z-t)$ for $t\in[0,\infty)$ and $H(\infty)=0$, which is continuous and strictly decreasing from $H(0)=1-\alpha$ to $H(\infty)=0$. Passing from any subsequence of $\mathbb N$ to a further subsequence along which $r_n$ converges in $[0,\infty]$ and applying \eqref{eq:predictive-occupation-redraw-boundary-coverage} (or the escape argument at $c=\infty$ when $\beta\ne0$) give $P^\infty\{Pf\in I_{n,\alpha}(f)\}-H(|\beta|r_n/\sigma)\to0$. Consequently, when $\beta=Q_0f-Pf\ne0$,
\[
\begin{aligned}
\liminf_{n\to\infty}P^\infty\{Pf\in I_{n,\alpha}(f)\}
&=H\!\left(\frac{|\beta|}{\sigma}\limsup_{n\to\infty}\frac{m(n)}{n^{1/2}}\right),\\
\limsup_{n\to\infty}P^\infty\{Pf\in I_{n,\alpha}(f)\}
&=H\!\left(\frac{|\beta|}{\sigma}\liminf_{n\to\infty}\frac{m(n)}{n^{1/2}}\right),
\end{aligned}
\]
so for unequal means ($Q_0f\ne Pf$), attaining asymptotic nominal coverage $P^\infty\{Pf\in I_{n,\alpha}(f)\}\to1-\alpha$ (or $\liminf_{n\to\infty}P^\infty\{Pf\in I_{n,\alpha}(f)\}\ge1-\alpha$) at even a single interior level $\alpha\in(0,1)$ is equivalent to $m(n)=o(n^{1/2})$ (and equivalently gives limiting coverage $1-\alpha$ at every level). In the equal-means exception ($Q_0f=Pf$, $\beta=0$), the drift vanishes identically and every sublinear spend $m(n)=o(n)$ yields limiting coverage $1-\alpha$ at every level. Here $m(n)$ denotes the actual cumulative spend $\sum_{i<n}u_i$ of this redraw rule; necessity cannot be inferred from a loose upper budget cap alone.

For $P=\operatorname{Beta}(2,1)$ and $f(x)=x$, we have $Pf=2/3$, $\sigma^2=1/18$, and $\beta=-1/6$. The weights $u_i=(i+1)^{1/2}-i^{1/2}$ give $m(n)=n^{1/2}$, so \eqref{eq:predictive-occupation-redraw-boundary-coverage} gives limiting coverage of $89.10\%$ at the nominal $95\%$ level. For this particular schedule, the sampling shift also follows from \citet[Theorem~2.2]{Fabian1968}. The centered recursion has limiting drift coefficient one, bounded innovations and forcing $n^{1/2}u_n\beta\to-1/12$, giving the shift $(-1/12)/(1-1/2)=-1/6$. Our calculation needs only the cumulative weight, so it also treats unit interventions at square times. Under the bounded feature-operator condition in \mainref{eq:predictive-occupation-feature-operator-criterion}, \mainref{thm:predictive-occupation-coverage-under-adaptive-sublinear-intervention-budgets} restores asymptotic coverage $1-\alpha$ across all sublinear budgets $m(n)=o(n)$.

\subsection{Recurrent order-one smoothing and adaptive graph kernels}\label{sec:predictive-occupation-recurrent-order-one-smoothing-and-adaptive-graph-kernels}

For the long-freeze schedule (\mainref{sec:predictive-occupation-nonlocal-smoothing-chosen-from-the-data}),
\begin{equation}\label{eq:predictive-occupation-freeze-schedule}
I_j=\{2^j,\ldots,2^j+\lfloor2^j/j\rfloor-1\},
\qquad S=\bigcup_{j\ge3}I_j,
\qquad u_i=1_S(i),
\end{equation}
the prefix count $S_n^{\mathrm{int}}=\Theta(n/\log n)$ satisfies \eqref{eq:predictive-occupation-every-history-budget}. On $E=\{0,1\}$, the worst-case one-step refresh displacement in normalized total variation (\mainref{eq:predictive-occupation-tv-and-hellinger}) satisfies $\sup_{x\in\{0,1\}}\operatorname{TV}(K_i(x,\cdot),\delta_x)=\max(q_i,1-q_i)\ge1/2$ at every step $i\in S$, and $S_n^{\mathrm{int}}/n^{1/2}\to\infty$ as $n\to\infty$. However, although the unscaled overlap bound $2\{Cm(n)\}^{1/2}$ in \eqref{eq:predictive-occupation-overlap-bound} grows at order $(n/\log n)^{1/2}$, dividing by $(a+n)/n^{1/2}$ in \eqref{eq:predictive-occupation-intervention-empirical-equivalence-proof} sends the expected $n^{1/2}$-scale centering error to zero at rate $O[\{m(n)/n\}^{1/2}]=O\{(\log n)^{-1/2}\}$.

We can construct an analogous finite-state example under \eqref{eq:predictive-occupation-finite-state-kernel-update} by fixing a symmetric lazy proposal matrix $H$ on a connected finite graph with $H_{i,i}\ge1/2$ and at least one positive off-diagonal entry, and setting, for $q\in\Delta_d^\circ$,
\begin{equation}\label{eq:predictive-occupation-metropolis-kernel}
M_q(i,j)=H_{i,j}\min\{1,q_j/q_i\},\quad i\ne j,
\qquad
M_q(i,i)=1-\sum_{j\ne i}M_q(i,j).
\end{equation}

Then $M_q$ is in detailed balance with $q$, so $M_q^Tq=q$. If we run $M_i=M_{q_i}$ with the schedule \eqref{eq:predictive-occupation-freeze-schedule} under $P_p^\infty$ for $p\in\Delta_d^\circ$, almost-sure consistency $q_i\to p$ implies $M_{q_i}\to M_p\ne I$ along $i\in S$, and laziness together with a positive off-diagonal entry gives a strictly positive limiting trace deficit along $S$, while \mainref{thm:predictive-occupation-coverage-under-adaptive-sublinear-intervention-budgets} still yields asymptotic coverage $1-\alpha$. For arbitrary predictable proposals $u_n^{\mathrm{raw}}\in[0,1]$, the clipping rule
\begin{equation}\label{eq:predictive-occupation-budget-clipping}
u_n=\min\{u_n^{\mathrm{raw}},[m(n+1)-S_n^{\mathrm{int}}]_+\}
\end{equation}
enforces \eqref{eq:predictive-occupation-every-history-budget} on every history.

\subsection{An exact covariance interpretation for deterministic interventions}\label{sec:predictive-occupation-an-exact-covariance-interpretation-for-deterministic-interventions}

For \eqref{eq:predictive-occupation-refresh-kernel-update}, suppose now that $u_i$ is deterministic, without imposing a sublinear budget, and set $\omega_i=(1-u_i)/(a+i+1)$ and $v_n=1-\prod_{i\ge n}(1-\omega_i^2)$. The same formulas apply to identity updates $Q_{i+1}=Q_i+\omega_i(\delta_{X_{i+1}}-Q_i)$ driven by any deterministic step sequence $\omega_i\in(0,1]$ with $\sum_i\omega_i^2<\infty$. On every history,
\begin{equation}\label{eq:predictive-occupation-deterministic-refresh-covariance}
\operatorname{Cov}_n^*(\Theta_\infty)
=v_n\,C_\Phi(Q_n).
\end{equation}

Indeed, $\mathsf E_i^*C_\Phi(Q_{i+1})=(1-\omega_i^2)C_\Phi(Q_i)$; iterate this equality, multiply by the increment variance factor $\omega_i^2$, and sum the resulting telescoping product. For one set $A$ with $0<Q_n(A)<1$ and steps $\omega_i<1$, this recursion is equation~(2) of \citet{Pemantle1990}, and Theorem~2 there shows that $Q_\infty(A)\in\{0,1\}$ almost surely if and only if $\sum_i\omega_i^2=\infty$. Under external sampling from $P$, the centered update $Q_{i+1}\Phi-P\Phi=(1-\omega_i)(Q_i\Phi-P\Phi)+\omega_i\{\Phi(X_{i+1})-P\Phi\}$ has covariance $\operatorname{Cov}_P(Q_n\Phi)=s_nC_\Phi(P)$, where $s_0=0$ and $s_{i+1}=(1-\omega_i)^2s_i+\omega_i^2$.

For steps of harmonic order, $\omega_i=O(i^{-1})$ gives $\sum_{i=n}^\infty\omega_i^4=O(n^{-3})$; hence, expanding the logarithm of $\prod_{i=n}^\infty(1-\omega_i^2)$ gives
\[
nv_n
=n\sum_{i=n}^\infty\omega_i^2+O(n^{-1})
=1-n\sum_{i=n}^\infty\frac{2u_i-u_i^2}{(a+i+1)^2}+o(1).
\]
Whenever $n^{-1}\sum_{i<n}u_i\to0$, summation by parts sends $n\sum_{i=n}^\infty u_i/(a+i+1)^2\to0$ and hence $nv_n\to1$, while \eqref{eq:predictive-occupation-intervention-empirical-equivalence-proof} and the fourth-moment bound in \eqref{eq:predictive-occupation-intervention-moment-bounds} give $ns_n\to1$. Thus $(ns_n,nv_n)\to(1,1)$ for the sparse freeze schedule \eqref{eq:predictive-occupation-freeze-schedule}; nevertheless, under $\operatorname{Bernoulli}(1/2)$ sampling with $a=2$ and $q_0=1/2$, its Gaussian variance-ratio benchmark $2\Phi_{\mathrm N}\{z_{0.975}(v_n/s_n)^{1/2}\}-1$ rises slowly, reaching $92.23\%$, $93.34\%$, and $94.07\%$ at $n=2^{16}$, $2^{24}$, and $2^{40}$ (a normal variance-ratio benchmark rather than exact finite-sample binomial or beta probabilities). At the critical refresh weight $c=1/2$ ($\omega_i=\frac12(a+i+1)^{-1}$), multiplying $s_{i+1}=(1-\omega_i)^2s_i+\omega_i^2$ by $a+i+1$ yields the exact difference identity $t_{i+1}-t_i=(1+s_i)/\{4(a+i+1)\}$ for $t_i=(a+i)s_i$. Induction gives $0\le s_i\le1$, so first $s_i=O(\log i/i)$, making $\sum_i s_i/(a+i+1)<\infty$ and hence $t_n=\frac14\log n+O(1)$; combined with $nv_n=\frac14+O(n^{-1})$, this yields the variance-factor ratio $v_n/s_n\sim 1/\log n$ (without giving a rate for actual coverage). At $a=2$ and $n=1{,}000$, the same Gaussian variance-ratio benchmark evaluates to $57.29\%$, again distinct from exact finite-sample probabilities. By contrast, for persistent refresh $u_i\equiv 1-c$ with $1/2<c\le1$, $\omega_i=c/(a+i+1)$ gives $nv_n\to c^2$ and $ns_n\to c^2/(2c-1)$, so $(ns_n,nv_n)\to(9/8,9/16)$ at $c=3/4$, matching \mainref{eq:predictive-occupation-global-family-covariances}. For this $c$, nominal $95\%$ equal-tailed intervals have limiting coverage $83.42\%$ by \mainref{eq:predictive-occupation-reversible-mode-coverage}. Under $\operatorname{Bernoulli}(1/2)$ sampling with $a=2$, $q_0=1/2$, and $20{,}000$ replicates, Gaussian intervals formed from the exact conditional variance had empirical coverages $85.27\%$, $83.73\%$, and $83.32\%$ at $n=256$, $4{,}096$, and $65{,}536$, with Monte Carlo standard errors $0.25\%$ to $0.26\%$. Under the working law, the identity kernel with $i\omega_i\to c$ gives the same scalar factor $c^2$ in the conditional Gaussian limit in probability of \citet[Theorem~1 with~(10)]{BertiPratelliRigo2021}, whose strictly positive step requirement excludes full freezes even though \citet[(1) and~(4)]{BertiDreassiPratelliRigo2021} permit $\omega_i=0$.

The realized-variation argument of \citet[Theorem~2.2]{Crimaldi2009} still applies to sparse freezes on a working path with positive limiting variance. For bounded $f$, put $D_{i+1}=(Q_{i+1}-Q_i)f$. The conditional means $E(i^2D_{i+1}^2\mid\mathcal F_i)=i^2\omega_i^2\operatorname{Var}_{Q_i}(f)$ vanish on freeze steps and need not converge. We use the centering step in the proof of \citet[Lemma~2]{BertiCrimaldiPratelliRigo2011}. Since $D_{i+1}=O(i^{-1})$, the martingale difference series $\sum_{i\ge1}i\{D_{i+1}^2-E(D_{i+1}^2\mid\mathcal F_i)\}$ converges almost surely by square summability. Summation by parts replaces $n\sum_{i\ge n}D_{i+1}^2$ by $n\sum_{i\ge n}\omega_i^2\operatorname{Var}_{Q_i}(f)$ up to $o(1)$ almost surely. The deterministic tail estimate above gives $n\sum_{i\ge n}\omega_i^2\to1$, so the predictable sum tends to $\operatorname{Var}_{Q_\infty}(f)$, and $\sup_{i\ge1}i^{1/2}|D_{i+1}|$ is bounded.

For identity updates $K_i=I$ with constant harmonic multiplier $\omega_i=g/(a+i+1)$, where $g>1/2$ and $a+1>g$ (\mainref{rem:predictive-occupation-compensating-gain}), the same variance recursions give $nv_n=n\sum_{i=n}^\infty\omega_i^2+O(n^{-1})\to g^2$ and $ns_n\to g^2/(2g-1)$, while the initial bias $\prod_{i<n}(1-\omega_i)(Q_0\Phi-P\Phi)=O(n^{-g})=o(n^{-1/2})$ vanishes at $n^{1/2}$ scale.

For the external scalar sampling limit of i.i.d.\ bounded observations $Y_i$ of positive variance, setting response $x-Y_i$ with unit slope and step $g/i$ yields both asymptotic normality and second-moment convergence by \citet[Theorem~9]{Chung1954}, since bounded noise satisfies condition~(VII). Coupling the $g/(a+i)$ and $g/i$ recursions on the same observations gives a difference satisfying $\delta_i=(1-g/i)\delta_{i-1}+O(i^{-2})$ since the shifted iterates are bounded. Beyond finitely many steps $\prod_{j=k+1}^n(1-g/j)=O\{(k/n)^g\}$, so $\delta_n=O\{n^{-\min(g,1)}\log n\}=o(n^{-1/2})$ uniformly across sample paths. The same limit follows by taking drift and noise multiplier $ig/(a+i)$ in \citet[Theorem~2.2]{Fabian1968}. The continuation variance requires the martingale tail above.

\paragraph{Power-law step weights and asymptotic overcoverage}
Consider now identity updates $Q_{i+1}=Q_i+\omega_i(\delta_{X_{i+1}}-Q_i)$ with slower power-law weights $\omega_i=(a+i+1)^{-\zeta}$, where $1/2<\zeta<1$ and $a>0$ (\mainref{rem:predictive-occupation-compensating-gain}), and let $f:E\to\mathbb R$ be a bounded scalar feature with $\sigma^2=\operatorname{Var}_P(f)>0$. Set $b_n^2=\sum_{i=n}^\infty\omega_i^2$, so $b_n^2\sim n^{1-2\zeta}/(2\zeta-1)$ as $n\to\infty$. Under $P^\infty$, the sampling variance is $\sigma^2s_n$, where the variance factor $s_n$ satisfies $s_0=0$ and $s_{i+1}=(1-\omega_i)^2s_i+\omega_i^2$. Put $\delta_i=s_i/\omega_i-1/2$; using $(1-\omega_i)^2\omega_i+2\omega_i^2-\omega_{i+1}=(\omega_i-\omega_{i+1})+\omega_i^3$ and $\omega_i/\omega_{i+1}=1+O(i^{-1})=1+o(\omega_i)$ gives
\[
\delta_{i+1}=(1-\omega_i)^2\frac{\omega_i}{\omega_{i+1}}\delta_i+\frac{\omega_i-\omega_{i+1}+\omega_i^3}{2\omega_{i+1}}
=\bigl\{1-2\omega_i+o(\omega_i)\bigr\}\delta_i+o(\omega_i).
\]
For every $\varepsilon>0$, $|\delta_{i+1}|\le(1-\omega_i)|\delta_i|+\varepsilon\omega_i$ for all large $i$, so $\sum_i\omega_i=\infty$ forces $\delta_n\to0$, i.e., $s_n/\omega_n\to1/2$ and $\sigma^2s_n\sim\sigma^2\omega_n/2$. Meanwhile, the initial bias factor $\beta_n=\prod_{i=0}^{n-1}(1-\omega_i)\le\exp(-\sum_{i=0}^{n-1}\omega_i)$ decays exponentially in $n^{1-\zeta}$, whereas $b_n^{-2}\asymp n^{2\zeta-1}$ and $s_n/b_n^2\sim\frac12(2\zeta-1)n^{\zeta-1}\to0$. Thus $E_P\{(Q_nf-Pf)^2\}=O(\beta_n^2)+\sigma^2s_n=o(b_n^2)$, whence $b_n^{-1}(Q_nf-Pf)\to0$ in $P^\infty$-probability, and applying the same recursion to $f$ and $f^2$ yields $\operatorname{Var}_{Q_n}(f)\to\sigma^2$ in $P^\infty$-probability. Moreover, since $\sum_{i\ge n}\omega_i^4\le\omega_n^2b_n^2\le b_n^4$, \eqref{eq:predictive-occupation-deterministic-refresh-covariance} gives $v_n=1-\prod_{i\ge n}(1-\omega_i^2)=b_n^2\{1+O(b_n^2)\}$ and hence $\operatorname{Var}_n^*(Q_\infty f)/b_n^2=(v_n/b_n^2)\operatorname{Var}_{Q_n}(f)\to\sigma^2$ in $P^\infty$-probability.

Under continuation $\mathsf P_n^*$, $(Q_if)_{i\ge n}$ and $(Q_if^2)_{i\ge n}$ are bounded martingales; by Doob's $L^2$ maximal inequality, $\mathsf E_n^*\sup_{i\ge n}\{(Q_if-Q_nf)^2+(Q_i(f^2)-Q_n(f^2))^2\}\le 4C_f b_n^2\to0$, so $\sup_{i\ge n}|\operatorname{Var}_{Q_i}(f)-\operatorname{Var}_{Q_n}(f)|\to0$ in $\mathsf P_n^*$-probability on every history. Stop the continuation at $N_n=n^2$. The normalized omitted tail $b_n^{-1}(Q_\infty f-Q_{n^2}f)$ has conditional second moment at most $\|f\|_\infty^2 b_n^{-2}\sum_{i\ge n^2}\omega_i^2=O(n^{1-2\zeta})\to0$. On $n\le i<n^2$, the normalized martingale differences $D_{n,i}=b_n^{-1}\omega_i\{f(X_{i+1})-Q_if\}$ satisfy $|D_{n,i}|\le 2\|f\|_\infty\omega_n/b_n=O(n^{-1/2})\to0$, while along any sequence of histories with $\operatorname{Var}_{Q_n}(f)\to\sigma^2$, their predictable quadratic variation $b_n^{-2}\sum_{i=n}^{n^2-1}\omega_i^2\operatorname{Var}_{Q_i}(f)$ converges to $\sigma^2$ in $\mathsf P_n^*$-probability. By \eqref{eq:predictive-occupation-scalar-martingale-clt} (\Cref{sec:predictive-occupation-a-bounded-increment-hilbert-martingale-limit}) and the negligible tail, $\mathcal L_n^*\{b_n^{-1}(Q_\infty f-Q_nf)\}\Rightarrow N(0,\sigma^2)$ in $P^\infty$-probability. Consequently, for every $\alpha\in(0,1)$, the scaled conditional equal-tailed endpoints converge to $\pm\sigma z_{1-\alpha/2}$ in $P^\infty$-probability while $b_n^{-1}(Pf-Q_nf)\to0$, straddling the target and proving $P^\infty\{Pf\in I_{n,\alpha}(f)\}\to1$.

\paragraph{Gaussian-copula minorization boundary}
Writing $F_Q$ for the distribution function of $Q$ and $c_\rho$ for the bivariate Gaussian copula density at correlation $\rho$, the continuous-$F_Q$ update of \citet[arXiv:1508.07448v5, (10)--(12)]{HahnMartinWalker2018} uses $K_Q(x,dy)=c_\rho\{F_Q(x),F_Q(y)\}Q(dy)$ (with row $Q$ at ranks $0,1$), and \citet[(2.2)]{HolmesWalker2023} take weight $(a+i+1)^{-1}$ at parameter $a+1$. At $\rho=0$, $c_0\equiv1$ gives complete refresh $K_Q(x,\cdot)=Q$. For $0<|\rho|<1$ and continuous $F_Q$, every interior row $x$ ($0<F_Q(x)<1$) is equivalent to $Q$, yielding strictly positive first-step variance loss for every bounded scalar feature of positive $Q$-variance. \citet[Corollary~1 and~(4.4)--(4.6)]{FongHolmesWalker2023} supply the martingale interpretation, note insufficient spread at $(i+1)^{-1}$, and introduce the larger weight $(2-i^{-1})/(i+1)$; however, for continuous $F_Q$, $0<|\rho|<1$, and every interior row $x$ with $u=F_Q(x)\in(0,1)$, writing $x_u=\Phi_{\mathrm N}^{-1}(u)$ and $x_v=\Phi_{\mathrm N}^{-1}(v)$ gives
\[
c_\rho(u,v)=(1-\rho^2)^{-1/2}\exp\!\left\{-\frac{\rho^2(x_u^2+x_v^2)-2\rho x_u x_v}{2(1-\rho^2)}\right\}\longrightarrow0
\qquad(v\to0\text{ or }v\to1).
\]
Thus, for continuous $F_Q$ and $0<|\rho|<1$, no interior row $K_Q(x,\cdot)$ admits a positive lower multiple of $Q$, so any larger harmonic weight $g_i/(a+i+1)$ with $g_i>1$, including the weight $(2-i^{-1})/(i+1)$ of \citet{FongHolmesWalker2023}, eventually violates minorization $K_Q(x,\cdot)\ge(1-g_i^{-1})Q$ and leaves the invariant Markov class \mainref{eq:predictive-occupation-harmonic-update}.

\subsection{Uniform finite-sample scalar coverage bound}\label{sec:predictive-occupation-finite-sample-budget-proof}

\begin{proposition}\label{prop:predictive-occupation-finite-sample-budget-coverage}
In the bounded-operator budget regime of \mainref{thm:predictive-occupation-coverage-under-adaptive-sublinear-intervention-budgets}, let $f=c_0+T\Psi:E\to\mathbb R$ be a bounded scalar feature with $\sup_x|f(x)|\le B_f<\infty$ and $\sigma^2=\operatorname{Var}_P(f)\ge v>0$. Put
\[
d_n=\left\{\frac{1+m(n)}n\right\}^{1/3},\qquad
b_n=\sup_{k\ge n}\frac{m(k)}k.
\]
There exists a constant $C<\infty$, depending only on $(a,m,B,L,\|T\|,B_f,v)$ and uniform over $Q_0$, all sampling laws $P$ with $\operatorname{Var}_P(f)\ge v$, and all admissible predictable policies obeying \eqref{eq:predictive-occupation-every-history-budget}, such that for every $n\ge1$,
\begin{equation}\label{eq:predictive-occupation-finite-sample-scalar-coverage-bound}
\sup_{\alpha\in(0,1)}\bigl|P^\infty\bigl\{Pf\in I_{n,\alpha}(f)\bigr\}-(1-\alpha)\bigr|
\le C\bigl(d_n+b_n^{1/3}\bigr).
\end{equation}
\end{proposition}

\begin{proof}
For random variables $V,W$ with $E|V-W|^2\le e^2$, suppose $\sup_x|\Pr(W\le x)-G(x)|\le\delta$ for a distribution function $G$ with density bounded by $M$. Shifting cutoffs by $t>0$ and bounding $\Pr(|V-W|>t)$ gives $\sup_x|\Pr(V\le x)-G(x)|\le\delta+Mt+e^2/t^2$.

\emph{Step~1 (Sampling center).} By the i.i.d.\ Berry--Esseen bound \citep[Theorem~2.1.3]{Vershynin2018} applied after standardization, with $|f-Pf|\le 2B_f$ and $\sigma^2\ge v$, $\sup_x|P^\infty\{n^{1/2}(\mathbb P_nf-Pf)\le x\}-\Phi_{\mathrm N}(x/\sigma)|\le C_1n^{-1/2}$. Applying the $L^2$ centering bound \eqref{eq:predictive-occupation-intervention-empirical-equivalence-proof} with $t=d_n$ and $M=(2\pi v)^{-1/2}$ yields $\sup_{x\in\mathbb R}|P^\infty\{-n^{1/2}(Q_nf-Pf)\le x\}-\Phi_{\mathrm N}(x/\sigma)|\le C_2d_n$ (matching left limits as well).

\emph{Step~2 (Dirichlet gamma-process Berry--Esseen bound).} Fix any probability measure $q$ on $E$ with $v_q=\operatorname{Var}_q(f)\ge v/2$, put $s=a+n$, and draw $D\sim\operatorname{DP}(sq)$ as $(\sum_{j=1}^n G_j)/\sum_{j=1}^n G_j(E)$, where $G_1,\ldots,G_n$ are i.i.d.\ rate-$1$ gamma random measures of shape $(s/n)q$, using the gamma normalization of \citet[Theorem~2]{Ferguson1973} and the rowwise $n$-block split in the first display of the proof of \citet[Theorem~4.2]{James2008}. Compare \citet[Appendix~A6, Lemma~3]{ZhangFengHu2026}, whose Theorem~3(i) states an $O(s^{-1/2})$ fixed-base scalar rate. We require uniformity across all eligible bases at step $n$. For $x\in\mathbb R$, set $d=xn^{-1/2}$ and $h=f-qf-d$. Since $\sum_{j=1}^n G_j(E)>0$ almost surely, $n^{1/2}(Df-qf)\le x$ if and only if $\sum_{j=1}^n G_jh\le0$. Moving the cutoff inside the unnormalized integral is due to \citet[Theorem~2.5 and~(2.9)]{HannumHollanderLangberg1981} for the Dirichlet process, with a general version in \citet[p.~564, before~(4)]{RegazziniLijoiPrunster2003}, and avoids a separate denominator-ratio estimate.

Each summand $W_j=G_jh$ has mean $\mu_W=-(s/n)d$, variance $\sigma_W^2=(s/n)(v_q+d^2)\ge v/2+d^2$, and fourth cumulant $6(s/n)qh^4$, so $E\{(W_1-\mu_W)^4\}/\sigma_W^4\le C_3<\infty$ uniformly over $x\in\mathbb R$, $n\ge1$, and $q$ with $v_q\ge v/2$. The standardized third absolute moments are therefore uniformly bounded. Applying the same Berry--Esseen bound to each row gives $\Pr\{n^{1/2}(Df-qf)\le x\}=\Phi_{\mathrm N}\{x(s/n)^{1/2}(v_q+x^2/n)^{-1/2}\}+O(n^{-1/2})$ uniformly. Setting $z=x/v_q^{1/2}$, when $|z|\le\{n/\max(1,4B_f^2)\}^{1/2}$ the two normal arguments differ by at most $C_4|z|(1+z^2)/n$ and have intermediate density at most $C_5e^{-z^2/8}$, whereas for larger $|z|$ both arguments have the same sign and absolute values at least $\{n/\max(2,8B_f^2)\}^{1/2}$, giving $\sup_{x\in\mathbb R}|\Pr\{n^{1/2}(Df-qf)\le x\}-\Phi_{\mathrm N}(x/v_q^{1/2})|\le C_6n^{-1/2}$ uniformly over $q$ with $v_q\ge v/2$.

\emph{Step~3 (Posterior comparison and variance replacement).} On every history, $\mathfrak d_i(f)\le 4B_f^2u_i$, and grouping $i\ge n$ into dyadic blocks $[2^rn,2^{r+1}n)$ gives $\Omega_n(f)\le 4B_f^2n\sum_{r=0}^\infty(2^rn)^{-2}m(2^{r+1}n)\le 16B_f^2b_n$. By \eqref{eq:predictive-occupation-general-budget-tv-and-feature}, $|v_{Q_n}-v_{\mathbb P_n}|\le 6B_f^2\{a+m(n)\}/(a+n)$, while Chebyshev's inequality on the first two empirical moments gives $P^\infty(|v_{\mathbb P_n}-\sigma^2|>n^{-1/3})\le C_7n^{-1/3}$. Take $\eta_n=C_8(d_n+b_n^{1/3})$; when $\eta_n\ge1/4$ \eqref{eq:predictive-occupation-finite-sample-scalar-coverage-bound} holds trivially by enlarging $C$, so assume $\eta_n<1/4$ with $C_8$ chosen large enough that on the event $\mathcal E_n=\{|v_{\mathbb P_n}-\sigma^2|\le n^{-1/3}\}$, we have $|v_{Q_n}-\sigma^2|\le C_9d_n\le v/2$ and hence $v_{Q_n}\ge v/2$. On $\mathcal E_n$, $|\Phi_{\mathrm N}(x/v_{Q_n}^{1/2})-\Phi_{\mathrm N}(x/\sigma)|\le C_{10}|v_{Q_n}-\sigma^2|\le C_{11}d_n$ uniformly in $x$, and coupling $Z_n$ to $\widetilde Z_n$ via \mainref{thm:predictive-occupation-exact-covariance-loss-and-future-occupation} with $t=d_n+b_n^{1/3}$ yields $\sup_{x\in\mathbb R}|\mathsf P_n^*\{n^{1/2}(\Theta_\infty-Q_nf)\le x\}-\Phi_{\mathrm N}(x/\sigma)|\le\delta_n:=C_{12}(d_n+b_n^{1/3})$.

\emph{Step~4 (Random quantile brackets).} On $\mathcal E_n$, for every $p\in(0,1)$, the deterministic normal quantiles $\sigma z_{(p-\delta_n)\vee0}$ and $\sigma z_{(p+\delta_n)\wedge1}$ (with $z_0=-\infty$ and $z_1=\infty$) bracket $n^{1/2}\{\xi^*_{n,p}(f)-Q_nf\}$. Use left limits at the lower endpoint to include atoms and take the inner interval to be empty if $1-\alpha\le 2\delta_n$. Applying these inner and outer deterministic brackets at $p=\alpha/2$ and $p=1-\alpha/2$ on $\mathcal E_n$, together with Step~1 for $-n^{1/2}(Q_nf-Pf)$ and $P^\infty(\mathcal E_n^c)\le C_7d_n$, bounds $|P^\infty\{Pf\in I_{n,\alpha}(f)\}-(1-\alpha)|\le 2\delta_n+C_{13}d_n$ uniformly over $\alpha\in(0,1)$, proving \eqref{eq:predictive-occupation-finite-sample-scalar-coverage-bound}.
\end{proof}

The future fraction $b_n$ (or its dyadic tail sum $\sum_{r\ge0}2^{-r}m(2^{r+1}n)/(2^{r+1}n)$) cannot be omitted from a bound uniform over irregular sublinear schedules: for any large $N$, take $M_i(x,\cdot)=Q_i$ with $u_i=0$ for $i<N$ and $i\ge N^2$ and $u_i=1$ on $[N,N^2)$. The budget $m(k)=\sum_{i<k}u_i$ satisfies $m(N)=0$ and $m(k)\le N^2=o(k)$ as $k\to\infty$, yet at $n=N$ the opinion remains fixed until $N^2$. The conditional variance of $Q_\infty f$ is at most $B_f^2/(a+N^2+1)$, so the scaled endpoint distances from $Q_Nf$ vanish at each fixed level. Since $N^{1/2}(Q_Nf-Pf)\Rightarrow N(0,\sigma^2)$ with $\sigma^2>0$, this drives coverage at $n=N$ to zero as $N\to\infty$.

\section*{Acknowledgments}
\noindent\textit{Statement on AI use.}
The author built and directed a virtual research lab using AI models from
OpenAI, Anthropic, Google, Z.ai, and Moonshot AI. The agents contributed
throughout the project. They explored ideas, reviewed the literature,
developed and critiqued proofs and counterexamples, wrote code, checked
calculations and figures, and formalized results in Lean. They also helped
draft, edit, and typeset the paper.
The author set the research direction, reviewed the full paper, and takes
full responsibility for its integrity, originality, and correctness,
including its results, arguments, references, and disclosures.

\noindent\textit{Formal verification.}
The formalization compiled with Lean~4.37.1. The standard Lean kernel
and Nanoda independently checked the exported proofs. An axiom audit
found no reliance on proof placeholders in the audited results.

The author received no funding for this work.

\bibliographystyle{plainnat}
\bibliography{references}
\end{document}